\documentclass[11pt]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{lmodern,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks}
\hypersetup{
  pdftitle={The Auslander Conjecture in All Dimensions via Semisimple Projection Dimension Bounds},
  pdfauthor={Qian Peng and Peiwei Wu},
  bookmarksnumbered=true,
  bookmarksdepth=2
}

\newtheorem*{mainthm}{Main theorem (Auslander conjecture)}
\newtheorem*{dimthm}{Dimension theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{The Auslander Conjecture in All Dimensions via Semisimple Projection Dimension Bounds}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\makeatletter
\let\fulltitle\@title
\renewcommand{\@title}{\parbox{.72\linewidth}{\centering\fulltitle}}
\renewcommand{\l@section}{\addvspace{.075em}\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\maketitle

\begin{abstract}
We prove Auslander's conjecture in all dimensions. Every affine
crystallographic group on \(\mathbb R^n\), \(n\ge1\), is virtually
polycyclic and hence virtually solvable.

The proof rests on a dimension bound for proper actions on unipotent
homogeneous spaces, without assuming cocompactness. If a noncompact
simple factor survives the affine reduction, we obtain, up to finite
index, jointly faithful discrete projections to disjoint semisimple
subproducts. Their images admit classifying spaces of total dimension
strictly less than that of the homogeneous space. For a compact
quotient this contradicts nonvanishing of top homology.

For faithful crystallographic actions the index of the solvable radical
divides Minkowski's \(M(n)\) and has maximum \((n+1)!\) for
\(n\ge22,\ n\ne24\). The universal torsion-free and poly-\(\mathbb Z\)
indices form \(M(n)\mathbb Z_{>0}\). For sufficiently large \(n\) the
sum-zero lattice with coordinate permutations maximizes the least
polycyclic index without normality.
\end{abstract}

\begingroup
\small\linespread{.96}\selectfont
\tableofcontents
\endgroup
\clearpage

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

\subsection*{Affine crystallographic groups}

By Bieberbach's theorem, a discrete group of Euclidean motions with compact
quotient contains a lattice of translations of finite index. How much of
this conclusion survives if we allow arbitrary affine transformations
\(x\mapsto Ax+b\), with \(A\) invertible?

We call an action by elements of \(\operatorname{Aff}(\mathbb R^n)\)
\emph{crystallographic} if it is properly discontinuous and has compact
quotient. Thus a compact set meets its image under only finitely many group
elements. For a torsion-free group the quotient is a compact complete
affine manifold. Auslander's conjecture~\cite{Au64} concerns the
fundamental groups of these manifolds. We prove it in the following form,
allowing finite point stabilizers.

\begin{mainthm}
For every \(n\ge1\), every affine crystallographic group on \(\mathbb R^n\) is virtually solvable.
In fact it is virtually polycyclic.
\end{mainthm}

Here a virtually solvable group has a solvable subgroup of finite index,
and a polycyclic group has a finite subnormal series with cyclic quotients.
The stronger conclusion of virtual commutativity already fails in
dimension three. In exponential coordinates on the real Heisenberg group,
left translations are affine by the two-step Campbell--Hausdorff formula.
An integral Heisenberg lattice acts crystallographically, and nonzero
powers of two noncommuting generators still do not commute.

In the same dimension one can see why compactness matters.
Milnor~\cite{Mi77} asked whether the fundamental group of a complete
affine manifold could contain a nonabelian free group. Fried and
Goldman~\cite{FG83} proved Auslander's conjecture in dimension three,
ruling this out in the compact case. In that very dimension
Margulis~\cite{Ma83} constructed proper affine actions of nonabelian
free groups, necessarily with noncompact quotient.

One way of exploiting compactness is to compare two spaces on which
the same group acts. Following his work on generalized Lorentz space
forms~\cite{To90}, Tomanov~\cite{To16} considers algebraic homogeneous
spaces whose stabilizer contains a maximal reductive subgroup.
After removing the part of the acting group lying in the solvable
radical, one can bound the dimension of the resulting compact quotient
by that of the symmetric space of the semisimple group. Tomanov proves
virtual solvability in this setting when each simple factor of the
Levi subgroup has real rank at most one. His Levi subgroup is semisimple.
Our Levi group \(L\) is reductive and may have a central torus.

Abels, Margulis and Soifer developed proximal methods~\cite{AMS95}
and combined dynamics with dimension comparisons in their work on
the conjecture~\cite{AMS12,AMS20}. Theorem~1.2 of
Abels, Margulis, Slutsky and Soifer~\cite{AMSS26} proves the conjecture
for \(n<7\). The two questions at the end of~\cite{AMS20} pinpoint
the difficulty in dimension seven. Could the linear holonomy
be Zariski dense in \(\mathrm{SO}(4,3)\), or in the split group of type
\(G_2\) in its seven-dimensional representation? Their symmetric spaces
have dimensions \(12\) and \(8\), respectively. Neither \(7\le12\) nor
\(7\le8\) gives a contradiction. In the orthogonal case even the sign
of a hyperbolic element used in the dynamical argument is unchanged by
inversion.

We shall keep the dimension comparison, but look for smaller classifying
spaces. The gain can be seen quite explicitly in signature \((4,3)\).
Under a growth bound described below, a discrete torsion-free projection
admits a classifying space of dimension at most \(6\) in place of the
symmetric space of dimension \(12\). This is small enough to exclude
a compact quotient in dimension seven by top homology. The problem
is to deduce enough such bounds from properness, especially when
several simple factors act on the same vector space.

\subsection*{The dimension estimate}

As Danciger, Gu\'eritaud and Kassel~\cite[\S1.1]{DGK18} observe,
Auslander's conjecture is equivalent to saying that every group acting
properly discontinuously by affine transformations on \(\mathbb R^n\)
is virtually solvable or has virtual cohomological dimension less than \(n\).

Chapter~\ref{ch:1} reduces the affine action, up to finite index and
a solvable kernel, to a proper cocompact action of a torsion-free
group \(\Delta\) on a contractible manifold of dimension \(d\).
If the reduced group is infinite, the quotient is a closed aspherical
\(d\)-manifold. In that case its homology with coefficients \(\mathbb F_2\)
is nonzero in degree \(d\). This remains true in every finite cover.

Suppose \(\Delta\) embeds in a product of groups with classifying CW
complexes of dimensions \(d_1,\ldots,d_k\). Tensoring their cellular
resolutions over \(\mathbb F_2\) and restricting to \(\Delta\) gives a
free resolution of length at most \(d_1+\cdots+d_k\). A sum strictly
less than \(d\) would contradict top homology.

Where can we find such a product? The projection to the product of
all adjoint simple factors is discrete and faithful, yet the image
in a single factor may be dense. When a noncompact factor is present,
we select disjoint subproducts so that, up to finite index, \(\Delta\)
is a subdirect product of discrete images with \(d_1+\cdots+d_k<d\).
We need this strict CW dimension bound without cocompactness. In the
induction a subgroup of the joint kernel acts properly on a smaller
orbit whose quotient need no longer be compact.

\begin{dimthm}
Let \(G=U\rtimes L\) be a connected real linear algebraic group with unipotent radical \(U\) and
reductive Levi group \(L\). Let \(B\subset U\) be an algebraic subgroup normalized by \(L\). The
action on \(U/B\) is by left translation and the automorphisms induced by \(L\). Suppose a finitely
generated algebraically dense subgroup \(\Delta\) acts properly discontinuously there and its
projection to the product of the adjoint simple factors of \(L\) is discrete and faithful. Suppose
also that at least one of these factors is noncompact. Put \(d=\dim_{\mathbb R} U/B\).

Then \(d>0\). Up to finite index there are disjoint nonempty subproducts of the adjoint factors such
that their individual projected images are discrete, the joint projection is injective and the sum
of the dimensions of classifying CW models for the individual images is at most \(d-1\).

More precisely, the same sum is at most \(\dim_{\mathbb R}(B'/B)-1\)
for every \(L\)-normalized algebraic subgroup \(B\le B'\le U\) such
that \([L,L]\) acts trivially on \(U/B'\).
\end{dimthm}

The stabilizer \(B\) need not be normal in \(U\), so \(U/B\) need
not even be a group. Coordinates adapted to the lower central series
give the triangular action \eqref{eq:1.4}. On each layer the action is
affine once the preceding coordinates have been specified, with
polynomial dependence on those coordinates. In the vector group case
with \(B=1\), one may take \(B'\) to be the span of all \(su-u\) for
\(s\in[L,L]\), \(u\in U\). Only this span enters the sharper estimate,
even if the center of \(L\) acts on the remaining directions.

For a compact quotient the homology argument now excludes every
noncompact simple factor. A discrete subgroup of the remaining compact
product is finite. The structure of the kernel removed in the reduction
then gives virtual polycyclicity.

In particular the main theorem implies Conjecture~10.1
of~\cite{AMSS26} on invariant quadratic forms and answers Question~10.2
there negatively. Indeed the derived word identities pass to the
Zariski closure of a solvable subgroup of finite index. Thus the
identity component of the Zariski closure of the linear holonomy is
solvable. In dimension \(2n+1\) this rules out Zariski density in
\(\mathrm{SO}(n+1,n)\) even for odd \(n\ge1\). The obstruction to
proper discontinuity in~\cite{AMS26} concerns semisimple part
\(\mathrm{SO}(n+1,n)\) in dimension \(2n+2\) for even \(n\).

\subsection*{From the size of an orbit to the dimension of a classifying space}

For a discrete torsion-free projection the symmetric space quotient
is a classifying manifold. We bound its homotopy dimension by counting
the nonpositive eigenvalues of the Hessian of a smooth exhaustion.

The estimate involves a count of group elements in sets defined by
singular values. As the point of evaluation ranges over a possibly
noncompact quotient, the center of the set moves. In a product even
the compact window in the auxiliary factors has to move with it.

For instance, let \(P\) be the real orthogonal model of signature
\((3,4)\), with no auxiliary factor. If the growth exponent
\(\beta_P\) of \eqref{eq:5.2} is at most \(1/2\), then \eqref{eq:5.9}
bounds the classifying dimension by
\[
                  (1+2\beta_P)\frac{24}{7}
                       \le \frac{48}{7}<7 .
\]
Since the dimension is an integer, it is at most six. The orientation
argument of \S\S\ref{sec:7.2}--\ref{sec:7.3} is one way of obtaining
the required bound on \(\beta_P\). How does an orientation control
the size of an orbit?

Suppose that a single translate contains many elements. We arrange
that the images of small sets under two of them meet at a common
point. Their quotient carries a point of one small set into the other,
and the center has disappeared. The choice of the two elements allows
us to compare each minor of the quotient with the same minor of its
inverse. Thus even when the quotient escapes to infinity, we retain
information about the limit of its graph in the direct sum of two
copies of the representation space.

In signature \((3,4)\) we start with two opposite null two-planes
and an equivariant orientation satisfying \eqref{eq:7.3}. Adjoining
the same null vector perpendicular to both gives two maximal null
planes. Their orientations project with opposite signs onto a fixed
positive three-space by \eqref{eq:7.4}.
A large count would allow us to carry one two-plane arbitrarily
close to the other while returning a small perturbation of the last
vector to a neighborhood of itself. This is impossible since the
connected group preserves the sign of the projection.

For \(\mathrm{SL}_m(\mathbb R)\) with \(m=2r+1\ge3\), a growth exponent
\(\beta_P>1\) would give a sequence of returns along which \(s\) singular values
tend to infinity and \(s\) to zero, with \(1\le s\le r\).
If \(s<r\), we obtain two orders of the coordinate lines, increasing
and decreasing on \([s+1,m-s]\) and identical elsewhere. The closure
properties of the available positions do not allow us to cancel the
first permutation to isolate the reversal. Instead we transport
refinements around quadrilaterals of opposite partial flags. A continuous
equivariant orientation of the middle quotient line would then orient
the tautological line over a real projective line. When \(s=r\),
the single residual slot admits no nontrivial reversal, and we compare
orientations directly at opposite partial flags using \eqref{eq:7.2}.

\subsection*{Which projection to use}

A tangent direction can belong to a tensor product on which several
simple factors act. To avoid counting it more than once, we assign
dimensions on the original tangent space, before taking any kernels
(Proposition~\ref{prop:allocation}). For a set \(\mathcal T\) of
factors we reserve the full symmetric space dimensions. Each
irreducible constituent of the complexified tangent representation
of the noncompact semisimple algebra then involves at most one
absolute factor outside \(\mathcal T\).

Proposition~\ref{prop:selection} is the induction step. As long
as the joint kernel is nontrivial, we
find another discrete projection within its assigned dimension, using
only factors still available.

We apply Theorem~\ref{thm:alternatives} to \(\Delta\) on a subproduct
of the remaining factors. The first two cases give the desired projection.
In the third, simultaneous graph limits realize all connected residual
isometries with the opposite planes fixed. These limits and the density
assertion pass to any normal subgroup algebraically dense on the relevant
factors, allowing us to work on a smaller orbit.

\subsection*{Two difficulties with neutral directions}

Our proof for arbitrary linear holonomy through dimension eight used
a list of possible tangent modules~\cite[Theorem~1.1]{PW26a}. The allocation
above replaces that list. Our earlier proof in all dimensions assumed
reductive linear holonomy~\cite[Theorem~A]{PW26b}. We retain the periodic
flags, transport and graded approximation of both papers without invoking
their main theorems.

The triangular count in~\cite[Theorem~1]{PW26b} needs no cocompactness.
The descent to an affine quotient in~\cite[Theorem~C]{PW26b} requires
cocompactness and conditions on neutral brackets and the stabilizer.
Tracking two words on \(U/B\) gives our dimension bound without these
hypotheses.

Consider the Heisenberg algebra \([X,Y']=Z\) with weights \(1,-1,0\).
With stabilizer \(\exp(\mathbb RY')\) and representatives
\(\exp(xX+zZ)\), the action of \(\exp(tY')\) is
\[
                         (x,z)\longmapsto(x,z-tx).
\]
The origin is fixed, yet two points with the same \(z\) can acquire
different \(z\)-coordinates. On which sets can we follow a neutral
coordinate unambiguously?

The nonnegative and nonpositive weight spaces form two cylinders
meeting along the neutral space. Projection onto it gives the
\emph{label}. A lifted flag records a translated cylinder and how to
read its labels. For opposite lifts either label determines the
intersection point. Bounded labels give bounded points uniformly
on compact sets of opposite pairs in fixed charts.

Now let the stabilizer be trivial. The Heisenberg commutator
\([\exp(tX),\exp(tY')]=\exp(t^2Z)\) can move arbitrarily far in the
center while projecting to the identity in the abelianization.
Yet it is in an abelianization that we can choose our increments.
How can we control a return upstairs?

We compare two words \(W_1,W_2\). A \emph{connector} brings the forward reference
flag opposite the reverse one. A \emph{junction} \(h\) sends the reverse
flag to an opposite flag. Under \(W_1hW_2^{-1}\) a label travels back
along the second word, crosses the junction and continues along the
first. As the words grow, the transfer at the junction varies. The
correction on the right in \eqref{eq:11.12} absorbs this variation into
the second product. The normalized products have the same projected
Levi coordinate.

We choose the words so that at regular intervals both products differ
from a common motion by bounded left factors in the effective neutral
group. This motion conjugates a fixed junction representative.
Strict separation of the moved weights from zero would let us contract
their weight spaces and find bounded fixed points of the conjugates.
By \eqref{eq:11.11} the escaping words \(W_1hW_2^{-1}\) would then carry
bounded points to bounded points. Properness forces \eqref{eq:11.9}.

For each junction there is a factor on which its sign differs from
that of every connector. For planes we pair oriented wedges. Comparison
with a common opposite flag orients the individual limit set continuously
and equivariantly. Such an orientation cannot extend to the whole flag
variety, forcing discreteness.

\subsection*{Why the inequality is strict}

The classifying dimensions of the final projections sum to at most
\(d\). Equality requires every constituent to contribute to a factor
outside \(\mathcal T\) and each such factor to exhaust its share.
The estimates from a residual three-space or a middle line save at
least one dimension. In the remaining cases of equality every
constituent has a split factor whose split torus acts without a zero weight.

Outside the finitely many weight kernels in the product of these
split tori, the eigenvalue \(1\) is absent on every layer at once.
By algebraic density some nonidentity element of \(\Delta\) satisfies
this Zariski open condition. The unique solution of \((I-A)x=b\) on
each layer of \eqref{eq:1.4} determines the right hand side on the next.
The resulting fixed point contradicts properness and torsion freeness.

For the sharper bound the same projections suffice. A sufficiently
deep derived subgroup fixes the base \(U/B'\) pointwise and still
projects Zariski densely to \([L,L]\). We solve the equations on the
fiber \(B'/B\), now using the lower central series of \(B'\) itself.

\subsection*{The index of a polycyclic subgroup}

How much can normality cost? Let \(\Lambda\) be the lattice of integral
points in \(\sum_{i=1}^5 x_i=0\). In \(\Lambda\rtimes\mathfrak S_5\)
the stabilizer of one letter lifts to a polycyclic subgroup of index
five, but the largest normal polycyclic subgroup is \(\Lambda\), of
index \(120\).

For a faithful crystallographic group \(\Pi\) the solvable radical
\(R\) is polycyclic. Thus the least polycyclic index is the least
index of a solvable subgroup of \(\Pi/R\), or \([\Pi:R]\) if we
require normality. For sufficiently large \(n\) the sum-zero example
on \(n+1\) letters maximizes both minima (Theorems~\ref{thm:indices}
and~\ref{thm:unrestricted}). Corollary~\ref{cor:extremal} classifies
the extremal quotients without normality.

For \(n\ge22,\ n\ne24\), the maximum of \([\Pi:R]\) is \((n+1)!\),
attained exactly when \(\Pi/R\cong\mathfrak S_{n+1}\). In dimension
\(24\) the Weyl groups and permutations of the three summands of
\(E_8^3\) give the sharp value \(6\cdot348364800^3>25!\).
Since \([\Pi:R]\mid M(n)\) in every dimension, lifting a Sylow \(p\)-subgroup
of \(\Pi/R\) gives a polycyclic subgroup of index dividing the
prime-to-\(p\) part of \(M(n)\). For \(n\ge1\) the universal torsion-free
and poly-\(\mathbb Z\) indices are precisely the positive multiples of \(M(n)\).

\subsection*{Guide to the proof}

The induction in \S\ref{sec:1.6} passes to a subgroup of the joint
kernel acting on a smaller orbit. The original tangent space still
determines the dimension available there.

On one factor, transport around quadrilaterals restricts flag positions
(Chapters~\ref{ch:2}--\ref{ch:4}). An orientation then rules out the
returns a large count would force, giving the growth bound for the
Hessian argument (Chapters~\ref{ch:5}--\ref{ch:7}). For exterior
powers an invariant cone suffices.

On a product we have to find the factor and the orientation together.
In the limits of Chapter~\ref{ch:8} the connected residual isometries
vary while the opposite planes stay fixed. Chapter~\ref{ch:9} supplies
one pair of flags on the remaining factors for all these choices.

Once we lift the flags to the smaller orbit, how freely can we
translate labels while approximating a prescribed Levi action?
For targets in a compact set, Proposition~\ref{prop:lists} gives
finite lists of letters. After one change of coordinates the convex
hulls of their abelian translations contain a common ball for every
target and input. The ball may miss zero, so we allow both words to
drift. Theorem~\ref{thm:tracking} shows that they can track the same
motion in the nilpotent group even with the summable errors introduced
by the moving junction.

By Theorem~\ref{thm:weights}, properness forces zero into the convex
hull of the moved weights. We test movement on neutral vectors fixed
by the compact representatives of the connector components. Can
different factors cancel one another? Projecting away the auxiliary
coordinates separates the regular factors. If a moved weight projects
to zero, a real plane factor already gives the comparison. In either
case Proposition~\ref{prop:comparison} gives, for each junction, a factor
with negative sign there and positive sign at every connector.
Chapter~\ref{ch:13} constructs the orientation on that factor and uses
normality to pass discreteness to the original group.

Chapter~\ref{ch:15} on indices uses only the conclusion of the main
theorem and can be read separately.

\emph{Conventions.} Sections and equations are numbered by chapter.
Algebraic density means real Zariski density. Ordinary closure and
density refer to the Lie group topology. When both groups occur,
\(\Delta\) acts on the original reduced space and \(\Gamma\) on a
smaller orbit. The original tangent space determines \(\mathcal T,\mathcal P\).
At each step \(P\) denotes the factors treated by partial planes,
\(S\) those treated by full flags and \(T\) the auxiliary product
with ordinarily dense projection.

\clearpage
\section{Reduction to a polynomial action with a discrete semisimple projection}\label{ch:1}

The solvable radical of the algebraic hull accounts for certain
directions in which the quotient is already compact. We shall divide
out these directions, retaining a proper cocompact action and a faithful
projection to a semisimple group. The order of the argument matters.
We prove discreteness of the projection while we still have the
original affine group at our disposal. After descent we shall have
a polynomial action on a homogeneous space, and it is the tangent
space of this new action that governs the choice of projections.

Let \(\Pi\) act properly discontinuously and cocompactly by affine
transformations on a finite-dimensional real affine space. The kernel
\(F\) is finite by properness. Conjugation on \(F\) shows that its
centralizer in \(\Pi\) has finite index, and the kernel on this
centralizer is \(Z(F)\), hence abelian. For now we work with the
faithful image. We restore the kernel in \S\ref{sec:13.6}.

Throughout, we work with linear algebraic groups in characteristic zero. We use real points and
specify identity components as needed. Algebraic density means real Zariski
density. Ordinary closure refers to the Lie group topology. On real unipotent
groups exponential and logarithm are polynomial inverses and all algebraic
subgroups are connected. For the structure results see Chapter~\ref{ch:14}.

\subsection{The unipotent orbit}\label{sec:1.1}

Properness implies discreteness. To see finite generation, consider
a relatively compact open set whose translates cover the space. Their
intersection graph is connected since the space is connected, and has
finite degree by properness. A path from the original set to any of its
translates expresses the translating element as a product from the finite
list of elements giving intersections with the original set.

Selberg's lemma, applied to the matrices in homogeneous coordinates,
gives a torsion-free subgroup of finite index. Passing further to finite
index, we may suppose that the algebraic closure \(G\) is connected and
that our group \(\Gamma\) lies in its real identity component. These
passages preserve cocompactness. Once the hull is connected they also
preserve algebraic density, since an irreducible variety cannot be
covered by finitely many translates of a proper closed subvariety.

Write \(G=U\rtimes L\) with \(U\) the unipotent radical and \(L\) reductive. The solvable radical is
\(R=U\rtimes Z(L)^\circ\), with algebraic identity component in this formula. The group \(L\) fixes
an origin \(o\) by complete reducibility on homogeneous coordinates. Its \(G\)-orbit is \(Uo\), on
which \(\Gamma\) acts. The smooth homogeneous space of this orbit is \(U/B\), \(B=U_o\), and is
contractible by the coordinates in \S\ref{sec:1.4} below. The action there is proper since compact
sets have compact images in the affine space. All the proper actions of the torsion-free group on
these spaces are free.

We use mod-two coefficients for homology. The original compact quotient has nonzero top homology,
and its universal cover is contractible. Thus the dimension of any classifying manifold of
\(\Gamma\) is at least the affine dimension. Applied to the orbit this gives equality. The orbit is
also closed. For completeness a unipotent linear group has closed orbits on a vector space, by
induction using a fixed line and the representation modulo the line. The lower-dimensional orbit is
closed and embedded by induction. Over one of its points the stabilizer acts by translations on the
affine fiber line, with image either zero or all translations by connectedness. Thus the orbit
upstairs is the full inverse image or a graph of a continuous section over that orbit. The section
is smooth using local sections of the lower orbit map, which exist by the homogeneous space theorem.
This proves the induction, including embeddedness. Applied to the
representation in homogeneous coordinates, it shows that \(Uo\) is
closed in the affine space. Being of full dimension, this orbit is
also open, and the affine space is connected.

\subsection{Why the semisimple image is discrete}\label{sec:1.2}

\begin{proposition}[Discreteness before descent]
For the torsion-free affine group \(\Gamma\) with connected hull \(G\) above,
the image in \(G/R\) is discrete.
\end{proposition}
\begin{proof}
We keep the solvable kernel so that a single change of basis can contract both
unipotent lifts. All iterated commutators then lie in one fixed discrete group.

Write \(S=[L,L]\). If the closure of the image of \(\Gamma\) in \(G/R\) had positive dimension, the
Lie algebra of its identity component would be a nonzero ideal by invariance under an algebraically
dense subgroup. Thus that component is semisimple. The closure of the commutator subgroup of the
image contains this component, by continuity and perfectness of connected semisimple groups. The
projection to \(L\) of \([\Gamma,\Gamma]\) lies in \(S\), which maps to the semisimple quotient up
to finite center. The map on real identity groups is a finite covering. Consequently the ordinary
closure of this latter projection in \(S\) has positive-dimensional identity component, with Lie
algebra again a semisimple ideal by algebraic density. Here we used that the finite central map is
proper on its image. The passage to real identity components preserves
the dimension of the closure, since a real algebraic group has only
finitely many components in its group of real points.

Fix a faithful matrix representation of \(G\). There are changes of basis \(a_t\),
\(t\to+\infty\), centralizing \(L\) and contracting every fixed element of \(U\) to identity under
conjugation. Indeed, the successive fixed spaces of \(U\), each taken on
the quotient by the preceding space, give an \(L\)-invariant filtration.
It exhausts the representation by unipotence. We split it by
\(L\)-invariant complements and multiply the \(j\)-th complement by \(t^j\), in
order from the first fixed space. All strictly upper blocks contract.

In a sufficiently small matrix neighborhood of identity we have
\[
  \|[g,x]-1\|\le \tfrac12\|x-1\|,\qquad [g,x]=g x g^{-1} x^{-1}.
  \tag{1.1}\label{eq:1.1}
\]
For a submultiplicative norm we can estimate the difference between
\(gx\) and \(xg\) before multiplying by the two inverses. Indeed,
\(gx-xg=(g-1)(x-1)-(x-1)(g-1)\), and the inverses are uniformly
bounded near the identity.

In the identity component of the closure in \(S\) above, choose a noncentral semisimple element
\(g\) from the actual projection of \([\Gamma,\Gamma]\) arbitrarily close to identity. This is
possible since the component is open in the closure, and the regular semisimple locus of the
connected semisimple subgroup is open dense. One can also take a neighborhood of a sufficiently
small regular Cartan exponential there. The simple ideals involved integrate to algebraic semisimple
factors up to finite center.

For this fixed \(g\), if \(x\) is sufficiently close to identity and \([g,x]\) commutes with \(g\),
then \(x\) commutes with \(g\). In fact \(xgx^{-1}\) then commutes with \(g\). In the complex
eigenspace decomposition of \(g\) this conjugate is block diagonal. For each eigenvalue \(\lambda\),
projection from \(xV_\lambda\) to \(V_\lambda\) is onto, by proximity to identity. Projecting the
eigenvalue equation shows that the corresponding diagonal block equals \(\lambda I\).

Since \(g\) is noncentral, the same projection contains an \(x\)
arbitrarily close to the identity which does not commute with \(g\).
We may thus arrange that the preceding implication holds throughout
the ball of radius \(\|x-1\|\) about the identity and that the two
matrices satisfy the smallness requirements of \eqref{eq:1.1} with
room to spare. The iterates of \(x\mapsto[g,x]\) stay in this ball.
If one were the identity, backwards induction would give commutativity
of \(x\) and \(g\).

On the other hand, for lifts of these elements in \([\Gamma,\Gamma]\)
a single \(a_t\) brings both into the neighborhood of \eqref{eq:1.1}
by conjugation. Their iterated commutators converge to the identity
in a fixed discrete group and hence are eventually trivial. Undoing
the conjugation and projecting to \(L\) gives the contradiction.
This proves discreteness in \(G/R\).
\end{proof}

\subsection{Removing the solvable kernel}\label{sec:1.3}

Put \(D=\Gamma\cap R\), and let \(H\) be its algebraic closure. It is normal in \(G\), since its
algebraic normalizer contains \(\Gamma\). Set \(U_H=H\cap U\). The orbit of \(H\) at each point is
just its \(U_H\)-orbit. Indeed the unipotent part of any element of \(H\) lies in \(U_H\), since
\(R/U\) is a torus. Its semisimple part \(s\) fixes some affine point \(x\), by the eigenspace
decomposition in homogeneous coordinates. For every \(u\in U\), \(s(ux)=[s,u]ux\) with \([s,u]\in
U_H\) by normality of both groups. Transitivity of \(U\) makes this argument applicable at every point.

\begin{lemma}[Compact fibers]
For the kernel \(D=\Gamma\cap R\) and hull \(H\) above, every \(U_H\)-orbit
has compact quotient by \(D\).
\end{lemma}
\begin{proof}
Let \(D_0=D\cap H(\mathbb R)^\circ\). It is normal and of finite
index in \(D\), and algebraically dense in \(H^\circ\). The algebraic
closure \(N\) of \(D_0\cap U\) is normal in \(H^\circ\). We first recall
why a discrete subgroup of a real unipotent group is a uniform lattice
in its algebraic closure \(N'\). A nontrivial such subgroup has a
nonidentity central element, central also in \(N'\) by density.
Its logarithm generates a closed central line group, meeting the discrete
subgroup in a lattice. Projection of the discrete subgroup along the line is discrete. Indeed a
convergent sequence of projections can be lifted into a fixed compact set by local sections and
multiplication by lattice elements. The induction hypothesis applies in the quotient, where density is preserved.
Compact lifts of a compact covering set in the quotient, together with the compact covering interval
in the central line, give cocompactness upstairs. This proves the assertion in particular for
\(D_0\cap U\) in \(N\).

The image of \(D_0\) in \(H^\circ/N\) is discrete by the same compact-lift argument. That algebraic
quotient is commutative, since \([R,R]\subset U\) and the commutator condition extends from \(D_0\)
by density. Its unipotent part is \(U_H/N\), with the remaining factor a torus. A discrete subgroup
of the connected real points of such a group is finitely generated abelian up to the finite kernel
of projection along the compact torus. Indeed that projection is proper and the image is a discrete
subgroup of a vector group. Its rank \(k\) is at least \(\dim(U_H/N)\), since the projection to the
additive unipotent part must span it by algebraic density. Thus a finite-index subgroup of \(D_0\)
is an extension of a free abelian group of rank \(k\) by \(D_0\cap U\).

The homology of this extension is nonzero in degree \(\dim N+k\).
Indeed a flag of direct summands of \(\mathbb Z^k\) gives successive
extensions by \(\mathbb Z\), starting with the fundamental group of
the closed aspherical nilmanifold for \(D_0\cap U\). Each extension
by an infinite cyclic group splits. The homology
sequence of the mapping torus gives at each step one-dimensional top homology one degree higher with
zero homology above, since the monodromy acts trivially on a one-dimensional space over \(\mathbb
F_2\). The same conclusion follows from the two-column group homology spectral sequence. Each \(U_H\)-orbit is a
contractible homogeneous space on which the indicated subgroup acts properly and freely. Hence
\[
  \dim(U_H x)\ \ge\ \dim N+k\ \ge\ \dim U_H .
  \tag{1.2}\label{eq:1.2}
\]
Equality holds. The quotient of the orbit by that subgroup is compact, since a connected noncompact
manifold without boundary has zero ordinary top homology. In particular the same compactness holds
for \(D\).
\end{proof}

There are two quotients to consider. Dividing by the discrete kernel
\(D\) leaves compact fibers, and collapsing these fibers gives a
homogeneous space again. For the first quotient, the action of
\(\Gamma/D\) on \(D\backslash(U/B)\) is proper and cocompact.
Indeed local sections give a compact set upstairs covering any given
compact set downstairs. Each return downstairs lifts to a return
upstairs after a \(D\)-correction.

For the second quotient consider the induced submersion
\[
 D\backslash(U/B)\longrightarrow X=U/(U_H B),\qquad Dx\longmapsto U_Hx .
\]
Here \(U_H B\) is algebraic by normality of \(U_H\). Each fiber
\(D\backslash(U_Hx)\) is connected and is compact by the lemma.
It follows that the submersion is proper. To see this, we transport a
fiber horizontally along short radial segments in a closed base ball,
using any smooth horizontal complement. Compactness gives
uniform existence, and each transported image is open by flow inversion and
closed by compactness. Connectedness makes it the whole fiber. This gives
compact inverse images locally. Properness thus descends to \(X\) by taking
inverse images of compact sets, and cocompactness by projection.

Since \(H\) fixes the orbit space, the action factors through \(G/H\), with
unipotent radical \(U/U_H\) acting by translations and Levi the image of
\(L\) acting by conjugation preserving the stabilizer. The map to \(G/R\)
factors through this quotient and embeds \(\Gamma/D\) discretely by
\S\ref{sec:1.2}. This gives the homogeneous-space reduction of~\cite[\S\S1--2]{To16}.

\subsection{The reduced setting and its coordinates}\label{sec:1.4}

Write \(\Delta=\Gamma/D\) and rename the reduced hull and stabilizer
\(G=U\rtimes L,B\), or start with the dimension theorem's hypotheses.
The finite central map from the semisimple quotient to the adjoint product
preserves discreteness. We work in the real identity groups. Selberg's lemma~\cite{Selberg}
gives a torsion-free subgroup of finite index in each finitely generated
linear group in characteristic zero. Applying it to \(\Delta\) and
each adjoint simple image, we intersect the preimages of the resulting
subgroups. This removes the finite kernel
and preserves algebraic density. Every adjoint subproduct image of every
subgroup is now torsion free. Later kernels need no finite generation,
and finite central lifts need not be torsion free. Put
\[
  X=U/B,\qquad V=\mathfrak u/\mathfrak b,\qquad
                d=\dim X=\dim_{\mathbb R}V .
  \tag{1.3}\label{eq:1.3}
\]

We need coordinates on \(X\) that will also be available on the
smaller orbits. The lower central series of \(\mathfrak u\) provides
them. At each successive level we choose \(L\)-invariant lifts of the image of
\(\mathfrak b\) from within \(\mathfrak b\), together with \(L\)-invariant complementary lifts
\(V_i\) of the rest of the level. The multiplication
\[
  (v,b)\longmapsto \exp(v)\exp(b),\qquad
                v\in\bigoplus_i V_i,\quad b\in\mathfrak b
\]
is a polynomial isomorphism onto \(U\). In the finite Baker--Campbell--Hausdorff formula the new
level is the sum of the two current terms plus a polynomial of previous levels, giving the inverse
recursively. This identifies \(X\) with the vector space in \eqref{eq:1.3}, and for \(g\in G\) with
Levi projection \(l(g)\) gives the action
\[
  (g x)_i=\rho_i(l(g))x_i+P_{g,i}(x_1,\ldots,x_{i-1}) .
  \tag{1.4}\label{eq:1.4}
\]
The Levi acts linearly, with representations \(\rho_i\), and the other terms are polynomial,
allowing constant terms. In particular \(X\) is contractible. No normality of \(B\) in \(U\) is
required.

In the affine reduction, every further finite cover of the compact quotient has
nonzero mod-two homology in degree \(d\). We set this fact aside until
\S\ref{sec:13.6}. For the dimension theorem, density on a noncompact factor forces
\(\Delta\) infinite, so properness alone gives \(d>0\).

\subsection{Dimension estimates from the original tangent representation}\label{sec:1.5}

Two simple factors may act on the same irreducible summand of the
tangent space. If we estimated their contributions independently,
we might count that summand twice. The following assignment lets us
use the whole symmetric space for some factors and singles out those
for which we must do better.
On the original tangent \(V\) count only the
noncompact simple real Lie algebras of its Levi, retaining multiplicities. Write \(d_i\) for the
dimension of the symmetric space of simple factor \(i\), zero on compact factors. Put \(e_i=1\) for
an absolutely simple algebra, \(e_i=2\) for a complex simple algebra considered as real. Call the
\(e_i\) simple summands of its complexification its absolute factors. Give each one the number
\(c_i=d_i/e_i\).

For an absolute factor of rank \(r\) with \(a\) positive roots, and any nontrivial irreducible
complex module of dimension \(n\),
\[
  c_i\le r+a\le f(n):=(n-1)(n+2)/2,\qquad
              c_i\le (n^2-1)/2\quad\text{if }e_i=2 .
  \tag{1.5}\label{eq:1.5}
\]
For a real form, extend a maximal split Cartan part to a Cartan algebra and refine the restricted
positives. The split rank is at most \(r\) and the sum of positive restricted multiplicities counts
at most \(a\) roots. For a complex group \(d_i=r+2a\). For the middle inequality represent the split
form faithfully at the Lie algebra level on \(\mathbb R^n\) by the split highest-weight
construction, using the real highest vector and split lowering operators. Equivalently conjugation
for the split form fixes the highest weight, so an antilinear intertwiner exists. Its square is
scalar and is positive on the one-dimensional highest line. Rescale it to square one and take its
fixed space. For a Cartan inner product its symmetric complement of dimension \(r+a\) embeds in
symmetric traceless matrices. The final inequality uses the embedding of the complex simple Lie
algebra in \(\mathfrak{sl}_n\).

\begin{proposition}[Separation of the absolute factors]\label{prop:allocation}
There is a set \(\mathcal T\) of simple real factors, including the compact ones, and numbers
\(b_i\ge0\) on all the others, with
\[
  d=\dim_{\mathbb R}V
         \ \ge\ \sum_{i\in\mathcal T}d_i
                 +\sum_{i\notin\mathcal T} e_i b_i ,
            \qquad b_i\le c_i .
  \tag{1.6}\label{eq:1.6}
\]
Each irreducible constituent of \(V_{\mathbb C}\) under the noncompact semisimple algebra is
nontrivial on \textbf{at most one absolute factor} outside \(\mathcal T\). On each absolute factor
above \(i\notin\mathcal T\), \(b_i\) is the sum of dimensions of its simple modules, once for each
constituent nontrivial there, omitting the dimensions of the other tensor factors. Multiplicities in
the decomposition under the noncompact semisimple algebra are counted. The sum agrees on conjugate
halves.
If equality holds in the dimension sum, every constituent has such a factor.
A constituent involving two or more noncompact absolute factors then has type
\(2\otimes2\) with a retained split \(\mathfrak{sl}_2\).
\end{proposition}
\begin{proof}
In a tensor of nontrivial simple modules of dimensions \(n,k_1,\ldots,k_u\)
let the first have largest size \(n\). We can reserve \(n\) at that
distinguished absolute factor and \(c_j\) on each of the others, since
\[
  n\prod_\nu k_\nu\ge n+\sum_\nu n(k_\nu-1)
                       \ge n+\sum_\nu f(k_\nu).
  \tag{1.7}\label{eq:1.7}
\]
Here \((k+2)/2\le n\) for \(2\le k\le n\). If \(u>0\), equality in both inequalities requires
\(u=1,\ n=k_1=2\). A trivial constituent has no reservation.

The choice of a largest factor must respect conjugation on the multiset.
Conjugate types admit conjugate choices, and for a self-conjugate type
we can distinguish a largest factor with fixed absolute index whenever
one exists. Otherwise there are conjugate largest indices of size \(n\).
In this case we distinguish none and reserve \(c_j\) on every
factor of the tensor. The inequality is strict since the conjugate pair requires
at most \(n^2-1\) by \eqref{eq:1.5}, and \(n^2\prod k_\nu\ge n^2+\sum f(k_\nu)\) for the rest.

We put \(i\) in \(\mathcal T\) if one of its absolute factors received a
reservation as a nondistinguished factor. By conjugation each of its absolute
factors then has at least its full \(c_i\) reserved. We also include the
compact factors at zero cost and any remaining factor whose total per
absolute factor strictly exceeds \(c_i\). Equality alone does not put a
factor in \(\mathcal T\) by this last rule. On the complement, \(b_i\)
is the total reserved per absolute factor. This gives \eqref{eq:1.6}
and the asserted separation.

If the first inequality in \eqref{eq:1.6} is equality, no constituent is trivial under the
noncompact semisimple algebra and the special conjugate-pair rule is never used. No distinguished
factor can have entered \(\mathcal T\), since its positive reservation would be extra above a full
nondistinguished reservation, or part of a strict excess. Hence every constituent has a
factor outside \(\mathcal T\). A tensor using more than one noncompact absolute factor must consist
of two modules of dimension two by \eqref{eq:1.7}. Its distinguished algebra is \(\mathfrak{sl}_2\)
by Lie algebra faithfulness, with the split real form since complex type has \(c_i=3/2<2\).
\end{proof}
These counts are made once on the original \(V\). On restricting to a subproduct containing a given
factor, and then taking any submodule, its possible individual simple types can only decrease as a
set. Multiplicities can change on restriction. We use the original dimension restrictions only on
types and their coexistence in \(V\).

\subsection{The selection step}\label{sec:1.6}

\begin{proposition}[Selection on the original group]\label{prop:selection}
Under the dimension theorem's hypotheses after the reductions of \S\ref{sec:1.4},
fix Proposition~\ref{prop:allocation}'s assignment. Suppose disjoint blocks of
adjoint factors have discrete \(\Delta\)-images and their joint kernel is nontrivial.
There is a further nonempty block disjoint from them with discrete \(\Delta\)-image.
Up to finite index its image has a classifying CW model of dimension at most
the sum of the assigned amounts on this block. It is either a subproduct of
\(\mathcal T\) at full symmetric-space cost, a block with the strict saving
\eqref{eq:13.4}, or one factor outside \(\mathcal T\) with one of the comparisons,
module requirements and bounds of \eqref{eq:13.2}.
\end{proposition}

The proof occupies \S\S\ref{sec:13.1}--\ref{sec:13.4}. Starting with
the empty selection, we can apply the proposition as long as a joint
kernel remains. Each application uses a new simple factor, so the
process ends with a faithful family. The question left at that point
is whether the sum can equal the entire tangent dimension. We return
to it in \S\ref{sec:13.5}.

\section{Ordinary flags, logarithms and regular elements}\label{ch:2}

The next projection may have to be chosen among factors on none of
which the image is known to be discrete. We shall need a single
element with suitable attracting and repelling flags on all of them.
Periodic pairs allow us to impose finitely many open conditions at
once. The requirements on the logarithms of the expanding eigenvalues
are more delicate, since an algebraic open condition alone need not
detect a relation among real logarithms.
In this chapter \(S\) is a product of connected noncompact simple real linear groups with finite
centers, considered up to finite central maps. We also allow a subgroup of a larger real algebraic
group projecting onto these factors, and write \(\Gamma\) for the subgroup. Its projection to the
factors in use is algebraically dense. When rational functions on the larger group are used, that
group is the connected algebraic hull of \(\Gamma\). There is no finite generation or ordinary
discreteness assumption in this chapter.

In the standard Cartan, restricted root and Bruhat decompositions we
write \(A=\exp\mathfrak a\)
for a maximal real split part with a chosen positive chamber, \(K\) for a compatible maximal compact
and \(M=Z_K(A)\). Write \(N^\pm\) for the two strict root groups with parabolics \(P^\pm=MA N^\pm\),
and \(b\) for the longest restricted Weyl element. A full flag is a translate of \(P=P^+\) in
\(S/P^+\), using a symbol for the parabolic also for its base point. Put \(Q=bP\), with any
representative in the normalizer. The open orbit of pairs consists of the opposite pairs
\((sP,sQ)\). A frame \(s\) is determined modulo \(MA\). Partial flags are the analogous spaces at
larger parabolics. For different opposite types the two corresponding spaces are used. In the
applications to an individual orientation the types at the two ends will be identical.

\subsection{A simultaneous rank-one limit}\label{sec:2.1}

On each simple factor take in the real adjoint representation the exterior power of degree
\(\dim\mathfrak n^+\) and the cyclic subrepresentation of the full wedge of \(\mathfrak n^+\). This
is an irreducible representation with strictly dominant highest restricted weight \(2\rho\), with
multiplicities included in the sum of positive roots. Indeed its highest level on an interior
chamber vector is a line, so complete reducibility gives the irreducibility assertion. Strict
dominance follows since a simple reflection reverses just the positive roots proportional to its
simple root. A first lowering by each simple root is nonzero, by the associated root
\(\mathfrak{sl}_2\) and the positive coroot pairing. The stabilizer of the highest line is the
minimal parabolic, by Bruhat decomposition. The orbit of the dual highest-line test, the functional
reading this highest coordinate, is the opposite flag variety. A flag passes this nonvanishing test
exactly when it is opposite the kernel flag. These descriptions follow also by using the opposite
unipotent chart.

\begin{lemma}[Simultaneous regularity]
If the projection of \(\Gamma\) to \(S\) is jointly algebraically dense,
the projective matrix closure in these models contains a tuple of rank-one
maps with transverse ends. Some element is regular on every factor.
\end{lemma}
\begin{proof}
The advantage of minimizing the sum of the ranks is that a drop on
even one factor will give a contradiction. We equip the representations
with Cartan inner products, obtained by restriction to the real space
from the compact form of the complexified algebra. Thus \(K\) acts
orthogonally and \(A\) by positive symmetric matrices. In the product
of the projective matrix spaces, one for each simple factor, the
closure of the joint image of \(\Gamma\) admits multiplication whenever
every component of the product is nonzero. Let a tuple in this closure
minimize the sum of the ranks.

Cartan decomposition and passage to subsequences describe its image
and kernel in each factor. In singular
frames the image is the top level \(D\) for the grading zero on the simple roots with bounded Cartan
gap, one on the other simple roots. The kernel is the complement to this same level in the input
frame. Indeed every weight difference below the highest is a nonnegative integral sum of simple
roots and the ratios of entries tend to zero precisely when an unbounded gap occurs in this
difference. Along a further subsequence all bounded gaps converge, so
the surviving coefficients are invertible on the top level. This
description includes finite matrices, for which every gap is bounded.

We may arrange transversality of all kernels to the corresponding
images by one right multiplication. In each factor the singular frames
show that this is a nonempty algebraic open condition, so joint density
suffices. On the images, a singular projective limit of powers would
lower the sum of the ranks. Hence the positive powers have relatively
compact closure in the product of projective linear groups on the images.
Differences of exponents along convergent subsequences give the
identity there. We have obtained in the original closure a tuple of projections \(p\) onto the
images along the kernels.

By the same minimum-rank argument the simultaneous nonzero compressions
\(pgp\), \(g\in\Gamma\), restrict to invertible tuples on the images and
generate a projectively relatively compact semigroup there. Its closure is
a group by differences of powers. Lifting in each coordinate with absolute
determinant one, allowing both signs, gives a compact group. Thus the
compressions preserve a positive definite form up to scale. Proportionality
of forms is polynomial, so density gives this for every nondegenerate
compression in the ambient group. The split torus of the image frame
preserves the level, so its compression is just restriction. A bounded
gap would put the highest weight and its first lowering by that simple root
on this level, giving distinct positive eigenvalues for some torus element,
impossible for a similarity. Thus every image is a line.

The resulting rank-one tuple has image flags and opposite kernel flags. For approximants in the
group there is eventually a simple dominant eigenvalue on each of the representations, by continuity
at these rank-one matrices. The projected elements then have regular hyperbolic part on every
factor. Indeed the real Jordan decomposition gives exponential eigenvalue moduli from the hyperbolic
logarithm in the closed positive chamber. A zero simple gap would give multiplicity at least two at
the largest modulus by the first lowering. Regularity makes the unipotent part trivial on these
factors, since the centralizer of an interior split logarithm is \(MA\). A regular element in its
pair frame thus has form \(m\exp H\) for \(m\in M\) and \(H\) in the open positive chamber. The
attracting and repelling flags are the two ends of that frame. On compact subsets of the cell
opposite the repelling flag its positive powers converge smoothly to the attracting flag by
contraction of the negative root spaces. There is the reverse assertion for negative powers.
\end{proof}

\subsection{Minimal sets and open tests}\label{sec:2.2}

There is a unique minimal nonempty compact invariant subset \(\Lambda\) of the product of full flag
spaces. Indeed take the attracting flag of one regular element found above. Every nonempty closed
invariant set contains that flag, by moving a point into its basin using algebraic density and then
taking powers. The closure of its orbit is therefore the required minimal set. This argument also
applies to all regular attracting and repelling flags. Projection to any subproduct or any indicated
partial flag type gives the corresponding unique minimal set. The set is algebraically dense in the
full variety, by the orbit of a point and algebraic density. Each nonempty relatively open patch is
algebraically dense as well. Finitely many translates cover by compactness and minimality, and the
variety is irreducible. We will use this reasoning also with an oriented minimal lift projecting
onto the minimal set.

To test a condition on an opposite pair it will often suffice to
work at the two ends of one regular element. Indeed the pairs of
regular attracting and repelling flags, or \emph{periodic pairs},
are dense among the opposite pairs of \(\Lambda\). For \(a\in\Gamma\)
regular with pair \(P,Q\), consider \(x a^n y\) for fixed
\(x,y\in\Gamma\) such that \(xP,y^{-1}Q\) are opposite. The rank-one
argument, applied also to the dual tests, gives regularity for large
\(n\) and convergence of the two flags to these ends. The translates
can be chosen independently in dense orbits. Squaring removes signs
on real split weight lines without changing the pair.

\begin{lemma}[Closed tests on opposite pairs]\label{lem:closed}
On opposite pairs in the joint minimal set above, a relatively closed invariant
test holding on a nonempty product of relative patches holds everywhere. In
any finite cover by such tests one test holds everywhere.
\end{lemma}
\begin{proof}
For a periodic pair in this product, negative
powers of its period, fixing the first flag, carry any partner opposite to it into the second patch.
Thus the test holds at that first flag with every opposite partner.
By density of periodic pairs and closedness, this remains true for every
first flag in the first patch. Its translates cover by minimality.
Tests failing somewhere are thus nowhere
dense, so any finite list of them is avoided on a dense relatively open set.
\end{proof}

The occurrence of a position in one apartment need not tell us what
happens in another. We call a Weyl element \(w\) \emph{available} when
\[
  F_w(sP,sQ)=s wP\in\Lambda\quad
            \text{for all opposite pairs } (sP,sQ)\in\Lambda^2 .
  \tag{2.1}\label{eq:2.1}
\]
This is well defined since \(MA\) fixes the apartment flags. It is a test as above. At a periodic
pair chosen outside all exceptional tests, every apartment flag in the limit set is therefore at an
available position. Using both orders gives closure of the available positions under \(w\mapsto b
w\). If both \(w,w b\) are available, the pair may be changed simultaneously by \(w\), and hence
also by its inverse by iteration. When \(b\) is central, every available position allows this
simultaneous change. This last observation holds for a product if the longest element is central in
each factor.

\subsection{A nonarithmetic logarithm test}\label{sec:2.3}

We now need to vary a period while keeping its ends in prescribed
patches. For this purpose we study the split coordinate in an ordinary
big cell on \(S\), written
\[
  h=n_-\,m(h)\exp t(h)\,n_+,\qquad
  n_\pm\in N^\pm,\quad m(h)\in M,\quad t(h)\in\mathfrak a .
  \tag{2.2}\label{eq:2.2}
\]
Reversing the two signs throughout gives the corresponding version for the other cell. The entire
middle in \eqref{eq:2.2} is algebraic, and the split logarithms can be recovered by real linear
combinations of logs of absolute values of matrix coefficients. For each maximal parabolic take the
wedge of its strict positive nilradical and the module of its highest line. The wedge is the unique
top line on a cocharacter defining that face, by the maximal sum of positive eigenvalues with
multiplicities. Its weight is a nonzero multiple of the corresponding fundamental restricted weight,
by internal Weyl invariance and positivity on the cocharacter. These weights form a real basis of
\(\mathfrak a^*\). The coefficient on the highest line in \eqref{eq:2.2} is the corresponding
exponential times a sign. The opposite-cell tests come from these coefficients by Bruhat
decomposition. These constructions work also for nonreduced restricted roots.

The cell coefficients detect the flags algebraically. For the split
coordinate we need a further fact. Even after an algebraic open
restriction, a nontrivial linear form on the logarithm cannot agree
with a rational function, nor can its circle character do so.
\begin{lemma}[Logarithms and circle characters]\label{lem:log}
Let \(\Gamma\) be Zariski dense in its connected algebraic hull as above.
Fix either of the following identities. Suppose it holds for every member
\(h\in\Gamma\) in the cell and rational domain satisfying a prescribed
nonempty algebraic open condition.
\[
 L(t(h))=R(h)\qquad\text{or}\qquad \exp(iL(t(h)))=R(h)
 \tag{2.3}\label{eq:2.3}
\]
Here \(L\) is real linear and \(R\) rational on the hull, possibly complex valued.
Then \(L=0\) and \(R\) is respectively zero or one. In particular
\(c+L(t(h))\in\mathbb Z\) forces \(L=0\), by taking \(2\pi L\) and
\(R=\exp(-2\pi i c)\).
\end{lemma}
\begin{proof}
Let \(a\in\Gamma\) be regular on \(S\). Its commuting Jordan parts
in the full hull give
\[
  a^n=k^n\exp(nH)\exp(nN)
\]
in a faithful algebraic representation, with compact closure of the elliptic powers, split \(H\) and
nilpotent \(N\). Squaring if necessary makes the leading eigenvalues
on the real highest lines positive. A further finite power makes the
closure of the elliptic powers connected, since a compact monothetic
matrix group is a torus times a finite group. For \(x,y\in\Gamma\)
satisfying the generic open transversality conditions, consider \(x a^n y\). In
each coefficient on \(S\) the top exponential is simple and has constant nonzero multiplier, by the
two end conditions, and there are only finitely many lower exponential rates. Their multipliers are
continuous analytic functions of the compact variable \(k^n\). The unipotent part projects to
identity on \(S\). Consequently
\[
  L(t(x a^n y))=n\alpha+c_{xy}+\ell_n(k^n),
  \tag{2.4}\label{eq:2.4}
\]
where \(\alpha\) is independent of \(x,y\). After extracting the leading terms use the convergent
series for \(\log(1+z)\). Thus \(\ell_n(k')\) has an absolutely uniformly convergent series in
finitely many variables \(e^{-n\delta}\), \(\delta>0\), with no constant and with analytic
coefficients on the compact group of the \(k'\).

In the circle case include \(e^{in\alpha}\) in the joint compact powers
\(k_n\), otherwise put \(k_n=k^n\). Exponentiating the correction preserves
absolute uniform convergence for large \(n\). Write \(R=A/D\) with regular
numerator and denominator, multiplying both by a nonzero regular function
whose nonvanishing enforces the extra open test. Require \(xy\) in the cell
with \(D(xy)\ne0\) and, in the circle case, \(A(xy)\ne0\), possible by
density. For \(\Psi(u)=u\) or \(e^{iu}\), the identity
\[
 D^2\Psi(L(t))-DA=0
 \tag{2.5}\label{eq:2.5}
\]
holds at \(xa^ny\) for all large \(n\), including denominator zeros.
Expanding the regular functions in matrix entries and inverse determinants
gives a series
\[
  \sum_{\beta} e^{n\beta}
       \sum_{j=0}^b n^j f_{\beta,j}(k_n).
  \tag{2.6}\label{eq:2.6}
\]
The exponents are bounded above, with finitely many above any prescribed level, since they are
finitely many shifts minus nonnegative integral combinations of the finitely many gaps. The
coefficient functions are continuous on the joint compact closure. Only the
nilpotent exponential and the additive linear term contribute polynomial
degrees. Absolute convergence at one large argument bounds each tail by a
polynomial times its highest exponential, uniformly in the compact parameters.
After division by the leading exponential and power of \(n\), only
the leading coefficient can contribute to a limit. By compact recurrence,
subsequences at unbounded times approach every point of the joint
closure. Thus the coefficient vanishes throughout that closure. Repeating
the argument in descending order of degree at each successive rate
shows that every coefficient vanishes.

We may now set \emph{all} compact variables, including the circle,
equal to the identity and replace \(n\) by a large real \(v\).
On \(z(v)=x\exp(v(H+N))y\), in the
hull by Jordan decomposition, \(D\) is a real-rate exponential polynomial
nonzero at zero, hence eventually nonzero. Thus \(R(z(v))\) equals
\(L(t(z(v)))\) or \(\exp\big(i(L(t(z(v)))-\alpha v)\big)\), respectively.
Differentiation, logarithmic in the circle case, gives identities
rational in the matrix entries since \(d\log|u|=du/u\) for real
\(u\ne0\). Clearing denominators gives exponential polynomial identities,
valid also at zero. By algebraic density in \(x,y\) they hold throughout
the open domain.

For fixed \(z=xy\) in that domain we can vary \(x\) and subtract the
identities for two choices. In right-trivialized tangent coordinates
we thus obtain the identities on the span of the differences of
\(\operatorname{Ad}(x)(H+N)\). This span is an
ideal and its projection contains every simple algebra in \(S\), by noncentrality of the projected
split element on each. In a Levi decomposition with radical, it contains the corresponding chosen
simple subalgebras themselves. Indeed modulo the ideal each such simple algebra would map into the
solvable image of the radical and would therefore vanish. Differences have
removed the constant \(-i\alpha\). Thus along the left split torus of the
chosen Levi we have \(L(dt)=dR\) or \(iL(dt)=dR/R\). Left multiplication
adds its logarithm in \eqref{eq:2.2}. Along a positive algebraic cocharacter
of velocity \(H'\) and parameter \(s\), \(L(dt)=L(H')\,ds/s\).
At zero a rational derivative has zero residue, while a rational logarithmic
derivative has real integral residue. In the second case \(iL(H')\) is purely
imaginary. Hence \(L(H')=0\) in both cases. Cocharacters span \(\mathfrak a\),
and density determines \(R\).
\end{proof}

\subsection{Generic periods}\label{sec:2.4}

\begin{corollary}[Generic periods]
For any finite list of nonzero linear forms on \(\mathfrak a\), regular periods
with hyperbolic logarithms avoiding their kernels have pairs dense among
opposite limit pairs.
\end{corollary}
\begin{proof}
Let \(a=m\exp H\) be a regular element written in the frame of its
pair. After squaring we may assume that it acts positively on the
highest lines. For any fixed finite list \(h_1,\ldots,h_j\) of
elements in the big cell \eqref{eq:2.2}, the product
\[
  a^n h_1 a^n h_2\cdots a^n h_j
\]
is eventually regular with hyperbolic logarithm
\[
  jnH+\sum_{\nu=1}^j t(h_\nu)+o(1).
  \tag{2.7}\label{eq:2.7}
\]
Indeed in each highest-line model normalization of \(a^n\) by its largest eigenvalue gives the
projection to that line. The limiting product is rank one with nonzero eigenvalue the product of the
cell coefficients. The strictly dominant model gives regularity and
the maximal parabolic models determine the logarithm. If every such
period were on one of the hyperplanes, each of the finite sums in
\eqref{eq:2.7} would be killed by some form in the list vanishing on \(H\), by a constant
subsequence of forms. But the \(t(h)\) span the whole space by \eqref{eq:2.3} with \(R=0\), and the
positive integer combinations of a basis cannot lie in a finite union of proper hyperplanes, by
polynomial nonvanishing. This contradiction proves existence.

These additional conditions still allow us to approximate every
opposite pair. Indeed the elements \(x a^n y\) of \S\ref{sec:2.2},
now formed with the chosen generic \(a\), have logarithms \(nH+O(1)\)
by the same matrix coefficients. Powers removing compact signs
preserve all these nonvanishings. Thus the
choice avoiding any finite list of exceptional flag tests of \S\ref{sec:2.2} may include all the
stated linear avoidances.
\end{proof}

\section{Positions and transports in the ordinary limit set}\label{ch:3}

An opposite pair in the limit set determines an apartment. How many
of the other flags in that apartment must belong to the limit set?
Degenerating pairs gives further positions, but for the orientation
argument we shall need a whole family of refinements of a partial
flag. We obtain such families by transporting a refinement around
a quadrilateral and varying its vertices.
We work first on the full flag manifold of a split real simple group. The subgroup is algebraically
dense, \(\Lambda\) is its minimal set and \(\mathcal A\) the available positions of \eqref{eq:2.1}.
We use the ordinary Bruhat order, support (the set of simple reflections used in a reduced
expression) and length \(\ell\). For a set \(J\) of simple nodes write \(W_J\) for the parabolic
Weyl subgroup, \(b_J\) for its longest element and \(\tau_J\) for conjugation by \(b_J\) on its
nodes. Write \(b,\tau\) for the full set.

\subsection{Products of positions and degenerations of flags}\label{sec:3.1}

A simple step in an apartment acts by a reflection. If we allow the
flag to vary in its panel, the generic step instead selects the longer
of the two positions. This is the Demazure product
\(x\star s=\max(x,xs)\) at a simple reflection \(s\), extended on the
right by the successive letters of a reduced expression.
In the Bruhat subword description, the possible products of subwords of the concatenation of reduced
expressions of \(x,y\) form the full interval down from \(x\star y\). At a simple step every \(z\le
x\) satisfies \(z,zs\le\max(x,xs)\), by appending a letter if length increases, and otherwise using
an expression for \(x\) ending in \(s\). Every subword of the new maximum is realized by omitting
letters. This proves the assertion inductively. Thus the product is well defined, associative,
monotone in both arguments, takes unions of supports, and inversion reverses the order of the
factors in a product. We use the ordinary Bruhat subword and deletion properties for Weyl groups.
Multiplication by \(b\) on the left reverses the Bruhat order. Consequently
\[
  D_y(x)=b((b x)\star y),\qquad
  D_y(x)\le z\ \Longleftrightarrow\ x\le z\star y^{-1},\qquad
  x\star y=b\ \Longleftrightarrow\ b x\le y^{-1}.
  \tag{3.1}\label{eq:3.1}
\]
For the adjunction first take \(y=s\) simple. If \(\min(x,xs)\le z\), apply the increasing Bruhat
operation to both sides. The reverse implication follows by applying the decreasing operation to
\(x\le\max(z,zs)\). Iterate in reverse order on the right. The last equivalence follows by setting
\(z=1\).

\begin{lemma}[Increasing Demazure operations]
For the available positions of the split group above,
\[
  \mathcal A\star\mathcal A\subseteq\mathcal A,\qquad
  b_J\in\mathcal A\ \text{for }J\text{ a union of supports in }\mathcal A .
  \tag{3.2}\label{eq:3.2}
\]
\end{lemma}
\begin{proof}
At a positive periodic pair \(P,Q\), the flag \(xP\) belongs to
\(\Lambda\) for \(x\in\mathcal A\). As \(Y\) runs
over opposite partners in \(\Lambda\), the flags \(F_y(xP,Y)\) are algebraically dense in the cell
\(x P^+ y P\), by the rational projection of the opposite unipotent chart. Its generic position
relative to \(P\) is \(x\star y\). Indeed a reduced word for \(y\)
specifies a succession of simple panels. In each rank-one fiber
the unique flag of the shorter of the two possible Bruhat
positions is exceptional, and the complement has the longer position, by the rank-one Bruhat
decomposition. A gallery of the specified reduced type with each step nonstationary has endpoint of
position \(y\) relative to its start, by induction from the shorter position at each step. All
endpoints in that cell are obtained by transitivity of the stabilizer of the start. The successive
generic choices are dense by the open panel charts, so yield the generic position just stated.
Negative powers of the period contract the upper unipotent defining the position and give \((x\star
y)P\in\Lambda\). Density of periodic pairs gives availability.
Repeating the words with the specified union of supports eventually
leaves the length unchanged. All their simple reflections are then
right descents, so we have reached the longest element of that
parabolic subgroup.
\end{proof}

\begin{lemma}[Ordinary left complementation]
For any node set \(J\),
\[
  b_J\in\mathcal A,\quad x\in\mathcal A\cap W_J
             \quad\Longrightarrow\quad b_J x\in\mathcal A.
  \tag{3.3}\label{eq:3.3}
\]
\end{lemma}
\begin{proof}
For a full \(P\) forget the nodes of \(J\). The possible refinements are the flags of the Levi of
the resulting parabolic. For \(Y\) opposite \(P\), its projection to this fiber is
\(V(Y)=F_{b_J}(P,Y)\). In positive unipotent coordinates \(Y=n_{\mathrm{ext}} n_J Q\), with the
external radical first and the internal positive unipotent second, we have \(V(Y)=n_J b_J P\). The
external radical acts trivially on the fiber. For a refinement \(X\) in the fiber, \(X,Y\) are
opposite exactly when \(X,V(Y)\) are internally opposite. For \(x\in W_J\) the operation
\(F_x(X,Y)\) is the internal operation on \(X,V(Y)\). Indeed remove \(n_{\mathrm{ext}} n_J\) to
reduce to \(Y=Q\), and use the internal negative cell at \(P\), which is the intersection of the
ambient negative cell with the fiber.

At a periodic pair we can carry out the limiting argument entirely
in this fiber. The \(V(Y)\) for \(Y\in\Lambda\) in the chart are
algebraically dense there, so some \(V(Y)\) is internally opposite
to \(b_J P\). Under positive powers of the period it tends to \(P\)
while remaining internally opposite to \(b_J P\). Applying \(F_x\)
with first argument \(b_J P\) and passing to the limit gives
\(b_J xP\), proving \eqref{eq:3.3}. The same
projection computation shows that if the \(V(Y_i)\) are pairwise opposite internally, then
\[
  F_{b_J}(V(Y_i),Y_j)=V(Y_j)\quad (i\ne j).
  \tag{3.4}\label{eq:3.4}
\]
\end{proof}

For later use we record a rule on supports that also works without central opposition. Put
\(\mathcal J=\{\operatorname{supp} x:x\in\mathcal A\}\). For \(L\in\mathcal J\),
\[
  \tau_L(L\cap\tau L)\in\mathcal J .
  \tag{3.5}\label{eq:3.5}
\]
In fact \(b_L\star(b b_L)=b b_L b_H\), \(H=\tau_L(L\cap\tau L)\). Multiply on the left by \(b\).
This computes the length-decreasing left operations of a word for \(b_{\tau L}\) on \(b_L\). The
letters outside \(L\) are inert. The retained letters have Demazure product \(b_{L\cap\tau L}\),
since they use just these nodes and have that longest element as a subword product by Bruhat order
inside \(W_{\tau L}\). On the longest element of \(W_L\) the operation therefore gives
\(b_{L\cap\tau L} b_L=b_L b_H\). Left complementation by \eqref{eq:3.3} gives the assertion.

\subsection{Transport around opposite quadrilaterals}\label{sec:3.2}

Opposite partial flags identify their two fibers of refinements.
Along a single edge this identification merely carries one compact
set of limit refinements to another. Around a closed quadrilateral
it acts on one fixed fiber. The point is that, as the vertices vary,
these actions can generate a group transitive on that fiber.

\begin{proposition}[Transport around opposite quadrilaterals]\label{prop:transport}
For a proper node set \(L\) in the split simple group above, availability of
\(b_L,b_{\tau L}\) puts the entire refinement fiber over every partial limit
flag of type \(L\) in the limit set.

More generally, use the Levi transports below on a product of simple
quotients, also allowing underlying real groups of complex simple factors.
Suppose actual admissible parameters are locally compact and jointly
algebraically dense on each relative open patch of the charts. If the
mixed derivatives of the ambient loop family span the product Lie algebra,
the closed group generated by the actual loops contains the product of the
connected simple images.
\end{proposition}
\begin{proof}
Let \(C,D\) be opposite partial flags of types \(L,\tau L\).
In a frame for \(C,D\) write \(L_0\) for the common Levi. The
canonical identification from the \(D\)-fiber to the \(C\)-fiber
sends \(l Q\) to \(l b_L P\) for \(l\in L_0\), since the stabilizers
in \(L_0\) agree. For a full opposite pair refining \(C,D\) the map is exactly the operation
\(F_{b_L}\), by taking its own frame. The reverse identification is given by \(b_{\tau L}\).
Consequently the identification carries the two compact sets of actual limit refinements bijectively to each other.
Indeed approximate any pair of full limit refinements by opposite pairs of limit flags, using
density on patches. Their partial flags converge to the prescribed opposite pair, where the
identification is continuous.

With \(C,D\) in standard opposite positions, let \(n,\bar n\) be
strict upper and lower external unipotents in the two opposite
parabolic charts. The quadrilateral has vertices
\[
  C,\quad D,\quad \bar n C,\quad nD .
  \tag{3.6}\label{eq:3.6}
\]
We require all four vertices to lie in the corresponding minimal sets
and each successive pair to be opposite, including the last and first.
In these frames three transports are the identity. The fourth is the
Levi term of the Gauss decomposition
\[
  n^{-1}\bar n=\bar u\,l\,u,\qquad l\in L_0.
  \tag{3.7}\label{eq:3.7}
\]
Indeed, moving the fourth frame back by \(n^{-1}\) leaves two
unipotent terms. The term \(\bar u\) fixes the opposite fiber
pointwise and \(u\) fixes the initial fiber pointwise. Reversing
the loop gives the inverse. The Levi matrix is rational in the
variables on the cell. The parameter choices from the
minimal sets are individually algebraically dense on each relative patch, by the opposite unipotent
coordinates and \S\ref{sec:2.2}.

Let \(H\) be the closure of the group generated by these loops. In the
refinement case \(H\) preserves the compact set over \(C\). Its Lie algebra is
invariant under conjugation by the ambient family \eqref{eq:3.7} by algebraic
density on its rational domain. The mixed derivative for \(n^{-1}=\exp(tX)\), \(\bar
n=\exp(sY)\) at zero is the Levi projection of \([X,Y]\), with pure first derivatives zero, by
multiplying out \eqref{eq:3.7}. These projections span the Levi Lie algebra. In fact the
Killing-orthogonal annihilator in that algebra centralizes both strict algebras, by invariance and
the perfect Killing pairing between opposite degrees. This centralizer in degree zero is stable
under degree zero as well, so is an ideal of the simple algebra, necessarily zero. Thus
\(\operatorname{Lie}H\) is an ideal in the Levi Lie algebra. Its projection to every simple Levi
summand is nonzero. Otherwise the adjoint image in that summand would be countable since it is
constant on each component of the second countable Lie group \(H\). The rational family would be
constant there on a nonempty relative product patch by the Baire theorem on the locally compact
parameter sets and the closed fibers of the map. This forces algebraic constancy, contradicting the
spanning derivatives. This proves the product assertion as well, taking
independent parameters in the ambient charts and using joint patch density
for the actual choices. All calculations are real, including for complex
groups viewed as real. In the refinement case the connected derived Levi
therefore preserves the set and acts transitively on the fiber.
\end{proof}

\subsection{The penultimate orthogonal positions}\label{sec:3.3}

Consider the following split groups on real spaces with nondegenerate symmetric bilinear form \(B\).
\begin{itemize}
\item In \(\mathrm{SO}_0(q,q+1)\), \(q\ge3\) odd, take \(k=q-1\).
\item In split \(G_2\) take the short-root representation with \(q=3,\ k=2\).
\item In \(\mathrm{SO}_0(r,r)\), \(r\ge5\) odd, take \(k=r-1\).
\end{itemize}

The form is positive on the first number of axes in signature notation. In the first model a full
flag records nested null planes through dimension \(q\), with paired Witt vectors \(e_j,f_j\) and a
negative middle axis. In the last model the \(k\)-plane is the intersection of two maximal null
extensions. The two fork nodes parametrize the two maximal planes, and forgetting either allows
varying the \(k\)-plane between a fixed \((r-2)\)-plane and a fixed maximal plane. The \(k\)-plane
has dominant weight \(\omega_{r-1}+\omega_r=\epsilon_1+\cdots+\epsilon_{r-1}\). Positive Cartan
entries are ordered in type \(D\) with the last allowed either sign, its absolute value no larger
than the preceding entry.

For clarity on the middle model use short and long simple roots \(\alpha,\beta\) of \(G_2\). The
first three weights are \(2\alpha+\beta,\alpha+\beta,\alpha\), followed by zero and the three
negatives in reverse order. These follow from the short fundamental module of dimension seven, by
Weyl's dimension formula and the short root strings. It is self-dual with a symmetric invariant form
(an alternating nondegenerate form is impossible in odd dimension).
The three weight pairs and the zero line give signature \((3,4)\)
after a choice of sign. The flag map to the complete null flag uses
this weight order. The initial two-plane has wedge of highest weight \(3\alpha+2\beta\), the long
fundamental weight. Both simple raising operators kill this wedge, since the only raising of the
second weight goes into the first. The two-plane is thus a long-node partial flag. Opposition on
these planes is nonzero determinant pairing, by the corresponding highest-line test. In the common
Levi of a pair of such planes the short root algebra acts on the residual three-space by the adjoint
representation on weights \(\alpha,0,-\alpha\), and on the initial pair by its standard two-space.
This also proves the corresponding assertions on the complex models over \(\mathbb C\).

\begin{lemma}[Omission of the plane nodes]
If the partial limit \(k\)-planes in the three models above carry a continuous
equivariant orientation, every proper available support omits the designated
node, or both forks in odd \(D\).
\end{lemma}
\begin{proof}
A whole panel changing the plane would force a reversal of its
orientation. In the orthogonal groups one intermediate line varies
in a two-dimensional quotient, so an orientation would orient the
tautological line on a projective line. In \(G_2\) the rank-one compact half-turn at the long root
changes sign on the highest wedge line since the fundamental weight pairs by one with that coroot.
This also follows by restriction to the two-dimensional highest string.

In the first two cases the longest element is central. Thus \eqref{eq:3.2} and \S\ref{sec:3.2} show
that every proper available support omits the node specifying this plane. In odd \(D\) a
proper support containing both forks is stable by opposition and is similarly impossible. If a
proper support touches a fork, choose such a support \(L\) of least size. It contains only one fork
\(i\). Its component containing \(i\) has type \(A\). If the component has at least two nodes,
\eqref{eq:3.5} deletes exactly \(\tau_L i\ne i\), contradicting minimality.

It remains to check the isolated fork. For any full \(X\) and opposite partner \(Y\) in the minimal
set, \(X'=F_{b_L}(X,Y)\) has a different \(k\)-plane \(F'\) from \(F\) of \(X\), intermediate
between the same lower plane \(A'\) of dimension \(r-2\) and the same maximal plane \(D'\). Indeed
\(L\) omits the branch node and the other fork. Orient \(D'\) by projection to a fixed positive
\(r\)-space. This convention is equivariant under the connected group, by continuity since
projection from a maximal null plane is always an isomorphism. Orient \(F'/A'\) by the isomorphism
to \(D'/F\) and cancel it from the specified orientation of \(F'\), using the order \(A',F'/A'\).
This assigns an orientation to \(A'\) depending only on \(X\). For a periodic first flag, negative
powers of a positive split period bring every partner to the same repelling flag without reversing
any coordinate orientation. Continuity and equivariance give independence there, and approximation
by periodic first flags proves it everywhere.

Algebraic density on the fiber supplies three \(X_j=V(Y_j)\) as in
\eqref{eq:3.4} whose refinements are pairwise opposite internally.
They share \(A',D'\). For \(i'\ne
j\) the two orientations assigned to \(A'\) using \(X_{i'},X_j\) as the respective first flags must
be opposite. In fact append to one reference basis of \(A'\) line vectors \(v_{i'},v_j\) giving the
two oriented \(k\)-planes separately. By \eqref{eq:3.4} the two assigned signs are those of the
reference basis followed by \(v_{i'},v_j\) or by \(v_j,v_{i'}\), relative to \(D'\). This would give
three pairwise opposite signs. Therefore all proper supports omit both forks.
\end{proof}

\subsection{Restrictions on the order of flag positions}\label{sec:3.4}

Let \(K_1\) be the union of all proper available supports, where proper means
strictly smaller than the full node set.

\begin{lemma}[Extremal position]\label{lem:extreme}
Suppose \(K_1\) is proper and \(\mathcal A\) contains a position outside
\(W_{K_1}\cup bW_{K_1}\). For a longest such \(v\), put \(a=b_{K_1}\),
\(p=bv,\ u=p\star a\). Both \(v,p\) have full support and
\[
  \begin{gathered}
          p^{-1}=b p b,\qquad p\le z\quad
                      \text{for every available full support }z,\\
             p\le v=bp,\qquad p\le u^{-1},\qquad u=p\star a=p a .
  \end{gathered}
  \tag{3.8}\label{eq:3.8}
\]
\end{lemma}
\begin{proof}
A position outside the two cosets and its
left complement have full support. Sorting \(v\) with \(a\) on the right
stays outside both cosets, hence \(v\star a=v\). For every available full support
\(z\), \(z\star v\) strictly increases length from \(v\), since otherwise all simple reflections
would be left descents of \(v\). It has full support and is still right sorted on \(K_1\), so by
maximality it belongs to \(b W_{K_1}\) and equals \(b\), the unique right sorted member there. Put
\(p=bv\). Applying \eqref{eq:3.1} to \(p\star v=b\) gives \(v\le v^{-1}\), hence equality by
lengths. For each \(z\) above, \(z\star v=b\) gives
\(bz\le v^{-1}=v\), hence \(p\le z\).
Indeed \(p\) has right ascents on \(K_1\), and \(v\star u=b\) by the same strict increase, full
support and sorting argument starting at \(v\) on the left. The last inequality follows from
\eqref{eq:3.1}.
\end{proof}

\begin{proposition}[Two cosets under a weight hypothesis]\label{prop:cosets}
Suppose there is a nonzero dominant weight \(\lambda\) fixed by
\(W_{K_1}\), with \(b\lambda=-\lambda\). Then
\[
  \mathcal A\subset W_{K_1}\cup b W_{K_1}.
  \tag{3.9}\label{eq:3.9}
\]
\end{proposition}
\begin{proof}
The weight makes \(K_1\) proper. If the conclusion fails, use Lemma~\ref{lem:extreme}.

A Bruhat inequality \(x\le y\) gives \(x\lambda\ge y\lambda\) in dominance order, and the same for
inverse images, by following the increasing reflection steps. From \(p\le u^{-1}\) we get
\(p^{-1}\lambda\ge p\lambda\), since \(a\lambda=\lambda\). But \(p^{-1}\lambda=(-b)p\lambda\) and
\(-b\) is an involutive automorphism of the dominance cone. Thus there is equality. This common
vector is different from \(\lambda\) by full support and the Weyl stabilizer of a dominant weight.
It has negative pairing with some simple coroot. The corresponding reflection \(s\) is both a left
and a right descent of \(p\). Thus
\[
  p\star p=(p s)\star p\le(p s)\star u^{-1},
                \qquad D_u(p\star p)\le p s<p .
\]
The latter available element has proper support by \eqref{eq:3.8}. It is at most \(a\), so
\eqref{eq:3.1} gives
\[
  p\le p\star p\le a\star u^{-1}=u^{-1}.
  \tag{3.10}\label{eq:3.10}
\]
In all successive right steps from \(p\) to \(p\star p\) the inverse applied to \(\lambda\) is
therefore constant. This weight is antidominant. Indeed a positive pairing would force a
length-increasing step changing it at that simple reflection, which occurs by full support. Hence
\(p\lambda=p^{-1}\lambda=-\lambda\). This contradicts \(p\le bp\).
\end{proof}

\begin{corollary}[Periodic planes]\label{cor:periodic}
In each model of \S\ref{sec:3.3} suppose the limit \(k\)-planes carry a
continuous equivariant orientation. Choose a positive split periodic pair
avoiding all unavailable positions, with distinct standard eigenvalues and
in type \(D\) nonzero last log, as in \S\ref{sec:2.4}. Only the two opposite
initial planes \(R,S'\) are coordinate limit \(k\)-planes in this frame.
Every other limit plane pairs to full rank with both.
\end{corollary}
\begin{proof}
The weight giving \eqref{eq:3.9} is the designated fundamental
weight in the first two groups and the sum of the fork weights in
the third. To see why the resulting restriction applies to a
coordinate plane, lift it to a full limit flag. Iteration by the
period gives a coordinate full lift, as one sees from the leading
exterior coefficients and strict positivity of the split eigenvalues.
In \(G_2\) an invariant full flag for a regular split element is an
apartment flag, also by contraction in the unipotent coordinates of
its Bruhat position.

If a different plane pairs defectively with \(R\), negative powers preserve
that defect, so its coordinate limit must be \(R\). Its wedge
has the unique highest rate in positive time, so convergence to it in negative time forces the
original plane to be \(R\). At the other end positive powers give the same conclusion.
\end{proof}

\section{A reversal on a middle interval in a special linear group}\label{ch:4}

The configuration we shall meet in Chapter~\ref{ch:7} is easy to
picture in dimension five. Two flags order the coordinate lines as
\[
                (f,i,j,k,e),\qquad (f,k,j,i,e),\qquad i<j<k .
\]
The outside lines agree and the middle three occur in reverse order.
If the reversal itself were available, transport would give a
family of refinements incompatible with an orientation of the
middle quotient line. We have only the two orders, and cancelling
the first permutation is unjustified. We shall recover the interval
on which to apply transport directly from the two orders.
Let \(W=\mathbb R^m\) and use the full ordinary flags of an algebraically dense subgroup of
\(\mathrm{SL}(W)\). The \(i\)-th quotient line at \(X\) is \(X_i/X_{i-1}\). Denote by \(I\) the set
of indices for which this line on the limit set has a continuous equivariant orientation. Call its
members marked. A permutation \(x\) in \eqref{eq:2.1} lists its image slots in the order
\(x(1),\ldots,x(m)\). Products without a star are ordinary products, with the rightmost permutation
acting first.

\begin{proposition}[Right reversal in a marked middle interval]\label{prop:reversal}
For the available positions and marks above, suppose \(m=2r+1\), \(c=r+1\in I\), and \(1\le s<r\). Put
\(A=[s+1,m-s]\) and let \(B\) reverse \(A\), fixing its complement. Then
\[
  x,\ xB\in\mathcal A,\qquad x\text{ increasing on }A
                  \quad\text{are impossible}.
  \tag{4.1}\label{eq:4.1}
\]
\end{proposition}
The distinction between observing two positions and knowing their
quotient is essential even for three letters.

\begin{remark}[Right division can fail]
The formal set \(\{123,213,231,321\}\subset S_3\) satisfies
\eqref{eq:3.2} and \eqref{eq:3.3}, as direct multiplication shows.
Its only nonempty proper support is the first node. Yet \(x=213\)
increases on slots \(2,3\) and \(xB=231\) belongs to the set for
\(B=132\) outside it. This off-center example concerns the operations alone.
It asserts neither geometric realizability nor an exception to \eqref{eq:4.1}.
\end{remark}

\subsection{Marks and reflected blocks}\label{sec:4.1}

We first follow the orientation when a flag changes position in
an apartment. This will let us recognize an obstruction on a smaller
block without having to extend the orientation to the full flag variety.

For any \(x\in\mathcal A\) the quotient at slot \(i\) of \(F_x(X,Y)\) and that at slot \(x(i)\) of
\(X\) identify with the same apartment line
\[
  X_{x(i)}\cap Y_{m+1-x(i)} .
\]
Thus \(i\in I\) supplies an orientation at slot \(x(i)\) of \(X\) depending at first on \(Y\). For a
periodic first flag, negative powers of a positive period give independence of the partner by
continuity and positivity at \(X\). Approximate by periodic first flags for any two opposite
partners to obtain independence everywhere. A fixed local partner gives continuity. Thus \(xI=I\).
Fix one orientation for each marked quotient. Comparison on the above line has constant sign on
opposite pairs, by equivariance, continuity and \S\ref{sec:2.2}. Using \(x=b\) also shows that the
orientation at \(i\) depends only on \(X_{i-1},X_i\). Indeed two flags with these spaces equal have
a common opposite partner. The comparison with the partner at the reflected index uses exactly the
same maps from the common line. Descent is continuous by compactness.

Number cuts between consecutive slots by the smaller slot. A set of cuts \(J\) defines consecutive
blocks, with all internal cuts in \(J\) and the separating cuts outside \(J\), including singleton
blocks. In this notation \(b_J\) reverses each block and \(\tau_J\) reflects the internal cuts of
each. We say an interval occurs when it is one whole block of some \(J\in\mathcal J\) of
\S\ref{sec:3.1}. The full interval and all singleton intervals occur. All reversals \(b_J\) used in
the definition are available by \eqref{eq:3.2}.

A two-slot block meeting \(I\) cannot occur. Both slots would be
marked by invariance under its block reversal. The three refinements
\(V(Y_j)\) of \eqref{eq:3.4}, chosen pairwise internally opposite,
give three different lines in the two-dimensional block quotient, each
oriented, with an orientation also on the quotient by it. For two distinct choices the sign of
projection from the second line to the quotient by the first is constant, by the comparison for
\(b_J\) and \eqref{eq:3.4}. The apartment line in this comparison projects to precisely the second
line in the block quotient. Thus, relative to a fixed orientation of the two-space, the sign of the
ordered pair of positive vectors is a fixed sign times the orientation given by the first line and
its oriented quotient. Interchanging the two flags makes the ordered sign negative of the old one.
The orientations of the two-space given by the three flags would be pairwise opposite, impossible.

\subsection{Internal positions and the reflected-block obstruction}\label{sec:4.2}

\begin{lemma}[Restriction to occurring intervals]
Inside any occurring interval \(V\) the available internal
permutations can be defined by choosing \(J\) exhibiting \(V\) as a block and restricting
\(\mathcal A\cap W_J\) to it. The marks are \(I\cap V\). The rules \eqref{eq:3.1}--\eqref{eq:3.3},
the support rule below and mark invariance hold inside. Moreover the intervals occurring in this
system are exactly the globally occurring intervals contained in \(V\).
\end{lemma}
\begin{proof}
In addition to unions, the available supports are closed under the two operations below.
\[
  K\cap L,\qquad \tau_L(L\cap\tau_J K)
        \quad(K,L\subseteq J,\quad J,K,L\in\mathcal J).
  \tag{4.2}\label{eq:4.2}
\]
For intersection, \(D_{b_L}(b_K)=b_K b_{K\cap L}\) by sorting each \(L\)-block increasingly. Entries
from different \(K\)-blocks are already in the required order.
Equation \eqref{eq:3.3} now gives the intersection. For the second
operation put \(H=\tau_L(L\cap\tau_J K)\). We have
\[
  b_K\star(b_J b_L)= b_J b_L b_H .
\]
Indeed \(b_J b_L\) is formed in each \(J\)-block of increasing intervals of values decreasingly
ordered between the intervals. A left sort by \(b_K\) sorts the positions of the values descendingly
in each \(K\)-block. Thus it reverses just the increasing runs in individual \(L\)-blocks whose
values belong to one \(K\)-block. Their internal cuts are exactly
those of \(H\), so two applications of \eqref{eq:3.3}, first for
\(J\) and then for \(L\), give the second operation.

There is also an erasure rule. For \(L\in\mathcal J\), \(y\in\mathcal A\), the available permutation
\(b_L D_y(b_L)\) is obtained by erasing from a reduced word of \(y\) all letters outside \(L\) and
taking the Demazure product of the rest. Indeed in ascending sorts on \(b_L\) the other comparators
are inert, and complement by \(b_L\) converts the sorts within each block into descending ones. In
particular the restrictions of positions in \(\mathcal A\cap W_J\) satisfy the internal version of
\eqref{eq:3.3}. To use an internal support, lift it to a support inside \(J\) and erase to this lift
before applying \eqref{eq:3.3}. An already supported internal permutation is unchanged by this
erasure since the factors on different blocks commute. The same argument shows that if two supports
exhibit \(V\), one may erase to their intersection without changing the internal restriction.
Intersection also shows that every globally occurring block contained in \(V\) occurs internally.
Conversely an internal block is a block of a support contained in \(J\), hence a global block. This
proves the assertions and justifies restriction to successively smaller intervals.
\end{proof}

\begin{lemma}[Reflected blocks]\label{lem:reflection}
In any occurring \(V\), a proper nonsingleton interval \(B_0\) meeting
\(I\) and its reflection in \(V\) cannot both occur. In particular a proper nonsingleton block
meeting \(I\) cannot be centered in \(V\).
\end{lemma}
\begin{proof}
We prove the assertion even though the internal system need not be a limit set for a new group. For
\(V=[a+1,a+d]\), fix the two spaces at its boundaries from a full limit flag \(P\), and put
\(W'=P_{a+d}/P_a\). Let \(S\) be the compact set of all internal full flags on \(W'\) arising from
limit flags with these boundary spaces, and \(S'\) the subset obtained by \(F_{b_J}(P,Y)\) for
\(Y\in\Lambda\) opposite \(P\). This subset is algebraically dense on every relative patch in the
full internal flag variety, by the unipotent projection of \S\ref{sec:3.1}. More explicitly the
inverse image of each relative neighborhood contains a relative open set of opposite partners, and
their rational projection on the unrestricted cell has dense image.

For \(X\in S\) and \(Y'\in S'\) internally opposite, and every internally available \(w\), one has
both
\[
  F_w(X,Y'),\quad F_w(Y',X)\in S .
  \tag{4.3}\label{eq:4.3}
\]
With a full ambient lift of \(X\) fixing the boundary spaces, we can
approximate the external partner defining \(Y'\) by limit partners
opposite to both \(P\) and this lift. The internal projection from
such a partner uses just the two boundary spaces. Its space of dimension \(j\) is the projection of
\(Y_{m-a-d+j}\cap P_{a+d}\) modulo \(P_a\), by the apartment formula. The lines of the full
apartment at the slots of \(V\) project exactly to the lines of the resulting internal pair. Indeed
the line at \(a+i\) is the intersection of the lift's \((a+i)\)-space with \(Y_{m-a+1-i}\),
projecting isomorphically to the intersection in dimensions \(i,d+1-i\).
The two orders in \eqref{eq:4.3} therefore follow by taking limits
for an ambient lift of \(w\) supported in \(J\) and for its left
complement by \(b_J\) from \eqref{eq:3.3}.

Write the two reflected intervals locally as \([u+1,d-v]\), \([v+1,d-u]\), of length \(l=d-u-v\).
For opposite partial vertices \(C,D\) of the two boundary types take the identification
\[
  C_{d-v}/C_u\ \longleftarrow\ C_{d-v}\cap D_{d-u}\ \longrightarrow\ D_{d-u}/D_v .
  \tag{4.4}\label{eq:4.4}
\]
The two arrows are isomorphisms by opposition. For both partial
vertices in the projections of \(S'\), consider at each vertex all
middle-block refinements from \(S\). If the two blocks occur,
\eqref{eq:4.4} identifies these compact refinement sets bijectively. To transport from \(C\) to
\(D\), fix an extension in \(S'\) at \(D\) and any extension in \(S\)
at \(C\). By the patch property of \(S'\) the former can be approximated
by projections opposite the latter. In \eqref{eq:4.3} we can thus put
the approximating flag first and apply a block reversal exhibiting
the indicated block at \(D\). The projection formula gives exactly
\eqref{eq:4.4}, which depends continuously just on
the opposite partial pair. The reverse direction uses a fixed extension in \(S'\) over \(C\). This
argument never requires all refinements to lie in \(S'\).

For block sizes \(u,l,v\) the loop calculation \eqref{eq:3.6}--\eqref{eq:3.7}
gives the spanning property directly. Interchanging the two types
if necessary, we may assume \(v>0\). With
\(n^{-1}=I+tX_{23}\), \(\bar n=I+sY_{32}\), the middle block after elimination is \(I_l+st
X_{23}Y_{32}\). These products span all \(l\)-square matrices. Thus the stabilizer of the refinement
set contains \(\mathrm{SL}_l(\mathbb R)\) by Proposition~\ref{prop:transport}. In using Baire
there one may take the external partners defining the two vertices as parameters on relatively open
subsets of \(\Lambda\), so the parameter space is locally compact. Density of their rational
projections on every such patch gives the same conclusion. The refinement set is consequently the
entire internal flag variety of this block. A marked quotient in it would be oriented continuously,
by the descent at the start of \S\ref{sec:4.1}. Vary the space at that slot between its two
neighbors, or the preceding space if the mark is at the end of the block. This would orient a
tautological line or its one-dimensional quotient on a projective line. This contradiction proves
the reflected-interval restriction.
\end{proof}

\subsection{Cuts omitted by proper supports}\label{sec:4.3}

The geometric obstruction concerns blocks that actually occur.
To apply it to an observed reversal, we need a way to recognize a
block from the available permutations. We begin by looking for a
cut that no proper support crosses.

\begin{lemma}[An omitted cut]
Use local slot numbers \(1,\ldots,d\) in an occurring interval \(V\) of length at least two meeting
\(I\). Denote the full set of internal cuts by \(J\) and the union of all proper internal supports
by \(K\). Then \(U=J\setminus K\) is nonempty.
\end{lemma}
\begin{proof}
Indeed let \(T_i\) be the intersection of all internal supports containing cut \(i\). For \(L=T_i\),
\(j=\tau_J\tau_L i\), \eqref{eq:4.2} gives
\[
  \tau_J T_i\subseteq T_j .
  \tag{4.5}\label{eq:4.5}
\]
The support \(\tau_L(L\cap\tau_J T_j)\) contains \(i\) and is contained in \(L\), so equals \(L\).
If the initial cut is incident with a mark, so is its image under
the two block reflections. Moreover, as long as \(T_i\) is proper
the inclusion in \eqref{eq:4.5} is strict.
Equality would exhibit its block through \(i\) and the reflection of that block, impossible by
\S\ref{sec:4.2}. Beginning at any cut incident with a mark, we therefore increase
the cardinality at each step until the minimal support is full.
The resulting cut belongs to \(U\).
\end{proof}

We need a second consequence of \eqref{eq:4.2}. For an occurring block \(C=[a+1,d-b']\) inside
\(V\), reflection first in \(V\) and then in \(C\) translates the reflected copy of \(C\) onto \(C\)
by \(t=a-b'\). For every occurring interval \(D\) in \(V\),
\[
  C\cap(D+t)\quad\text{occurs if nonsingleton}.
  \tag{4.6}\label{eq:4.6}
\]
Indeed, in the transfer \eqref{eq:4.2} let \(L\) be a support
exhibiting \(C\) and the other a support exhibiting \(D\).
The internal cuts contributed by \(D\) are its translated cuts restricted
to \(C\). A different source block can contribute only beyond a missing boundary cut of the
translated \(D\). Omitted internal boundaries stay omitted and no exterior cut adjoining \(C\) is
used.

Consequently \(V\) cannot be partitioned into two nonempty adjacent proper occurring intervals,
allowing singleton parts. To see this write their lengths \(s,t\) with \(s\ge t\), reversing the
numbering if needed. Throughout this argument a reversal of numbering relabels the entire system,
with its marks and its supports. It requires no closure of the given set under conjugation. Equal
lengths contradict reflection or the two-slot restriction. When \(s>t\), the longer part meets a
mark by reflection of \(V\) if necessary. Applying \eqref{eq:4.6}
there with translation \(-t\), first with the longer and then with
the shorter part as source, gives \([1,s-t]\) and \([s-t+1,s]\).
Both occur if nonsingleton. Descent in total length proves the claim.

\subsection{The two-coset assertion inside every marked interval}\label{sec:4.4}

Our intermediate assertion for every marked occurring \(V\) of \S\ref{sec:4.3} is
\[
  \mathcal A_V\subset W_K\cup b W_K,
  \tag{4.7}\label{eq:4.7}
\]
where \(b\) reverses \(V\) and \(\mathcal A_V\) is its internal system.
At an omitted cut, the first coset preserves the initial set of
values and the second replaces it by the terminal set of the same
size. This is precisely the information about prefixes that will
locate the observed reversal. We argue by contradiction on a
shortest interval where this description fails.

\begin{lemma}[A shortest exception gives a reduced power]\label{lem:power}
Suppose \(V\) is a shortest marked occurring interval violating \eqref{eq:4.7}.
Put \(a=b_K\) and take \(v,p,u\) from Lemma~\ref{lem:extreme}.
There are \(r_0\ge2\) and \(e\in\mathcal A_V\cap W_K\) such that
\[
  \begin{gathered}
        p^{r_0}=b e,\qquad \ell(p^{r_0})=r_0\ell(p),\qquad
            e^2=1,\qquad e p e=p^{-1}=b p b .
  \end{gathered}
  \tag{4.8}\label{eq:4.8}
\]
No pair of letters changes order twice during these \(r_0\) iterations.
\end{lemma}
\begin{proof}
By \eqref{eq:3.8}, \(p\) has full support, increases on each
\(K\)-block, \(p^{-1}=b p b\) and \(u=p a\). No cut of \(U\) has its reflection in \(U\), since
otherwise the sum of the two corresponding fundamental weights would satisfy the hypothesis of Proposition~\ref{prop:cosets},
proving \eqref{eq:4.7}. The argument of \S\ref{sec:3.4} only uses the operations already proved for
internal systems.

For a permutation \(x\) write \(R_x(i,j)=|[i]\cap x([j])|\), using
\([0]=\varnothing\). In this notation \(x\le y\) in Bruhat order gives \(R_x\ge R_y\), by the
increasing reflection steps. We use
\[
  \begin{aligned}
  R_{x\star y}(i,j)&=\max_t\{R_x(i,t)+R_y(t,j)-t\},\\
  R_{D_y(x)}(i,j)&=\min_t\{R_x(i,t)+j-R_y(t,j)\} .
  \end{aligned}
  \tag{4.9}\label{eq:4.9}
\]
For the first formula start at \(y=1\), using the zero-one increments. A descending right step at
cut \(j\) updates only column \(j\), replacing its entry in each row by \(\max(r_{j-1},r_{j+1}-1)\)
in terms of the neighboring entries of that row. This commutes with the maximum in \eqref{eq:4.9}.
The second formula follows by left complementation. In particular \(D_y(x)\) preserves the prefix
\([h]\) exactly when
\[
  x^{-1}([h])\preceq y([h]),
  \tag{4.10}\label{eq:4.10}
\]
where \(\preceq\) compares sorted lists componentwise. Indeed \eqref{eq:4.9} at \((h,h)\) requires
\(R_x(h,t)\ge R_y(t,h)\) for every \(t\).

Write \(z_j=p^{\star j}\). These powers eventually reach \(b\) by full support. Let \(r_0\ge2\) be
the first exponent giving \(z_{r_0}\in b W_K\). Then \(z=z_{r_0-1}\) is outside both cosets, since
it has full support. We have \(z^{-1}=bzb\) by inversion and diagram reflection of the Demazure
product. Thus \(w=bz\) is involutive and \(p\le w\) by \eqref{eq:3.8}. Now \(D_p(w)=b z_{r_0}\in
W_K\), so for \(h\in U\)
\[
  w([h])=w^{-1}([h])\preceq p([h])\preceq w([h])
\]
by \eqref{eq:4.10} and \(p\le w\). Hence \(w=p e\) for \(e\in W_K\), with length additive by increase
of \(p\) within blocks. In fact
\[
  e=b(p\star(bw))=b z_{r_0}\in\mathcal A_V .
\]
The first expression on the right performs the decreasing-length left operations on \(w\) of a word
for \(b p b=p^{-1}\). They remove the initial \(p\) from a reduced expression \(p e\), in order from
the left.

The increase in length from \(z\) to \(z_{r_0}\) is therefore \(\ell(w)-\ell(e)=\ell(p)\). The
successive increases cannot grow. In fact by prepending the comparators of \(p\) from right to left
and retaining the increasing steps one writes \(z_j=y z_{j-1}\) with length additive. Thus
\(z_{j+1}=y\star z_j\) by associativity, so its increase is at most \(\ell(y)\). The first increase
is \(\ell(p)\), and all through \(r_0\) must be equal. Thus the ordinary
power has the asserted length and \(p^{r_0}=z_{r_0}=be\).
The last two identities follow from \(e=b p^{r_0}\). No pair of different letters changes its order
twice in the first \(r_0\) iterations of \(p\). Indeed at each step \(\ell(p)\) pairs change order
and the total inversion number is the sum of these numbers. The assertion applies starting at any
two letters.
\end{proof}

\subsection{The obstruction to a reduced power}\label{sec:4.5}

The length equality in \eqref{eq:4.8} lets us follow individual
pairs of letters. Once a pair has changed order, no later iterate
in the product can undo that change. We first examine the resulting
partition when the involution is the full block reversal. We shall
then show that the shortest exception necessarily has this form.

\begin{lemma}[Stable classes of a reduced power]\label{lem:classes}
On any finite ordered set take a partition into \(s\ge2\) consecutive nonempty blocks. Write \(A\)
for reversal in the blocks, \(B\) for full reversal. Suppose \(P\) increases on the blocks, and
\[
  P^{-1}=B P B=A P A,\qquad P^{r_0}=B A,\qquad r_0\ge2,
  \tag{4.11}\label{eq:4.11}
\]
with no pair changing order twice in these \(r_0\) steps. Then \(P\) has descents at every boundary
between the blocks. The classes of letters in the same block with images in the same block are intervals permuted by \(P,A,B\).
\end{lemma}
\begin{proof}
The permutation \(P\) has full support, since \(P^{r_0}\) sends the first letter above the last one.
For every boundary \(h\) we have \(P([h])=A P^{-1}([h])\) and \(P^{-1}([h])\) takes an initial
segment of each block. Consequently \(P^{-1}([h])\preceq P([h])\). If \(d'-h\) is also a boundary,
\(d'\) the number of letters, the same comparison there gives the reverse one at \(h\). Indeed
\(X\mapsto B(X^c)\) preserves the componentwise order on equal-size subsets and exchanges these two
sets with those at the reflected cut in reversed roles, by \(P^{-1}=BPB\). Equality is impossible.
The common set differs from \([h]\), so has indicator zero followed by one somewhere. At that cut
both \(P\) and \(P^{-1}\) have descents. The pair of preimages of those two consecutive values would
then cross twice in the first two steps. Thus boundary cuts are disjoint from their reflection.

For a permutation \(Y\) make a bipartite graph on two copies of the \(s\) blocks, with one edge
\(i,j\) when \(Y\) sends at least one letter of block \(i\) into block \(j\). The graph for
\(P^{r_0}\) is connected and has \(2s-1\) edges. It lists precisely the intersections of the
reflected partition with the original one, where reading from left to right only one block changes
at each boundary. The graph for \(P\) is connected as well. On a single copy of the blocks its
incidences are symmetric by \(P^{-1}=A P A\). This undirected graph, allowing loops, must be
connected since any union of components is preserved by \(P^{r_0}\). If bipartite then \(P^{r_0}\)
would preserve both parts or interchange them, contrary to connectedness on two copies. Thus it has
an odd closed walk, and paths of either parity are possible between any two vertices. This gives
connectedness on two copies for \(P\).

For \(1\le j\le r_0\) let \(S_j\) be the cuts inside blocks whose two letters are sent by \(P^j\) to
different blocks. A pair starting in one block cannot change order during the next \(r_0\) steps.
Indeed \(BA\) leaves their order unchanged, and two changes are excluded. A pair starting in
distinct blocks must change order in that time. It follows that \(S_1\subseteq\cdots\subseteq
S_{r_0}\). Otherwise a pair starting together, separated at time \(j\), would be together at time
\(k\) with \(j<k\le r_0\). The two ranges without crossings from times \(0\) and \(k\) cover the
next \(r_0\) steps from time \(j\), a contradiction. By increase within each block, the number of
bipartite edges for \(P^j\) is \(s+|S_j|\). The two connectedness results give
\[
  |S_1|=s-1,\qquad S_j=S_1\quad(1\le j\le r_0).
  \tag{4.12}\label{eq:4.12}
\]
For each cut in \(S_1\), its reflection within the block is a descent of \(A P A=P^{-1}\), since
\(A\) preserves the order between distinct blocks. The identity \(P^{-1}=B P B\) gives at least
\(s-1\) descents of \(P\), all at the \(s-1\) possible boundaries. This proves the descent
assertion.

The intervals separated by the boundaries and \(S_1\) will be called classes in this argument. Two
letters belong to the same class precisely if they belong to one block and still do after one step.
By \(S_2=S_1\), \(P\) preserves this equivalence. Its inverse does also, by finiteness, so \(P\)
permutes whole classes, in increasing order inside each. Equivalently membership in a single class
can be tested by staying in a single block one step backwards. Hence \(A\) permutes classes by \(A P
A=P^{-1}\), and so does \(B\).
\end{proof}

\subsection{From the marks to all slots}\label{sec:4.6}

We must still identify \(e\) in \eqref{eq:4.8}. On a block meeting
a mark we can appeal to minimality. The issue is how to propagate
this information to the other slots.

\begin{lemma}[Full block reversal]\label{lem:fullblock}
In the shortest exception of Lemma~\ref{lem:power}, \(e=a=b_K\).
\end{lemma}
\begin{proof}
In the notation of \eqref{eq:4.8} let \(M_1=I\cap V\),
\(K'=\operatorname{supp}e\subseteq K\) and \(a'=b_{K'}\).
Our first claim is the equality on marked slots
\[
  e|_{M_1}=a'|_{M_1}.
  \tag{4.13}\label{eq:4.13}
\]
For a nonsingleton \(K'\)-block \(C\) meeting \(M_1\), \(e_C\) is internally available with full
support on \(C\). Since \(C\) is shorter than \(V\), \eqref{eq:4.7} holds there, and \(z=b_C e_C\)
is available with proper support there. Involutivity gives \(z^{-1}=b_C z b_C\), so its support is
invariant by reflection. Its nonsingleton blocks are therefore proper and occur with their
reflections, so none meets a mark by \S\ref{sec:4.2}. Thus \(z\) fixes those marks, as required.
Singletons need no argument.

At least two distinct \(K\)-blocks meet \(M_1\). Otherwise both \(b\) and the reversal of that one
block preserve the same nonempty set of marks. Comparing its least and greatest members makes the
block centered in \(V\). A nonsingleton such block was excluded in \S\ref{sec:4.2}, and a centered
singleton would have its two incident cuts in \(U\) reflected in one another.

The nonempty intersections with the \(K'\)-blocks thus partition
the ordered set of marks into at least two parts. By \eqref{eq:4.8}, \eqref{eq:4.13}, \(p,b,e\) restrict to \(P,B,A\) as in
\eqref{eq:4.11}. No claim about restricting a Demazure product is needed. Order changes of pairs and
ordinary iteration restrict directly. Therefore \(p\) has a descent on every pair of consecutive
marks belonging to different parts of this partition. Since \(p\) increases on \(K\)-blocks, no such
pair is in a single \(K\)-block. Thus the two partitions by \(K,K'\) agree on the marks, and
\[
  a|_{M_1}=a'|_{M_1}=e|_{M_1}.
\]
The permutation \(u=p a\) restricts on these marks to the involution \(p e\). It crosses a boundary
of the partition there, since otherwise \(p\) too would preserve all its parts, contrary to full
support in \S\ref{sec:4.5}. Hence there are \(i\le h<j\) for some \(h\in U\) with
\[
  u(i)=j,\qquad u(j)=i .
  \tag{4.14}\label{eq:4.14}
\]

We show that \(u\) must be involutive on all slots. The available \(D_u(u)\) is increasing
on each \(K\)-block since the sorting word ends in \(a\). If in \(W_K\) it is identity, whence
\(u\le u^{-1}\) by \eqref{eq:3.1}, giving equality. Otherwise \eqref{eq:3.8} gives \(p\le D_u(u)\le
u\). At every \(h\in U\) the two extremes have the same prefix set, so \(D_u(u)\) has these prefix
sets as well. Thus \(D_u(u)=p\), the unique blockwise increasing member of \(p W_K\).

The second alternative is impossible by \eqref{eq:4.14}. Put \(M_h=p([h])=u([h])\). The final sort
by \(a\) does not affect this prefix, so \(D_p(u)\) would have prefix \(M_h\). Formula
\eqref{eq:4.9} at \((h,h)\) would have to give \(R_u(h,h)\).
The excess of its term indexed by \(t\) over that value is
\[
 \begin{cases}
 |[t]\setminus M_h|+|u((t,h])\setminus[h]|,&t\le h,\\
 |M_h\setminus[t]|+|u((h,t])\cap[h]|,&t\ge h .
 \end{cases}
\]
In the first line \(i\notin M_h\) and \(u(i)>h\), so either \(t\ge i\)
or \(t<i\) makes a summand positive. In the second use \(j\in M_h\) and
\(u(j)\le h\) according as \(t<j\) or \(t\ge j\).
Thus \(u=u^{-1}\).

Both \(e\) and \(a\) now conjugate \(p\) to \(p^{-1}\). Thus \(e a\) commutes with \(p\). For each
orbit \(O\) of \(e a\), the map \(p^{r_0}\) increases on \(O\) since each intermediate orbit lies in
one \(K\)-block and \(p\) increases there. Hence \(e=b p^{r_0}\) decreases on \(O\). So does \(a\),
and \(e(O)=a(O)\) since \(a=e(e a)\). This gives \(e=a\) everywhere.
\end{proof}

\subsection{The cycle obstruction}\label{sec:4.7}

The stable classes now have two descriptions. They are permuted by
the reduced power construction, and their cuts come from occurring
intervals. Comparing these descriptions will rule out the shortest
exception.
\begin{proposition}[Two cosets in a marked interval]\label{prop:internal}
For every occurring interval \(V\) of length at least two meeting \(I\),
\eqref{eq:4.7} holds for its own proper-support union \(K\).
\end{proposition}
\begin{proof}
In a shortest exception Lemmas~\ref{lem:power} and \ref{lem:fullblock}
give \eqref{eq:4.11}. We can therefore apply Lemma~\ref{lem:classes}
to all the slots with \(P=p,A=a,B=b\) and the \(K\)-blocks. The
resulting classes are occurring intervals. Indeed their internal cuts are
\[
  K\setminus S_{r_0}=\tau_K(K\cap\tau_J K),
  \tag{4.15}\label{eq:4.15}
\]
since \(p^{r_0}=b a\) and \eqref{eq:4.12} holds. This is an available support by \eqref{eq:4.2}. The
classes are permuted by \(b\), so no nonsingleton class meets a mark, by \S\ref{sec:4.2}.

On the ordered set of classes use upper-case \(P,A,B\) for the induced permutations. There are
\(D=2s-1\) classes by \eqref{eq:4.12}, \(s\) the number of \(K\)-blocks. \(B\) reverses all the
classes and \(A\) reverses them within the induced blocks. The boundary cuts between these blocks
and their reflection partition the \(D-1\) cuts, since each separates classes, they are disjoint and
together number \(2s-2\). Equations \eqref{eq:4.11} hold and no pair changes order twice in \(r_0\)
steps, by lifting the two classes to individual letters. In particular every nontrivial cycle of
\(P\) has length at least \(2r_0\). Indeed \(P\) cannot be increasing on an entire nontrivial cycle,
so track one inverted pair in it. In a period there must be at least two changes, separated
cyclically by at least \(r_0\) steps.

Put \(T=P^{r_0}=B A\). Call the cuts inside blocks inner and the other cuts outer. Reverse the
numbering if needed so the first is inner, hence the last outer. Write \((\alpha_i,\beta_i)\),
\(1\le i\le L\), for the successive left and right endpoints of the nonsingleton blocks. We have
\(\alpha_1=1,\ \beta_L<D\). The set of right endpoints is preserved by \(B\), since the incident
cuts in order are inner, outer and reflection reverses order while exchanging kinds. Likewise \(B\)
reverses the list of left endpoints other than the first. It exchanges \(1,D\), with \(D\) a
singleton. Hence
\[
  T(\alpha_i)=\beta_{L+1-i},\quad T(\beta_1)=D,\quad T(D)=\alpha_1,
  \qquad T(\beta_i)=\alpha_{L+2-i}\quad (2\le i\le L).
\]
They form one odd cycle. Each other letter is strictly interior to a block or is a singleton with
two outer cuts, and \(B\) exchanges the two descriptions. For an interior \(v\) fixed by \(A\) we
have a two-cycle \(v,Bv\). Otherwise \(w=A v\ne v\) gives the four-cycle \(v,Bw,w,Bv\). Each even
cycle has exactly two \(A\)-fixed letters.

If any even cycle exists, its \(P\)-orbit consists of \(T\)-cycles of the same length, as \(T\) is a
power of \(P\). With \(x\) an \(A\)-fixed member, \(A\) acts on the orbit by \(P^j x\mapsto
P^{-j}x\), giving at most two fixed members there. Thus there is only one such constituent cycle in
the orbit, and \(r_0\) must be coprime to its length \(2\) or \(4\). Then \(r_0\ge3\), contradicting
the cycle length bound \(2r_0\).

It follows that on the classes there are only two-letter blocks and one end singleton, and \(T\),
hence \(P\), is transitive. All classes have the same cardinality since \(p\) permutes whole
classes. Some class meets a mark, so \eqref{eq:4.15} makes all classes singletons. Transitivity and
invariance of marks now mark every slot. There is a two-slot block in \(K\), contrary to
\S\ref{sec:4.1}. This proves \eqref{eq:4.7}.
\end{proof}

\subsection{Recovering the interval of the observed reversal}\label{sec:4.8}

We return to the two orders supplied by the flag argument. If they
lie in the same coset we can move into a smaller block. In different
cosets their prefixes at the omitted cuts force the reversed interval
to reach an end.

\begin{lemma}[Occurrence]\label{lem:occurrence}
Inside each occurring \(V\) meeting \(I\), if \(x,xB\) are internally
available and \(B\) is reversal of a single nonsingleton subinterval meeting \(I\), with \(x\)
increasing there, that subinterval occurs.
\end{lemma}
\begin{proof}
We argue by induction on \(|V|=d\), the assertion being immediate
when the subinterval is the whole of \(V\). Proposition~\ref{prop:internal}
places the two positions in the cosets of \eqref{eq:4.7}. If they
belong to the same coset, \(B\in W_K\). In the second coset, left
complementation gives the available pair \(b x B,b x\) in \(W_K\)
in the required order. In either case the whole subinterval lies
in one \(K\)-block, to which the induction hypothesis applies.

Suppose the cosets differ. At every \(h\in U\) the two prefixes of length \(h\) give the sets of the
first and the last \(h\) values, in one order or the other. The reversed interval crosses every such
cut, so \(x\) increases there. It cannot belong to \(b W_K\), whose members have descents there.
Hence
\[
  v=x,\qquad w=b x B \quad\text{are in }W_K
\]
and both increase on the indicated interval. If \(2h\le d\), the first \(h\) slots are disjoint from
their images under \(B\) since \(v\) sends the two sets to the first and the last \(h\) values. The
interval therefore begins at 1 and has length at least \(2h\). If \(2h\ge d\) it similarly ends at
\(d\). For a proper interval, reversing the numbering if needed, all omitted cuts are smaller than
\(d/2\), and \(B\) reverses \([1,t]\) with \(t<d\).

For \(h=\max U\) we have
\[
  2h\le t,\qquad v,w\text{ fix }[h]\text{ pointwise},\qquad
                      C=[h+1,d]\text{ occurs},
  \tag{4.16}\label{eq:4.16}
\]
and the two restrictions to \(C\) are internally available. With
\(v,w,B,t\) fixed, let \(h\) now be the largest index
satisfying \eqref{eq:4.16} and this restriction property. Reflection
of \(V\) shows that \(C\) meets a mark. With \(C\) as both receiver
and source in \eqref{eq:4.6}, we find that \([2h+1,d]\)
occurs, including the singleton possibility. It is proper in \(C\). Every omitted cut in the
internal system on \(C\) consequently has local index at most \(h\), and at least one exists.

If any such index is less than \(t-h\), the restrictions of \(v,w\) increase across it and must both
belong to the first coset in \eqref{eq:4.7} on \(C\). Let \(h'\) be \(h\) plus the largest local
omitted cut. Then \(h<h'\le2h\le t\), and both permutations preserve and increase on \([h']\), hence
fix it pointwise. In fact \(2h'\le t\). Otherwise \(i=t+1-h'\) belongs to \([h']\), as does
\(B(i)=h'\), giving \(i=w(i)=d+1-h'>i\). The new suffix \([h'+1,d]\) is the last block of the union
of proper supports on \(C\), with both restrictions internally available. This contradicts
maximality.

Thus the sole local omitted cut is \(h=t-h\), so \(t=2h\). The equality \(w=b v B\) and its fixed
prefix give
\[
  v(h+i)=d-h+i\qquad(1\le i\le h).
\]
On \(C\) the left complement of \(v|_C\) reverses exactly the initial \(h\) slots as a block,
preserving the cut after them. Its support exhibits \([h+1,2h]\) if nonsingleton. Together with
\([2h+1,d]\) this partitions \(C\) into two proper occurring intervals, contrary to \S\ref{sec:4.3}.
This completes the induction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:reversal}]
By Lemma~\ref{lem:occurrence} the interval in \eqref{eq:4.1} would occur.
It is proper, nonsingleton, marked and equal to its reflection, contradicting
Lemma~\ref{lem:reflection}.
\end{proof}

\section{Dimension bounds from counts and from an invariant cone}\label{ch:5}

We turn from flags to the dimension of a classifying space. For a
discrete torsion-free image the symmetric-space quotient is a natural
classifying manifold, but its dimension may already be too large in
the seven-dimensional examples of the introduction. To obtain a
smaller CW model we bound the Morse indices of an exhaustion by
counting group elements in translates of sets defined by singular
values. The resulting bound on free resolution length will apply
when the original group embeds in a product of such images. For the
exterior powers we shall obtain a second estimate from an invariant
cone. All dimension statements here concern discrete torsion-free images.

\subsection{A potential on a symmetric space}\label{sec:5.1}

The potential will be evaluated throughout the quotient. We need
a measure of displacement that behaves well under translation and
a smooth function, at bounded distance from it, whose second
derivative we can compute.
In a determinant-one matrix model let \(s_1(A)\ge\cdots\ge s_m(A)\) be the singular logarithms and
put
\[
  h(A)=\sum |s_j(A)|,\qquad
  F(A)=\sum\log\cosh s_j(A)=\log\det\big((1+A A^t)/2\big).
  \tag{5.1}\label{eq:5.1}
\]
Here \(0\le h-F\le m\log 2\). Both functions are unchanged by inversion. We have
\(h/2=\max_j\log\|\bigwedge^j A\|\), giving subadditivity of \(h\). In particular fixed left and
right multiplications change \(h\) by bounded amounts. Models have Cartan metrics, so the compact
group is orthogonal and the symmetric tangent acts by symmetric matrices. We require finite kernel
and closed image. Direct sums give sums of the two functions.

For a discrete subgroup \(\Delta<P\times T\), with \(P,T\) connected semisimple groups of finite
center and \(T\) possibly trivial, define
\[
  \beta_{P\mid T}=\limsup_{R\to\infty} R^{-1}
   \log\sup_{x\in P,y\in T}
    \#\{\gamma\in\Delta:h(x^{-1}\gamma_P)\le R,\ y^{-1}\gamma_T\in K_0\}.
  \tag{5.2}\label{eq:5.2}
\]
Here \(K_0\) is a fixed compact identity neighborhood in \(T\). It can be changed by finite
coverings, and the model of \(P\) is specified in each application. For a single group use
\(\beta_P\). The exponent is finite. Indeed if the set is nonempty translate one element to
identity, putting the ratios in cost \(2R\) on \(P\) and a fixed compact on \(T\). Such sets are
covered by \(O(e^{C R})\) left translates of any fixed identity neighborhood. In faithful matrix
coordinates with norms of matrices and inverses \(O(e^{C'R})\), cover a box by boxes of diameter \(c
e^{-C'R}\). The relative differences within the small boxes are uniformly small. A finite covering
kernel is handled by a fixed finite subdivision. Discreteness bounds the number in each translate
using the ratios. The estimates also hold for an adjoint model on \(T\).

The point of the supremum over both centers is that the potential below is
evaluated at a moving point of a possibly noncompact quotient. Even its compact
window in \(T\) moves.

For \(a>\beta_{P\mid T}\), let \(F_T\) be the function of
\eqref{eq:5.1} in the adjoint model and \(d_T\) the symmetric space
dimension of \(T\). On the quotient of the product symmetric space
by \(\Delta\) we consider, for sufficiently large \(b'>0\), the potential
\[
  f(x,y)=-\log\sum_{\gamma\in\Delta}
     \exp\{-a F(x^{-1}\gamma_P)-b' F_T(y^{-1}\gamma_T)\}.
  \tag{5.3}\label{eq:5.3}
\]
Right compact changes of the frames leave this expression unchanged. Integer ranges for \(h,F_T\)
give uniform summable tails in the contracted sum. Indeed \(\{F_T\le j\}\) is covered by
\(O(e^{Cj})\) translates of \(K_0\) by the box argument. The tails
are therefore summable by \eqref{eq:5.2}, with a rate strictly
between \(\beta_{P\mid T}\) and \(a\) and with \(b'>C\).
If the least total cost is bounded,
representatives modulo \(\Delta\) stay in a compact set by moving a minimizing term to identity and
using \eqref{eq:5.1}. Thus \(f\) is proper and bounded below.

At a fixed frame let \(V\) be tangent to the \(P\)-slice and write \(A=x^{-1}\gamma_P\), \(D=A
A^t\), \(H=(1-D)(1+D)^{-1}\). The derivatives of \(F(\exp(-tV) A)\) at zero are
\[
  \operatorname{tr}HV,\qquad
  \operatorname{tr} V^2-\operatorname{tr}(H V H V)
     =\tfrac12\|[H,V]\|_2^2+\operatorname{tr}((1-H^2)V^2).
  \tag{5.4}\label{eq:5.4}
\]
Here \(\|\cdot\|_2\) is the Frobenius norm. Since \(\operatorname{tr}V=0\),
we can differentiate the logarithm of the determinant of
\((\exp(2tV)+D)/2\). With \(J=(1+D)^{-1}\) the derivatives are
\(2\operatorname{tr}JV\), \(4\operatorname{tr}(JV^2-JVJV)\), which gives \eqref{eq:5.4}. In bounded
translated charts the derivatives of each positive order of the logarithm are uniformly bounded by
this determinant formula, using the uniform bound on \((\exp(2V)+D)^{-1}\), and similarly on \(T\).
Differentiation of \eqref{eq:5.3} is therefore justified by locally uniform summability. The curves
used here are geodesics in the symmetric space.

Normalizing the summands in \eqref{eq:5.3} to have sum one gives
probability weights. With respect to these weights the Hessian divided by
\(a\) on this slice is the mean second derivative minus \(a\) times the variance of the first. All
eigenvalues of \(H\) have modulus strictly less than one. Thus \(\operatorname{tr}((1-H^2)V^2)>0\) for \(V\ne0\). On a subspace of nonpositive Hessian
in the slice, for every nonzero \(V\),
\[
  \tfrac12\mathbb E\|[H,V]\|_2^2
                    <a\,\mathbb E(\operatorname{tr}HV)^2.
  \tag{5.5}\label{eq:5.5}
\]
For an arbitrary nonpositive subspace we lose at most \(d_T\) dimensions on intersecting with this
slice.

\begin{lemma}[Index bound for an exhaustion]\label{lem:index}
A proper bounded-below smooth function on a manifold whose Hessian has at most
\(k\) nonpositive directions everywhere gives a CW model of dimension at most
\(k\). One may use any smooth torsion-free connection.
\end{lemma}
\begin{proof}
For any auxiliary Riemannian metric, if \(k\) is below the manifold
dimension, the \((k+1)\)-st eigenvalue in increasing order is continuous
and positive. Thus a smooth Morse approximation suffices, provided the
value error is less than one and the pointwise Hessian error is less
than half this eigenvalue.

For completeness, on a countable locally finite cover by precompact
patches we fix smaller compact sets still covering the manifold.
In each patch we add a coordinate linear function with a smooth
cutoff equal to one near the smaller set. Sard's theorem applied to
the derivative permits an arbitrarily small perturbation making all
critical points there nondegenerate. On the finite union already
treated this property is \(C^2\)-open. We can therefore make the
subsequent perturbations geometrically summable within these margins
and the prescribed value and Hessian bounds. Local finiteness ensures
smoothness. The resulting proper Morse function has indices at most
\(k\), since the Hessian at a critical point is independent of the
connection. Morse handle attachment on compact sublevels through an
exhaustion by regular levels gives the result.
\end{proof}
Here the symmetric space is contractible and the discrete torsion-free action is
free and proper by compact isotropy, so the quotient is a classifying manifold.

\subsection{The Clifford estimate}\label{sec:5.2}

To bound the dimension of a subspace satisfying \eqref{eq:5.5}, we
want to measure the trace and the skew part of a product at the same
time. In a Clifford product they occur in the scalar and degree-two
components, which are orthogonal.

Let \(\mathcal C_m\) be the real Clifford algebra with generators
\(e_i^2=-1\), \(e_i e_j=-e_j e_i\) for \(i\ne j\). The ordered
monomials \(e_J\), indexed by subsets, are orthonormal for our
Euclidean metric. Multiplication uses symmetric difference with sign \((-1)^{\#\{(i,j)\in J\times K:i\ge
j\}}\) on \(e_J e_K\), so right multiplication by any monomial is an orthogonal signed permutation.

For square-summable real matrices \(Y_\alpha\) of size \(m\times n\) take the map from \(\mathcal
C_m^n\) to lists of Clifford elements
\[
  (\mathcal T u)_\alpha
        =\sum_{j=1}^n (Y_\alpha e_j)u_j .
  \tag{5.6}\label{eq:5.6}
\]
Here \(Y_\alpha e_j\) denotes the \(j\)-th column as a vector in the generator space. Its image
\(L\) has dimension at most \(n2^m\) and is invariant in both directions under right monomial
multiplications. Therefore all projections to the individual monomial lists have equal traces on
\(L\), meaning the traces of their orthogonal compressions. In particular the trace for scalar lists
is at most \(n\). Insert \(u_j=X e_j\), with \(X\) another rectangular matrix. The output is
\[
  -\operatorname{tr}(Y_\alpha^t X)
      +\sum_{i<j}(Y_\alpha X^t-X Y_\alpha^t)_{ij} e_i e_j .
  \tag{5.7}\label{eq:5.7}
\]
This follows by collecting the coefficients in the product of the two columns. The squared norm of
the nonscalar part is half the sum of the squared Frobenius norms of the skew matrices shown.

\begin{lemma}[Special linear index]
For a discrete torsion-free subgroup of \(\mathrm{SL}_m(\mathbb R)\),
the classifying dimension is at most
\[
  (1+\beta_P)(m-1).
  \tag{5.8}\label{eq:5.8}
\]
\end{lemma}
\begin{proof}
For \(m=1\) the group is trivial and a point suffices. For \(m\ge2\)
and \(P=\mathrm{SL}_m(\mathbb R)\) use \(Y_\alpha\) from the symmetric \(H\)'s of \eqref{eq:5.5},
subtracting each scalar part and including the square root of each probability. This does not change
either form in \eqref{eq:5.5}, since \(V\) is traceless. In \eqref{eq:5.6} all \(u_j=e_j z\),
\(z\in\mathcal C_m\), are now in the kernel by symmetry and zero trace, giving one full Clifford
dimension of kernel. The trace bound drops to \(m-1\). On inserting \(X=V\) from the nonpositive
subspace the map is injective by \eqref{eq:5.5}, and the squared projection ratio on scalar lists is
greater than \(1/(1+a)\). Extending an orthonormal basis of this
image to one of \(L\) thus bounds the slice dimension strictly
by \((1+a)(m-1)\). The claim follows by letting \(a\) decrease to
\(\beta_P\) and using integrality in Lemma~\ref{lem:index}.
\end{proof}

\subsection{Orthogonal models}\label{sec:5.3}

Let the model on \(P\) take values in a real orthogonal group with positive and negative dimensions
\(p,n>0\). In our basis the form is \(\operatorname{diag}(I_p,-I_n)\)
and the Cartan metric is Euclidean. For a product we add the signatures
and put all the positive directions first. This includes the
real orthogonal and split \(G_2\) models of \S\ref{sec:3.3}. For the latter, the invariant form
relative to a Cartan inner product has square scalar by irreducibility, since the form operator
intertwines with the Cartan involution. Rescale to have square identity. Complex orthogonal models,
with compact form real orthogonal, use real and imaginary parts and the real part of the bilinear
form. Complex \(G_2\) uses its compact real form acting orthogonally on the real seven-space and the
complexification. The symmetric tangent and the matrix \(H\) of \eqref{eq:5.4} have the forms
\[
  V=\begin{pmatrix}0&X\\X^t&0\end{pmatrix},\qquad
  H=\begin{pmatrix}0&Y\\Y^t&0\end{pmatrix}.
\]
For \(H\) use that conjugation of \(D\) by the signature matrix gives \(D^{-1}\). On a nonpositive
slice put
\[
  A_0=\mathbb E(\operatorname{tr}Y^tX)^2,\quad
  C_1=\tfrac12\mathbb E\|Y X^t-X Y^t\|_2^2,\quad
  C_2=\tfrac12\mathbb E\|Y^t X-X^t Y\|_2^2 .
\]
For nonzero \(X\), \eqref{eq:5.5} gives \(C_1+C_2<4a A_0\).

\begin{lemma}[Joint signature bound]
For the discrete torsion-free group of \eqref{eq:5.2} with the preceding
orthogonal model of total signature \((p,n)\), the classifying dimension
is at most
\[
  d_T+(1+2\beta_{P\mid T})\,\frac{2pn}{p+n}.
  \tag{5.9}\label{eq:5.9}
\]
\end{lemma}
\begin{proof}
The trace terms for a matrix and its transpose agree, so it pays
to estimate them together. Consider the orthogonal sum of the two
whole image spaces in \eqref{eq:5.6} for the lists of \(Y,Y^t\),
including the square roots of the probabilities. On the scalar lists
\(s_1,s_2\) the quadratic form \(\|\lambda s_1+\mu s_2\|^2\) has
trace on this direct sum at most
\(n\lambda^2+p\mu^2\) by using separate orthonormal bases. On inserting \(X,X^t\) the two scalar
lists agree, so the form is \((\lambda+\mu)^2 A_0\) and the inserted vector has squared norm \(2
A_0+C_1+C_2<(2+4a)A_0\). For \(\lambda=p,\mu=n\) the same trace
argument bounds the dimension of the nonpositive slice strictly
by \((1+2a)2pn/(p+n)\). Here \(X,Y\) are matrices in the
whole model, so the square of the sum of traces includes all the needed cross terms.
Let \(a\) decrease to \(\beta_{P\mid T}\) as above. For \(\beta_{P\mid T}\le1/2\)
this gives at most \(d_T+p+n-(p-n)^2/(p+n)\).
\end{proof}

For example, with \(T\) trivial and signature \((3,4)\), the
hypothesis \(\beta_P\le1/2\) gives \(48/7\) in \eqref{eq:5.9}.
Thus a six-dimensional model suffices even though the full symmetric
space has dimension twelve.
\subsection{A uniform strict saving for the complex models}\label{sec:5.4}

The gain \((p-n)^2/(p+n)\) vanishes precisely at balanced signature.
This includes the complex models viewed over the reals. Their extra
skew symmetry will give a strict inequality even at the critical
growth rate.
When the model is entirely a sum of complex orthogonal models, \(p=n=m\) and the matrices \(X,Y\) of
\S\ref{sec:5.3} are real skew matrices of size \(m\). In fact the symmetric tangent consists of
imaginary multiples of real skew matrices or a subspace thereof. The logarithm of the positive
Hermitian \(A A^*\) is of this type and its odd function \(-\tanh(\tfrac12\log(A A^*))\) is also of
this type in the ambient orthogonal group. Thus \(C_1=C_2\) and the needed inequality becomes
\(C_1<2a A_0\).

\begin{lemma}[Second Clifford product]\label{lem:skew}
For any square-summable list of real skew matrices \(Y_\alpha\) of size
\(m\ge1\), put
\[
 A(X)=\sum_\alpha(\operatorname{tr}Y_\alpha^t X)^2,\qquad
 C(X)=\tfrac12\sum_\alpha\|[Y_\alpha,X]\|_2^2 .
\]
If \(\rho\ge1\) and \(C(X)<\rho A(X)\) on every nonzero member of a
\(k\)-dimensional real skew subspace, then
\[
 k<(1+\rho)m-\frac{\rho^2}{1+2\rho}.
 \tag{5.10}\label{eq:5.10}
\]
\end{lemma}
\begin{proof}
Assume \(k>0\). Isometrically identify the finite span of the coefficient lists
\(((Y_\alpha)_{ij})_\alpha\) with a Euclidean space. This gives a finite list
preserving both forms. Write \(x=X^\flat=\sum_{i<j}X_{ij}e_i e_j\),
\(y_\alpha=Y_\alpha^\flat\), so \(\|x\|^2=\|X\|_2^2/2\).
Rescale the nonzero list to \(\sum\|y_\alpha\|^2=1\).
In \eqref{eq:5.6} let \(J\) extract scalars, \(Q_V=JP_VJ^*\) for orthogonal
projection \(P_V\), and \(Bx=(\langle y_\alpha,x\rangle)_\alpha\).
Thus \(\operatorname{Tr}Q_L\le m\) and \(\|B\|_{\mathrm{HS}}^2=1\).

The insertion \(Tx\) of \eqref{eq:5.7} and a second product give
\[
 (Tx)_\alpha=-2(Bx)_\alpha-[Y_\alpha,X]^\flat,\qquad
 y_\alpha x=-(Bx)_\alpha-[Y_\alpha,X]^\flat+y_\alpha\wedge x .
 \tag{5.11}\label{eq:5.11}
\]
In the second product equal pairs give the scalar, disjoint pairs the wedge and
a shared index the commutator with the displayed sign since
\(e_i e_j e_j e_l=-e_i e_l\) for distinct indices. Inserting \(u_j=e_j\)
gives the list \(2y_\alpha\), so the second product lies in the right module
\(L\). Subtraction gives \(Wx=J^*Bx+Dx\in L\), with
\((Dx)_\alpha=y_\alpha\wedge x\).

Now \(\|JTx\|^2=A(X)=4\|Bx\|^2\), \(\|Tx\|^2=A(X)+C(X)\).
On the test subspace \(T\) is injective. Its image \(E\) has only degrees
zero and two. All \(k\) positive eigenvalues of \(Q_E\) exceed
\(\kappa=1/(1+\rho)\) by the squared singular values of \(J|_E\).
Put \(d'=\operatorname{Tr}Q_E-k\kappa>0\), \(t=m-k\kappa\).
Since \(Q_L-Q_E\ge0\) has trace at most \(t-d'\),
\(\|Q_E\|\le\kappa+d'\) and \(\|Q_L\|\le\kappa+t\).

Suppose \(t\le f(1-\kappa)\), where \(f(s)=s^2/(1+s)\).
Then \(\kappa+t\le2/3\), since
\((2/3-\kappa)(2-\kappa)-(1-\kappa)^2=(1-2\kappa)/3\ge0\).
Applying \(\|J|_L\|^2\le2/3\) to \(Tx\) for \emph{all} \(x\) yields
\(C(X)\ge2\|Bx\|^2\). For any two bivectors,
\[
 \|y\wedge x\|^2=\|y\|^2\|x\|^2+\langle y,x\rangle^2-\|YX\|_2^2 .
 \tag{5.12}\label{eq:5.12}
\]
Indeed take orthogonal normal form \(y=\sum c_a e_{2a-1}e_{2a}\).
For wedge multiplication \(L_y\) and projection \(N_j\) onto monomials
containing \(j\),
\(L_y^*L_y-L_yL_y^*=\sum c_a^2(I-N_{2a-1}-N_{2a})\).
Disjoint pair operations commute and a single pair counts absence of both
minus presence of both. Pair with \(x\), using \(L_y^*x=\langle y,x\rangle\)
and \(\|N_jx\|^2=\sum_l X_{jl}^2\). This proves \eqref{eq:5.12}.
Since \(XY=(YX)^t\), \(C(X)\le2\sum\|Y_\alpha X\|_2^2\).
Summing \eqref{eq:5.12} therefore gives \(\|D\|\le1\).

Set \(R=(I-P_E)W\), \(\mu=\operatorname{Tr}B^*(I-Q_E)B\ge1-\kappa-d'\).
Degree four is orthogonal to \(E\), so \(JR=(I-Q_E)B\) and
\(R^*R=B^*(I-Q_E)B+D^*D\). As \(R\) maps into \(L\ominus E\),
\[
 \mu^2=\langle B,JR\rangle_{\mathrm{HS}}^2
 \le\operatorname{Tr}(Q_L-Q_E)\|R\|^2\le(t-d')(1+\mu).
\]
Thus \(t\ge d'+f(\mu)>f(1-\kappa)\), since \(d'>0\) and
\(0\le f'<1\) on \([0,\infty)\). This contradiction gives
\(t>f(1-\kappa)\), equivalent to \eqref{eq:5.10}.
\end{proof}

\begin{corollary}[Purely complex products]\label{cor:complex}
For the discrete torsion-free group of \eqref{eq:5.2} with only complex
orthogonal models on \(P\), let \(m\) be the sum of their complex sizes.
If \(\beta_{P\mid T}<1/2+1/(6m)\), the classifying dimension is at most
\(d_T+2m-1\).
\end{corollary}
\begin{proof}
The strict hypothesis on the exponent permits \(a=1/2+1/(6m)\)
in \eqref{eq:5.3}. Including the square roots of the probabilities
in a single list on the direct sum retains all correlations. At
\(\rho=2a=1+1/(3m)\), \(3\rho^2-2\rho-1=(\rho-1)(3\rho+1)>0\).
Thus Lemma~\ref{lem:skew} gives \(k<2m\) on the slice. Lemma~\ref{lem:index} now applies.
\end{proof}

\subsection{A separate index bound from a cone}\label{sec:5.5}

For a second exterior power, an orientation on the line-hyperplane
limit set will give a convex cone generated by rank-one operators.
The negative index of the trace form on their span is exactly the
dimension we need. We first explain the estimate for a general cone.
\begin{lemma}[Invariant cone]\label{lem:cone}
Let \(B\) be any nondegenerate real symmetric form of signature \((p,n)\) on \(V\), with \(p>0\). A
discrete torsion-free subgroup of \(\mathrm O(B)\) preserving a closed convex spanning cone \(C\)
with \(B(C,C)\ge0\) has classifying dimension at most \(n\).
\end{lemma}
\begin{proof}
Indeed the cone has nonempty interior, contains no line by nondegeneracy and spanning, and
\(B(X,Z)>0\) on \(X\in C^\circ,\ 0\ne Z\in C\), by varying \(X\) in a ball. The section
\[
  \Omega=\{X\in C^\circ:B(X,X)=1\}
\]
is diffeomorphic by radial projection to the open bounded convex section \(B(Y,X)=1\) for fixed
\(Y\in\Omega\), using the strict positive lower bound on unit vectors of \(C\). The action is
proper. In fact for \(X,gX\) in fixed compacts of \(\Omega\) we have \(X\pm c e_j\in C\) for a fixed
basis and uniform \(c>0\). Then \(gX\pm c g e_j\in C\) have uniformly bounded norm by testing
against \(B(Y,\cdot)\). This bounds \(g\), and hence its inverse by orthogonality. Thus the quotient
is a classifying manifold.

On \(C^\circ\) put \(F_0(X)=\int_{C^*}\exp(-\ell(X))\,d\ell\), where \(C^*\) is the dual cone and
Lebesgue measure is fixed. This is positive, smooth and convex by the uniform lower bound on
\(\ell(X)/\|\ell\|\) on compacta. It is invariant by determinant modulus one and homogeneous of
degree \(-\dim V\). It diverges at each finite boundary point. In fact the dual contains a ball
about \(B(Y,\cdot)\) and all its translates by positive multiples of a supporting functional
vanishing at that point. There are arbitrarily many disjoint such
translates, and on each finite union we may pass to the limit in
the integral. Each translate then contributes the same positive amount.

Write \(\Delta\) for the subgroup. On \(\Omega\) let \(m(X)=\min_{\gamma\in\Delta} B(X,\gamma Y)\).
The minimum is attained, continuous, invariant and positive. Indeed \(\|\gamma Y\|\) leaves bounded
sets off finite sets since \(F_0(\gamma Y)\) is constant and the action proper. The linear lower
bound for \(B(X,\gamma Y)\) is uniform for \(X\) on compacta. The joint sublevels of \(F_0,m\) are
compact modulo the group. Moving a minimizing orbit point to \(Y\) bounds \(X\), and the barrier
excludes finite boundary points.

For \(Z\in\Omega\) put \(r_Z(X)=m(Z)/B(X,Z)\) on \(C^\circ\). These functions are convex, are
permuted by the group and satisfy
\[
  r_X(X)=m(X)\quad (X\in\Omega),\qquad
           \sup_Z r_Z(X)\le\sup_{0\ne Z\in C}\frac{B(Y,Z)}{B(X,Z)} .
\]
The last bound is locally uniform. For each \(j\ge1\) the set \(F_0\le j,\ 4j\le m\le8j\) in
\(\Omega\) is compact modulo the group. Hence a finite list
\(\mathcal Z_j\) of \(Z\)'s suffices for the translates of the
patches \(r_Z>2j\) to cover it. Let \(\psi\) be smooth, convex and
nondecreasing, zero up to 1 and at least one from 2 onwards. Such a
function is obtained by integrating a nonnegative bump twice and
rescaling. We set
\[
  F=F_0+\sum_{j\ge1}\sum_{Z\in\mathcal Z_j}
              \sum_{\gamma\in\Delta} j\,\psi(r_{\gamma Z}/j).
\]
The sum is locally finite on \(C^\circ\) by the displayed upper bound and escape of each orbit of
\(Z\) in norm. This is an invariant convex smooth function with \(dF_X(X)<0\) by radial homogeneity
of \(F_0\) and decrease of the other terms on rays. It is proper on \(\Omega/\Delta\). If \(F_0\)
remains bounded while \(m\to\infty\), the term with \(j=\lfloor m/4\rfloor\)
gives \(F\ge j\) for large \(m\). Thus a bound on \(F\) bounds both
\(F_0\) and \(m\), and the joint compactness gives properness.

For \(v\in X^{\perp_B}\) the second derivative on the radial normalization of \(X+t v\) to
\(\Omega\) is
\[
  d^2F_X(v,v)-B(v,v)dF_X(X).
\]
It is positive on the nonzero members of a positive \((p-1)\)-plane. This is the Hessian for the
invariant connection given by projecting along \(X\), since the acceleration of the curve is radial
at zero. Thus at most \(n\) directions can be nonpositive and the Morse argument of \S\ref{sec:5.1}
proves the claim.
\end{proof}

\begin{corollary}[The exterior comparison]\label{cor:cone}
Let a discrete torsion-free Zariski dense subgroup of \(\mathrm{SL}_m(\mathbb R)\)
or its connected adjoint group preserve a continuous orientation of \(l\otimes(W/H)\)
on the line-hyperplane limit set in the defining or dual space. If comparison
through \(l\wedge l'\) at opposite flags is negative with the ordered maps of
\eqref{eq:13.1}, its classifying dimension is at most \(\binom m2\).
\end{corollary}
\begin{proof}
The orientation of a line canonically orients its dual. Thus the
given orientation determines positive generators \(a\otimes f\)
of \(l\otimes(W/H)^*\) up to positive multiples. These are traceless
rank-one operators. The point of the negative comparison is that
\[
  \operatorname{tr}((a\otimes f)(a'\otimes f'))
                     = f(a') f'(a)>0
  \tag{5.13}\label{eq:5.13}
\]
for opposite flags. This follows by comparing \(a\otimes(a'\bmod H)\) and \(-a'\otimes(a\bmod H')\).
By density of opposite pairs the trace is nonnegative everywhere.
The generated closed convex cone spans \(\mathfrak{sl}_m\), since the span
has algebraic stabilizer, density persists at finite index and the Lie algebra
is simple. The trace form is positive on symmetric traceless matrices and
negative on skew matrices, of dimension \(\binom m2\). Lemma~\ref{lem:cone}
therefore applies to the discrete adjoint image, which is faithful
after torsion reduction. The argument
is identical on the dual.
\end{proof}

\section{Returns from counts with moving centers}\label{ch:6}

The center in \eqref{eq:5.2} need not be a group element. Translating
one counted element to the identity can double the radius, a loss
we cannot afford in the exponent. Instead we look for two elements
carrying nearby test data to a common point. In their quotient the
center cancels. We need more than a return, however. To control its
limiting graph we must compare every minor of the quotient with the
same minor of its inverse, all for a single pair. We first isolate
the selection argument that makes this possible with constants
independent of the number of points.

\subsection{Selection by a maximum minor}\label{sec:6.1}

For a minor of \(\alpha^{-1}\beta\), interchanging the row and
column indices \(\alpha,\beta\) of the array gives that minor of
the inverse. Cauchy--Binet bounds the rank of the array even when
the number of group elements is large. This is the only feature
of minors needed in the following lemma.
\begin{lemma}[Simultaneous comparison]\label{lem:minors}
Let \(M_\ell\), \(1\le\ell\le p\), be arrays on \(E^2\) for a finite set \(E\),
each of rank at most \(D\) over its field, real or complex, with \(p,D\ge1\).
Set \(a_\ell(i,j)=\max(1,|M_\ell(i,j)|)\le U\), \(U\ge1\).
For \(K\ge(D+1)^2\), if no distinct \(i,j\) satisfy
\[
 K^{-1}\le a_\ell(i,j)/a_\ell(j,i)\le K\quad(1\le\ell\le p),
 \tag{6.1}\label{eq:6.1}
\]
then
\[
 |E|\le U^{F/\log K},\qquad F=4p(2D+1)\log(8p).
 \tag{6.2}\label{eq:6.2}
\]
\end{lemma}
\begin{proof}
Suppose every distinct pair fails \eqref{eq:6.1}. A column with many small
entries need not give a subarray with small entries throughout.
We can, however, use that column to border a minor of the subarray.
For nonempty \(S\subset E\) let \(u_\ell\) be the maximum of \(a_\ell\) on
\(S^2\) and \(\Delta_\ell\) the largest absolute minor of \(M_\ell\)
there, allowing different row and column sets and the empty minor
\(1\). We measure the decrease by
\(\Phi(S)=\prod_\ell u_\ell\Delta_\ell\), \(z=\sqrt{K/(D+1)}\).

If \(n=|S|\ge2\), record one failure \(a_\ell(j,i)>K a_\ell(i,j)\) per
unordered pair. Some coordinate has at least \(n(n-1)/(2p)\ge n^2/(4p)\)
records. Suppress its subscript. Then \(u>K\) and each row \(i\) recorded in
column \(j\) has \(|M(i,j)|<u/K\). At least \(n/(8p)\) columns have at least
\(n/(8p)\) such rows, by counting the records in these columns and the rest.
Call this set of columns \(B\).

If \(u(B)\le u/z\), the set \(B\) itself gives the desired decrease.
Otherwise there are \(i_0,j_0\in B\) with \(|M(i_0,j_0)|>u/z>1\).
Let \(S'\) consist of the recorded rows of column \(j_0\). Neither
index belongs to \(S'\), by distinctness and \(u/z>u/K\). We can
therefore border a minor attaining \(\Delta(S')\) by row \(i_0\)
and column \(j_0\). In the expansion along the new column the
determinant and every cofactor have modulus at most \(\Delta\),
even when the enlarged determinant vanishes by rank. Thus
\[
 (u/z)\Delta(S')<(1+D u/K)\Delta\le (D+1)(u/K)\Delta ,
\]
where the first strict inequality uses the corner. Hence \(\Delta(S')<\Delta/z\).
Every other factor is nonincreasing. In either case we retain at least \(n/(8p)\)
indices and divide \(\Phi\) by at least \(z\). Since \(\Phi\ge1\), iteration
to a singleton gives \(|E|\le(8p)^{\log\Phi(E)/\log z}\) for nonempty \(E\).
For \(|E|\ge2\), \(U>K\), hence \(\Delta_\ell(E)\le D!U^D\le U^{2D}\).
Now \(\log z\ge(\log K)/4\) gives \eqref{eq:6.2}, trivial for \(|E|\le1\).
\end{proof}

\subsection{Three packing tests}\label{sec:6.2}

For \S\S\ref{sec:6.2}--\ref{sec:6.4} we assume that the discrete subgroup counted in \eqref{eq:5.2}
projects Zariski densely to the joint product of the tested factors of \(P\), and we take the
period and all right multipliers from that subgroup. No ordinary density on \(T\) is needed.

For the three models of Chapter~\ref{ch:5} we fix frames of a
periodic pair on the indicated factors. The period is positive split
on real split factors and regular diagonal in a paired complex frame
for complex models. Changing the Cartan basepoint changes \(h\) by
a bounded amount, with the centers conjugated as well. The flags
may satisfy any of the finite avoidances of \S\ref{sec:2.4}.

The same group may occur in two tests. In \(\mathrm{SO}_0(3,4)\),
for instance, we can follow a null axis or the central axis of square \(-1\).

\begin{enumerate}
\item On \(\mathrm{SL}_m(\mathbb R)\), \(m=2r+1\), use the pair \(e_c,e_c^*\), \(c=r+1\), with the
dual action on the covector. The volume cost exponent is at most \(h\).
\item On each real model of \S\ref{sec:3.3} with the orientation of that section use one last
contracting null axis, described below. The volume cost exponent is at most \(h/2\).
\item Let \(P\) be a product of split odd \(B_q\) of odd rank
\(q\ge3\), split \(G_2\), or their complex versions as real groups.
Here and below \(B_q\) denotes the root system of the odd orthogonal
group. The standard spaces are \(W_i\) over \(\mathbb K_i=\mathbb R\) or \(\mathbb C\),
\(m_i=2q_i+1\), \(q_i=3\) for \(G_2\), with the real and imaginary parts counted in \(h\) for
complex models. On each use its central axis vector \(z_{0,i}\) in the periodic pair frame, of
bilinear square \(-1\). The joint volume cost exponent is \(h_P/2=\sum_i h_i/2\). An arbitrary \(T\)
as in \eqref{eq:5.2} is permitted here.
\end{enumerate}

One right multiplier must align the contracting input singular frame
of \(A=x^{-1}\gamma_P\) with the first periodic frame up to signs or
phases. The test determines which lines and planes must align.

On \(A^{-1}\) the adjustment is left multiplication by \(b_0^L h_0\),
where \(b_0\) is the period. Even at ties we can choose singular flags
in the ordinary compact factors. For each required initial singular
wedge of \(A^{-1}\), nonvanishing of its leading periodic coordinate
after \(h_0\) is a nonempty algebraic open condition by variation in
that factor. Joint density gives simultaneous nonvanishing.
Compactness supplies a finite list of \(h_0\)'s with uniform positive margins.

After division of each exterior map by its original leading singular
value and by the leading modulus of \(b_0^L\) there, the top row has
norm bounded below and the others tend uniformly to zero with \(L\).
The periodic wedge is uniquely fastest, so the leading singular wedge
line aligns even with complex phases. The resulting right adjustments
have bounded multiplicity, change singular logs by bounded amounts
and require only a fixed compact enlargement in \(T\).

For the odd special linear group all proper initial wedges are needed
to align the ordered lines. In odd orthogonal dimension, including \(G_2\), the maximal null
plane and its Euclidean or Hermitian form-dual determine the middle
axis by orthogonal complementation. The null-axis test also requires
the \(k\)-plane. In even orthogonal dimension the \(k\)-plane alone
suffices. Its two maximal extensions vary continuously, one in each
component, since the residual split two-plane has just two null lines.
Either paired null axis extending the initial \(k\)-plane can serve
as the last contracting axis. At ties we choose an extension and
retain a common choice on at least half the list.

For the vector--covector test let \(t_j\) be the adjusted singular logs
in decreasing order in a unit box. The axis near \(e_c\) has log \(t_c\).
With that coordinate set to one, the other widths are
\(\eta\min(1,\exp(t_c-t_j))\) for small fixed \(\eta>0\).
The projective output volume is at least a constant times
\[
  \exp(-\sum_j(t_c-t_j)^+)
\]
since widths scale by \(\exp(t_j-t_c)\). Output lengths are comparable
to \(\exp(t_c)\). The independent dual box reverses signs on the same
axes. Thus the joint volume is at least a constant times
\(\exp(-\sum_j|t_j-t_c|)\), hence at least a constant times
\(e^{-h}\) since the median minimizes the sum of absolute deviations.
The constant absorbs the bounded changes in the logs.

For the central-axis test set the middle singular coordinate to one,
choosing sign or phase for proximity to the prescribed vector.
Widths are small and fixed on contracting axes and a small constant
times \(e^{-t_j}\) on expanding axes of log \(t_j\ge0\).
Output lengths are comparable to one and the shrinking widths now
lie on the contracting axes. The volume in each factor is at least
a constant times \(\exp(-[\mathbb K_i:\mathbb R]\sum_j t_j)=\exp(-h_i/2)\),
using real area in each complex disk.

For the null-axis test write \(k=q-1\) or \(r-1\) as appropriate, \(t_1\ge\cdots\ge t_k\ge\sigma\ge0\) for the
positive-side logs with the last absolute value \(\sigma\), \(T_0=\sum_{i\le k} t_i\), and \(b'=1\)
for odd total dimension or zero for even. The ambient real dimension
is \(2k+2+b'\). In the projective null chart where the last contracting
coordinate equals one, the first \(k\) contracting coordinates have
small fixed widths. The corresponding expanding coordinates have
widths a small constant times \(e^{-t_i-\sigma}\), with width a small
constant times \(e^{-\sigma}\) on an extra
negative axis if present. The null equation gives last expanding entry \(O(e^{-2\sigma})\). The
output norm is comparable to \(e^{-\sigma}\). In the output chart with last contracting coordinate
again one, the first contracting widths have factors \(e^{-t_i+\sigma}\), while the other free
widths become fixed small widths. Hence the output volume is bounded below by
\[
  c_0 e^{-T_0+k\sigma}\ge c_0 e^{-h/2}.
  \tag{6.3}\label{eq:6.3}
\]
All these are estimates for fixed smooth positive densities on compact projective spaces or the
smooth projective null quadric. The chart regions stay in fixed compact boxes in frames from compact
groups. The input representatives can be made arbitrarily close to the prescribed vectors,
independently of the size of the logs, by first choosing the alignment and then the constants.

\subsection{One packing estimate at finite radius}\label{sec:6.3}

The tests in \S\ref{sec:6.2} concern, in order, a vector and its
dual, a null axis and the central axes of a product. Fix the test,
period, frame, input and output neighborhoods of the prescribed vectors
and a compact forbidden set in the whole ordinary group.
A witness is an element of the counted subgroup
outside this set sending some vector from each input neighborhood
into the corresponding output neighborhood. The null-axis test requires
null vectors and allows either last axis in even dimension. For the
central axes the witness must also lie in a prescribed identity
neighborhood on \(T\) and, in each factor of \(P\), in a prescribed
identity neighborhood or outside a prescribed compact set. Every
minor in each tested factor must satisfy
\[
 K^{-1}\le\frac{\max(1,|M_{IJ}(g)|)}{\max(1,|M_{IJ}(g^{-1})|)}\le K .
 \tag{6.4}\label{eq:6.4}
\]

\begin{proposition}[Uniform return bound]\label{prop:return}
For the discrete subgroup of \S\ref{sec:6.2}, jointly Zariski dense on the
nonempty tested product \(P\), use its own period and multipliers. Let \(p\) count all minors of
positive size on the tested models and \(D=\max_i\binom{m_i}{\lfloor m_i/2\rfloor}\)
using sizes over the defining fields. If there is no witness for \(K\ge(D+1)^2\),
then for every center and \(R\ge0\) the count \(N_R\) in \eqref{eq:5.2} satisfies
\[
 N_R\le C(1+R)^a\exp\big((b_*+F/\log K)R\big),
\]
with \(F\) from \eqref{eq:6.2}, \(b_*=1\) in case 1 and \(1/2\) otherwise.
The constants \(C,a\) may depend on the group, frames, neighborhoods and
compact sets, but are independent of \(K,R\) and both centers.
\end{proposition}
\begin{proof}
We first find a large family in which \emph{every} pair gives a
return. There are polynomially many unit singular-log boxes at radius
\(R\). On a largest box we make the fixed right adjustments of
\S\ref{sec:6.2}. The integral of the output multiplicity against
the fixed finite volume is the sum of the output volumes. By the
lower bounds just proved and bounded multiplicity of the adjustments,
some output belongs to at least \(c(1+R)^{-a}e^{-b_*R}N_R\)
distinct adjusted elements.

For each test we fix a unit representative there. The scalar relating each
actual output to that representative, divided by its predicted size using the unadjusted box center,
belongs to a fixed compact subset of \(\mathbb R^*\) or \(\mathbb C^*\).
A finite subdivision makes ratios within each cell as close to one
as prescribed. For any two adjusted elements \(\alpha,\beta\)
in one cell the ratio \(\alpha^{-1}\beta\) therefore takes inputs near the prescribed test back near
that test. The left center cancels. In the null-axis test the small
rescalings preserve nullity.

For the central axes the ratio must also be close to the identity
in \(T\) and, in each component of \(P\), either in a chosen identity
neighborhood or outside a chosen compact set. For \(T\) a subdivision
of the fixed compact after translation by the center suffices.
For each component of \(P\) we color the list as follows. A net of
sufficiently small mesh for a complete left invariant metric, with
separated centers, gives cells within which all ratios belong to
the identity neighborhood. Two distinct cells are adjacent if a
ratio can lie in the compact set or its inverse. The neighboring
centers are separated in a translate of a fixed compact set. This
bounds the degree, so greedy coloring uses a bounded number of colors.

We keep a largest joint color. Finally, in all three cases, a greedy
selection excludes compact ratios in the entire group.
By discreteness, each point retained excludes at most a fixed number
of others, counting both the compact set and its inverse. These
fixed losses only decrease \(c>0\).

For each minor the array on this list
\[
 M_{IJ}(\alpha^{-1}\beta)=
 \sum_{|L|=|I|} M_{IL}(\alpha^{-1})M_{LJ}(\beta)
\]
has rank at most \(D\) over the defining field by Cauchy--Binet. If the adjusted
radii are at most \(R+L_0\), the left center cancels in the quotient, whose cost
is at most \(2(R+L_0)\). Thus \(U=e^{R+L_0}\) suffices by \eqref{eq:5.1},
also for complex minors since realification repeats the singular logarithms.
Every distinct pair already meets the return and exclusion conditions. Without
a witness the list therefore has size at most \(U^{F/\log K}\) by
Lemma~\ref{lem:minors}. Comparing the two bounds proves the assertion, absorbing
\(e^{F L_0/\log K}\) uniformly for \(K\ge(D+1)^2\), \(L_0\ge0\).
\end{proof}

\begin{corollary}[Escape in the counted group]\label{cor:escape}
Under the same hypotheses with \(\beta_{P\mid T}>b_*\), every allowed periodic
frame admits a sequence \(g_n\) escaping in the whole group and satisfying
\eqref{eq:6.4} with one \(K\) for all frames. Inputs and outputs converge to
the prescribed vectors, remaining null in case 2. In case 3 a nonempty subset
of components escapes and all others, including \(T\), tend to identity.
\end{corollary}
\begin{proof}
First fix \(K\ge(D+1)^2\) with \(F/\log K<\beta_{P\mid T}-b_*\).
Proposition~\ref{prop:return} would contradict \eqref{eq:5.2} for any fixed tests without a witness.
As the neighborhoods shrink and the compact sets exhaust the group,
we obtain witnesses with the same \(K\). A subsequence fixes the
finite axis and component choices. For the central-axis test, escape
in the whole group rules out convergence to the identity in every component.
\end{proof}

\subsection{What the graph comparison gives}\label{sec:6.4}

Inversion exchanges the two copies of the space in a graph. By
\eqref{eq:6.5} the limiting graph and its interchange have the same
Pl\"ucker support. On this support the coordinate ratios have moduli
in \([K^{-1},K]\). Conjugation by the period reveals this constraint
on each axis.
\begin{lemma}[Diagonal graph limit]\label{lem:graph}
For the returns of Corollary~\ref{cor:escape}, subselection and periodic
conjugation give on each escaping factor the relation \eqref{eq:6.6} with the
test incidences below. In the orthogonal cases \eqref{eq:6.8} holds, and in
case 3 the residual entries satisfy \eqref{eq:6.7} with the same \(K\).
\end{lemma}
\begin{proof}
On an escaping factor of dimension \(m\) over its own field the
graph is an \(m\)-plane in two copies of the standard space. Its
exterior vector is the wedge of the columns of the stack of \(I\)
above \(g_n\), so its coordinates are precisely the minors up to
sign. Interchanging the two copies gives the exterior vector for
\(g_n^{-1}\), since the determinant is one. The norm tends to
infinity. If \(p,p'\) denote a limit of the normalized vectors
and its interchange, respectively, \eqref{eq:6.4} gives
\[
  |p_j|\le K |p_j'|,\qquad |p_j'|\le K |p_j|
  \tag{6.5}\label{eq:6.5}
\]
coordinatewise, since the floor disappears on division. Every returning test vector \(z\) gives
\((z,z)\) in this relation. A returning dual covector \(f\) means \(f(x)=f(y)\) on every \((x,y)\)
in the relation, by evaluating along convergent graph vectors.

We now conjugate by positive powers of the period, acting diagonally
on the two copies, normalize and pass to a further limit. In the
complex groups compact recurrence gives a common subsequence on which
all unit phases tend to one. Corresponding coordinates are multiplied
by identical factors, so \eqref{eq:6.5} persists, as do the incidences
of the designated test axes. These are still limits of actual group
graphs, by first taking the original limit for fixed power
and then a diagonal sequence. In the central-axis test the components tending to identity retain that
property. The final Pl\"ucker line is invariant under the positive diagonal of moduli, by taking the
highest occupied weight. Its plane splits by equal-modulus spaces.

The sole possible tie is the last pair in split type $D$. Write
that plane as $\langle z,z'\rangle$, with $z$ the returned null axis
and $B(z,z')=1$ in a null basis. In its two copies the relation is
totally isotropic for $B\oplus(-B)$, of dimension two by maximality,
and contains $(z,z)$. Orthogonality to this vector writes a second
generator as $(a z+b z',c z+b z')$. Nullity gives $b(a-c)=0$.
If $b\ne0$ this is the diagonal graph on the plane. Otherwise we
have the two copies of $z$. Thus the relation splits over the
individual axes in all cases.

A one-dimensional such subspace projects nontrivially to both copies by
the common coordinate support in \eqref{eq:6.5}. Indeed if one projection vanished, every nonzero
Pl\"ucker coordinate would be interchanged with a zero one.

Write \(F\) for the span of axes of multiplicity two, \(E\) for the absent axes, \(R_0\) for the
remaining coordinate span. There are equally many axes of the first two kinds, say \(s\) each, and
\(s\ge1\) since the all-input coefficient is zero. The relation is
\[
  \{(u+y,D y+v):u,v\in F,\quad y\in R_0\},
  \tag{6.6}\label{eq:6.6}
\]
with \(D\) diagonal invertible. For the odd special linear group the
vector and covector force the axis \(c\) in \(R_0\) and
\(D_{cc}=1\).

For the singular-value interpretation we pass to a subsequence
along which the singular frames converge and all singular values
converge in the extended nonnegative line. A singular value tending to
infinity gives a free output, one tending to zero a free input, and positive finite ones the
residual isomorphism on the orthogonal quotients. This follows directly by spanning the graph by the
paired singular vectors with their coefficients, normalizing each. Thus in \eqref{eq:6.6} exactly
\(s\) logs tend to each infinity, all others are bounded with singular values those of \(D\) in the
limit. Both limiting top \(s\)-planes for the map and its inverse are \(F\), and both top
\(s\)-dimensional input singular spaces tend to \(E\). Orthogonality
here refers to the Euclidean or Hermitian coordinate metric, for
which \(E=(F+R_0)^\perp\).

For orthogonal models the relation is totally isotropic for the bilinear form \(B\oplus(-B)\).
Paired null axes must have multiplicities summing to two. Indeed the sum for each pair is at most
two by nondegeneracy between the two copies of the axes, the middle axis if present has multiplicity
at most one, and the total is \(m\). Thus \(F,E\) are paired null spaces, \(R_0=(F+E)^{\perp_B}\),
and \(D\) is an isometry with reciprocal entries on paired axes.
The central-axis test forces the central coefficient to be one,
so \(\det D=1\). For this test we obtain
\[
  K^{-1/2}\le |D_{jj}|\le K^{1/2}.
  \tag{6.7}\label{eq:6.7}
\]
Indeed the Pl\"ucker coordinate using both entries on each free axis
and only the input on the residual axes, except for the output on
\(j\), has absolute ratio \(|D_{jj}|^2\) to the interchanged
coordinate, since \(|\det D|=1\).

For these bilinear models there is also a parity constraint
\[
  \det D=(-1)^s .
  \tag{6.8}\label{eq:6.8}
\]
Interchanging the \(s\) paired axes \(F,E\) on the input gives
approximating matrices of determinant \((-1)^s\).
In block order \(F,R_0,E\) their first diagonal block is invertible
eventually. Indeed the input \(R_0,E\) components and the output \(F\) component freely coordinatize
the limiting graph, hence every nearby graph. Eliminate the first diagonal block. If it is \(A\) and
the residual Schur block is \(U\), orthogonality gives the remaining last pivot \(A^{-t}\) in paired
bases. For detail factor out the lower unipotent isometry taking \(F\) to the graph of the first
column of blocks over \(F\). It exists by nullity of that column, by the formula in \S\ref{sec:8.1}
below. The resulting isometry stabilizes \(F\) and is block upper triangular, with first block \(A\)
and middle block \(U\). Hence the determinant is \(\det U\), and \(U\to D\) by setting output \(F\)
and input \(E\) components to zero in the graph coordinates. This includes the case of empty
residual space with determinant one. The calculation uses the field of the individual graph, so in
complex models \(s\) counts complex axes.
\end{proof}

\section{Dimension consequences of individual orientations}\label{ch:7}

We apply Chapters~\ref{ch:5}--\ref{ch:6} to a discrete torsion-free
algebraically dense subgroup of a single group. An orientation on
its ordinary limit set, with a prescribed comparison at opposite
flags, can prevent the returns forced by a large count. For
\(\mathrm{SL}_m(\mathbb R)\) with \(m\) odd, we use the middle
reversal of Chapter~\ref{ch:4} when several residual slots remain
and compare orientations directly when only one remains. For
orthogonal groups the obstruction comes from the pairing of oriented
null planes. The action on a unipotent homogeneous space will supply
the orientations later.

\subsection{The middle line in odd dimension}\label{sec:7.1}

\begin{proposition}[Odd middle quotient]\label{prop:middle}
For a discrete torsion-free Zariski dense subgroup of \(\mathrm{SL}_m(\mathbb R)\) use \(m=2r+1\ge3\), \(c=r+1\), and the partial flags \((E_X,H_X)=(X_r,X_c)\). The orientation
required here is on \(H_X/E_X\), continuous and equivariant on this partial limit set. For opposite
flags the common line \(H_X\cap H_Y\) projects isomorphically to both quotients. Assume that the two
orientations compared on this line are negative, meaning opposite. We claim the classifying
dimension is at most
\[
  2(m-1).
  \tag{7.1}\label{eq:7.1}
\]
\end{proposition}
\begin{proof}
By \eqref{eq:5.8} it suffices to prove \(\beta_P\le1\). We shall
separate the entries of exterior matrices by conjugation. For this
purpose we fix a positive regular periodic pair avoiding unavailable
positions, with the following further property. For disjoint subsets
\(I,J\) of the axes with \(0<|I|=|J|\), the ratios \(b_I/b_J\)
are distinct for distinct such ordered pairs, where \(b_I\) denotes
the product of the positive diagonal period entries on \(I\).
This is possible by \S\ref{sec:2.4}.
Indeed the exponent vector has \(+1\) on \(I\), \(-1\) on \(J\) and zero elsewhere, with sum zero,
so distinct pairs give different linear forms even on trace-free logarithms.

If \(\beta_P>1\), the vector--covector test of Chapter~\ref{ch:6}
gives actual group elements with graph limit
\eqref{eq:6.6}, \(e_c\in R_0\), \(D_{cc}=1\). In the notation
\(F,E,R_0\) of that formula let \(s=\dim F=\dim E\ge1\) and
\(K_F=F+R_0\). Necessarily \(s\le r\).

\subsubsection*{Refinement outside the residual interval}

For \(m=5,\ s=1\), write \(f,e\) for the axes of \(F,E\) and
\(i<j<k\) for the residual axes. The intended orders
\((f,i,j,k,e)\) and \((f,k,j,i,e)\) keep the outside slots fixed.
For general \(s<r\) we force the two positions of \eqref{eq:4.1}.
Since intermediate gaps may be small, we take exterior limits before
isolating entries by conjugation and ordering the residual slots.

Along a common subsequence all the exterior matrices of the maps
and their inverses have normalized limits.
For \(1\le j\le s\) the limiting matrices have support only on rows \(I\) in \(F\) and columns \(J\)
in \(E\). In fact in the singular expansion the top \(s\) output spaces converge to \(F\) and the
top \(s\) input spaces to \(E\), in both directions, by \eqref{eq:6.6}. Every term using an axis
beyond the first \(s\) has size relative to the top product at most the ratio of singular values at
slots \(s+1,s\), which tends to zero.

We conjugate the original sequence by the \(k\)-th power of the
same period, first taking the limit for fixed \(k\).
The graph \eqref{eq:6.6} is unchanged because the residual map commutes with the period
and the summands are coordinate spaces. On every exterior matrix just described, a nonzero entry of
the normalized limit is multiplied, before the new normalization, by \((b_I/b_J)^k\). The two sets
\(I,J\) are disjoint. Thus on taking \(k\to\infty\) a single entry survives in each normalized
limit. A diagonal sequence of actual group elements realizes these
limits together with the same graph. The external leading flags at
every cut \(j\le s\) for the map and its inverse are
coordinate flags with divergent gaps, since a normalized exterior rank-one limit is equivalent to
the corresponding ratio of successive singular values tending to infinity.

We can now order the residual directions without disturbing the
exterior image lines. For this purpose we multiply on the right
by a positive or negative power \(l\) of the period. For fixed
\(l\) all the exterior coordinate image lines just obtained are unchanged. On the forward
matrices it multiplies the right of the rank-one limits by an invertible matrix. On the inverse it
multiplies the left by a diagonal matrix. The graph now has the same fast and slow summands and
residual map \(D b_{R_0}^{\pm l}\), by changing the input coordinates in \eqref{eq:6.6}. Here
\(b_{R_0}\) is the positive diagonal of the period restricted to \(R_0\). The residual singular
vectors at the output are therefore the coordinate vectors ordered by \(|D_{jj}| b_j^{\pm l}\) once
these are distinct. To justify reading them from the graph, take convergent singular frames at each
fixed \(l\). The bounded part of that graph is the isomorphism on the orthogonal input and output
quotients. Its singular vectors for distinct singular values are unique as lines. The ordered list
at all slots beyond \(m-s\) is fixed by the inverse input leading flags, equivalently by the forward
smallest output directions. Those lines also stay unchanged, since the inverse normalized exterior
matrices have coordinate column as well as row support consisting of a single entry. More
explicitly the inverse right singular spaces are the forward bottom output spaces, and the inverse
left multiplication above preserves both lines in each rank-one matrix.

For \(l\to+\infty\) the two residual orders are respectively increasing and decreasing in the
original axis indices, with all successive ratios diverging. Another diagonal selection gives full
output flag limits of the two sequences with all gaps divergent and with the same exterior orders.
Each flag belongs to \(\Lambda\) by applying the sequence to a generic limit flag surviving the
finitely many leading exterior tests. Hence the positions of these two coordinate flags in the
chosen periodic frame are available by \S\ref{sec:2.2}. They differ by right reversal of
\([s+1,m-s]\), with the first increasing there. The central quotient is marked. This contradicts
\eqref{eq:4.1}.

\subsubsection*{The single residual slot}

When \(s=r\) there is no interval left to reverse. We have
\(R_0=\mathbb R e_c\), and both leading partial flags tend to
\(P'=(F,K_F)\). Applying the sequence to a generic limit flag shows
that \(P'\) belongs to the partial limit set. For a limit partial
flag \(Z=(E_Z,H_Z)\) opposite \(P'\), opposition gives
\(v\in H_Z\cap K_F\) with \(v-e_c\in F\). The limiting relation
contains \((v,e_c)\), and also \((F,0)\). There are actual graph vectors
\[
  (v_i,g_i v_i)\longrightarrow (v,e_c),
          \qquad v_i\in H_Z .
  \tag{7.2}\label{eq:7.2}
\]
Indeed projection of the relation from the input to \(W/H_Z\) is onto, since \(F\oplus H_Z=W\). Thus
its kernel is the limit of the corresponding kernels on the graphs, by ordinary elimination with a
fixed nonzero minor. Also \(g_i Z\to P'\) by the two gaps and opposition to the inverse leading
partial flag. This follows directly by normalizing the exterior maps at \(r,c\), whose input
rank-one tests are transversality to the inverse leading complementary spaces. The orientation sign
of \(v\) at \(Z\) is opposite to that of \(e_c\) at \(P'\), by the comparison and \(v-e_c\in F\).
Equation \eqref{eq:7.2}, continuity and equivariance make the signs equal. This proves
\eqref{eq:7.1}.
\end{proof}

\subsection{A last null direction}\label{sec:7.2}

A last null direction lets us compare the orientations of two
planes by projecting their extensions to a common positive space.
A negative determinant pairing will force opposite signs there.
The return obtained from a large count will preserve this sign.
\begin{proposition}[Oriented null planes]\label{prop:planes}
For a discrete torsion-free Zariski dense subgroup in the real models of \S\ref{sec:3.3} use a continuous equivariant orientation of the indicated
\(k\)-planes. For a positive generator \(\xi_F\) of a plane wedge write \(B_k\) for the determinant
pairing induced by \(B\) in that degree. Suppose
\[
  B_k(\xi_F,\xi_D)\le0
  \tag{7.3}\label{eq:7.3}
\]
throughout the partial limit set. In particular it is strictly negative for opposite pairs. We claim
that \(\beta_P\le1/2\). By \eqref{eq:5.9} the classifying dimension is then at most \(2q\) in the
odd-dimensional models and \(2r\) in the even-dimensional model.
\end{proposition}
\begin{proof}
In the periodic frame of Corollary~\ref{cor:periodic} let \(R,S'\)
be the two \(k\)-planes and \(z\) either permitted last contracting
null test of \S\ref{sec:6.2}. It is perpendicular to both by the
bilinear form, and cannot lie in any limit \(k\)-plane. Otherwise inclusion persists on taking a
coordinate limit by the period, whereas neither \(R\) nor \(S'\) contains it. For a limit
\(k\)-plane \(F\subset z^{\perp_B}\) let \(\epsilon_F(z)\) be the orientation sign of \(\xi_F\wedge
z\) under projection to a fixed maximal positive space, projected along its negative orthogonal
complement. This is defined since \(F+\mathbb R z\) is maximal null. For opposite such planes
\(F,D\),
\[
  \epsilon_F(z)\epsilon_D(z)
               =\operatorname{sign} B_k(\xi_F,\xi_D).
  \tag{7.4}\label{eq:7.4}
\]
To verify the formula, consider paired bases with identity pairing.
Their positive paired sums span a positive \(k\)-space, which we
complete by a positive line in the remaining signature \((1,1)\)
or \((1,2)\). The projection of the nonzero null \(z\) on that
positive line is nonzero. The reference signs therefore agree for
those bases. The product is unchanged when moving the positive space by continuity and
connectedness, also seen using graphs of maps of norm less than one. Changing the orientation of one
generator gives \eqref{eq:7.4} in general. By \eqref{eq:7.3} three such pairwise opposite planes
would give three pairwise opposite signs. Every other limit \(k\)-plane is opposite to both \(R,S'\)
by \S\ref{sec:3.4}, so
\[
  F\in\Lambda_k,\ F\subset z^{\perp_B}
                          \quad\Longrightarrow\quad F=R\text{ or }S' .
  \tag{7.5}\label{eq:7.5}
\]

If \(\beta_P>1/2\), Lemma~\ref{lem:graph} applied to the null-axis
test gives a limiting graph \eqref{eq:6.6} with free null
plane \(F\) of dimension \(s\), common to both ends. We can retain actual null inputs \(z_i\to z,\ g_i z_i\to z\). At each fixed conjugating power transform the input and output by the same power and
rescale both by the reciprocal of the eigenvalue on \(z\), then use the diagonal choice. We use only
the concluding graph, in which \(F\) is a coordinate space.

If \(s<k\), the limit set of \(k\)-planes has at least two different members containing \(F\). Here
this case needs proof only for the full orthogonal groups. In \(G_2\), \(t_1\le2t_2\), so escape
forces \(s\ge2=k\). In the orthogonal groups we may pass to a subsequence with convergent
singular frames. After normalization by the top norm in exterior degree
\(k\), the limit uses every expanding direction and arbitrary \(k-s\)
residual directions. On the open set of surviving null \(k\)-planes its image is therefore a plane
containing \(F\), and is nonconstant. Indeed in the limiting input frame take the \(s\) expanding
axes and vary a null \((k-s)\)-plane in the residual space, which has positive index \(k+1-s\) and
negative index at least that large. Its image varies by the invertible residual map. Thus by
algebraic density the actual limit flags in that open set give more than one image. All such images
belong to \(\Lambda_k\) by passage to the limit.

But every plane containing the nonzero coordinate \(F\) has both periodic limits containing \(F\) as
well. For a plane in \(\Lambda_k\) these limits are among \(R,S'\), which are disjoint. Thus its two
limits must be the same. The positive and negative leading terms of its wedge can give the same line
only if it is already invariant under the positive diagonal. Hence there is at most one such plane.
This excludes \(s<k\).

For \(s=k\) the leading \(k\)-planes at both ends tend to \(F\), which belongs to \(\Lambda_k\) by
the gap, and must be \(R\) or \(S'\). For \(s=k+1\) in the even-dimensional model the residual space
is empty. Equation \eqref{eq:6.8} is impossible since \(s=r\) is odd. In the odd-dimensional models
with \(s=k+1=q\), \(F\) is a maximal null plane and contains \(z\), since \(z\) is null and
perpendicular to \(F\) by the return in \eqref{eq:6.6}. Equivalently \(F^{\perp_B}/F\) is negative
definite. Every limit \(k\)-plane in \(F\) lies in \eqref{eq:7.5}, so there is at most one, as
\(R,S'\) cannot both lie in a null plane.

In this last case the gap \(t_k(g_i)-t_{k+1}(g_i)\) tends to infinity. Otherwise pass to convergent
singular frames and bounded gap with ratio converging. The normalized \(k\)-wedge map then survives
on the first \(k\) expanding axes and also on the plane replacing axis \(k\) by axis \(k+1\), in the
limiting input frame. The images are distinct and lie in \(F\), and every nonzero image of a plane
is in \(F\) since all \(q\) expanding rates diverge. In \(G_2\) the second test plane belongs to the
required partial flag variety because the long simple reflection interchanges the second
and third short weights and fixes the first. Thus the same algebraic density argument gives two
different limit \(k\)-planes in \(F\), impossible. With the gap, both leading \(k\)-planes at the
two ends converge, after subselection, to the unique member of \eqref{eq:7.5} contained in \(F\).

\subsection{The null correction}\label{sec:7.3}

It remains to complete the proof of Proposition~\ref{prop:planes}.
To compare signs we need the returning vector to be both null and
orthogonal to the initial plane. The first correction ensures
orthogonality. Its failure to preserve nullity will be small enough
to correct without losing the return.

Relabeling \(R,S'\) if necessary, we may suppose that the common
limiting \(k\)-plane is \(R\). In either remaining case the
\(k\)-th gap diverges and \(g_i S'\to R\) by transversality.
The contracting input \(k\)-plane \(F_i\) of \(g_i\) tends to \(R\).
Since \(R,S'\) pair invertibly, there is a correction \(d_i\in F_i\)
with \(u_i=z_i+d_i\in(S')^{\perp_B}\) and \(d_i\to0\).
Since \(z_i\) and \(F_i\) are null,
\[
  B(u_i,u_i)=2B(g_i z_i,g_i d_i)=o(e^{-t_k(g_i)}),\qquad g_i u_i\to z .
  \tag{7.6}\label{eq:7.6}
\]
Starting with \(b'\in(R+S')^{\perp_B}\) satisfying \(B(z,b')=1\),
we can add a vector of \(S'\) tending to zero to obtain
\(b_i'\perp_B F_i\), still in \((S')^{\perp_B}\). We have \(B(u_i,b_i')\to1\) and \(\|g_i
b_i'\|=O(e^{t_{k+1}(g_i)})\), using the absolute last log in the even model. Indeed the first \(k\)
expanding input components vanish by orthogonality to \(F_i\). The quadratic equation for
\(w_i=u_i+c_i b_i'\) to be null has a solution \(c_i=o(e^{-t_k(g_i)})\) by \eqref{eq:7.6} and the
derivative bounded away from zero near \(c_i=0\). Thus
\[
  w_i\in (S')^{\perp_B},\qquad w_i\to z,\qquad g_i w_i\to z .
\]
The oriented wedge of \(S'\) followed by \(w_i\) gives positive-projection sign \(\epsilon_{S'}(z)\)
for large \(i\). The connected group preserves the sign of maximal null wedges by continuity. At the
output, the orientations of \(g_i S'\) converge to the orientation at \(R\), so the limiting sign is
\(\epsilon_R(z)\), contrary to \eqref{eq:7.3}--\eqref{eq:7.4}. This proves the claimed count and
dimension bounds.
\end{proof}

\section{Simultaneous limits in orthogonal factors}\label{ch:8}

On a product we may have no orientation on any individual factor.
A large conditional count can nevertheless give simultaneous graph
limits with prescribed isometries on residual three-spaces.
Theorem~\ref{thm:alternatives} gives three alternatives, which need
not be mutually exclusive. Either of the first two already gives a
discrete projection with the desired dimension bound. Only in the
third alternative do we change groups. There we shall need the
limits to persist, with the same pairs of planes, on passing to an
algebraically dense normal subgroup.

Let \(P\) be a product of the odd orthogonal and \(G_2\) groups
in the central-axis test of \S\ref{sec:6.2}, with \(W_i,\mathbb K_i,m_i\) as
there, \(k_i=q_i-1\) and \(e_i=[\mathbb K_i:\mathbb R]\). In \(G_2\) all references to two-planes
concern the long-node partial flags. Let \(T\) be a product of connected simple linear groups with
finite centers, allowing compact factors. Work first in the indicated ordinary representations of
\(P\) and up to finite centers of \(T\). All products can be empty.

\subsection{Linear relations}\label{sec:8.1}

In one of the orthogonal spaces write \(M_F=F^{\perp_B}/F\) for a null plane \(F\). Write
\(L(F,E;D)\) for the linear relation consisting of
\[
  x\in F^{\perp_B},\qquad y\in E^{\perp_B},\qquad
                         [y]=D[x]\quad(D:M_F\longrightarrow M_E),
\]
where \(D\) is an isometry. For \(F,E\) opposite, their quotients are canonically identified with
\(M=(E+F)^{\perp_B}\). Call this identification transport.

\begin{lemma}[Transverse composition]\label{lem:transverse}
For successive relations \(L(F,E;D),L(F',E';D')\) with \(E,F'\)
opposite, the product of approximating graphs converges to the relation
from \(F\) to \(E'\) with transport from \(M_E\) to \(M_{F'}\) inserted
between \(D,D'\). Matching has full rank and forgetting the matched
vector is injective.
\end{lemma}
\begin{proof}
Each class in \(M_E\) has a unique representative perpendicular to \(F'\).
On the direct sum of the two relations equality
of the two middle vectors imposes full rank by \(E^\perp+(F')^\perp=W\), and forgetting the middle
is injective by \(E\cap F'=0\). This proves continuity of the product as a limit of graphs, by
elimination, including when either map is a fixed ordinary isometry acting at one end. Inverses of
approximants interchange the two spaces of a relation and invert \(D\).
\end{proof}

In the order \(E,M,F\) use paired bases of \(E,F\) and let \(B_M\) denote the middle form. An
ordinary orthogonal matrix whose first diagonal block \(A\) is invertible has a unique expression
\[
  \bar n\,\operatorname{diag}(A,U,A^{-t})\,n,\qquad
  \bar n=
  \begin{pmatrix}
   I&0&0\\ X&I&0\\ Z-X^t B_M X/2&-X^t B_M&I
  \end{pmatrix},\qquad Z^t=-Z ,
  \tag{8.1}\label{eq:8.1}
\]
where \(n\) is of the same form in reversed order and \(U\) is an isometry. Transposes here are
bilinear. The first column, divided on the right by \(A\), specifies \(\bar n\) by nullity. Removing
it leaves an isometry preserving both \(E\) and \(E^\perp\), which gives the other factors. In a
parabolic chart of \(G_2\) these factors are in the indicated group by its own Gauss decomposition
and uniqueness, since the orbit condition for the chart is nonzero pairing of the plane wedges.

\begin{lemma}[Opposite graph coordinates]
Convergence of graphs to \(L(F,E;D)\) for an opposite pair is equivalent to eventual factorization
\eqref{eq:8.1} with
\[
  A^{-1}\to0,\qquad U\to D,\qquad \bar n,n\to 1 .
\]
\end{lemma}
\begin{proof}
Indeed \(y_E,x_M,x_F\) give free coordinates in the limit and hence nearby. The coefficients of
\(x_E\) in them are \(A^{-1},-n_{12},-n_{13}\) and tend to zero. Those of \(y_M\) are \(X,U,U
n_{23}\) and tend to \(0,D,0\). The coefficient of \(y_E\) in \(y_F\) is the last left block of
\(\bar n\), tending to zero. These facts and orthogonality give the limits, and substitution proves
sufficiency. In particular \(\det U\) is the full determinant. This verifies also the elimination
used in \eqref{eq:6.8}.
\end{proof}

For the later passage to a normal subgroup, a different pair of
planes for each residual isometry would be of little use. The
following property allows us to vary the isometries while keeping
the ends of every relation fixed.
For \(I\subseteq P\), identifying subproducts with their index sets, consider the following
property. There are fixed opposite pairs \(F_i,E_i\) of \(k_i\)-planes for which, for each
tuple of connected residual isometries \(D_i\), group elements give limits
\[
  L(F_i,E_i;D_i)\ (i\in I),\qquad
             g_{P\setminus I}\to1,\qquad g_T\to1 .
  \tag{8.2}\label{eq:8.2}
\]
Here connected means in the identity component of \(\mathrm{SO}(M_i)\) in the common
identifications, with \(M_i=(E_i+F_i)^\perp\). For the empty subset the property is automatic. All
assertions refer just to the listed ordinary projections.

\begin{theorem}[Three projection alternatives]\label{thm:alternatives}
Let \(\Delta\) project algebraically densely to \(P\times T\), with no initial assumption on
ordinary discreteness there. At least one of the following holds.

\begin{enumerate}
\item The image is discrete on a nonempty subproduct \(T'\) of \(T\).
\item The image is discrete on \(P'\times T'\) with \(P'\ne\varnothing\), and \(\beta_{P'\mid
T'}\le1/2\).
\item For some subset \(I\), possibly empty, \eqref{eq:8.2} holds and the projection to
\((P\setminus I)\times T\) is dense in the ordinary topology. Both assertions then pass to any
normal subgroup algebraically dense in \(P\times T\).
\end{enumerate}

In the first two cases a torsion-free projected group has classifying dimension at most,
respectively,
\[
  d_{T'},\qquad d_{T'}+\sum_{i\in P'}e_i m_i-1 .
  \tag{8.3}\label{eq:8.3}
\]
\end{theorem}
The subset and pair in the third alternative are fixed before prescribing
the connected tuple. We prove the theorem in \S\ref{sec:8.5}.

\subsection{Residual isometries from a large conditional count}\label{sec:8.2}

The passage from a return to \eqref{eq:8.2} has two parts. We first
obtain the identity transport between opposite planes by reversing
a periodic pair. We can then vary the residual map by going around
loops while leaving the two endpoints unchanged.

\begin{proposition}[High conditional count]\label{prop:high}
Suppose \(P\ne1\), the image on \(P\times T\) is discrete and algebraically dense, and \(\beta_{P\mid T}>1/2\).
Then some nonempty \(I\) satisfies \eqref{eq:8.2}.
\end{proposition}
\begin{proof}
At every regular periodic pair in the joint flags of \(P\), the
central-axis test of Chapter~\ref{ch:6} supplies a return. In
each escaping component \(i\) equation \eqref{eq:6.6} gives \(L(F_i,F_i;D_i)\), with the same
coordinate free plane at both ends, \(\det D_i=1\) and \eqref{eq:6.7}. By \eqref{eq:6.8} its
dimension \(s_i\) is even, so \(2\le s_i\le k_i\). In \(G_2\) it is two. The residual coordinates
use the complementary paired axes and the central axis. The free planes are partial flags belonging
jointly to the projected limit set in the escaping components. Indeed there are gaps at \(s_i\) by
\S\ref{sec:6.4}. In \(G_2\) the top two-plane in a singular frame
is a long-node plane. After passage to subsequences for convergence
of the singular frames, algebraic density supplies one joint full
limit flag surviving all the limiting leading wedge tests. Under
the sequence its indicated planes tend to the free planes.
In the other components the ordinary projections
tend to identity.

We justify choosing the same data on all opposite joint full limit pairs. The set of choices of
escaping components and signed coordinate axes for \(F_i\) is finite. The diagonal parameters,
reciprocal on paired axes and one in the center, belong to a common compact by \eqref{eq:6.7}. A
particular such choice, allowing parameters in a closed subset of that compact, gives a closed
invariant test on opposite pairs. Indeed the diagonal maps and coordinate spaces are well defined in
pair frames modulo \(MA\), depend continuously on local frames, and the attainable graph and
identity limits form a closed set. One can include the just proved membership of the free planes in
the projected limit set. Periodic-pair density and Lemma~\ref{lem:closed} give a choice working everywhere.
Cover the parameter compact successively by finitely many compact subsets of shrinking diameter,
retaining at each step a subset of the preceding one working everywhere. Intersection gives
fixed \(D_i\) working everywhere.

Exchanging the two input flags acts by the longest element in all the frames. It takes \(F_i\) to
the paired coordinate plane \(E_i\), fixes the common residual summand and conjugates the specified
diagonal map there to \(D_i^{-1}\), since it exchanges each pair of axes. Composition now gives
\(L(F_i,E_i;1)\) simultaneously, with either direction allowed.

To replace this coordinate selection by the standard initial
\(s_i\)-planes, we work first at a periodic pair outside all
unavailable positions of \S\ref{sec:2.2}. A lift of the selected
tuple of free planes to a joint full limit flag tends under iteration
of the period to a coordinate flag. Indeed in any Bruhat
position the contracting direction of iteration kills the defining unipotent coordinates, since
regularity dominates the compact phases. This preserves the selected planes, which are invariant.
The resulting position \(v\) is available. The longest element is central in every factor of \(P\),
so the simultaneous change by \(v^{-1}\) is available too. In this frame the selected planes in the
changed pair are the original initial planes, because \(v\) carries the latter to the selection and
commutes with opposition. This identity of coordinate choices holds in every pair frame. Hence we
have the two canonical directed relations at all standard opposite full pairs. By density of
opposite full lifts and passage to limits, we have them between any two tuples of the projected
partial limit set opposite in the retained factors. The projections to every unretained component
still tend to identity.

To vary the residuals we follow paths of opposite partial tuples.
A path of odd length is realized with exactly its chain of
transports by using relations on edges numbered \(1,3,5,\ldots\) and the
automatic matching transports on the intervening edges. In particular any even loop at a first tuple
followed by one edge to its fixed opposite tuple is realized. Loops can be reversed and
concatenated. Thus we obtain the closure of the group of even loop transports at the first tuple,
followed by that final identification.

The quadrilaterals \eqref{eq:3.6} work on these quotients. The strict unipotents act trivially on
the quotient of the corresponding plane, and the common Levi acts by its middle block. Hence the
mixed derivative, patch density and closed subgroup argument of Proposition~\ref{prop:transport} give the full
product of connected residual groups. In fact the Levi action on each residual space has Lie image
the entire odd orthogonal algebra, by independent middle matrices in \eqref{eq:8.1} or the
short-root action of \S\ref{sec:3.3}. These algebras have real signature \((q_i-s_i,q_i+1-s_i)\) in
the split models, or are the underlying real algebras of complex odd orthogonal algebras. Each is
simple, since the size is odd and at least three. In the complex case a real ideal complexifies to
an ideal in the two simple summands stable by their interchange with conjugation. Joint patch
density applies with two independently varying partial tuples by \S\ref{sec:2.2}.

It remains to extend the planes of one opposite full pair to size
\(k_i\). In the residual quotients we let diagonal isometries expand
without bound on the extra output axes and contract reciprocally
on their input partners, prescribing any connected isometry on the
new residual three-spaces. As relations these converge to exactly
\eqref{eq:8.2}, by the singular graph
description or the direct sum of the paired coordinates. In \(G_2\) no extension is needed. A
diagonal choice of approximants gives the assertion.
\end{proof}

\subsection{Passage to normal subgroups}\label{sec:8.3}

Normality lets us conjugate a fixed element of the subgroup by
approximants in the larger group. On the residual spaces this
produces conjugates of a few fixed isometries. We first explain
why products of such conjugates supply a neighborhood of the identity.
\begin{lemma}[Connected conjugations]\label{lem:conjugate}
Let \(H^\circ\) be semisimple with finitely many simple ideals, and let \(c\in H\)
preserve each ideal with nontrivial adjoint action on each. Products of finitely
many pairs of connected conjugates of \(c,c^{-1}\) contain an identity
neighborhood in \(H^\circ\).
\end{lemma}
\begin{proof}
For a pair of conjugates of \(c,c^{-1}\) the product is the
identity when the two conjugators agree. Varying the first and
holding the second fixed gives, as the common initial conjugator
varies, the connected adjoint translates of
\((1-\operatorname{Ad}(c))X\). With \(X\) in one summand at a time,
these span that summand by simplicity. Finitely many pairs thus
give a product map with surjective differential at a point above
the identity. The submersion theorem proves the assertion.
For zero Lie algebra one pair suffices.
\end{proof}

\begin{lemma}[Normal passage with fixed planes]\label{lem:normal}
Suppose \eqref{eq:8.2} holds for a group \(\Delta\), and \(\Gamma\triangleleft\Delta\) is
algebraically dense on \(I\). Then \eqref{eq:8.2} holds with the same planes for \(\Gamma\).
\end{lemma}
\begin{proof}
Write \(H=\prod_{i\in I}\mathrm{SO}(M_i)\) and \(H_0\) for its identity component. For
\(h\in\Gamma\) with \(hF\) opposite \(F\) componentwise, define
\[
  D_F(h)=\operatorname{transport}_{hF\to F}
                            \circ h|_{M_F}.
  \tag{8.4}\label{eq:8.4}
\]
The notation uses tuples. This is rational and lies in \(H\), by first interchanging \(E,F\) with
identity on \(M\), an isometry of determinant one since the plane dimension is even, and applying
\eqref{eq:8.1} to \(h\) times this interchange. Equivariance and reversal of transport give
\(D_F(h^{-1})=D_F(h)^{-1}\). The algebraic image is dense in \(H\). In each factor one can move
\(F\) to \(E\) by a group element, then use the common Levi with full connected residual action. The
same assertions hold at \(E\).

For approximants \(g\) in \eqref{eq:8.2} with residual \(U\in H_0\),
normality gives \(g h g^{-1}\in\Gamma\). The limits run from \(E\)
to \(E\) with residual \(U D_F(h) U^{-1}\), while all other ordinary
projections tend to those of \(h\). If also \(h^{-1} E\) is opposite
\(E\), conjugating \(h^{-1}\) by opposite-direction approximants
with residual \(V\in H_0\) gives relations from \(F\) to \(F\).
Composition cancels the unretained projections. Thus the closed
semigroup of attainable \(F\)-to-\(E\) residuals from \(\Gamma\),
subject to the other identity limits, contains
\[
  A B,\qquad A=U D_F(h)U^{-1},\qquad
                B=V D_E(h^{-1})V^{-1}
  \tag{8.5}\label{eq:8.5}
\]
for all \(U,V\in H_0\). Products in the semigroup are allowed by opposition. Replacing \(h\) by
\(h^{-1}\) gives also \(A^{-1}B^{-1}\).

We may assume that all individual residual elements for \(h\) in this
formula have distinct eigenvalues over \(\mathbb C\). Indeed the two
density assertions separately give nonempty algebraic open sets
whose intersection is nonempty on the irreducible ordinary hull.
A real residual group is \(\mathrm{SO}(1,2)\),
identified with \(\mathrm{PGL}_2(\mathbb R)\) by conjugation on traceless two-square matrices.
Indeed the determinant has the required signature up to sign, the differential is an isomorphism,
and the other component acts reversing the time orientation, seen on a skew matrix by conjugating
with \(\operatorname{diag}(1,-1)\). If both \(A_i,B_i\) are outside the identity component, make
them commute by independent connected conjugations. Each negative determinant representative has two
distinct real eigenlines and is diagonalizable by a positive determinant change. If the diagonal
choices give inverse elements, swap the two eigenlines of one by a positive determinant matrix. Its
projective ratio is not its own inverse by distinctness in the adjoint action.

In each remaining factor, including every complex one, at least one of \(A_i,B_i\) is connected. The
product \(A_i^{-1} B_i^{-1}\) is then conjugate by a connected element to \(B_i^{-1} A_i^{-1}\).
Since neither factor is central, varying a conjugate gives \(A_i B_i\ne1\).
Thus we have obtained \(A B\) nontrivial in every coordinate together
with its inverse and all connected
conjugates of both. The group centralizer of each connected residual group
is trivial in its full special orthogonal group. Lemma~\ref{lem:conjugate}
therefore gives an identity neighborhood in the semigroup, hence \(H_0\).

Whenever other coordinates in the identity limit are observed only up to a finite central kernel,
they can be required to converge to identity on the given finite cover as well. Pass to a
subsequence converging there, and take a fixed power killing the kernel. The residual power map
contains a neighborhood of identity from its exponential chart, and products give all connected
residuals. This argument applies simultaneously to finitely many covers.
\end{proof}

\subsection{Enlarging the set of planes}\label{sec:8.4}

For maximality we must combine two sets of relations, one of which
is visible only after forgetting the first set of factors. The
difficulty lies in the behavior of a lift on the forgotten factors.
\begin{lemma}[Enlargement of the plane set]
Suppose \eqref{eq:8.2} holds on \(I\), and in the projection forgetting \(I\) it holds on a further
nonempty subset \(J\) of \(P\setminus I\). Assume algebraic density on \(I\). Then \eqref{eq:8.2}
holds on \(I\cup J\).
\end{lemma}
\begin{proof}
For prescribed connected residuals on \(J\), let \(h_j\) be lifts
to the full group of elements realizing the additional relations.
Their behavior on \(I\) is unrestricted. A single group element
moving the pairs \(F,E\) to \(F',E'\) in these coordinates will
suffice to arrange that
\[
  h_j E'\text{ is opposite } F',\qquad
      E\text{ is opposite }F',\qquad E'\text{ is opposite } F
  \tag{8.6}\label{eq:8.6}
\]
on a tail of a subsequence. Indeed, on the irreducible highest-line
modules spanned by the plane wedges we can normalize the matrices
of \(h_j\) and obtain nonzero limits simultaneously. The
determinant bilinear pairing on each module is nondegenerate by opposition and irreducibility. Its
pairing of the varied wedge of \(F'\) with the limiting image of the varied wedge of \(E'\) is
nonzero somewhere, since both orbits span. This holds somewhere on opposite pairs by openness and
density. Such pairs are the orbit of the original pair. Hence the condition is nonempty algebraic
open on the conjugating group, and the other two conditions of \eqref{eq:8.6} hold already at
identity. Algebraic density gives the common change.

For each fixed \(j\), compose an original \(F\)-to-\(E\) relation, a moved \(F'\)-to-\(E'\)
relation, \(h_j\), another moved and then another original relation, in this time order. The
required matches are \eqref{eq:8.6}. Only \(I\)-relations were used around \(h_j\), so all other
components give exactly those of \(h_j\) in this limit. The residual on \(I\) lies in \(H\) by
\eqref{eq:8.1}, since the initial and final planes are again \(F,E\).
Varying the last connected residual lets us obtain any prescribed
connected left multiple of the fixed representative of its component.
By \S\ref{sec:8.3} each component has a representative of order
dividing two. The corrections may depend on \(j\).

Along a subsequence the component is constant, and the second limit
now gives joint relations on \(I\cup J\). Composing two such limits
with one connected multiplier equal to the identity cancels the
component representatives. This realizes arbitrary connected residuals
on \(I\) and the squares of the prescribed residuals on \(J\), with
the original \(I\)-pairs. The squares generate the connected group,
proving the assertion.
\end{proof}

\subsection{Maximality and projection}\label{sec:8.5}

For a maximal set of planes there are two ways the remaining factors
could give further planes. An entire simple factor might lie in the
ordinary closure, or a discrete projection might have a large
conditional count. The enlargement lemma rules out both possibilities.
\begin{proof}[Proof of Theorem~\ref{thm:alternatives}]
The first bound in \eqref{eq:8.3} uses the symmetric space of \(T'\).
Compact isotropy and torsion freeness give a free proper action. For the
second use Corollary~\ref{cor:complex} on purely complex products. Otherwise
the real signatures have the same imbalance and complex factors add equally
to both sides. Thus \(4pn/(p+n)<p+n\) in \eqref{eq:5.9} and integrality
saves at least one.

Let \(I\) be maximal for \eqref{eq:8.2} and put \(P'=P\setminus I\). The
Lie algebra of the ordinary closure on \(P'\times T\) is invariant under the whole group by
algebraic density and so is a sum of simple ideals. If it contains a factor of \(P'\), the closure
contains that entire connected factor with identity elsewhere. There
we can arrange equal expanding rates on the first \(k_i\) axes and
the full connected residual action. For \(G_2\) the relevant grading
is \(\alpha=0,\ \beta>0\) in \S\ref{sec:3.3}. Multiplication by a
fixed Levi element for any prescribed residual preserves divergence
of the fast block. Thus \eqref{eq:8.2} holds on this singleton in
the projection, by diagonal approximation. This contradicts \S\ref{sec:8.4} or directly maximality
for empty \(I\).

The identity component of the closure is therefore a subproduct \(T_0\) of \(T\). Along this full
factor the projection of the closure is closed and discrete on \(P'\times(T\setminus T_0)\), equal
to the projected image there. If \(P'\) is empty this gives alternative 1 or 3. If it is nonempty, a
conditional count above \(1/2\) gives by Proposition~\ref{prop:high} a further nonempty subset with
\eqref{eq:8.2} in this discrete projection. It lifts with identity limit also on \(T_0\), since the
ordinary closure contains the whole \(T_0\) independently. Again this contradicts maximality,
proving alternative 2. Finally in alternative 3 use Lemma~\ref{lem:normal} and the fact that a closed
normal algebraically dense subgroup of a connected semisimple linear group is the whole group.
Indeed modulo its identity component it is discrete normal, hence central, and density forces the
semisimple quotient to have zero Lie algebra.
\end{proof}

\goodbreak
\section{Adding unrestricted simple factors to the graph limits}\label{ch:9}

The simultaneous limits of Chapter~\ref{ch:8} were obtained after
forgetting some simple factors. Restoring those factors raises a
problem even for two sequences with the same limiting graphs. Their
attracting and repelling flags on the restored factors might have
nothing in common. We shall find one pair of ends that works for
every prescribed observation on the other factors. We can then ask
which split logarithms and compact components occur with these ends.
The compact components may remain correlated.

Let \(\Gamma\) have algebraically dense projection to \(P\times S\times T\).
The factors of \(P\) are as in Chapter~\ref{ch:8}, those of \(S\) are
noncompact simple real groups, and the semisimple product \(T\) may
include compact factors. Either \(P\) or \(S\) may be empty. We assume
\eqref{eq:8.2} on all of \(P\) after forgetting \(S\), and density
of the projection to \(T\) in the Lie group topology.

The ambient connected algebraic hull may be larger, for instance
if it has a unipotent radical. Algebraic density of subsets will
always refer to the full hull. As in \S\ref{sec:8.3} we work with
connected real linear groups and allow finite central covers. Passing
to the preimage in a product of such covers keeps the centers separate.
Finite kernels do not affect properness.

The key to fixing the ends is that we can impose algebraic open
conditions in the full hull even if we insist on an arbitrarily
close approximation to one prescribed observation.

\subsection{Algebraic density in small neighborhoods}\label{sec:9.1}

In \(P\) use the planes \(F,E\) of \eqref{eq:8.2} and common middle spaces \(M_i\). Write
\[
  \mathcal R=\prod_{i\in P}\mathrm{SO}(M_i),\qquad
  u(h)=\big(\operatorname{transport}_{hE\to F}\circ h|_{M_E},\,h_T\big)
                       \in\mathcal R\times T.
  \tag{9.1}\label{eq:9.1}
\]
The cell condition is \(hE\) opposite \(F\), including \(h=1\). This is the middle matrix of
\eqref{eq:8.1} and the \(T\)-coordinate, hence rational. Write \(O\) for the subgroup containing the
identity component of \(\mathcal R\times T\) and having component group generated by those of
\(u(h)\) for \(h\in\Gamma\) in the cell. The component map records time orientation in the real
residuals, so the component group has exponent at most two. A limit with data \(o=(r,t)\) means
graphs converging to \(L(F,E;r)\) in \(P\), and convergence to \(t\) in \(T\), with no conditions on
\(S\) for now.

\begin{lemma}[Density over each observation]\label{lem:small}
Under the hypotheses above every \(o\in O\) occurs, and the preimage in \(\Gamma\) of every neighborhood of such a limit is
algebraically dense.
\end{lemma}
\begin{proof}
We first show that the preimage in \(\Gamma\) of any nonempty open set
in \(T\) is algebraically dense in the hull. Among the algebraic closures of preimages of
identity neighborhoods in \(T\) there is a least one, by the
descending chain condition and finite intersections of neighborhoods.
Shrinking the neighborhoods before taking products and inverses shows
that it is a group. Such a preimage generates \(\Gamma\), since one
may follow any path in the connected \(T\) by sufficiently close elements of the dense projection
with the two endpoints specified, and use successive differences. Thus the least closure is the full
hull. Translation proves the assertion for open sets. In particular \(h_T\) from the cell of
\eqref{eq:9.1} are dense in \(T\).

The set of attainable data is a closed semigroup by Lemma~\ref{lem:transverse}. It lies in \(O\), since
\eqref{eq:8.1} applies eventually and gives convergence of the middle. It contains \(\mathcal
R^\circ\times\{1\}\) by hypothesis and each \(u(h)\) by inserting \(h\) between two limits with data
identity. Modulo \(\mathcal R^\circ\) its image is closed since the whole subgroup is contained with
its inverses. That image projects onto \(T\), by the density just proved and finiteness of the other
coordinate. The identity fiber is a subgroup of a finite group, so a lift over the inverse point
followed by a correction in that fiber gives inverses everywhere. This closed subgroup of a finite
group times \(T\) contains \(\{1\}\times T\) by connectedness, and all the specified components.
This proves attainability.

Let \(D_o\) be the least algebraic closure of the preimage of a neighborhood of the limit with data
\(o\), again using the descending chain condition. Transverse composition gives
\[
  D_o D_{o'}\subseteq D_{oo'},\qquad
  D_1 h D_1\subseteq D_{u(h)} .
  \tag{9.2}\label{eq:9.2}
\]
For each inclusion we first fix a neighborhood realizing the right
side. The product then lies in this neighborhood for sufficiently
small neighborhoods on the left, and we can take algebraic closures.

The nonempty closed algebraic semigroup \(D_1\) is a subgroup.
For \(x\in D_1\) the descending chain of left translates by powers of \(x\) stabilizes, so
\(xD_1=D_1\), giving \(1,x^{-1}\in D_1\). Each \(D_o\) is a single coset on both sides. For
\(x,x'\in D_o,\ y\in D_{o^{-1}}\), the products \(xy,x'y,yx,yx'\) are in \(D_1\), giving
\(x'x^{-1},x^{-1}x'\in D_1\). The reverse inclusion follows from
\eqref{eq:9.2}. Moreover a neighborhood realizing \(D_o\) is still
a neighborhood at every sufficiently close observation. This gives
inclusion of the corresponding cosets, hence equality. The coset is
therefore locally constant. Thus there are only finitely many cosets, and by
\eqref{eq:9.2} they contain all elements of \(\Gamma\) in the cell. Irreducibility of the full hull
and algebraic density give the assertion.
\end{proof}

\subsection{Common attracting and repelling flags}\label{sec:9.2}

In the minimum-rank argument of \S\ref{sec:2.1} it was enough to
find one transverse tuple. Here the images and kernels on \(S\)
must stay fixed while the observation on the other factors varies.
We achieve this by placing the tuple on
both sides of a variable middle term.

\begin{proposition}[Common regular ends]\label{prop:ends}
Under the hypotheses of this chapter, after one possible change of \(F\) in \S\ref{sec:9.1} there is a fixed opposite pair of full flags
\(Q_S,P_S\) such that \textbf{over every} \(o\in O\) there are simultaneous rank-one limits in the
strictly dominant representations of \S\ref{sec:2.1} on \(S\), with image and kernel flags
\(Q_S,P_S\), respectively.
\end{proposition}
\begin{proof}
Consider the closed set of observations together with simultaneous
projective matrix limits on \(S\). It projects onto \(O\) by compactness
of the projective spaces. We can multiply tuples whenever all projective
products are nonzero, and insert fixed cell elements between tuples.
Let \(p\) have least total rank, with images \(D_i\) and kernels \(K_i\)
in the representations of \(S\). By \S\ref{sec:2.1} each image is
a highest level in a singular frame and the corresponding kernel is
complementary to such a level in another frame. Algebraic density
therefore supplies a single \(h\in\Gamma\) in the cell with \(hD_i\)
transverse to \(K_i\) for all \(i\).

To make this choice independent of the observation we translate
all sequences on the right by \(h\). The new input planes \(h^{-1}F\)
are opposite \(E\). This is a bijection of the two classes of limits
allowing all residual isometries and all
\(T\)-limits, preserving ranks. In the new common identifications via \(E\), the data are right
multiplied by \(u(h)\), since \(h\) carries transport from \(E\) to \(h^{-1}F\) into transport from
\(hE\) to \(F\). Thus the new set of attainable data is still \(O\), and neighborhood preimages are
still algebraically dense. Insertions in the new cell still give elements of \(O\), by using the new
identity data on both sides, and all components occur on actual cell elements by taking
approximants. We retain the notation \(F\), \(u\) and \(p,K_i\) for
the new objects. Now \(D_i\) is transverse to \(K_i\).

For tuples with precisely these images and kernels, restriction of
the projective coordinates to the \(D_i\)'s gives a semigroup
\[
  \mathcal L\subset O\times
              \prod_i\mathrm{PGL}(D_i).
  \tag{9.3}\label{eq:9.3}
\]
It is closed and has compact inverse images of compacta in \(O\).
Indeed, after extension by zero on the \(K_i\)'s we can take limits
in the projective matrix spaces over converging data. The image and
kernel inclusions and minimality preclude any drop in rank.

To prove surjectivity, fix \(o\) and let \(a\) be a tuple over
\(o_p^{-1}o o_p^{-1}\), where \(o_p\) denotes the data of \(p\).
Consider products of the form
\[
  p h_1 a h_2 p.
\]
We can make every projective product nonzero with the graphs and
\(T\)-coordinates of \(h_1,h_2\) arbitrarily close to the identity
data of \S\ref{sec:9.1}. Indeed, the nonvanishing conditions
are nonempty algebraic open conditions by irreducibility of the
individual representations. Translates of a nonzero vector span,
first at one insertion and then at the other. Lemma~\ref{lem:small}
permits both choices.
Their \(u(h_j)\) approach identity by \eqref{eq:8.1}. The products have the required images and
kernels by minimality, so compactness over compacta gives surjectivity. The identity fiber is a
compact group by differences of powers, and inversion by a correction in that fiber makes \(\mathcal
L\) a group.

\subsubsection*{The algebraic closure of the group of limiting data}

We want to vary a split torus while fixing the observation. Since
this variation will take place in the real algebraic closure of
\eqref{eq:9.3}, we must show that the kernel over the identity stays
compact in that closure.

The surjective Lie group projection is onto on Lie algebras, for
instance by the constant rank theorem and countably many charts.
The base has semisimple Lie algebra, so the radical maps to zero.
Omitting from a Levi subalgebra of \(\operatorname{Lie}\mathcal L\)
the simple summands in the kernel leaves a subalgebra projecting
isomorphically. Its integrated connected subgroup has algebraic
closure of the same dimension as the base. Indeed, we can complexify
the matrix representations, using conjugation on matrix algebras to represent projective
groups faithfully. The representations of the semisimple algebra integrate algebraically on the
simply connected complex semisimple group by the highest-weight theorem, or by the integral weight
characters and finite root exponentials on the big cell. This bounds the dimension of the algebraic
closure above by the Lie dimension, while projection gives the lower bound. In particular this
complement closure has finite algebraic kernel.

The original compact kernel has compact real algebraic closure by averaging a positive definite
inner product in the matrix representations. It is normalized by the complement and normalization
extends algebraically. Over the complexification the product of these two algebraic subgroups is an
algebraic subgroup, by the algebraic group image theorem for the semidirect product. Its kernel over
identity is in finitely many translates of the complexified compact kernel by finiteness for the
complement. Each translate meeting the real points has its real points in a real translate of the
compact real closure. This suffices without any assertion about factoring arbitrary real points. The
original group over the identity component of \(O\) is covered by this product since the integrated
complement maps onto that component. There are only finitely many further cosets, whose algebraic
closures add at most finitely many translates to the kernel over identity. This proves compactness.

For each cell element \(h\in\Gamma\) with the compression invertible the product \(p h p\) gives
\[
  \left(o_p u(h)o_p,\ \big[p_i h_i p_i|_{D_i}\big]_i\right)
                                                \in\mathcal L .
\]
This expression is rational and so lies in its algebraic closure for every ambient \(h\) in the open
domain. As \(h\) varies only in a split torus on \(S_i\) in the singular image
frame, preserving \(D_i\), the first coordinate stays constant. Dividing by the expression at identity shows that the projective
restriction of the torus to \(D_i\), up to fixed conjugation by \(p_i|_{D_i}\), is relatively
compact. As in \S\ref{sec:2.1} any bounded simple gap would put two different split weights on that
level, a contradiction. Hence all the \(D_i\)'s are lines. The two transverse flags are as asserted,
by surjectivity of \eqref{eq:9.3}.
\end{proof}

\subsection{The bounded split coordinate}\label{sec:9.3}

We fix a common frame in which the reverse flag \(P_S\) is positive
and \(Q_S\) negative. The longest restricted Weyl element \(b\)
splits the logarithms into two parts,
\[
  \mathfrak a_S=\mathfrak f\oplus\mathfrak r,\qquad
  \mathfrak f=\ker(b+1),\qquad \mathfrak r=\ker(b-1),\qquad \iota=-b .
\]
The rank-one limits of \S\ref{sec:9.2} in this frame are equivalent to
\[
  g_S=n_+ m\exp(t)n_-,\qquad n_\pm\to1,\quad m\in M=Z_{K_S}(A_S),
                 \quad\alpha(t)\to-\infty\quad(\alpha\text{ simple}).
  \tag{9.4}\label{eq:9.4}
\]
Indeed the two strict coordinates are specified by \(g_S Q_S,g_S^{-1}P_S\). These tend to
\(Q_S,P_S\) by the two flag tests, the inverse assertion following also from singular frames. After
removing the strict coordinates compare the lowest line with each first raising in the
representation of \S\ref{sec:2.1}. Conversely \eqref{eq:9.4} gives the limits directly. The forward
and reverse tuples \((E,Q_S),(F,P_S)\) are in the joint partial limit set by applying such a
sequence and its inverse to generic joint flags as in \S\ref{sec:8.2}.

The simple gaps in \eqref{eq:9.4} must diverge. Nevertheless the
component of \(t\) fixed by \(b\) can have a prescribed finite limit.
The reason is that reversing a segment changes the sign of just
this component of the logarithm.
\begin{proposition}[Prescribing the projected logarithm]\label{prop:projected}
For the common ends of Proposition~\ref{prop:ends}, write \(\mathcal B\subset O\times\mathfrak r\) for the pairs \((o,v)\) occurring with \eqref{eq:9.4}
and finite limit \(v=\lim\operatorname{pr}_{\mathfrak r}t\). We claim
\[
  \mathcal B=O\times\mathfrak r .
  \tag{9.5}\label{eq:9.5}
\]
This concerns limits with diverging simple gaps in \eqref{eq:9.4}. The assertion is immediate from
\S\ref{sec:9.1} if \(S=1\).
\end{proposition}
\begin{proof}
The set is closed by diagonal selection. Two successive segments satisfying \eqref{eq:9.4} multiply
with split logarithms adding up to an \(o(1)\) error and compact coordinates multiplying with an
error tending to identity. With a fixed connector \(h\) in the simultaneous cells of \eqref{eq:9.1},
\eqref{eq:9.4}, insert also the data
\[
  u(h),\qquad s(h)=\operatorname{pr}_{\mathfrak r}t(h),
                       \qquad m(h)
  \tag{9.6}\label{eq:9.6}
\]
and the full split log for a computation using \(t\). Here cell membership in \eqref{eq:9.4} means
just existence of the factorization. In fact factor the product of the adjacent small strict terms
and \(h_S\) in this cell. The new strict factors are bounded and are contracted to identity on being
moved to the outside by the adjacent long diagonals, since \(m\) preserves all split root spaces and
is compact. In \(P\) this is precisely the matching of \S\ref{sec:8.1}. Thus \(\mathcal B\) is a
semigroup. For a reversed segment on \(S\) use a fixed compact representative \(w\) of \(b\),
writing the inverse as \(w\) times a segment in the same cell times \(w^{-1}\). Its new split log is
\(\iota t\). On \(P\) a reversed segment has interchanged planes and inverse residual.

\subsubsection*{Varying the observation at a fixed projected logarithm}

We first seek a single \(v_*\in\mathfrak r\) for which \(\mathcal B\)
contains \(V_*\times\{v_*\}\) for an identity neighborhood \(V_*\)
in \(O^\circ\). The sequences \(g_j,d_j\) of \S\ref{sec:9.2} can
have independent data in \(O^\circ\), but we have no bounds yet on
their \(\mathfrak r\)-entries. To cancel these entries, for a fixed
generic \(h\in\Gamma\) we form
\[
  g_j h g_j^{-1}\ d_j^{-1} h^{-1} d_j .
  \tag{9.7}\label{eq:9.7}
\]
Here \(h F\) must be opposite \(F\) and \(h^{-1}E\) opposite \(E\)
in \(P\), with \(h_S w,\ w^{-1}h_S^{-1}\) in the cell of
\eqref{eq:9.4}. These and their counterparts for \(h^{-1}\) are
nonempty algebraic open conditions.

On \(P\) inversion takes \(L(F,E;D)\) to \(L(E,F;D^{-1})\).
The corresponding change of frame interchanges \(E,F\) and fixes
the common middle space pointwise, as in \S\ref{sec:10.1}.
Reading \eqref{eq:9.7} from the right, \(d_j^{-1}h^{-1}d_j\)
therefore runs from \(F\) to \(F\), and \(g_j h g_j^{-1}\) from
\(E\) to \(E\). The two relations compose across the opposite
pair \(F,E\). The data in \(O\) are \(A B\),
where \(A,B\) are independently chosen \(O^\circ\)-conjugates of
\[
  (D_F(h),h_T),\qquad (D_E(h^{-1}),h_T^{-1}).
\]
This follows from \eqref{eq:8.4}--\eqref{eq:8.5}, using the inverse
of the second conjugator, still arbitrary.

On \(S\) the Weyl representative \(w\) exchanges \(P_S,Q_S\).
Write \(g=g_{j,S}\), \(d=d_{j,S}\) and
\(x^\vee=w^{-1}x^{-1}w\) for \(x=g,d\). Since \(w\) interchanges
the positive and negative unipotent subgroups, \(x^\vee\) again
has the form \eqref{eq:9.4},
with split logarithm \(b^{-1}(-t_x)=\iota t_x\).
Substituting \(x^{-1}=w x^\vee w^{-1}\) in \eqref{eq:9.7}
cancels the adjacent \(w^{-1}w\) and gives
\[
  g\,(h_S w)\,g^\vee d^\vee\,(w^{-1}h_S^{-1})\,d .
\]
The outside frames are unchanged. The two parenthesized factors
are fixed connectors, so the addition rule above gives the logarithm
\[
  t_g+\iota t_g+\iota t_d+t_d+t(h_S w)+t(w^{-1}h_S^{-1})+o(1).
\]
Since \(1+\iota=1-b\) has image in \(\mathfrak f\), each of
\(t_g+\iota t_g\) and \(t_d+\iota t_d\) projects to zero in
\(\mathfrak r\), even if the individual projections diverge.
Only the two connector terms contribute to the limiting projection
\(v_h\), which is therefore independent of both conjugations.

We can in addition require the distinct eigenvalues of \S\ref{sec:8.3}
and noncentrality of \(h\) in every simple \(T\)-coordinate.
The choices there make \(c=A B\) noncentral in each simple residual
coordinate and realize \(c^{-1}\) using \(h^{-1}\). In each factor
of \(T\) varying the conjugate of a noncentral element gives a
noncentral product. Connected conjugation by one of the two factors
reverses the order as required for the inverse. Thus
\[
  (a c a^{-1},v_h),\qquad
          (a' c^{-1}(a')^{-1},v_{h^{-1}})\in\mathcal B
                              \qquad(a,a'\in O^\circ).
\]
The pairs of Lemma~\ref{lem:conjugate} vary the first coordinate
while the second coordinate of each pair remains \(v_h+v_{h^{-1}}\),
independently of the conjugators. The submersion therefore gives
the desired neighborhood at a single logarithm, also for trivial
base algebra.

\subsubsection*{Projected logarithms over the identity}

Let \(B_0=\{v:(1,v)\in\mathcal B\}\). This is a closed additive semigroup containing \(v_*\). Every
connected observation is obtainable at some \(n v_*\) by generating \(O^\circ\) with a symmetric
neighborhood inside \(V_*\). Inserting a connector \(h\) from
\eqref{eq:9.6} between two segments with data \((1,v_*)\) adds
its projected logarithm. Squaring puts the observation in the
connected component, where we can correct it to the identity. Thus
\[
  2s(h)+(4+n)v_*\in B_0
  \tag{9.8}\label{eq:9.8}
\]
for some nonnegative integer \(n\). Thus \(B_0\) spans \(\mathfrak r\), by \S\ref{sec:2.3} applied
to any functional annihilating it.

Full span alone leaves open the possibility of a proper semigroup.
To obtain the opposite directions, let \(p_j\) realize \(v\in B_0\)
over the identity. For each fixed positive integer \(N\) consider
\[
  p_j h p_j^{-N} h' p_j
  \tag{9.9}\label{eq:9.9}
\]
with two fixed connectors transverse at the unlike orders, as for \eqref{eq:9.7}. The projected
limit is \(-Nv\) plus a fixed vector independent of \(N\), since \(\operatorname{pr}_{\mathfrak
r}\iota=-\operatorname{pr}_{\mathfrak r}\). The observation is independent of \(N\) as well, by the
reversed identity residuals and \(T\)-limits. Squaring and correcting as before gives \(-2Nv+c'\in
B_0\) with \(c'\) fixed. Thus finitely many elements of \(B_0\) enclose zero in the interior of
their convex hull, using a basis in \(B_0\) and sufficiently long reversed rays divided by their
lengths, then undoing the positive rescalings.

It follows that \(B_0\) is a group. Indeed, let \(v\) belong to
the semigroup. After we adjoin \(v\) to the list, zero is still
interior to its convex hull. We therefore have a strictly positive
real combination equal to zero, which we normalize to have coefficient
one on \(v\). By recurrence on a torus there are positive integer
multiples tending to infinity for which all the scaled coefficients
approach integers with errors tending to zero. Subtracting one
copy of \(v\) from the nonnegative integer sums gives \(-v\) in
the closure. The zero-dimensional case is immediate.

Any proper closed subgroup with full span in a real vector space admits a nonzero linear functional
integral on it, by quotienting by its vector component and using a lattice basis. By \eqref{eq:9.8}
this would make twice that functional integral on all \(s(h)\), impossible by \S\ref{sec:2.3}. Thus
\(B_0=\mathfrak r\), proving \eqref{eq:9.5} on the identity component. Every other component occurs
for an actual simultaneous connector by taking an approximant in \S\ref{sec:9.2}, eventually in both
cells with the required component. Insert this connector between two identity segments and use the
identity component to finish \eqref{eq:9.5}. In particular the pairs
\((s(h),u(h))\) for actual connectors are dense in \(\mathfrak r\times O\),
since the sequences just obtained eventually consist of such connectors.
\end{proof}

\subsection{Avoiding prescribed walls}\label{sec:9.4}

We have prescribed the finite part of the logarithm. On the
complementary space \(\mathfrak f\) the later choice of a grading
requires certain weight differences to grow in modulus, even
though their signs are not prescribed.
\begin{lemma}[Simultaneous avoidance of walls]\label{lem:walls}
Call a sequence realizing \eqref{eq:9.5} with \(o=1\) and some finite \(v\) eligible. For any finite
list of nonzero real linear forms on \(\mathfrak f\) there is an eligible sequence with
\[
  |l(\operatorname{pr}_{\mathfrak f}t_j)|\longrightarrow\infty
                          \quad\text{for every listed }l .
  \tag{9.10}\label{eq:9.10}
\]
\end{lemma}
\begin{proof}
We extend the forms by zero on \(\mathfrak r\). It suffices to find
an eligible sequence on which a given form is unbounded, separately
for each form. Indeed, on adding a new sequence we can arrange that
all tests converge in the extended reals and the new test diverges
in modulus. For each index of the preceding sequence we go far enough
along the new one to dominate all previous values on the diverging
tests. On the bounded tests the previous divergences persist.
The multiplication rules of \S\ref{sec:9.3} give the claim by induction.

Suppose instead that \(l\) is bounded along every eligible sequence,
with no common bound assumed. It is then bounded along each sequence
for any \((o,v)\) with \(o\in O^\circ\). Otherwise we could multiply
an unbounded sequence by a correcting sequence over \(o^{-1}\).
Choosing the indices of the unbounded sequence last, we could
dominate even unbounded correcting values and obtain an unbounded
eligible sequence. If an eligible \(p_j\) has \(l(t_j)\to b'\ne0\),
we consider
\[
  p_j^N h p_j^{-N} h' p_j
\]
with the connectors of \eqref{eq:9.9}. At each fixed \(N\) the projected log limit and observation
are independent of \(N\) and the \(l\)-limit is \((2N+1)b'\) plus a fixed constant, since
\(l\iota=l\). A diagonal choice as \(N\to\infty\) approximates all
these limits within \(1/N\), retaining convergence of the endpoints
and divergence of the gaps. After squaring, the fixed limiting
observation can be corrected to the identity by a sequence with
bounded \(l\)-values, as just proved. This contradicts boundedness
on eligible sequences. Hence \(l(t_j)\to0\) on each of them.

For \(o\in O^\circ\) multiply any realizing sequence with finite projected log by a fixed one over
\(o^{-1}\) with converging \(l\)-values. The sum must tend to zero, independently of the two
projected logs. Thus the \(l\)-limit exists and depends only on \(o\). It is an additive
homomorphism on \(O^\circ\), hence zero by perfectness. This last use does not require continuity of
the homomorphism. For connected semisimple groups the commutator subgroup contains an identity
neighborhood by the submersion argument of \eqref{eq:9.7} applied to ordinary commutators. Finally
insert any fixed connector \(h\) between two eligible sequences and square. The observation is
connected, so \(2l(t(h))=0\) for all connectors. Section~\ref{sec:2.3} contradicts \(l\ne0\). This
proves \eqref{eq:9.10}.
\end{proof}

\subsection{The compact centralizer}\label{sec:9.5}

So far we have left the compact entry of a connector unspecified.
Restoring it gives the group
\[
  J=M\times\mathfrak r\times O .
\]

A fixed multiplier will enter when we pass to lifted flags.
The next result allows this shift while keeping track of the
components that actually occur. It gives independent variation
in the identity component, with no such assertion about the finite
component classes.
\begin{proposition}[Shifted connectors]\label{prop:shift}
With the common ends and cells of \S\ref{sec:9.3}, for any fixed \(j_0\in J\) the closed semigroup generated by
\[
  j_0\,(m(h),s(h),u(h))
  \tag{9.11}\label{eq:9.11}
\]
over actual connectors is a group containing \(J^\circ\), with component group generated by the
indicated components. In particular it contains the component classes of the shift and of each
unshifted connector, by \(h=1\).
\end{proposition}
\begin{proof}
Let \(L_*\) be the closed semigroup of \eqref{eq:9.11}. It projects onto \(\mathfrak r\times O\) by
Proposition~\ref{prop:projected} and compactness of \(M\). As for \eqref{eq:9.3} its identity fiber is a compact group
and it is a group with proper projection. It has finitely many components, since its identity
component surjects onto the connected base component by Lie algebra surjectivity, and the kernel is
compact.

To retain rational dependence on a connector we pass from the
algebraic centralizer of the split torus of \(S\) to its algebraic
quotient \(\overline M\) by that torus. The centralizer is
algebraically connected by the torus centralizer theorem or the
complex root decomposition. The homomorphism \(M\to\overline M(\mathbb R)\) has finite kernel with
isomorphic Lie algebras by Cartan decomposition of the centralizer. The image of \(m(h)\) there is
rational in \(h\), by projecting the entire centralizer entry of the Gauss decomposition. Let
\(T_c\) be the compact simple product in \(T\). The projection of \(L_*\) to \(M\times T_c\) has
compact closure with full Lie algebra. Indeed in \(\overline M\) and the compact adjoint factors the
images of \eqref{eq:9.11} are algebraically dense by rationality, algebraic density of the connector
domain and independence on pure ordinary middle elements of the ambient product. Fixed shifts
preserve density. A compact matrix subgroup is real algebraic. To see this, separate it from any
distinct left coset by uniformly approximating the function zero on the subgroup and one on that
coset by a polynomial on their compact union, and then average the polynomial over right
multiplication by the subgroup. Subtract its value at identity. This gives a separating polynomial
equation.

The projection of \(\operatorname{Lie}L_*\) into \(\mathfrak m\oplus\mathfrak t_c\) is an ideal
there, by conjugation and density in the preceding closure. It contains the derived compact algebra.
Omitting a simple ideal would give zero Lie projection to the corresponding compact adjoint factor,
hence finite group image by finiteness of components, contradicting the full Lie algebra of the
closure. Each noncompact simple algebra of the base occurs purely in \(\operatorname{Lie} L_*\),
since a simple lift by Levi decomposition has zero homomorphism to any compact or vector algebra.
After subtraction of these pure parts, brackets discard the vector
and central coordinates, giving the pure derived compact algebra
as well.

It remains to include the central directions of \(\mathfrak m\). Write \(K\subset M\) for the kernel
over the base. If its Lie algebra lacks any of those directions, its compact image in the algebraic
torus \(\overline M/[\overline M,\overline M]\) has smaller dimension. That image is algebraic by
the compact argument above. There is a nonzero character of the complexified torus trivial on it, by
the integer characters of a torus and a power for finite components. Its pullback \(\chi\) to \(M\)
has nonzero differential and unit modulus, and is trivial on \(K\). On \(L_*\) it therefore factors
continuously through the base, using properness. It is trivial on connected semisimple factors by
perfectness and a fixed power kills the character of the finite components of \(O\). On \(\mathfrak
r\) the resulting character is the exponential of \(i\) times a real linear functional \(l\).
Evaluating on \eqref{eq:9.11} and dividing by the identity-connector value gives
\[
  \chi(m(h))^d=\exp(i l(s(h)))
\]
for a fixed \(d\ge1\). The left side is rational by construction. The circle assertion of Lemma~\ref{lem:log} forces it to
be identically one on the cell, impossible on pure ordinary middle elements by the nonzero
differential. This proves the full identity-component assertion. Finite components give exactly the
indicated subgroup by multiplication and closure.
\end{proof}

\section{Lifted flags and finite lists of group elements}\label{ch:10}

A return in the flag variety need not give a return on \(U/B\).
As the Heisenberg example below shows, even an element fixing the
origin can shear a neutral coordinate. We shall lift the flags so
that opposite lifts determine two families of points with a common
neutral parameter. For pairs of lifts in a compact subset of the
opposite-pair locus in fixed charts, a bounded parameter gives a
uniformly bounded point of intersection. To control that parameter
along long words we need several choices of contracting elements with different
translations. The decomposition \eqref{eq:10.1} used here will be
verified for the action on the smaller orbit in \S\ref{sec:12.1}.

The semisimple projection satisfies the hypotheses of Chapter~\ref{ch:9},
with \(P\times S\ne1\). We suppose that \(\Gamma\) is algebraically dense in
\[
  G=U\rtimes(P\times S\times T)
\]
acting on \(X=U/B\) as in \S\ref{sec:1.4}. Here \(U\) is unipotent
and the Levi factor \(P\times S\times T\) normalizes \(B\). We assume
in addition that the tangent space admits a decomposition compatible
with its layers,
\[
  V=V_{S,T}\ \oplus\ \bigoplus_{i\in P} W_i\otimes_{\mathbb K_i}L_i,
  \tag{10.1}\label{eq:10.1}
\]
where \(P\) acts trivially on \(V_{S,T}\) and \(P\times S\) acts trivially on \(L_i\). The latter
are \(T\)-modules over \(\mathbb K_i\), with complex tensor products read as real spaces, allowing
\(L_i=0\). There is no further restriction on \(V_{S,T}\). We keep
all coordinates of the semisimple projection, even those acting trivially.

\subsection{Two opposite cylinders}\label{sec:10.1}

In the frames of \S\ref{sec:9.3} we apply Lemma~\ref{lem:walls}
to all nonzero restrictions to \(\mathfrak f\) of the weights of
\(V,\mathfrak u\) and the roots of \(S\). Along a subsequence
the signs are fixed. Since the projected \(\mathfrak r\)-values stay
bounded, a sufficiently late \(\mathfrak f\)-projection of \(t\)
belongs to the open negative chamber with these signs.
In each \(P_i\) there is a split scalar acting by \(s,1,s^{-1}\) on
\(E_i,M_i,F_i\), \(s>0\), by \S\ref{sec:8.5}. The chosen negative
element on \(S\) and generic positive scalar logarithms in \(P\)
together define a grading \(H_c\). Thus a weight
vanishes on \(H_c\) in these finite lists exactly if it vanishes on the space \(\mathfrak e\)
spanned by \(\mathfrak f\) and the separate scalar directions. For mixed weights this uses avoidance
of finitely many affine hyperplanes in the scalar parameters. An
absent group contributes the zero space.

The signs \(+,0,-\) refer to the strictly positive, zero and strictly
negative weights of \(H_c\). In
\(\mathfrak u\) these give subalgebras with groups \(U_+,U_0,U_-\). In \(P\times S\times T\) write
\(N_+,L_0,N_-\) for the strict unipotents and common Levi. These signs are for the grading, so the
\(S\)-part of \(N_+\) is \(N_S^-\) in the root convention of Chapter~\ref{ch:9}. The forward and
reverse base flags are
\[
  (E,Q_S),\qquad(F,P_S),
\]
with parabolics \(L_0 N_+\) and \(L_0 N_-\), respectively.

There is a representative \(w\) interchanging these bases, taking \(H_c\) to \(-H_c\), acting on
\(S\) by a compact representative of \(b\), and fixing all \(M_i\)
pointwise. To see why the last requirement is compatible with the
component conditions, consider first a real orthogonal factor. A
common Levi element has blocks \(A,U',A^{-t}\), and in the ambient
identity group the time sign of \(U'\) on \(M_i\) equals
\(\operatorname{sign}\det A\). Indeed we may project to the positive
space of the paired sums and the remaining positive line. The first
determinant sign is that of \(A+A^{-t}\), equal to that of \(A\) since \(I+(A^t A)^{-1}\) is
positive definite. Connectedness preserves the full positive orientation. Conversely in determinant
one the positive orientation specifies the component, by the orthogonal Cartan decomposition. We can
interchange the paired planes fixing \(M_i\) since \(k_i\) is even. The common Levi realizes both
residual components. In split \(G_2\) its short-root algebra gives the entire connected residual
action by \S\ref{sec:3.3}. The long simple coroot at \(-1\) acts negatively on the highest plane
wedge and belongs to the identity group by the root \(\mathrm{SL}_2\). This gives the other
component. A longest representative interchanges the planes and has determinant one on \(M_i\), by
comparison with the ambient interchange. Cancel its residual action by the common Levi. For complex
groups there is only the connected residual group and the same determinant argument applies.

In the coordinates of \eqref{eq:1.4}, let the forward cylinder \(C_+\) be the sum of nonnegative
weight spaces, and \(C_-\) the sum of nonpositive ones. Each has projection \(\pi_\pm\) discarding
its strict coordinates to the common space
\[
  Y=X^{\mathfrak e}=V_{S,T}^{\mathfrak f}\ \oplus\ \bigoplus_{i\in P} M_i\otimes_{\mathbb K_i} L_i .
  \tag{10.2}\label{eq:10.2}
\]
The projected point, which we call a \emph{label}, records where
the fiber of \(\pi_\pm\) meets the common neutral space. Let
\(\mathcal N\) denote the effective image of \(U_0\) on \(Y\) and
\(\mathcal D=\mathcal N_{\mathrm{ab}}\) its abelianization, a real vector space. The kernel
is algebraic by polynomiality, so \(\mathcal N\) is again simply connected unipotent. The common
Levi acts on \(Y\), and by conjugation on \(\mathcal N\), through
\[
  \widehat J=M\times\mathfrak r\times
                         \mathcal R\times T .
  \tag{10.3}\label{eq:10.3}
\]
The full split log on \(S\) is taken modulo \(\mathfrak f\). The discarded ordinary coordinates act
trivially on \(Y\), hence on the effective group. All entries of \eqref{eq:10.3} lift to the common
Levi by the preceding component calculation. Also \(w\) preserves \(\mathfrak e\), so it normalizes
\(\mathcal N\) on \(Y\).

\begin{remark}[Why a label must descend]
In the Heisenberg algebra take \([X,Y']=Z\) with weights \(1,-1,0\) and
stabilizer \(\exp(\mathbb RY')\). Represent the cosets by
\(\exp(xX+zZ)\). Moving \(\exp(tY')\) through this representative to the
right gives \((x,z)\mapsto(x,z-tx)\). The stabilizer fixes the origin,
yet the new neutral coordinate depends on \(x\). We must require a single
map of labels on the entire cylinder.
\end{remark}

\subsection{Lifts and transfer of labels}\label{sec:10.2}

The shear in the example explains why we impose a condition on
every point of a cylinder. Let \(H_+\subset U\) consist of the
elements preserving \(C_+\) and inducing a member of \(\mathcal N\)
on the labels. Thus \(\pi_+ g x=n\pi_+ x\) for all \(x\in C_+\)
with one \(n\in\mathcal N\). To see that this is an algebraic
subgroup, include \(n\) as an extra variable. The polynomial
coefficient equations on \(C_+\), also for the inverse, define an
algebraic subgroup of \(U\times\mathcal N\) whose projection is
injective by effectiveness, hence an
isomorphism to its algebraic image by exponential coordinates. Thus the induced unipotent entry is
algebraic. Define \(H_-\) in the same way.

The parabolic \(L_0N_+\) preserves \(C_+\) and acts on its labels through its Levi, since the strict
ordinary roots raise the grading. It normalizes \(H_+\). Also \(U_+\subset H_+\) with trivial label
action, and \(U_0\subset H_+\) with its stated action. Indeed if a field in \(\mathfrak u\) has
weight \(\nu\), each of its polynomial terms in \eqref{eq:1.4} has output weight equal to \(\nu\)
plus the sum of its input weights. On nonnegative inputs a strictly positive field has only positive
outputs, and a neutral field has neutral outputs depending only on
neutral inputs. The assertions follow by integration of these fields,
and reversing signs gives the reverse assertions.

A forward lift records an ordinary base flag and a translated cylinder with its projection up to
these unipotent changes of labels. Its space is the quotient of \(G\)
by \(H_+\rtimes (L_0 N_+)\). The analogous quotient with signs
reversed parametrizes reverse lifts. Denote the two reference
points by \(\mathbf E,\mathbf F\), recording also the \(S\)-flags.
At a forward lift \(e\) above the ordinary cell opposite the reverse
base we choose a section
\[
  s_e=n u,\qquad n\in N_-,\quad u\in U_- .
  \tag{10.4}\label{eq:10.4}
\]
Here \(n\) is the ordinary unipotent cell frame. For \(U/H_+\)
we use the lower central coordinates of \S\ref{sec:1.4} with
\(L_0\)-invariant complementary lifts. Since \(H_+\) contains
\(U_0,U_+\), these lifts can be taken in the negative part. The
coordinates are polynomial in the fiber and the operations rational
in the ordinary charts. The section fixes \(\mathbf F\) and acts trivially on
its labels. For a reverse lift \(f\) use \(s_f\in N_+ U_+\). In a section the cylinder at \(e\) is
\(s_e C_+\) with label \(\pi_+ s_e^{-1} x\), and likewise at \(f\).

\begin{lemma}[Intersection of opposite cylinders]\label{lem:intersection}
For lifts with opposite bases the intersection of their cylinders is
parametrized by either label. On compact sets of such pairs in the section
charts, bounded labels give bounded points and the transfer is smooth.
\end{lemma}
\begin{proof}
For the reference lifts the assertion about the intersection is
just \(C_+\cap C_-=Y\). Every pair of lifts with opposite ordinary
bases lies in this same orbit. Indeed, after matching the bases,
a radical move matches the forward lift. In the reference frame
\(U_+\) fixes that lift and can match the reverse one by
\eqref{eq:10.4} with signs reversed. The intersection is therefore
parametrized bijectively by either label. Local smooth
common frames show that bounded labels give bounded points on
compact subsets of opposite pairs in fixed charts.

Let \(\tau(f,e)\) be the transfer from the forward label to the
reverse one. In the sections it belongs to \(\mathcal N\rtimes\widehat J\).
Indeed the changes from a common frame to the two sections belong
to the respective stabilizers and act by their unipotent and ordinary
label entries. Different common frames give the same transfer even with
redundant ordinary coordinates retained, since the simultaneous stabilizer has the same Levi entry
and the same action on \(Y\) at both ends. Local common frames can be chosen by opposite-cell
elimination followed by triangular radical solutions, giving smooth dependence. In particular
\[
  \tau(\mathbf F,e)=1,\qquad
              \tau(f,\mathbf E)=1
  \tag{10.5}\label{eq:10.5}
\]
by the section property.
\end{proof}

For \(g\in G\) let \(A(g,e)\) be its induced label map from \(e\) to \(ge\) in these frames, reading
the stabilizer element \(s_{ge}^{-1} g s_e\), and similarly for reverse lifts. It satisfies the
cocycle law. Write
\[
  m_G(g)=A(g,\mathbf E)=A(g,g^{-1}\mathbf F),\qquad
            A(g,e)=m_G(g)\,\tau(g^{-1}\mathbf F,e)
  \tag{10.6}\label{eq:10.6}
\]
on the relevant cells. These identities follow by equivariance and \eqref{eq:10.5}, first at
\(\mathbf E\) and then at \(e\). Write \(m_G(g)=n(g)o(g)\) in \(\mathcal N\rtimes\widehat J\) and
let \(z(g)\in\mathcal D\) be the image of \(n(g)\). The ordinary entry \(o(g)\) is the Levi
coordinate of \(N_- L_0 N_+\) projected to \eqref{eq:10.3}, exactly \((m(g_S),s(g_S),u(g))\) in the
notation of Chapter~\ref{ch:9}. The radical entry \(n(g)\) and the action matrix of
\(o(g)\) on \(\mathcal D\) are rational in \(g\) on the cell. Before
we separate the logarithms, the Levi coordinate and its action on the
effective quotient are algebraic there. After the cell factorization
in \(P\times S\times T\), the radical section and stabilizer entry
require only polynomial operations. On \(U_0\), \(n(g)\) is the effective image, and on \(L_0\)
it is the identity.

\subsection{A sequence contracting the two charts}\label{sec:10.3}

When we extend a word on the left, its forward endpoint moves under
the new letter, while the new inverse acts first at the reverse end.
We shall need contraction in both charts. The derivatives on the
fibers are triangular, so it is useful first to record how a bound
on their diagonal products controls the full derivative.
\begin{lemma}[Products preserving a filtration]\label{lem:interval}
Consider linear maps preserving a filtration with \(h+1\) graded pieces,
in fixed splittings. Suppose all one-step off-diagonal blocks are uniformly
bounded and each diagonal product on every interval of length \(t\) has
norm at most \(K\lambda^t\), with \(K\ge1,\ \lambda\ge\lambda_*>0\).
Then all products on such intervals have norm at most
\(C(1+t)^h\lambda^t\), uniformly also on finite histories.
\end{lemma}
\begin{proof}
A block summand changes degree strictly at most \(h\) times. There
are \(O((1+t)^h)\) possibilities for its successive degrees and
the \(a\le h\) change times. The intervening diagonal intervals
contribute at most \(K^{a+1}\lambda^{t-a}\). The remaining \(a\)
blocks and the missing powers of \(\lambda\) cost a fixed factor.
\end{proof}

\begin{proposition}[Contraction of both lift charts]\label{prop:charts}
Under the hypotheses of this chapter, including \eqref{eq:10.1}, after a fixed conjugation there is a sequence \(w_j\in\Gamma\) with
\[
  \begin{array}{ll}
      w_j e\longrightarrow\mathbf E &
                      \text{on the entire forward chart of \eqref{eq:10.4}},\\
      w_j^{-1} f\longrightarrow\mathbf F &
                      \text{on the entire reverse chart},\\
      o(w_j)\longrightarrow o_0 &\text{in }\widehat J .
  \end{array}
  \tag{10.7}\label{eq:10.7}
\]
The first two convergences are smooth on compact subsets. The reference ordinary bases remain in the
joint partial limit set. In the new frames the conclusion of Proposition~\ref{prop:shift} holds for the semigroup
of shifted connectors, with the actual components of the connectors and shift there.
\end{proposition}

Contraction in the ordinary flag variety leaves the vertical
directions to be estimated. We can read these directions from
the infinitesimal action on the cylinder. A nonzero vertical class
must either move a point out of the cylinder or change its neutral
coordinate in a way that depends on a strict coordinate.
\begin{lemma}[Vertical contraction]\label{lem:vertical}
Let \(l\) belong to the common Levi of \S\ref{sec:10.1} and suppose
\(\kappa=\max(\|l|_{V_-}\|,\|l^{-1}|_{V_+}\|)\le1\).
In the induced norms below, \eqref{eq:10.9} holds on both vertical
quotients and their successive layers.
\end{lemma}
\begin{proof}
In the coordinates \eqref{eq:10.4} on the fiber \(U/H_+\), the action on each lower central layer is
affine in that layer, with linear part the action of the ordinary parabolic from the input to output
ordinary frames. This follows from the same triangular solution as \eqref{eq:1.4}, since every
commutator with a radical translation increases the level. The other terms are polynomials in
earlier layers, smooth on the ordinary charts.

In the coordinates of \eqref{eq:1.4} write \(V=V_+\oplus Y\oplus V_-\)
for the decomposition by \(H_c\) in \S\ref{sec:10.1}. Polynomiality
and finite dimension give a common bound \(b\) for the degrees of
the infinitesimal fields of \(\mathfrak u\) on \(X\). For \(i,j\ge0\)
let \(D_{ij}=\operatorname{Sym}^i(V_+^*)\otimes\operatorname{Sym}^j(Y^*)\).
There is a common-Levi-equivariant linear injection
\[
  \mathfrak u/\mathfrak h_+\ \longrightarrow\ \bigoplus_{i+j\le b} V_-\otimes D_{ij}
               \ \oplus\ \bigoplus_{\substack{i+j\le b\\ i\ge1}} Y\otimes D_{ij} .
  \tag{10.8}\label{eq:10.8}
\]
Here \(\mathfrak h_+=\operatorname{Lie}H_+\). Interchanging the signs gives the reverse injection.

In fact every class is represented in \(\mathfrak u_-\), since \(\mathfrak h_+\) contains the
nonnegative part. Restriction of its vector field to the nonnegative
cylinder gives the negative and zero output coefficients in the
display. For a strictly negative field, the zero output on \(Y\) vanishes by the
grading, so the neutral terms require \(i\ge1\). The kernel on \(\mathfrak u_-\) is exactly
\(\mathfrak u_-\cap\mathfrak h_+\). Indeed a field in this intersection is tangent to the cylinder
and its neutral output depends only on \(Y\), so vanishes by its value on \(Y\). Conversely if these
coefficients vanish, the field is tangent to the cylinder and has zero label velocity there. Its
flow therefore preserves the cylinder with identity action on labels. This follows from uniqueness
of flow solutions, using closedness of the cylinder and completeness of the ambient flow. The
construction is equivariant since the common Levi preserves the three subspaces and acts linearly on
the coordinates.

We give the symmetric tensors the metrics induced from Euclidean
tensor powers and take the orthogonal sum in \eqref{eq:10.8}. Put
\(M_*=\max(1,\|l|_Y\|,\|l^{-1}|_Y\|)\). Then
\[
  \big\|\operatorname{Ad}(l)|_{\mathfrak u/\mathfrak h_+}\big\|,
  \quad\big\|\operatorname{Ad}(l^{-1})|_{\mathfrak u/\mathfrak h_-}\big\|
                         \ \le\ \kappa M_*^{b+1}.
  \tag{10.9}\label{eq:10.9}
\]
Every negative output term uses the contracting output factor. Every neutral output term uses at
least one contracting dual input factor. The same estimates hold on invariant subquotients with the
induced norms, including the successive vertical layers. Changing any of these fixed norms costs a
constant.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:charts}]
The sequence \(a_j\) of \S\ref{sec:9.4} used to choose \(H_c\)
has limiting observation the identity and \(\mathfrak r\)-limit
\(v\). When \(S=1\) the sequence comes from \eqref{eq:8.2}.
To adjust the coordinates in \(\mathfrak r\times\mathcal R^\circ\times T\)
we insert a fixed connector from the two cells of \S\ref{sec:9.3}
between two copies of \(a_j\). For \(a_j h a_j\) the projected
logarithms tend to \(2v+s(h)\) and the other two entries to \(u(h)\).
Thus \eqref{eq:9.5} permits corrections to arbitrary accuracy without
any control on the compact \(M\).

We spell out the uniformity on compact parts of ordinary charts. In \(P\) the outer factors in
\eqref{eq:8.1} tend to identity and the inverse fast matrices tend to zero by transverse
composition. In \(S\) we have \eqref{eq:9.4}, with all simple negative gaps diverging. For the
ordinary forward input \(n\) of \eqref{eq:10.4} refactor the right outer factor times \(n\) into
\(N_- L_0 N_+\). Its additional Levi and strict right term tend smoothly to identity uniformly on
these compacta. Its bounded strict left term contracts to identity on moving past the main Levi. In
\(S\) this follows from the unipotent root coordinates. On the orthogonal spaces the conjugation on
the lower unipotent in \eqref{eq:8.1} sends \(X,Z\) to \(U' X A^{-1}, A^{-t}Z A^{-1}\) for diagonal
blocks \(A,U',A^{-t}\), with bounded \(U'\). This proves smooth contraction on ordinary bases and
convergence of the ordinary corrections there, with the same statements for reverse inputs under the
inverse. The reverse main Levi is inverse in the reverse factorization. On each vertical layer the
Levi action just estimated is multiplied on the right by a bounded parabolic action from the
refactorization.

For each fixed finite list of corrections, \(\kappa\to0\) in \eqref{eq:10.9}
and \(M_*\) stays bounded. On \(V_{S,T}\) this follows from \eqref{eq:9.10}
for every nonzero \(\mathfrak f\)-restriction, since the two end contributions have the same sign
and the connector is fixed. Neutral values are bounded. On the orthogonal blocks it follows from the
inverse fast norms tending to zero, the paired inverse transpose on the other side and bounded residual and \(T\) actions with bounded inverses, by \eqref{eq:10.1}. The simple \(S\)-logs are all negative with arbitrarily large
absolute values, and the inverse fast norms are arbitrarily small also in the frame changes between
ordinary inputs and outputs.
Thus Lemma~\ref{lem:vertical} applies without comparing rates in different factors.

It remains to keep the product of the projected Levi coordinates
in a compact set. Fix small closed balls in the flag charts about the
reference flags so that every pair in their product is opposite. Consider
a compact identity neighborhood in
\(\mathfrak r\times\mathcal R^\circ\times T\) together with its right
translates by the finitely many fixed sign representatives in
\(\mathcal R\), allowing all of \(M\). For each point in this union
a connected left correction brings the noncompact coordinates to
the interior at the component representative. Compactness supplies
finitely many approximate corrections with a positive open margin.
We fix these before choosing the final large indices above. The
corrections then work uniformly for every forward flag in the chosen
ball, keeping the projected cocycle products at \(\mathbf E\) inside
the union.

For this finite list of actual letters we can require that the
balls in the flag charts map into their interiors with derivative norm less
than \(1/2\) and that each vertical diagonal layer map have norm
less than \(1/2\), both forwards and for inverses in the reverse
direction. Once the letters are fixed, compact vertical balls about
zero with nonempty interior can be chosen successively by layer
so that both boxes are invariant in the corresponding directions.
Indeed, the translations and earlier-layer terms are bounded on
the balls already chosen. For either
chart the derivative matrices are triangular with bounded off-diagonal blocks.
By Lemma~\ref{lem:interval} with \(\lambda=1/2\) the derivatives of words of
length \(d\) decay exponentially on these boxes, as do their image diameters.

With these choices the left-growing words \(W_d=g_d\cdots g_1\)
have \(o(W_d)\) in a compact set. Along a subsequence,
\[
  W_d\mathbf E\to e_\infty,\qquad W_d^{-1}\mathbf F\to f_\infty,
                  \qquad o(W_d)\text{ convergent}.
\]
The lifts are opposite. Their base flags belong to the joint limit set
by \S\ref{sec:9.3} and invariance. These flags determine the limits
of the two outer factors of the semisimple projection of \(W_d\).
In the middle, the inverse fast norms decay geometrically and the
simple \(S\)-logs go to minus infinity. Indeed the Levi coordinate is
the product of the Levi changes in the successive forward flag frames,
since the strict right radical is normal in the parabolic. The inverse fast
norms at each step may be taken less than \(1/2\) and all the simple \(S\)-logs less than \(-1\). In
particular the highest-line maps of the base flags, normalized in each factor, converge
projectively to rank-one maps with image and opposite kernel flags those of \(e_\infty,f_\infty\).
This follows in the plane wedge for \(P\) and in the strictly
dominant model of \S\ref{sec:2.1} for \(S\) from convergence of
the outside factors. The same holds in reverse.

\subsubsection*{From the contracting boxes to the full charts}

The bounds so far apply on boxes transported into themselves.
Later we must admit inputs moved by a fixed connector. The passage
to arbitrary compact subsets of the charts rests on a degree bound.
After clearing denominators it will suffice to know convergence on
a finite grid in the original boxes.

We conjugate by a common frame \(z\) carrying \(\mathbf E,\mathbf F\)
to \(e_\infty,f_\infty\). Since the balls in the flag charts were
small, we can take the semisimple projection of the frame near the identity
independently of its radical part.
In this frame the projective matrix limits have rank one in each required
model, with image and kernel flags the two reference flags. Let \(v\) be the leading vector for the
forward type and \(\ell\) its leading coefficient, \(\ell(v)=1\).
For the wedge of a complex plane both are defined over the complex
field. Denote the conjugated subsequence of \(W_d\) by \(w_j\).
Dividing the matrices in these models by \(\ell(w_j v)\), eventually nonzero, gives
\(T_j\to v\ell\). Thus as polynomials in opposite strict coordinates \(X\),
\[
  p_j(X)=\ell(T_j\exp X\,v)\ \longrightarrow\ 1
  \tag{10.10}\label{eq:10.10}
\]
coefficient by coefficient. The source coordinate vector has leading coefficient one.

To see the polynomial inverse on the cell directly, grade the strict algebra by giving external
simple roots degree one and internal ones degree zero. The opposite strict coordinates are
\(X=\sum_{i>0}X_{-i}\). In \(\exp X\,v\) the component at distance \(i\) below the top grade is
\(X_{-i}v\) plus a polynomial in the earlier coordinates, by the finite exponential sum. The linear
map \(X_{-i}\mapsto X_{-i}v\) is injective, since the line stabilizer has no strict negative
direction. Fixed linear left inverses therefore recover the
coordinates recursively, also in the presence of root multiplicities.
Applying this inverse to \(T_j\exp X\,v/p_j(X)\) gives ordinary target coordinates by polynomials
and only the indicated divisions.

To recover the radical coordinate, write \(w_j=a_j l_j\) with \(l_j\)
ordinary. For source section \(n u\) and ordinary output section
\(n'\), the radical coordinate is the projection to \(U/H_+\) of
\[
  \big((n')^{-1}a_j n'\big)
    \big((n')^{-1}l_j n\big)u\big((n')^{-1}l_j n\big)^{-1}.
\]
Indeed the last conjugation uses the parabolic element \((n')^{-1}l_j n\). On \(\mathfrak u\) this
action is the product of the three linear actions, with strict unipotents given by finite
exponentials. The projection is polynomial in exponential coordinates. There are no additional
variable denominators.

Consequently multiplying each coordinate by fixed powers of the finitely many denominators in
\eqref{eq:10.10}, using squared moduli in the complex case, gives real polynomials of some fixed
degree bound \(b'\). Let \(\mathscr G\) be a product grid with
\(b'+1\) distinct values in each chart coordinate. On every compact
\(K\) in the chart, for every fixed derivative order \(l\), eventually
\[
  \|w_j(\cdot)-\mathbf E\|_{C^l(K)}
            \le C(K,l,\mathscr G)\max_{x\in\mathscr G}
                                      \|w_jx-\mathbf E\|.
  \tag{10.11}\label{eq:10.11}
\]
Indeed tensor product Lagrange interpolation bounds the numerators
and their derivatives, and \eqref{eq:10.10} controls division on
\(K\) and the finite grid. The grid can be placed in any nonempty
open coordinate box of convergence. The original boxes supply such
a patch in the frame of the limiting pair, since all pairs of their
ordinary bases are opposite. This proves the extension, and the same
proof applies to inverses with the charts reversed.

To change frames, we refactor the converging outer terms of \(W_d\)
at the limiting pair. We check at the same time what happens to the old segments supplying
\eqref{eq:9.5}. For those segments both outer terms tend to identity.
In either case the fixed ordinary frame change is small. Factor the two
modified outer terms on the cell. Their Levi factors converge, and the
product to refactor is \(u_j l_j v_j\), with \(l_j\) the old middle,
\(u_j\in N_+\), \(v_j\in N_-\) in fixed compact sets. By the root estimates
and \eqref{eq:8.1}, \(l_j v_j l_j^{-1}\to1\). In the factorization of
\(u_j(l_j v_j l_j^{-1})\) the lower and middle terms therefore tend to
identity and the upper stays bounded. Moving that upper term through
\(l_j\) contracts it as well.

Thus the new middle is \(l_j\) multiplied on both sides by convergent
Levi factors in the identity component. On \(S\) this adds fixed split
logarithms up to vanishing error. On compact residual entries in \(P\)
it gives fixed left and right isometries up to vanishing error, and on
\(T\) at most a fixed conjugation. Radical frame changes have no ordinary
projection. This gives the middle convergence in \eqref{eq:10.7}.

The old segments need not have the new endpoints. Their transformed middle
data without \(M\) still fill the connected component in closure, since
the limiting changes carry it onto itself. For any shift a finite power
of the translated component gives the identity component. Adding the
actual other components gives the projected subgroup on the generated
components. Compactness of \(M\) lifts surjectivity to the projection of
the closed semigroup. The remainder of \S\ref{sec:9.5} applies unchanged,
since the rational and logarithm tests hold in every fixed frame.
\end{proof}

\subsection{Translation directions of a limiting semigroup}\label{sec:10.4}

Alternating steps \(1\) and \(2\) from zero keeps the walk within \(1/2\)
of \(3j/2\) at time \(j\). In the abelianization a ball in the convex
hull of translations plays the role of \([1,2]\). Its radius must stay
positive uniformly in the target, input and accuracy.

In the frames of \eqref{eq:10.7} let \(o_0=\lim_{j\to\infty}o(w_j)\).
Write \(J_1\subset\widehat J\) for the union of components generated by
the component of \(o_0\) and those of \(o(h)\) for \(h\in\Gamma\) in the cell. Let
\(C\) be the compact subgroup using precisely this component condition, with all such \(M\)-entries,
zero \(\mathfrak r\), identity on \(T\) and the fixed representatives
of the residual signs. In a complex residual the representative is the
identity. In a real residual the negative sign is represented by the
time-reversing involution \(J_i\) changing sign on the positive axis
and one negative axis. Omitting the generator \(o_0\) in this definition
gives \(C_0\subset C\). Both contain \(M^\circ\).
Here \(C_0\) records the connector components before the shift by
\(o_0\). The shift adds none. By \eqref{eq:10.7} the contracting
words \(w_j\) eventually lie in the connector cell and \(o(w_j)\)
in the open component of \(o_0\), so \(C_0=C\).

Let \(\rho\) be the action of \(J_1\) on \(\mathcal D\). Translations are written on the left.
We fix the target and chart compacta and the tolerances for target
approximation and \(C^1\) errors in both charts before choosing a single
finite family of letters that works uniformly for all targets and inputs.

\begin{samepage}
\begin{proposition}[Finite lists with a common ball]\label{prop:lists}
Under the hypotheses of Proposition~\ref{prop:charts}, in its new frames fix
any compact set of targets in \(J_1\), a desired small accuracy and compact parts of the forward and
reverse lift charts, including small closed boxes about the two reference lifts. There is a finite
family of letters \(g\in\Gamma\) such that

\begin{itemize}
\item on the specified compacta the forward maps and the reverse maps of the inverses are
arbitrarily close to the respective constants in \eqref{eq:10.7}, also in first derivatives,
\item for every target and every current input \(e\) in the forward box there is a sublist with
ordinary parts of \(A(g,e)\) within the accuracy of the target in \(J_1\),
\item after a \textbf{single} invertible linear change on \(\mathcal D\) commuting with
\(\rho(J_1)\), the abelian translations of this sublist have bounded norms and their convex
hull contains a common ball of positive radius about a common, possibly nonzero, \(C\)-fixed vector. The upper norm
bound and lower radius bound can be fixed independently of all targets and accuracies.
\end{itemize}

\end{proposition}
\end{samepage}

\subsubsection*{Normalizing the abelian translations}

The translations of the contracting sequence may be unbounded. To
normalize them without changing the \(J_1\)-action, we first choose
a metric for which \(\mathscr A=\operatorname{span}\rho(J_1)\) is
a transpose-stable matrix algebra. We make the split weight spaces
for \(\mathfrak r\) orthogonal, use Cartan inner products on the
connected semisimple representations and average over \(C\). This
preserves the Cartan transpose rule since the residual representatives
normalize the compact and symmetric parts and commute with the other
noncompact groups. All components are represented in \(C\). Thus
transposition preserves the algebra. For an orthonormal basis \(A_1,\ldots,A_l\) of it in Frobenius
norm put
\[
  Q(z)=\sum_i A_i z z^t A_i^t .
\]
Each \(Q(z)\) commutes with \(\mathscr A\). Left multiplication by any orthogonal element of the
algebra just changes the orthonormal basis. Spectral projections of symmetric elements are
polynomials in them and their associated reflections are orthogonal elements. For skew elements use
their exponentials and differentiate. These two cases suffice.

Set \(z_j=z(w_j)\) and \(B_j=(I+Q(z_j))^{-1/2}\). These changes commute with \(\mathscr A\), have
norm at most one and satisfy
\[
  B_j^2+Q(B_j z_j)=I .
\]
Thus \(B_j z_j\) is bounded, since \(I\in\mathscr A\). On a subsequence
\[
  B_j\to B,\qquad B_j z_j\to v,\qquad
         B\mathcal D+\mathscr A v=\mathcal D ,
  \tag{10.12}\label{eq:10.12}
\]
the last assertion following from the limiting identity. The limit
\(B\) may be singular. The last equality tells us where to look
for directions lost by \(B\), namely among the translates of \(v\).
We therefore consider the semigroup \(\Sigma\) in
\(\mathcal D\rtimes J_1\) generated by
\[
  (v+\rho(o_0)B z(h),\ o_0 o(h))
  \tag{10.13}\label{eq:10.13}
\]
as \(h\) ranges over \(\Gamma\) in the cell. The projections \(o_0 o(h)\)
are the shifted connectors of \eqref{eq:9.11} with \(j_0=o_0\).
Proposition~\ref{prop:charts} lets us apply Proposition~\ref{prop:shift}
of \S\ref{sec:9.5} in these frames. The closure of the projection
is therefore a group containing \(\widehat J^\circ\) and meeting
precisely the components of \(J_1\). Hence it equals \(J_1\).

\subsubsection*{Unboundedness in every linear direction}

\begin{lemma}[Unbounded translations]\label{lem:unbounded}
For \(\Sigma\) of \eqref{eq:10.13} and any fixed compact identity neighborhood in
\(J_1\), each nonzero real linear functional \(\xi\) on \(\mathcal D\) has
unbounded \(|\xi(z)|\) on elements \((z,o)\in\Sigma\) above that neighborhood.
\end{lemma}
\begin{proof}
Suppose some nonzero functional is bounded over this neighborhood.
It is then bounded over every compact subset of \(J_1\). Indeed,
by density one of finitely many fixed right multipliers returns the
ordinary part to the neighborhood, with bounded translation cost on
the original compact set. Left multiplication by fixed words, followed
by density and closedness, makes the space of such functionals
invariant under the dual action. Passing to the quotient of
\(\mathcal D\) by its annihilator gives a nonzero space \(D'\), with
quotient map \(\pi\) and action \(\bar\rho\), on which all projected
translations are bounded over compact sets.

By density and boundedness the closure of this projected semigroup
meets every fiber over \(J_1\). Over the identity only zero occurs,
since multiples of a nonzero translation would be unbounded. Multiplying
by a lift of \(o^{-1}\) thus gives uniqueness over \(o\). Closedness and
boundedness over compact sets give a continuous crossed homomorphism
\(f\), so \(f(oo')=f(o)+\bar\rho(o) f(o')\). It has the form
\[
  f(o)=a-\bar\rho(o)a+L(s)
  \tag{10.14}\label{eq:10.14}
\]
with \(s\) the vector coordinate in \(\mathfrak r\) and \(L\) linear into the invariant space. To
see this, on the connected residual and \(T\)-groups use the first Whitehead lemma, applied after
differentiating the continuous homomorphism to the affine group. One proof is to complexify the
affine Lie algebra representation, restrict to a compact real form, integrate on the simply
connected compact semisimple group and average a fixed point, then complexify back and take the real
part. Connectedness gives the asserted coboundary there. After subtracting it, the values on \(C\)
are invariant under these normal semisimple groups, by the cocycle
equation. Averaging on \(C\) in this invariant space gives a second
coboundary. After subtracting it we are left on the commuting vector
factor with a cocycle in the common fixed subspace of those groups
and \(C\). On a nontrivial split weight space some element acts by a
scalar different from one. Comparing the two orders of addition with
this element shows that the cocycle there is a coboundary. On weight
zero it is additive and continuous, hence linear. This proves
\eqref{eq:10.14}.

On the generators \eqref{eq:10.13} each coordinate of \(L(s(h))\) is rational on the cell by
\eqref{eq:10.6}, lifting \(a\) to \(\mathcal D\) before applying the ordinary matrix and projecting
by \(\pi\). Thus the identity requires no invariance of the quotient under additional ambient
components. Section~\ref{sec:2.3} forces \(L=0\), since \(s(h)\) is the projection of the split log,
and the remaining equality extends rationally to all ambient
elements of the cell. Varying \(h\in U_0\) now gives \(\pi\rho(o_0)B=0\),
so \(\pi B=0\). By \S\ref{sec:10.1} a pure ordinary Levi element
realizes \(o_0^{-1}\). Evaluating there gives \(\pi v=0\), and
invariance gives \(\pi\mathscr A v=0\). This
contradicts \eqref{eq:10.12}, proving unboundedness.
\end{proof}

\subsection{A common ball with finite lists}\label{sec:10.5}

\begin{proof}[Proof of Proposition~\ref{prop:lists}]
Unbounded absolute values do not put zero in the interior of a convex hull.
We shall instead find a simplex of controlled shape and average its
center. A second linear change will keep the simplex from flattening
while making the translations of any fixed finite list negligible.

Assume first \(d'=\dim\mathcal D>0\). By density there are fixed
elements of \(\Sigma\) whose ordinary matrices \(R_1,\ldots,R_l\)
form a basis of \(\mathscr A\). Among translations \(z\) over the
fixed compact identity neighborhood with \(\|z\|\le R\), let \(h_R\)
be the minimum over unit functionals of the supremum of \(|\xi(z)|\).
Then \(h_R\) tends to infinity with \(R\). Indeed, for each desired
bound the strict tests of Lemma~\ref{lem:unbounded} give a finite
subcover of the unit sphere. Hence for large \(R\) the columns
\(R_i z\) span. Let \(F_R\) be a matrix of \(d'\) such columns
\(R_{i_j} z'_j\) with absolute determinant greater than half the
supremum. By Cramer's rule the coefficients of every \(R_i z\) in
this basis are at most two in absolute value.
Put
\[
  Q_R=\sum_{j=1}^{d'}Q(z'_j),\qquad B'_R=Q_R^{-1/2}.
\]
As before \(B'_R\) commutes with \(\mathscr A\). Write \(\alpha,\beta>0\) for
the smallest and largest singular values of the coefficient map
\(x\mapsto\sum x_iR_i\) into the Frobenius space \(\mathscr A\).
Write \(I=\sum\lambda_i R_i\) and \(\tau_0=\sum|\lambda_i|\). Then
\[
  \frac{\alpha}{2d'\sqrt l}\le \sigma_{\min}(B'_R F_R),\qquad
            \|B'_R F_R\|\le\beta,\qquad
              \|B'_R\|\le 2\beta\sqrt{d'}\,\tau_0/h_R .
  \tag{10.15}\label{eq:10.15}
\]
Indeed let \(G\) sum the outer products of all \(R_i z'_j\) with \(1\le i\le l,\ 1\le j\le d'\).
Comparing bases on the functionals \(A\mapsto \xi(A z'_j)\), then using the coefficient bounds from
Cramer's rule, gives the two pairs of quadratic form inequalities
\[
  \alpha^2 Q_R\le G\le\beta^2 Q_R,\qquad
       F_R F_R^t\le G\le 4l(d')^2 F_R F_R^t .
\]
The last factor uses \(l d'\) columns, each a combination of the chosen basis with coefficient
vector of norm at most \(2\sqrt{d'}\). This proves the first two estimates of \eqref{eq:10.15}. For
every candidate \(z\) in the construction we have \(|\xi(z)|\le 2\sqrt{d'}\,\tau_0\|\xi F_R\|\) by
expanding the identity. Thus \(\|F_R^{-1}\|\le 2\sqrt{d'}\,\tau_0/h_R\), giving the last estimate.

The standard simplex has a ball of radius \(1/(d'+\sqrt{d'})\) centered at the vector with all
entries equal to that radius. Each coordinate face and the remaining sum face are at this distance.
Thus the simplex on zero and the columns of \(B'_R F_R\) contains a ball
of radius
\[
  r_*=\frac{\alpha}
    {2d'\sqrt l\,(d'+\sqrt{d'})} .
  \tag{10.16}\label{eq:10.16}
\]
Its vertices have norms at most \(\beta\).

The Haar average of the matrices of \(C\) is a convex combination
of a fixed finite list of them, since the convex hull of a compact
set in finite dimension is compact by elimination of affine
dependences. The convex hull of the corresponding images of our
simplex contains a ball of the same radius about the averaged,
\(C\)-fixed center. Indeed we can average points with the same
displacement from the centers of the respective balls.

To approximate the columns, we multiply the elements giving \(z'_j\)
on the left by fixed elements of \(\Sigma\) with ordinary matrices
approximating \(\rho(c)R_{i_j}\) for the finitely many choices of
\(c,i_j\). A sufficiently small constant accuracy suffices. The added
translations become small under \(B'_R\), while \(B'_R z'_j\) are
bounded since the \(R_{i_j}\) belong to a fixed finite list of
invertible matrices commuting with the change. One fixed element
approximates the zero vertex. All ordinary projections remain in a
fixed compact set independent of \(R\).

By density and a finite cover of the compact product of current
values and targets, a finite list of right multipliers brings the
projections within the desired accuracy of any prescribed target
in the compact set. Their translation cost before \(B'_R\) is
bounded independently of \(R\). This is why we fix the multipliers
before choosing \(R\). In dimension zero density alone suffices
and the ball consists of a single point.

For a fixed word of generators \eqref{eq:10.13} with product \((z,o)\), take the actual word
\[
  w_j h_1 w_j h_2\cdots w_j h_b w_j .
  \tag{10.17}\label{eq:10.17}
\]
On compact parts of the forward chart its label maps in abelian coordinates, with \(B_j\) applied to
the translations, converge uniformly to
\[
  (z+\rho(o)v,\ o o_0).
  \tag{10.18}\label{eq:10.18}
\]
Indeed each \(w_j\) sends its inputs to \(\mathbf E\) in the limit. Every intervening connector acts
at inputs tending to \(\mathbf E\), with limiting image \(h_i\mathbf E\) in the forward cell. For
any of these compact input ranges the correction in \eqref{eq:10.6} for \(w_j\) tends uniformly to
identity by \eqref{eq:10.5} and \eqref{eq:10.7}. All ordinary parts are eventually in \(J_1\) by
this convergence and openness of components. Commutation with \(B_j\) therefore permits multiplying
the normalized semidirect coordinates. In them all terms stay bounded by \eqref{eq:10.12} and
\(\|B_j\|\le1\), so the limits multiply, giving \eqref{eq:10.18}. This explains why no smallness
estimate multiplied by the original possibly unbounded \(\|z_j\|\) is needed. Both smooth
contraction assertions for \eqref{eq:10.17} follow from \eqref{eq:10.7} and the fixed transverse
joins, including the inverse joins at \(h_i^{-1}\mathbf F\).

The terminal \(o_0\) in \eqref{eq:10.18} requires a right adjustment
of the targets, with accuracy sufficiently small on the compact set.
With the left approximations and finite right corrections fixed, we
can take \(R\) large enough to make their additive errors and
\(B'_R\rho(o)v\) arbitrarily small. One sufficiently late \(j\)
then works for all the finitely many words. The single invertible
change \(B'_R B_j\) commutes with \(\rho(J_1)\). For \(d'>0\)
we can arrange total vertex movement at most \(\min(1,r_*/2)\).
Since support functions change by at most the largest displacement, the lists
retain radius \(r_*/2\) about the same \(C\)-fixed center and norm bound
\(\beta+1\). In particular the additional conjugations in \S\ref{sec:11.4}
with \(\|\rho(\bar r_a^{-1})-I\|\le r_*/(4(\beta+1))\) leave radius
\(r_*/4\) in these coordinates, independently of the condition number
of the change.
\end{proof}

\section{A necessary weight condition for properness}\label{ch:11}

Chapter~\ref{ch:10} gives us choices of increments in an
abelianization. Their partial sums do not record the displacement
in the higher central layers. For a return it is enough to control
the relative motion of two products in the full unipotent group.
This leaves room for both products to travel far in the center.
Our aim is the convex relation \eqref{eq:11.9} for every reverse junction.
If it fails, two words can track a common motion, possibly with nonzero drift.
We first prove the tracking and fixed-point statements, then turn this motion
into a return on the actual orbit.

\pagebreak
\subsection{Tracking two products}\label{sec:11.1}

In \eqref{eq:11.2} the common power occurs on the right. Hence at
the indicated times the quotient of the two products in the order
\(U_{1,ln}U_{2,ln}^{-1}\) stays bounded. With a junction inserted
between them the common motion instead conjugates the junction.
This is the reason for the fixed point argument in the next section.

\begin{theorem}[Tracking with summable left errors]\label{thm:tracking}
Let \(N\) be a simply connected nilpotent Lie group. Let \(C\) be a compact group acting on it by
automorphisms, and \(d_\epsilon=\exp(\epsilon D_1)\) a one-parameter group of automorphisms. Use an
invariant Euclidean metric under \(C\) on \(D=N_{\mathrm{ab}}\). At each step suppose there are two
independent choices \(c_{a,j+1}\in N\), \(a=1,2\), from lists depending on the history, all in one
compact set. Each projected list in \(D\) has convex hull containing the \textbf{same} ball
\(B(v,\rho)\) of positive radius about \(v\in D^C\). Suppose in the semidirect product we have
\[
  U_{a,j+1}=\eta_{a,j+1} c_{a,j+1}d_\epsilon U_{a,j},\qquad
      \eta_{a,j+1}\in N,\quad \|\log\eta_{a,j+1}\|\le L_j,\qquad
                       \sum_{j\ge0}L_j<\infty .
  \tag{11.1}\label{eq:11.1}
\]
The errors may depend even on both current choices. The initial points are in a compact subset of
\(N\) and all bounds and the ball are uniform for small \(\epsilon\ge0\). Then there are \(l\ge1,\ A\in N^C\) and a compact \(K_1\subset N\) such that for all sufficiently small \(\epsilon\ge0\) one
can choose indefinitely with
\[
  U_{a,ln}=k_{a,n}g^n,\qquad k_{a,n}\in K_1,\qquad
              g=A d_\epsilon^l .
  \tag{11.2}\label{eq:11.2}
\]
\end{theorem}
\begin{proof}
For \(N=1\) the conclusion holds with \(A=1,l=1\). Otherwise we
first construct a path in the graded group. We want nearby starting
points to reach the same endpoint in the same time, with the
velocities still in the interior of the available ball.

\subsubsection*{A path in the graded group}

With a \(C\)-invariant splitting of the lower central layers of
\(\mathfrak n\) and exponential coordinates, let \(\delta_R\)
multiply layer \(i\) by \(R^i\). The graded algebra retains just the
degree \(i+j\) component of a bracket of layers \(i,j\). It is
generated by the first layer \(D\). The original group and the
simply connected graded group have the same coordinate space.
Scaling the inputs by \(\delta_R\) and the output by \(\delta_R^{-1}\)
makes the original polynomial law converge with all derivatives on
compact sets to the graded law. Indeed each bracket has only terms
of degree at least the sum of the input degrees, and all higher ones have coefficients with a factor
at most \(1/R\) in the scaled law. This also follows directly through the finite
Baker--Campbell--Hausdorff polynomial.

There is a finite path of successive left increments \(\exp(t x)\), with positive durations
and piecewise constant velocities \(x\in B(v,\rho/2)\subset D\), whose graded endpoint is a
submersion in the velocities. In fact the span of \(\operatorname{Ad}(p)D\) over the semigroup of
such products is the whole algebra. It contains \(D\) by continuity, is invariant under the
semigroup, and hence under brackets with the allowed velocities by differentiation. These velocities
span the first layer. A single finite word can have its successive
final segments supply that span. Indeed, working backwards from the
last end, we can extend the product on the right by an earlier
segment whenever the current span is insufficient. Some such extension
supplies an independent direction, since the invertible adjoint of
the current product carries the full span onto the whole space.

We insert short intervals just before the selected final segments.
In right-translated tangent coordinates the derivatives in their
velocities, divided by their lengths, tend to the chosen
\(\operatorname{Ad}(p)D\) maps as the lengths decrease to zero. Small fixed positive lengths give
the required surjectivity.

To make the endpoint \(A_*\) fixed by \(C\), we average one degree
at a time. Suppose the current endpoint has logarithm \(a=\sum a_i\)
fixed in degrees \(i<k\). The compact average of \(c a_k\) is a
finite convex combination \(\sum_b\lambda_b c_b a_k\), \(\lambda_b>0\).
We concatenate copies of the path acted on by \(c_b\), scaling the
durations in copy \(b\) by \(\lambda_b^{1/k}\). The invariant ball
still contains the velocities, and graded dilation gives endpoint
logarithm \(\sum_i\lambda_b^{i/k}c_b a_i\) for this copy.
Thus the degree \(k\) coordinate of the product log is the fixed average plus
brackets involving only fixed lower degrees. Lower degrees stay fixed as well. Varying one copy
still gives a submersion by dilation and fixed left and right
translations. Induction from \(k=1\) through the nilpotency class
gives the desired endpoint.

By the submersion theorem there is a small compact coordinate neighborhood \(E\) of identity, with
identity in its interior, such that for every \(y\in E\) we can vary the velocities continuously
with fixed durations to reach \(A_* y^{-1}\) in the graded group.
Shrinking the neighborhood keeps the velocities in a compact subset
of \(B(v,\rho)\). Thus the same left products starting at \(y\)
end at \(A_*\).

\subsubsection*{The finite block estimate}

At a large scale \(R\) we subdivide each path at mesh \(1/R\),
rounding each duration to an integral number of steps. Since the
durations were fixed, the length \(l=O(R)\) is the same for all
allowed starts. In the original group put \(K_1=\delta_R E,\ A=\delta_R A_*\).
Equivariance of the splitting gives \(A\in N^C\). At the start of
a block of \eqref{eq:11.2} we follow the two path variations assigned
separately to the scaled coordinates of \(k_{a,n}\).

Before the errors are included, the partial sums of projected increments
can follow the prescribed unscaled velocities with bounded discrepancy
on each block. The discrepancy starts at zero. Whenever it is nonzero,
the convex hull hypothesis supplies a next increment whose projection
minus the target velocity has inner product with the unit discrepancy
at most minus the fixed interior margin. Expanding the squared norm
shows that it decreases outside a fixed ball, since the increments
are bounded. These choices are independent for the two lists and
require no future information.

For one list let \(P\) denote the left product of the realized choices
in the block, including the errors but omitting the \(d_\epsilon\)'s.
For \(k\) the corresponding initial bounded factor we claim
\[
  \delta_R^{-1}(P k)=A_*+O(1/R)
  \tag{11.3}\label{eq:11.3}
\]
in coordinates, uniformly in starts and histories. To estimate the
effect of one scaled step from a coordinate \(p\) on a fixed compact
set, we write its endpoint as
\[
  p+\frac1R F(p)x_j+O(R^{-2}+L_j/R),
\]
where \(x_j\) is the projection of the chosen \(c\) and \(F(p)x\) is the infinitesimal field of left
multiplication by \(\exp(t x)\) in the graded law. Indeed the scaled log of a bounded increment has
first coordinate \(x_j/R\) and higher ones \(O(R^{-2})\), the derivative of the scaled law differs
from the graded one by \(O(1/R)\), and the error contributes at most \(O(L_j/R)\) by compact bounds.
The target path has the same estimate with the prescribed velocity \(v_j\) and no \(L_j\) term,
using the rounded durations, which affect its endpoint by \(O(1/R)\).

Up to the first exit from a larger compact neighborhood of all the
target paths, the sum of the step lengths is bounded, hence so is
the variation of \(F(p)\). For every partial sum, summation by parts bounds
\[
  \left\|\sum_j F(p_j)(x_j-v_j)\right\|
    \le \sup_b\left\|\sum_{j\le b}(x_j-v_j)\right\|
         \left(\sup_j\|F(p_j)\|+\sum_j\|F(p_{j+1})-F(p_j)\|\right)
\]
by a constant. Summing the recurrences, the position error is thus bounded by \(C/R\) plus \(C/R\)
times the sum of earlier position errors, by Lipschitz continuity and \(\sum L_j<\infty\). Iteration
for \(O(R)\) steps gives \(O(1/R)\), which prevents exit for large \(R\). This proves
\eqref{eq:11.3}.

By \eqref{eq:11.3} and convergence of scaled multiplication we can
now fix \(R\) so that \(K_1\) contains all initial points and all
\(P k A^{-1}\) lie in a compact subset of its interior. Restoring
the automorphisms, we see that the actual new bounded factor must be
\[
  k'=\left(\prod_{\text{later on left}}^{l}
              \eta c\,d_\epsilon\right) k\,d_\epsilon^{-l} A^{-1}.
  \tag{11.4}\label{eq:11.4}
\]
It belongs to \(N\). With the same inputs this is \(P k A^{-1}\) at zero displacement. All the
inputs range in fixed compact sets and \(l\) is fixed. Thus uniform continuity gives \(k'\in K_1\)
for every sufficiently small \(\epsilon\), irrespective of how the inputs were chosen on their
histories. This proves \eqref{eq:11.2} by induction. No continuity of the choices as functions of
\(\epsilon\) is required.
\end{proof}

\subsection{Fixed points in a bounded set}\label{sec:11.2}

When a junction intervenes, the common motion need not cancel.
We need a bounded point fixed by each conjugate of the junction.
The point is allowed to vary with the conjugate. In particular,
we need no common fixed point for the entire sequence.
\begin{lemma}[Bounded fixed points]\label{lem:fixed}
Suppose \(N\) acts on a space \(Y\) in ordered vector layers as in \eqref{eq:1.4}, polynomially with
identity on the linear diagonal. Suppose \(C,d_\epsilon\) act linearly, preserving the layers and
inducing the given automorphisms, and commute with each other. Suppose \(D_1\) is real
diagonalizable on \(Y,\operatorname{Lie}N\). Write \(Z=Y^C\), with \(Z_{<0},Z_0,Z_{\ge0}\) referring
to \(D_1\)-weights. If a linear map \(\theta\) fixes \(Z_{\ge0}\) pointwise, then for \(g=A
d_\epsilon^l\) as in \eqref{eq:11.2} and each fixed \(\epsilon>0\), the maps
\[
  g^n\theta g^{-n},\qquad n=0,1,2,\ldots,
  \tag{11.5}\label{eq:11.5}
\]
have fixed points in one bounded subset of \(Y\), which may depend on \(\epsilon\).
\end{lemma}
\begin{proof}
The subgroup \(N^C=\exp((\operatorname{Lie}N)^C)\) preserves \(Z\)
and is normalized by \(d_\epsilon\). The first step is to conjugate
the translation part into the zero-weight subgroup. More precisely,
we can write
\[
  g=k\,a_0 d_\epsilon^l\, k^{-1},
  \qquad k,a_0\in N^C,\qquad [a_0,d_\epsilon]=1 .
  \tag{11.6}\label{eq:11.6}
\]
On each successive lower central quotient of \(N^C\), the map
\(1-\operatorname{Ad}(d_\epsilon^l)\) is invertible on the nonzero
weights. A change in \(k\) at that level therefore eliminates those
weights. Diagonalizability gives equivariant lifts of the remaining
zero-weight terms into the zero space. Conjugation by \(N^C\) acts
trivially on the quotient and later changes do not affect earlier
equations. This proves \eqref{eq:11.6}.

The point \(z_n=a_0^{-n}0\) belongs to \(Z_0\) and is polynomial in \(n\). The action of \(a_0^n\)
is polynomial jointly in \(n\) and the inputs, also seen by summing the successive triangular
recurrences. There are \(u_n\in Z_{<0}\), polynomial in \(n\), with
\[
  y_n=k(z_n+u_n)\in Z_{\ge0}.
\]
Indeed we can make the negative output coordinates of \(k\) vanish
one layer at a time. The current negative variable has coefficient
the identity, and the earlier polynomials lie in the \(C\)-fixed
spaces on \(Z\). Thus \(\theta y_n=y_n\), while
\[
  g^n y_n=k a_0^n(z_n+d_\epsilon^{ln}u_n)\longrightarrow k0
\]
since \(d_\epsilon^{ln}u_n\) decays exponentially up to a polynomial and \(a_0^n z_n=0\). These are
the bounded fixed points of \eqref{eq:11.5}.
\end{proof}

\subsection{Joining two words}\label{sec:11.3}

We return to the frames of \eqref{eq:10.7} and assume that \(\Gamma\)
acts properly on \(X\). The finite families of Chapter~\ref{ch:10}
provide contraction in the forward chart and inverse contraction in
the reverse chart, with a common ball of abelian translations. To
join two words from these families, fix \emph{any} \(h\in\Gamma\)
with \(h\mathbf F\) and \(\mathbf F\) opposite in ordinary position,
meaning
\[
  hF\text{ opposite }F\text{ on }P,\qquad
   h_S\in N_S^+\,m_h A_S w_S N_S^+\text{ on }S ,
  \tag{11.7}\label{eq:11.7}
\]
where \(w_S\) is the chosen representative in \S\ref{sec:10.1} and \(m_h\in M\) is the compact entry
in this decomposition. Such \(h\) exist by algebraic density.

\begin{samepage}
Define \(\theta=\theta_h\) on \(Y\) by
\begin{itemize}
\item the fixed representatives of the time signs of \(D_F(h)\) from \eqref{eq:8.4} in the real
residuals, identity in the complex ones,
\item \(m_h w_S\) on \(S\) and identity on \(T\).
\end{itemize}
\end{samepage}

It normalizes \(\mathcal N\) and the ordinary group \eqref{eq:10.3} acting on \(Y\). It preserves
the layers, and together with \(C\) is contained in a compact linear group, by the compact
normalizer of the split torus on \(S\) and the fixed commuting residual involutions. On the split
space
\[
  \mathfrak r\oplus\mathfrak a_T
  \tag{11.8}\label{eq:11.8}
\]
with any real split Cartan part of \(T\), both \(\theta\) and \(C\) commute with the corresponding
action, since \(b\) fixes \(\mathfrak r\). This action is real split on \(Y\) and on
\(\operatorname{Lie}\mathcal N\), by its construction through the effective quotient.

Consider the weights of \(Y^{C_0}\) for which the junction moves
some vector in the corresponding weight space. If they were all
negative on one split direction, the junction would fix the nonnegative
part pointwise, as required to control its conjugates. We test equality
in \(Y\), so the junction need not preserve the fixed subspace.
\begin{theorem}[Necessary weight condition]\label{thm:weights}
In the frames of \eqref{eq:10.7} assume the action on \(X\) is proper and
let \(h\) be any element satisfying \eqref{eq:11.7}.
Let \(B_h\) be the finite set of weights of \eqref{eq:11.8} in \(Y^{C_0}\) on whose weight spaces
\(\theta_h\) is not pointwise identity. We do not assume that it preserves \(Y^{C_0}\). Then
\[
  0\in\operatorname{conv} B_h .
  \tag{11.9}\label{eq:11.9}
\]
The convex hull of an empty set is empty.
\end{theorem}
\begin{proof}
Suppose \eqref{eq:11.9} fails. Strict separation gives \(D_1\)
in \eqref{eq:11.8} strictly negative on \(B_h\), with \(D_1=0\)
sufficing for the empty set. Since \(C_0=C\) by \S\ref{sec:10.4},
\(\theta\) fixes the nonnegative part of \(Y^C\) for \(D_1\) pointwise. We shall
arrange \eqref{eq:11.2} with \(d=d_\epsilon=\exp(\epsilon D_1)\)
for a small positive \(\epsilon\). The grading defining the cylinders
is unchanged.

We first explain how a return of labels would contradict properness.
Consider two words \(W_{a,j}\), \(a=1,2\), starting at the identity
and growing on the left by letters of
\S\S\ref{sec:10.4}--\ref{sec:10.5}. Write
\[
  e_{a,j}=W_{a,j}\mathbf E,\quad f_{a,j}=W_{a,j}^{-1}\mathbf F,\quad
              m_{a,j}=m_G(W_{a,j}),\qquad q_{a,j}=o(W_{a,j}) .
\]
Around the two lifts we fix small compact coordinate boxes with all
pairs opposite. When needed, we identify reverse lifts with forward
lifts by sending \(g\mathbf F\) to \(g w^{-1}\mathbf E\). This
preserves the underlying cylinder and is well defined since \(w\)
interchanges the gradings and normalizes
the effective neutral group. The two chart types are opposite to each other and admit this
identification by \(w\). On the respective charts we require
contraction into the boxes with derivatives of norm less than \(1/2\).
We also require forward entrance and contraction on the \(h\)- and
\(h^{-1}\)-images of the reverse box after identification. By
\eqref{eq:11.7} and smallness of the boxes these are compact subsets
of the forward cell. Both requirements are allowed in
\eqref{eq:10.7} and \S\ref{sec:10.4}. The lifts \(e_{a,j},f_{a,j}\) stay in their respective boxes.
In particular
\[
  \|f_{a,j+1}-f_{a,j}\|=O(2^{-j}),
\]
since the new inverse first acts on \(\mathbf F\) in the reverse box and is followed by the earlier
inverse contractions.

We seek a point \(x_2\) in the cylinder of \(f_{2,j}\) such that
\(x_1=h x_2\) lies in that of \(f_{1,j}\). The junction relates
the labels from side 2 to side 1 by a map
\[
  H_j=n_j^h\,\theta q_j^h,\qquad n_j^h\in\mathcal N,
                        \quad q_j^h\in\widehat J^\circ .
  \tag{11.10}\label{eq:11.10}
\]
Every label on side 2 occurs. To see this and verify the factorization,
write \(h_j=s_{f_{1,j}}^{-1} h s_{f_{2,j}}\) in the two reverse sections.
Its semisimple projection stays in the cell of \eqref{eq:11.7}.
It factors smoothly as
\[
  h_j=p_-\, n\, l\, w\, p'_-,\qquad
  p_-,p'_-\in U_-\rtimes N_-,\quad n\in U_0,\quad l\in L_0 .
\]
Parabolic elimination in \(P\times S\times T\) gives the semisimple
projections of these factors. The radical factors are then determined
by lower central layers for
negative, zero and positive weights. The last strict part uses \(\operatorname{Ad}(l w)\mathfrak
u_-=\mathfrak u_+\). For any \(y\in Y\) the point \((p'_-)^{-1} y\) has reverse label \(y\) and
image with reverse label \(n l w y\). Restoring the sections gives the required points. At the
initial pair the residual middle is \(D_F(h)\), since \(w\) fixes \(M_i\) and the strict factors on
the reverse side induce identity there. The \(S\)-compact entry is \(m_h\).
Near this pair removal of \(m_h w_S\) from \(m'w_S\) gives
\(w_S^{-1}m_h^{-1}m'w_S\in M^\circ\). Split logs project to \(\mathfrak r\),
real residuals differ from their sign representatives by connected isometries,
and the complex residuals and \(T\) are connected. Thus \(q_j^h\) is connected
even if the junction component is absent from the connector group.
All factors in \eqref{eq:11.10} and their inverses stay in compact sets with
successive changes \(O(2^{-j})\) by smoothness on the reverse boxes.

By \eqref{eq:10.6} we have the following action on points and their labels
in the cylinder of \(\mathbf F\).
\[
 \begin{array}{ccc}
 W_{2,j}x_2 &\xrightarrow{\quad W_{1,j}hW_{2,j}^{-1}\quad}& W_{1,j}x_1\\
 \downarrow &&\downarrow\\
 y_2&\xrightarrow{\quad m_{1,j}H_jm_{2,j}^{-1}\quad}&y_1 .
 \end{array}
  \tag{11.11}\label{eq:11.11}
\]
In particular if this transformation carries some bounded labels to bounded labels at a sequence of
positive times, the corresponding points on both sides are bounded. Indeed \(W_{1,j}x_1\)
lies also in the cylinder of \(W_{1,j}h f_{2,j}\), and \(W_{2,j}x_2\)
in that of \(W_{2,j}h^{-1}f_{1,j}\). The entrance and contraction properties put these lifts in the forward
box, so Lemma~\ref{lem:intersection} gives the asserted bounds.

On the other hand, the projections of \(W_{1,j}hW_{2,j}^{-1}\) to
\(P\times S\times T\) escape every compact set. Indeed, since
\(P\times S\ne1\), the reverse box contains lifts of two distinct
base flags. The inverse contractions, followed by \(h\) and the forward
contractions, bring their images arbitrarily close. A limit of the
projected elements would identify the two flags. Thus the bounded
returns above would contradict properness.

\subsection{Uniform error estimates for the two products}\label{sec:11.4}

To complete the proof of Theorem~\ref{thm:weights} it remains to
realize the bounded returns in \eqref{eq:11.11}. We shall put the
two label products in the form required by Theorem~\ref{thm:tracking}.
Its error bound must hold for every possible history before we
choose either word by tracking.

To give the two products the same projected Levi coordinate, we set
\[
  \begin{array}{ll}
       r_{1,j}=q_{1,j}d^{-j},&
                      U_{1,j}=r_{1,j}^{-1}m_{1,j},\\
       r_{2,j}=q_{2,j}(q_j^h)^{-1}d^{-j},&
                      U_{2,j}=r_{2,j}^{-1}m_{2,j}H_j^{-1}\theta .
  \end{array}
  \tag{11.12}\label{eq:11.12}
\]
Each \(U_{a,j}\) projects to \(d^j\) in \(\widehat J\), so both products
start in \(\mathcal N\). Indeed \(\theta\) acts on \eqref{eq:10.3} by
the indicated conjugations on the residuals and \(M\) and fixes
\(\mathfrak r,T\) pointwise. Thus \(H_j^{-1}\theta\) projects to
\((q_j^h)^{-1}\) even with the coordinates acting trivially on \(Y\)
retained. We obtain
\[
  m_{1,j} H_j m_{2,j}^{-1}
          =r_{1,j} U_{1,j}\theta U_{2,j}^{-1} r_{2,j}^{-1}.
  \tag{11.13}\label{eq:11.13}
\]

With both words fixed through step \(j\), we drop the index \(2\),
writing \(m_j,q_j,r_j\) for \(m_{2,j},q_{2,j},r_{2,j}\).
The moving junction term
\(\widetilde H_j=\theta^{-1}H_j\) projects to \(p_j=q_j^h\), with step
ratio \(Q_j=p_jp_{j+1}^{-1}\).

If the next label maps \(A(g_a,e_{a,j})\) are \(n_a o_a\) acting
on the left of \(m_{a,j}\), the natural targets for \(o_a\) are
\(d r_{a,j}^{-1}\). To measure the discrepancy we write
\[
  \bar r_a=o_a r_{a,j} d^{-1},\qquad
          c_a=\bar r_a^{-1} n_a\bar r_a .
\]
The \(T\)-coordinate of \(p_j\) stays fixed. Both reverse sections in
\(s_{f_{1,j}}^{-1}h s_{f_{2,j}}\) have identity \(T\)-entry by
\eqref{eq:10.4} with signs reversed. So do the strict factors, \(w\) and
\(\theta\). Thus \((p_j)_T=h_T\) for every \(j\), and each difference
\(p_l p_i^{-1}\) lies in \(J_*=M\times\mathfrak r\times\mathcal R\),
which \(d\) centralizes. Hence
\[
 r_{1,j+1}=\bar r_1,\qquad
 r_{j+1}=\bar r_2 d^{j+1} Q_j d^{-j-1}=\bar r_2 Q_j .
 \tag{11.14}\label{eq:11.14}
\]
For every \(l\ge i\), since \(q_j=r_j d^j p_j\),
\[
 q_l q_i^{-1}=r_l(p_l p_i^{-1})d^{l-i}r_i^{-1}.
 \tag{11.15}\label{eq:11.15}
\]
This requires no commutation of \(h_T\) with \(d\).

We must bound the targets without knowing which letters will be
available. With \(h\), the boxes, entrance and contraction fixed, let
\(\mathfrak n=\operatorname{Lie}\mathcal N\). We first restrict to
an interval \(0\le\epsilon\le\epsilon_0\) so small that
\(\nu=\exp(\epsilon\max(\{0\}\cup\operatorname{spec}(D_1|_{\mathfrak n})))
\le\nu_0<2\), using the infinitesimal action. We fix a compact
identity neighborhood for the \(\bar r_a\).
By \eqref{eq:11.14} and \(r_{1,0}=1,\ r_0=p_0^{-1}\), all \(r_{a,j}\)
and their inverses then stay in one compact set determined before any letter
is chosen. The targets \(d r_{a,j}^{-1}\) depend only on the past and lie in
a compact subset of \(J_1\), since \(p_j,d\) lie in the identity
component and the letters have Levi coordinates in \(J_1\).

Proposition~\ref{prop:lists} now applies to this compact target set.
If \(z_a\) is the projection of \(n_a\), the projection of \(c_a\)
is \(\rho(\bar r_a^{-1})z_a\). The uniform perturbation bound at
the end of \S\ref{sec:10.5} allows us to specify the accuracy
before fixing the letters. The single change \(D=B'_R B_{j_0}\)
chosen there with \(j_0\) fixed commutes with these matrices and with \(C\). If \(v_*\) is the
common center in the normalized coordinates, the inverse image of the
ball of radius \(r_*/4\) contains the ball about \(D^{-1}v_*\) of radius
\(r_*/(4\|D\|)\) in the original metric. Its center is still fixed by
\(C\). Only positivity of this radius for the fixed lists is needed.
In dimension zero this is automatic. The finite lists and compact
input boxes bound each increment. We can choose independently from
the two lists.

The first product satisfies \eqref{eq:11.1} exactly. For the second put
\(V'=c_2d U_{2,j}=\bar r_2^{-1}m_{j+1}\widetilde H_j^{-1}\).
To locate the error from the moving junction we compute
\[
 U_{2,j+1}=\eta_{2,j+1}V',\qquad
 \eta_{2,j+1}=Q_j^{-1}V'(\widetilde H_j\widetilde H_{j+1}^{-1})(V')^{-1}\in\mathcal N .
 \tag{11.16}\label{eq:11.16}
\]
Both \(U_{2,j+1}\) and \(V'\) project to \(d^{j+1}\) in \(\widehat J\).
Thus the error multiplies the full step on the left.

For \(\mathcal N=1\) this error is identity. Otherwise let \(c\) be its
nilpotency class. Filter the invariant Lie algebra
\(\mathfrak n\rtimes\operatorname{Lie}J_*\) by \(\mathfrak n\) and its
lower central series. Translations act trivially on every graded quotient.
The single-step adjoints of \(n_2o_2\) have bounded off-diagonal blocks now
that the lists are fixed. On every interval of length \(t\), \eqref{eq:11.15}
bounds the degree-zero product by a constant and the others by \(K\nu^t\),
since \(d\) centralizes \(J_*\) and acts by a split exponential on
\(\mathfrak n\) and its invariant subquotients. Lemma~\ref{lem:interval}
therefore bounds \(\operatorname{Ad}(m_{j+1})\) by
\(C'(1+j)^c\nu_0^{j+1}\) on this algebra. The two compact flanking factors
give the same bound up to a constant for \(V'\).

By constancy of the \(T\)-entry, the small local log of
\(\widetilde H_j\widetilde H_{j+1}^{-1}\) belongs to this algebra
and is \(O(2^{-j})\), as is \(\log Q_j\).
Conjugating the exponential in \eqref{eq:11.16} and using smooth
local multiplication on the uniformly small tail gives
\[
 \|\log\eta_{2,j+1}\|\le C''(1+j)^c(\nu_0/2)^j .
 \tag{11.17}\label{eq:11.17}
\]
The local logarithm agrees there with the global nilpotent one. For the
remaining finitely many indices use compactness of the factors and continuity
of the global logarithm. This single summable bound works for every adaptive
history, even a finite prefix, throughout the preliminary interval.

All hypotheses of Theorem~\ref{thm:tracking} are now in place.
Its block length can be fixed first. We then decrease the positive
displacement as required by the continuity argument in
\eqref{eq:11.4}, keeping the lists unchanged. For the choices
given by \eqref{eq:11.2}, at \(j=ln\) the right side of
\eqref{eq:11.13} is
\[
  r_{1,j} k_{1,n}\,(g^n\theta g^{-n})\,
                       k_{2,n}^{-1}r_{2,j}^{-1}.
\]
The action of \(\mathcal N\) on \(Y\) satisfies the hypotheses of Lemma~\ref{lem:fixed} by \eqref{eq:1.4} restricted to the
neutral layers. The middle maps thus have bounded fixed points and all outside factors and their
inverses range in compact sets. This produces bounded input and output labels at these times. The
contradiction at the end of \S\ref{sec:11.3} proves \eqref{eq:11.9}.
\end{proof}

\section{From the weight condition to a comparison on one factor}\label{ch:12}

Can weights from different simple factors cancel one another in
\eqref{eq:11.9}? Once we discard the auxiliary coordinates, the
assignment of \S\ref{sec:1.5} puts the contributions of distinct
remaining factors in separate summands. The difficulty is that a
term of the relation may disappear altogether under this projection.

\subsection{Factors requiring residual three-spaces}\label{sec:12.1}

A moving zero-weight line could satisfy the convex relation all
by itself, leaving no relation among nonzero weights to analyze.
For the following types a partial flag retains the action on a
three-space. In the real case the time orientation distinguishes
the two components of the residual special orthogonal group.
In the complex case this group is connected.

Among the noncompact factors outside \(\mathcal T\) form a set \(\mathcal P\) consisting of

\begin{itemize}
\item split or complex \(B_q\), \(q\ge3\) odd, with its standard type present on an absolute factor,
\item split or complex \(G_2\) with its short-root type present.
\end{itemize}

\begin{lemma}[Types on the plane factors]\label{lem:planetypes}
For \(\mathcal P\) just defined using \eqref{eq:1.6}, the decision is
conjugation invariant. At such a factor no other nontrivial type can occur.
\end{lemma}
\begin{proof}
The highest-weight theorem and the root strings let us exclude a
type as soon as its weights alone exceed the dimension available.
Recall first why a dominant weight below the highest weight in root
order occurs in the module. Starting at any weight
\(\lambda=\mu+\sum n_i\alpha_i\) above the dominant target \(\mu\),
we have \((\lambda,\lambda-\mu)>0\) if \(\lambda\ne\mu\), by
dominance of \(\mu\). Thus some \(n_i>0\) has positive coroot
pairing, and the root string permits lowering by \(\alpha_i\).
Iteration reaches \(\mu\).

A module containing a long root contains every root. Indeed all roots of each length form a Weyl
orbit and a long simple root adjacent to a short one gives also a short weight by the root string
across the bond. In detail if \(\alpha\) is long and \(\beta\) short with negative pairing,
\(\alpha+\beta\) occurs and has short length, since \(2(\alpha,\beta)=-(\alpha,\alpha)\). A root
also gives weight zero by its string. Thus the dimension is at least \(2a+1>r+a\).

For \(B_q\) a dominant integral highest weight in orthogonal coordinates with sum at least two
dominates \(\epsilon_1+\epsilon_2\), by the partial sums in the simple-root basis. The only other
nonzero integral possibility is the standard. A half-integral type has orbit size at least \(2^q\),
and
\[
  2q+1+2^q>q(q+1)=r+a\quad(q\ge3)
\]
by the initial inequality and successive differences. It cannot coexist with the standard. For
\(G_2\) the two fundamental weights are the highest short and long roots of \S\ref{sec:3.3}. Twice
the first dominates the second, so every other nontrivial type contains a long root. This proves the
assertion by \eqref{eq:1.6}.
\end{proof}

We can now verify the representation hypothesis used in
Chapters~\ref{ch:9}--\ref{ch:11}. Let \(\Gamma\) be an algebraically
dense subgroup acting properly on a unipotent orbit as there, with
the simple factors present forming a subproduct of the original
ones and the whole tangent a submodule of the restricted \(V\).
Let \(P\) consist of a selection of the present factors of
\(\mathcal P\) for which we require \eqref{eq:8.2}. The auxiliary
product \(T\) consists of the present factors of \(\mathcal T\)
and the remaining present factors of \(\mathcal P\), with ordinary
density required there. Let \(S\) consist of all other factors
present and assume \(P\times S\ne1\).

The tangent then satisfies \eqref{eq:10.1}. Indeed
Lemma~\ref{lem:planetypes} leaves only the indicated types on \(P\).
In the split case these are absolutely irreducible real modules. For a complex
factor, occurrences on its two halves are separated and conjugate, so
one isotypic part determines the real module as its underlying real representation with complex
multiplicity space. The separation of \S\ref{sec:1.5} makes all the multiplicity actions on these
types trivial on the other factors of \(P\times S\). These assertions hold on each layer by complete
reducibility.

\subsection{Passing to absolute weights}\label{sec:12.2}

Fix a junction \(h\) satisfying \eqref{eq:11.7}. The first step in
separating the factors in \eqref{eq:11.9} is to project the weights onto
\[
  \bigoplus_{i\in S}\mathfrak r_i^*.
  \tag{12.1}\label{eq:12.1}
\]
The split actions have real eigenvalues and the fixed-subspace tests
commute with complexification. We may thus decompose the complexified
tangent into irreducibles of the covering reductive product. For each
weight in the convex relation there is a vector \(v\in Y^C\) of that
weight with \(\theta_h v\ne v\). The difference \(\theta_h v-v\) has
nonzero projection to at least one summand. The corresponding projection
preserves the neutral space and commutes with \(C\), the split actions
and \(\theta_h\). Thus the projection of \(v\) has the same weight and
is still moved by the junction, even if the weight occurs with multiplicity.
By separation the contributions from regular factors are supported on single summands
in \eqref{eq:12.1}. A module trivial on \(P\times S\) has identity junction action.
Among the plane factors only a real factor of nonzero multiplicity
can contribute, and then every connector sign at that factor is positive
and the junction sign negative. Indeed, if any connector sign is negative
there, some element of \(C\) acts by \(J_i\) on this entire block and
trivially on its multiplicity space. Then \(J_i\) already fixes the
projection of \(v\).
A complex residual has identity representative. If a plane
contribution occurs, we retain this individual comparison.

In a regular factor complete the split Cartan part \(\mathfrak a\) by a maximal toral subalgebra
\(\mathfrak t\) in the compact centralizer. Since \(C\) contains \(M^\circ\), each contributing
weight comes from an absolute weight \(\mu\) satisfying
\[
  \mu|_{\mathfrak t}=0,\qquad
  b(\mu|_{\mathfrak a})=\mu|_{\mathfrak a}.
  \tag{12.2}\label{eq:12.2}
\]
The second condition says it vanishes on \(\mathfrak f\), by \eqref{eq:10.2}. For these weights
restriction to \(\mathfrak r\) determines the absolute weight by a linear injection, since
\(\mathfrak t+\mathfrak a\) is a real Cartan. A linear relation of these particular restrictions
therefore lifts with the same coefficients. In complex type a weight on a single half vanishing on
\(\mathfrak t\) must be zero, since the compact Cartan projects to a full compact Cartan on that
half.

For a system of absolute positive roots refining the restricted
positives, the weight satisfies
\[
  w_0^{\mathrm{abs}}\mu=\mu .
  \tag{12.3}\label{eq:12.3}
\]
Indeed the actual compact junction representative \(m_h w_S\)
normalizes \(\mathfrak a\) and its compact centralizer. By conjugacy
of compact maximal tori, left multiplication by an element of
\(M^\circ\) gives a representative normalizing \(\mathfrak t\).
It reverses positivity on the roots with nonzero split restriction.
A further compact-root Weyl change in \(M^\circ\) reverses the remaining positive
system, since these roots are those of the complexified centralizer apart from toral directions. We
have obtained an absolute longest representative. Both corrections act trivially on the image of an
\(M^\circ\)-fixed vector, which is again \(M^\circ\)-fixed. The representative acts as specified on
\(\mathfrak a\) and preserves \(\mathfrak t\), proving \eqref{eq:12.3}. In testing its action one
may work in the simply connected complex semisimple cover. The difference from any other absolute
longest representative is a single torus element for all weights, including possible
central choices.

\subsubsection*{Recognizing the real module}

Consider a noncompact absolutely simple real algebra, and its real Cartan \(\mathfrak a+\mathfrak
t\) as in \S\ref{sec:12.2}. Write \(\sigma\) for complex conjugation on weights for this Cartan. It
fixes their split parts and negates their compact parts. This follows by diagonalizing the split and
compact actions simultaneously. It acts on the root system, so is a Weyl element times a diagram
automorphism, by moving the transformed positive system back. In particular
\[
  \sigma\mu=\mu
         \quad\text{for the weights in \eqref{eq:12.2}}.
  \tag{12.4}\label{eq:12.4}
\]

\begin{lemma}[A real line of multiplicity one]\label{lem:real}
If the weight multiset of a complex irreducible \(W\) is \(\sigma\)-invariant
and a \(\sigma\)-fixed weight has multiplicity one, \(W\) has a real form
for this real algebra.
\end{lemma}
\begin{proof}
The highest-weight theorem identifies \(W\) with its conjugate. An invertible
antilinear intertwiner has scalar square by Schur's lemma. Its restriction
to the indicated line makes that scalar positive. Rescale to square one and
take fixed vectors.
\end{proof}

For \(B_q\) and \(D_r\) under consideration the defining weight multiset is invariant under the
diagram automorphisms. This follows from the fixed defining node, using \(r\ge5\) in \(D\). The zero
weight line in the odd-dimensional defining module or the contributing line of weight
\(\pm\epsilon_r\) in odd \(D\) gives the required multiplicity one. The invariant complex symmetric
form is unique up to scalar. On the real space just obtained a nonzero real or imaginary part is
invariant and nondegenerate, since its complexification is a nonzero invariant form. Dimension now
identifies the algebra with \(\mathfrak{so}(p,n)\), \(p\le n\).
For the split Cartan scaling \(p\) paired null axes the centralizer
on the remaining definite space contains all its connected
rotations, and these have zero fixed space when \(n-p\ge2\). This proves the nonsplit exclusion for
a zero weight in \(B_q\). If \(p<n\), interchanging a single pair of null axes and reversing one
remaining negative direction is in the connected group. It preserves the maximal positive
orientation and has determinant one. Thus the restricted Weyl group contains all sign changes, so
its longest element is minus identity. In \(D_r\) this excludes a nonzero contributing weight when
\(p<n\).
Here in \(D\) we apply the argument once the last axis has been identified
in \S\ref{sec:12.3}.

\subsubsection*{Zero absolute weights}

On a nontrivial simple module with weight zero, some root must be a weight, since otherwise the root
operators and Cartan kill the zero space. In simply laced types this contradicts the long-root bound
in \S\ref{sec:12.1}. When long roots are absent their root operators annihilate the zero space, so
their rank-one representatives fix it pointwise. In types \(C,F_4\) the long-root Weyl subgroup
contains minus identity, the absolute longest element, by coordinate sign changes in \(C\) and even
sign changes in the \(D_4\) long roots of \(F_4\). A torus change acts trivially on zero weight.

In \(B_q\) a module with zero weight has integral highest weight. Thus only the standard remains by
\S\ref{sec:12.1}. The definite-space argument above excludes nonsplit
absolutely simple forms. In split and complex models the middle sign is
\((-1)^q\) by determinant one and the \(q\) paired interchanges with
reciprocal coefficients. The odd ranks with possible movement are in
\(\mathcal P\). Rank one is simply laced and we identify \(B_2=C_2\).

The short-root module of \(G_2\) also enters \(\mathcal P\).
For \(G_2\) complexify the Cartan involution of a noncompact real form. It is a nonidentity
involution and is inner. Indeed after conjugating to preserve a Cartan and a positive system it acts
trivially on the diagram, and its scalars on the simple root vectors are realized by a torus
element. Removing the latter gives identity also on the negative simple vectors by the brackets,
hence on generators. In the complex adjoint group a representative of the involution is semisimple
and conjugate into a torus. The two simple-root signs are not both positive. Among the six positive
roots
\[
  \alpha,\quad\beta,\quad\alpha+\beta,\quad
  2\alpha+\beta,\quad3\alpha+\beta,\quad3\alpha+2\beta
\]
each nonzero coefficient vector modulo two occurs twice. Exactly four positive root spaces, and
their negatives, have sign \(-1\). Thus the symmetric space dimension is eight, attaining \(r+a\).
As in \eqref{eq:1.5}, equality forces the real split rank to be the full absolute rank, which means
the real form is split.
Thus no moved weight of a regular factor projects to zero in \eqref{eq:12.1}.

We have now excluded the only way a regular contribution could
disappear in \eqref{eq:12.1}. If there is no plane comparison,
\eqref{eq:11.9} therefore gives a positive relation of moved
nonzero absolute weights on \emph{one} regular factor,
\[
  \sum_\mu a_\mu\mu=0,\qquad a_\mu>0 .
  \tag{12.5}\label{eq:12.5}
\]
Indeed, among the terms with positive coefficients in the convex
relation, fix one and project to its summand. Each term supported
on a different summand drops out. The chosen term survives, and
\eqref{eq:12.2} lifts the resulting relation with its coefficients
unchanged. This argument requires no vanishing of the auxiliary
weights.

\subsection{Small modules with nonzero fixed weights}\label{sec:12.3}

By \eqref{eq:12.3} a nonzero contributing weight rules out \(w_0^{\mathrm{abs}}=-1\).
The negative of the longest element is a diagram automorphism. Outside
\(A,D,E_6\) the irreducible diagrams have no nontrivial length-preserving
automorphism, and in even \(D\) simultaneous negation belongs to the Weyl
group. Identify \(D_3=A_3\). All bounds below are on original simple sizes
in \eqref{eq:1.6}, allowing equality with \(r+a\).

\begin{lemma}[One lowering]\label{lem:lower}
In a simply laced system with roots of square two, if a highest weight
\(\lambda\) pairs by \(b'\ge2\) with \(\alpha_i^\vee\), the dimension is
at least the sum of the sizes of the Weyl orbits of \(\lambda\) and
\(\lambda-\alpha_i\).
\end{lemma}
\begin{proof}
The root string contains the lowered weight. Its squared norm drops by
\(2(b'-1)>0\), so the orbits are disjoint. In a connected diagram of
rank at least two the lowered weight is nonzero, since its pairing with
a neighboring simple coroot is positive.
\end{proof}

\subsubsection*{Special linear type}

For \(A_{m-1}\), \(m\ge3\), the bound is \((m-1)(m+2)/2\). A highest weight using at least two
different fundamental weights has at least three different coordinate values, so its orbit has at
least \(m(m-1)\) points by permuting equal blocks. This exceeds the bound.
For \(b'\omega_k,\ b'\ge2\), the first orbit has size \(\binom mk\).
The lowered weight of Lemma~\ref{lem:lower} is nonzero and has at least \(m\)
translates. For \(2\le k\le m-2\) this costs at least \(\binom m2+m\).
At \(k=1\) the lowered coordinates modulo a constant are
\((b'-1,1,0,\ldots,0)\), giving at least \(\binom m2\) translates beside
the original \(m\). Duality gives the same estimate at the other
end. In all cases the sum
exceeds the bound by at least one. Only exterior powers remain.
In \(3\le k\le m-3\) their dimension is at least \(\binom m3\), with
\[
  6\big(\binom m3-(m-1)(m+2)/2\big)=(m-6)(m^2-1).
\]
Only the pair \((m,k)=(6,3)\) meets the bound in this range.
Reversal fixes no weight of
\(\bigwedge^3\mathbb C^6\), since three slots cannot form a union of
reversal pairs. For \(m\ge4\) the second exterior power or its dual
leaves only \(m-1\) dimensions, too few for another nontrivial module.

In the coordinate weights \(\epsilon_j\) on traceless diagonals
the reversal makes the fixed weights explicit. In the standard and dual the only
possibilities are for odd \(m\), the middle weight \(\epsilon_{(m+1)/2}\) and its negative. Both
types are required for \eqref{eq:12.5}. For the second exterior power
the fixed weights are \(\lambda_j=\epsilon_j+\epsilon_{m+1-j}\),
\(1\le j\le\lfloor m/2\rfloor\), negated for the dual. We decide their
support below.

\subsubsection*{Odd rank in type \(D\)}

For \(D_r\), \(r\ge5\) odd, the bound is \(r^2\). The absolute longest element changes the signs of
the first \(r-1\) coordinates and fixes the last. A contributing nonzero weight lies on that last
axis. Half-integral highest weights have all coordinates half-integral on the whole module, so
cannot contribute.

Let \(\lambda_1\ge\cdots\ge\lambda_{r-1}\ge|\lambda_r|\) be a nonzero integral
dominant weight other than \(\epsilon_1\). Put \(k=2\) for even coordinate sum
and \(k=3\) for odd. Then \(\lambda\) dominates \(\epsilon_1+\cdots+\epsilon_k\).
Indeed the simple-root tests are
\[
 \sum_{j\le i}\lambda_j\ge\min(i,k)\quad(i\le r-2),\qquad
 \sum_{j<r}\lambda_j\pm\lambda_r\ge k.
\]
The two final half-differences are integral by parity. If
\(\lambda_{r-1}>0\), the first \(r-2\ge k\) entries are at least one
and \(\lambda_{r-1}\pm\lambda_r\ge0\). Otherwise the last two entries
vanish. The remaining nonnegative integers are decreasing and sum to
at least \(k\), since \(\lambda\notin\{0,\epsilon_1\}\).

By the descent in \S\ref{sec:12.1} the dominated weight occurs. It is a
long root for \(k=2\), and for \(k=3\) its orbit has
\(8\binom r3>r^2\) elements. Thus only the standard contributes.
No half-integral type can coexist with it, since its orbit has at least
\(2^{r-1}\) elements and \(2^{r-1}+2r>r^2\) for \(r\ge5\) by successive
differences. The real-form argument in \S\ref{sec:12.2} now forces split type.

\subsubsection*{The exceptional diagram}

In \(E_6\) the dimension bound will leave one minuscule orbit.
We number the chain \(1,2,3,4,5\) with \(6\) attached to \(3\),
take roots of square two and write \(A\) for the Cartan matrix.
The highest root has coefficients \(1,2,3,2,1,2\).
Indeed the vector has square two and is dominant by the simple pairings. A nonnegative integral
vector of square two is a root here, by reducing it using a simple positive pairing, which is one
unless it is already a simple root. Its perpendicular simple subsystem is \(A_5\). There are \(72\)
roots, by rank times Coxeter number \(12\) from the coefficients. Thus the Weyl group has order
\(72\cdot 6!\) by transitivity on roots. The bound is \(6+36=42\). A nonzero dominant weight has
parabolic Weyl stabilizer. Deleting either long-arm end gives \(D_5\) of order \(2^4 5!\), and each
other single deletion has order at most \(6!\) by the chain and product diagrams. Deleting both
long-arm ends leaves \(D_4\), also of order at most \(6!\). Thus the only possible highest weight is
a multiple of one of the long-arm end weights, with orbit size \(27\).
For a multiple at least two, Lemma~\ref{lem:lower} gives a second nonzero
orbit and \(27+27>42\). The end weights are minuscule by their highest-root
coefficients one, so their weights are
one orbit with multiplicity one. At most one of the two types can occur.

\subsubsection*{One relation on a single orbit}

We need to know how many distinct weight lines must move
together. Their number matters because the product of the junction
scalars on the support of the relation will be one. A Gram matrix
calculation determines the support size.
\begin{lemma}[Gram matrix of the support]\label{lem:gram}
Let \(k\ge1\) distinct weights of squared norm \(s<2\) have pairwise squared
distance \(4\). A positive relation on them has equal coefficients and
\(k=2/(2-s)\).
\end{lemma}
\begin{proof}
The Gram matrix is \(2I+(s-2)\mathbf1\mathbf1^t\). Its kernel equation is
\(2a_i=(2-s)\sum_j a_j\) for each \(i\). This also gives minimal support.
\end{proof}

After coalescing repeated terms in \eqref{eq:12.5}, the size
restrictions leave a single minuscule orbit at the chosen factor,
apart from the odd standard and dual case. In the normalization of
Lemma~\ref{lem:lower} the possibilities are
\[
\begin{array}{lcc}
 \text{Orbit}&s&\text{Required support}\\ \hline
 A_{m-1}\text{ exterior pair or dual}&2-4/m&m/2\\
 D_r\text{ standard, }r\text{ odd}&1&2\\
 E_6\text{ end, either choice}&4/3&3
\end{array}
\tag{12.6}\label{eq:12.6}
\]
Indeed the reversal pairs in \(A\) are disjoint, with common trace correction
\(2\mathbf1/m\) cancelling in differences. Thus \(m\) is even and every pair
occurs, including the outside pair. In \(D\) the fixed weights are
\(\pm\epsilon_r\) and both occur.

In \(E_6\), \((A^{-1})_{11}=\det D_5/\det E_6=4/3\) for the Cartan
matrices, also at the other end. Thus twice the first end weight is outside
the root lattice. Since reflections preserve weights modulo that lattice,
the longest element is minus the chain reflection. Differences of distinct
fixed weights lie in the even root lattice, are fixed by the longest
element and have squared norm at most \(4s=16/3\). Norm squared two would
give a root. Indeed mixed positive and negative simple coefficients give
at least four by evenness and nonpositive cross pairings, and for one sign
use the simple-reflection descent above after changing sign if necessary.
No root is fixed by the longest element. Hence the distance squared is four
here too, proving \eqref{eq:12.6} by Lemma~\ref{lem:gram}.

\begin{corollary}[Parity of moved lines]\label{cor:sign}
For each support of \eqref{eq:12.6}, the corrected junction eigenvalues
on its distinct lines have product one. If they are real signs and all
these lines are moved, the support has even size.
\end{corollary}
\begin{proof}
An absolute longest representative can be chosen to fix all these weight lines pointwise. In a
simply laced system take the reflection in the highest root and recurse on its perpendicular
subsystem. The reflection reverses all positive roots not perpendicular to it, since their pairing
is positive and subtracting the highest root gives a negative root, except for the highest root
itself which is reversed directly. The perpendicular Weyl subgroup preserves the sign of the pairing
with the highest root. This constructs the longest element as a product of reflections in mutually
perpendicular roots. A fixed weight is perpendicular to each selected root. In a minuscule module
neither adding nor subtracting it as a root is possible from that fixed weight, by equality of
weight norms. Hence the corresponding root groups act trivially there and the rank-one
representatives give the assertion. By \S\ref{sec:12.2} the corrected junction scalars are therefore
evaluations on one torus element. The distinct weights sum to zero by
Lemma~\ref{lem:gram}, so the product is one.
\end{proof}

For the three lines in \(E_6\) this parity obstruction will suffice
once we know that the scalars are real. This is where the real
structure of the original tangent is essential.
In \(E_6\) a distinct conjugate would also occur in the original tangent,
costing \(54>42\). Each contributing weight is \(\sigma\)-fixed by
\eqref{eq:12.4}. The intertwiner of Lemma~\ref{lem:real} preserves its
multiplicity-one line. The corrected compact representative commutes with
it and hence acts there by a real sign, by compactness. One may lift
products of exponentials of the connected real group, using a compact
invariant metric for the compact subalgebra. The multiplicity space is
unaffected, and on contributing \(M^\circ\)-fixed vectors the corrections
preserve the original action. Three negative signs contradict
Corollary~\ref{cor:sign}.

\subsubsection*{The surviving real forms and signs}

For \(A_{m-1}\) with \(m\ge3\), \(\sigma\) on the weights of the defining space is a permutation,
possibly multiplied by \(-1\). In the latter case on every \(H\) in the open split chamber the
ordered list of the \(\epsilon_i(H)\) is invariant as a multiset under negation. Thus the extremal
pair sums to zero, and the middle entry for odd size is zero. Consequently neither a nonzero middle
weight nor a nonzero outside pair with \eqref{eq:12.2} can occur. Indeed it would vanish on both
parts of the Cartan. In the permutation case a fixed middle weight is already a fixed defining line.
A fixed outside sum forces the set of the two outside slots to be invariant, by equality of
indicator vectors modulo a constant and their equal sizes. The two slots cannot be exchanged, since
on the open split chamber the largest and smallest values differ. Otherwise all values would vanish
at an interior nonzero \(H\) by tracelessness, contrary to faithfulness. Thus a defining line is
fixed in this case as well. Apply Lemma~\ref{lem:real} to the defining module. Tracelessness and
equality of dimensions identify the real algebra with \(\mathfrak{sl}_m(\mathbb R)\). This works
also when the original weight under test was the negative of the displayed one.
On the split middle line the standard and dual signs agree, being inverse
real signs. For the outside wedge the dual likewise has the same sign.

In \(\mathrm{SO}_0(r,r)\) choose the representative interchanging the first
\(r-1\) paired axes and fixing the last pair. It belongs to the connected group by evenness of
\(r-1\) and the positive orientation. Compact diagonal signs agree on paired vectors and their
product on the \(r\) positive axes is one. Hence the common scalar on the two last lines is the
determinant sign on the first \(r-1\) axes. This gives a positive connector sign and negative
junction sign on the paired \((r-1)\)-plane comparison.

\subsection{Conclusion of the weight test}\label{sec:12.4}

With the orientations of \S\ref{sec:13.1}, we read the sign on the
moved line from the determinant pairing for planes and from agreement
\((+1)\) or disagreement \((-1)\) on the common middle or exterior line.
The second map in \eqref{eq:13.1} already includes the minus sign from
\(a'\wedge a=-a\wedge a'\).
\begin{proposition}[Individual comparison]\label{prop:comparison}
In the proper action of \S\ref{sec:12.1}, with the original allocation and
the frames of \eqref{eq:10.7}, fix any junction satisfying \eqref{eq:11.7}.
For at least one individual factor we have a positive comparison at \textbf{every} ordinary
connector and a negative comparison at the chosen reverse junction. The four possibilities are a
real plane factor, the middle of a split odd special linear factor with both standard and dual
types, the outside pair of a second exterior power or its dual in split even special linear size,
and the penultimate plane of a split odd \(D\) standard type. All types stated here occur in the
original dimension count. The argument does not require that all copies survive on the smaller
orbit.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:weights} gives either the real plane comparison of
\S\ref{sec:12.2} or the relation \eqref{eq:12.5}. In the latter case
\S\ref{sec:12.3} leaves precisely the stated regular possibilities.
In each surviving regular case the moved line in the simple module is one-dimensional, with compact
connector acting by a scalar there. A nonzero projection to it from \(Y^{C_0}\) forces every such
scalar to be \(+1\), since \(C_0\) contains representatives of all connector components with
identity on its multiplicity space. The actual compact junction scalar is \(-1\) by movement. This
verifies the sign assertions even when several factors have correlated component classes.
\end{proof}

\section{Induction on the simple factors}\label{ch:13}

At each step of Proposition~\ref{prop:selection} one junction
suffices, even though the factor in Proposition~\ref{prop:comparison}
may depend on it. How can we compare two flags known to be opposite
only on that factor?

\subsection{From a comparison to an individual orientation}\label{sec:13.1}

In the setting of \S\ref{sec:12.1} the reverse and forward tuples \(X_-,X_+\)
of \eqref{eq:10.7} belong to the joint partial limit set, with full
flags in \(S\) and the indicated planes in \(P\) at both ends.
On the chosen factor we orient the reference pair as follows.

\begin{itemize}
\item For real planes and odd \(D\) we orient the \(k\)-planes by
wedges with positive determinant pairing. Its sign gives the
comparison at any opposite pair.
\item For the special linear group in odd dimension a common middle
vector orients both quotients \(X_c/X_{c-1}\) of \S\ref{sec:7.1}.
We compare orientations on the intersection line.
\item For the special linear group in even dimension we use the
line-hyperplane flags \((l,H)\) with orientations of \(l\otimes(W/H)\).
At two opposite flags the common exterior line \(l\wedge l'\)
provides the comparison. For \(a\in l,\ a'\in l'\) the two maps
send \(a\wedge a'\) respectively to
\[
  a\otimes(a'\bmod H),\qquad -a'\otimes(a\bmod H').
  \tag{13.1}\label{eq:13.1}
\]
The same exterior generator thus specifies both orientations at the
reference pair. The dual case uses the dual flag construction.
\end{itemize}

In each case comparison is positive at \((X_-,g X_+)\) with the indicated initial orientations
transported by \(g\in\Gamma\), whenever the joint bases are opposite. It is negative at \((X_-,h
X_-)\) with the junction from \eqref{eq:11.7}. To see this first remove the strict parabolic factors
in the ordinary cells. The one at the output fixes the reverse reference and its orientation, and
the one acting first fixes the source reference and its orientation. These are connected unipotent
groups. For a connector the remaining ordinary matrix is in the common Levi and the comparison reads
exactly its sign on the indicated line. For a junction the remaining ordinary matrix is a Levi
element times the interchange. On the real plane blocks these signs are the time signs of the
residuals by the determinant calculation of \S\ref{sec:10.1}, using the interchange fixing the
middle. At the junction the interchange sends the reference plane to its paired plane with positive
comparison in the ambient orthogonal group. Indeed the pure paired interchange in ordered paired
bases is connected for even \(k\), and any connected interchange fixing the middle differs by a Levi
element with positive first determinant. On odd \(D\) the same statement uses \S\ref{sec:12.3}. At
the middle axis the sign is that of the actual compact junction scalar. On the exterior line the
sign from exchanging its factors is already included in the action on the wedge by \eqref{eq:13.1}.
The remaining split parts have positive characters. These are precisely the comparisons of
\S\ref{sec:12.4}.

The comparisons depend on the connected adjoint images. Odd special linear determinant-one
representatives are unique, and in the even size \(-I\) acts trivially on \eqref{eq:13.1}. The real
odd orthogonal and \(G_2\) plane models are centerless, as is the connected split standard model of
odd \(D\), since \(-I\) reverses positive orientation there.

Approximation extends the positive comparison to flags opposite
on the chosen factor alone. The negative sign at the junction
then distinguishes the two lifts.
\begin{lemma}[Descent of the orientation]
Suppose the joint base is minimal, the projection is algebraically dense, and
the two comparisons above hold for the reference lifts. Then one individual
partial limit set admits a continuous equivariant orientation with negative
comparison at every opposite pair. The image on that factor is discrete.
\end{lemma}
\begin{proof}
We lift each tuple by its indicated orientation and take the two
\(\Gamma\)-orbit closures separately, retaining the joint base in
both. These lifted sets are minimal. Indeed each projects onto the
minimal base. Any minimal subset of a lifted set contains one of
the two lifts of the starting tuple. Reversing its sign if necessary
gives a minimal set containing the starting lift, hence equal to its
orbit closure. Thus every relative patch in either lift has
algebraically dense joint base projection by \S\ref{sec:2.2}.

On jointly opposite orbit points the comparison between the two
lifts is positive, as one sees by translating the first point back
to its starting tuple. Now suppose only the \emph{individual partial
flags} are opposite. In arbitrary patches about the two lifted points,
algebraic density of the base projections gives a jointly opposite
pair. Openness of opposition and density of the two orbits let us
approximate by jointly opposite orbit points. Continuity at the
individual opposite pair therefore gives the positive sign there too.

In each lifted set the orientation is now unique over every individual
partial flag. Indeed any two candidates can be compared with a common
opposite partner from the other set. By compactness we obtain two
continuous equivariant orientations on the individual partial limit
set. Their relative sign is constant by minimality. The negative comparison at
\((X_-,h X_-)\) makes them opposite, since the comparison between the two different lifts at the
same bases is positive. Thus comparison within one orientation is negative at every
opposite pair. For plane wedges we obtain \eqref{eq:7.3} by density and continuity.

This orientation forces discreteness. Otherwise the Lie algebra of
the ordinary closure of the projected image of \(\Gamma\) is nonzero.
By algebraic density it is invariant under the adjoint action, hence
is the whole simple algebra. The closure is then the connected group,
and our orientation is defined on the entire partial flag variety.

For planes this contradicts the panel obstruction in \S\ref{sec:3.3}.
For the middle quotient a half-turn of the adjacent axes \(c-1,c\)
reverses the orientation. For \eqref{eq:13.1} we may hold \(H\)
fixed and let \(l\) run over the lines in a fixed two-dimensional
subspace of \(H\). In the latter two cases we would orient the
tautological line or its quotient on a projective line.
\end{proof}

\begin{remark}[Return to the original frame]
Periodic frames and the frame \(z\) in \S\ref{sec:10.3} act by separate
inner automorphisms on the original simple ideals. They preserve discreteness
and change counting radii by bounded amounts by \eqref{eq:5.1}. If \(z_i\)
is the adjoint projection, transport the orientation for \(z^{-1}\Gamma z\)
back by \(\mathcal O(X)=z_i\mathcal O'(z_i^{-1}X)\) \emph{before} using
normality. Simultaneous translation preserves all comparisons, including
the ordered maps \eqref{eq:13.1}. A finite central preimage acting on
the smaller orbit \(X_K\) constructed in \eqref{eq:13.3} below projects
onto exactly the original adjoint subgroup. The center
preserves both types and the orientations descend by \S\ref{sec:13.1},
so the ambient normalizer needs no lift.
\end{remark}

\subsection{Enlarging a normal projection}\label{sec:13.2}

The induction requires a discrete image of \(\Delta\). At present
we have one only for the normal subgroup that supplied the
comparison. The following argument passes both discreteness and,
up to finite index, the orientation to the larger group.
\begin{lemma}[Enlarging the discrete image]
If the orientation and discreteness above hold on an algebraically dense normal
projection of a subgroup of \(\Delta\), the full projection is discrete and a
finite-index subgroup preserves the orientation.
\end{lemma}
\begin{proof}
A sequence tending to identity there eventually commutes with each of any fixed finite list
from the normal projection, since the conjugates converge inside a discrete group. By algebraic
density and finite dimension a finite list has common centralizer of zero Lie algebra. Its
centralizer is discrete, making identity isolated in the larger projection.

The individual minimal sets agree. Uniqueness makes the smaller group's set invariant by the larger
group by normality, and every nonempty closed invariant set for the larger contains the one for the
smaller. The orientation constructed above is unique up to constant reversal by minimality under the
normal group. The larger projected group therefore acts on the two orientations by a sign character.
Its kernel has finite index. The bounds of Chapters~\ref{ch:5} and \ref{ch:7} apply on this kernel,
using the orientation restricted to its minimal set if necessary. Finite-index groups retain
algebraic density in the connected hull.
\end{proof}

The resulting bounds on classifying dimension and on the dimensions reserved in \eqref{eq:1.6} are
\[
  \begin{array}{c|c|c}
     \text{individual comparison} &\text{upper bound}&
                               \text{lower bound on } e_i b_i\\ \hline
     \text{real plane}&2q_i&2q_i+1\\
     \text{odd middle}&2(m-1)&2m\\
     \text{outside exterior pair}&\binom m2&\binom m2\\
     \text{odd }D_r&2r&2r .
  \end{array}
  \tag{13.2}\label{eq:13.2}
\]
For rows one and four apply Proposition~\ref{prop:planes}, for row two
Proposition~\ref{prop:middle}, and for row three Corollary~\ref{cor:cone}
with \eqref{eq:13.1}. The odd middle requires both standard and dual by
\S\ref{sec:12.3}. The other lower bounds use just one copy.

\subsection{The kernel and its orbit}\label{sec:13.3}

\begin{proof}[Proof of Proposition~\ref{prop:selection}]
Suppose the blocks already selected have a nontrivial joint kernel
\(K\). We seek a further nonempty block, disjoint from them, with
discrete image of \(\Delta\) and a classifying space within the
assigned dimension. Initially there are no blocks and \(K=\Delta\).

Throughout the proof we work with the discrete faithful projection
of \(\Delta\) to the connected adjoint simple product of
\S\ref{sec:1.4}, with each projected image torsion free. The sets
\(\mathcal T,\mathcal P\) and the numbers of
\S\S\ref{sec:1.5}, \ref{sec:12.1} remain fixed on the original
tangent. At each stage the selected blocks are disjoint subproducts
with discrete images of \(\Delta\).

For \(K\ne1\) let \(G_K\) be the algebraic identity component of
the Zariski closure of \([K,K]\) and set
\[
  \Gamma=[K,K]\cap G_K(\mathbb R)^\circ .
\]
This is normal in \(\Delta\), of finite index in \([K,K]\) and algebraically dense in \(G_K\). Both
the algebraic closure of \(K\) and \(G_K\) are normal in \(G\) since their algebraic normalizers
contain \(\Delta\). On the adjoint projection, the Lie algebra of the closure of \(K\) is a sum of
simple ideals of unselected factors. It contains a noncompact one. Otherwise the algebraic projected
group has compact identity component and finitely many components, so the discrete faithful image of
\(K\) is finite, contrary to torsion freeness. The same Lie algebra is obtained for \(G_K\), since
the algebraic closure of the commutator subgroup contains all commutators of the closure by density.
In the ordinary Levi the commutators also remove the reductive center, being contained in the
semisimple derived group.

Consequently
\[
  G_K=U_K\rtimes L_K,\qquad U_K=G_K\cap U ,
\]
where \(L_K\) consists of the corresponding connected simple factors of the original Levi up to
finite central maps. Indeed each indicated original simple Lie summand maps in the quotient by
\(\operatorname{Lie} G_K\) into the image of \(\mathfrak u\), so maps to zero by simplicity. Thus
these original simple subgroups lie in \(G_K\), giving the decomposition.
Call these factors active. Each other adjoint projection of \(G_K\)
has zero differential and hence is trivial by algebraic connectedness.
The action of \(\Gamma\) on
\[
  X_K=U_K/(U_K\cap B),\qquad
  V_K=\mathfrak u_K/(\mathfrak u_K\cap\mathfrak b)
                       \lhook\joinrel\longrightarrow V
  \tag{13.3}\label{eq:13.3}
\]
is proper by the equivariant continuous map of the orbit to \(X\). The injection on tangents is
\(L_K\)-equivariant. This is all the induction needs on the smaller space. We use no compactness of
its quotient or finite generation of \(\Gamma\).
The inclusion \eqref{eq:13.3} concerns modules for the active simple product. The lower central
series of \(U_K\) need not be the restriction of the lower central series of \(U\). We use complete
reducibility to identify each whole tangent with the direct sum of its own layers. Thus
\eqref{eq:13.3} controls the set of simple types on the smaller layers, which suffices for
\eqref{eq:10.1} and the weight test. The quantities \(b_i,d_i\) in the dimension comparisons are
always the original ones, even if a multiplicity changes or a type disappears on the smaller orbit.

When working in a product covering the active Levi, take the full finite preimage in the semidirect
product with \(U_K\). Properness persists by finiteness and algebraic density persists by equality
of Lie dimensions for the algebraic closures under a finite covering. One can use the real identity
groups of the simply connected algebraic simple covers, which map onto the corresponding connected
groups. Ordinary density on a connected adjoint subproduct implies density in the corresponding
lifted projection. Its closure projects onto that subproduct by properness of the finite covering,
hence has full Lie algebra. Identity limits required through these covers are supplied by
\S\ref{sec:8.3}.

\subsection{Selecting another block}\label{sec:13.4}

To complete the selection step, write \(P_1,T_1\) for the active
parts of \(\mathcal P,\mathcal T\), and \(S\) for all other active
factors. Although the smaller orbit is now available, we apply
Theorem~\ref{thm:alternatives} to the projection of the \emph{original}
\(\Delta\) on \(P_1\times T_1\), with no discreteness assumption
there. For a trivial product the third alternative applies with
empty plane set.

The first alternative supplies a nonempty discrete projection on
\(T'\subset T_1\) with dimension bound \(\sum_{i\in T'} d_i\).
In the second the discrete projection is on \(P'\times T'\), and
its dimension bound is at most
\[
  \sum_{i\in T'}d_i+\sum_{i\in P'} e_i b_i-1,
  \tag{13.4}\label{eq:13.4}
\]
since each indicated plane type gives \(b_i\ge m_i\), and \eqref{eq:8.3} is strict there.

Only in the third alternative do we change groups. The assertions about graphs and ordinary density pass to \(\Gamma\) by
normality and algebraic density. In the notation of \S\ref{sec:12.1},
\(P\) is the indicated subset \(I\) of \(P_1\) and the remaining
product of \(P_1\times T_1\) is the auxiliary \(T\). Either \(I\) or
\(S\) is nonempty. Otherwise \(\Gamma\) would be dense on its whole active adjoint product, where it
is discrete since all its other adjoint projections are identity. This is impossible on the
nontrivial connected active product. Thus \eqref{eq:13.3} satisfies the hypotheses of
Chapters~\ref{ch:9}--\ref{ch:12} and \S\S\ref{sec:13.1}--\ref{sec:13.2} give a single new discrete
projection of \(\Delta\) with the bounds \eqref{eq:13.2}.

Each step with nontrivial kernel selects a further nonempty block of unselected factors. Since there
are only finitely many simple factors, the procedure ends with trivial kernel.
\end{proof}

\subsection{Equality and the fixed point}\label{sec:13.5}

For an affine transformation the equation \((I-A)x=b\) has a
unique solution whenever \(1\) is absent from the spectrum of \(A\).
In our triangular coordinates we need this condition on every layer
for the \emph{same} element. Equality in the dimension count will
supply precisely the representation-theoretic restriction that makes
such an element possible.
\begin{proof}[Proof of the dimension theorem]
As in \S\ref{sec:1.4}, \(d>0\). Iterating
Proposition~\ref{prop:selection} leaves a trivial kernel. We pull
back the finitely many finite-index restrictions to \(\Delta\)
and intersect them. Each resulting projected image is a subgroup
of the group for which its bound was proved. The corresponding cover of the classifying CW
model has the same dimension bound and contractible universal cover. The joint
projection is still faithful. For the sum of the resulting model dimensions we have
\[
  D_{\mathrm{selected}}\ \le\ \sum_{i\in\mathcal T}d_i+\sum_{i\notin\mathcal T}e_i b_i
                 \ \le\ d .
  \tag{13.5}\label{eq:13.5}
\]
If \(D_{\mathrm{selected}}=d\), then \eqref{eq:13.4} and the first two rows of \eqref{eq:13.2}
never occur. Every factor outside \(\mathcal T\) with \(b_i>0\) must have been selected by one of
the last two rows, since leaving it unselected would save its positive contribution. Its original
nontrivial types are exactly a split odd \(D\) standard or a second exterior power in split even
special linear size, possibly dual, by equality of the reserved dimension with the bound.

By equality in \eqref{eq:1.6} every constituent has a factor outside \(\mathcal T\). A tensor
involving two noncompact absolute factors would require a retained split \(\mathfrak{sl}_2\) of
positive cost by \S\ref{sec:1.5}, impossible in the two remaining rows. In particular every
original constituent has a retained split factor on which no weight is zero. This is
immediate from the standard weights \(\pm\epsilon_j\) in \(D\), and the pair sums on a traceless
diagonal of even size at least four for the exterior types.

In the product of these split tori, taking all other entries identity, choose a logarithm avoiding
the finitely many weight kernels. This gives nonvanishing of \(\det(I-\rho_i(l))\) on every layer of
\eqref{eq:1.4}, a nonempty algebraic open condition on the actual Levi. Density supplies an element \(g\)
of \(\Delta\) satisfying it. Since \(d>0\) the element is nonidentity. Each equation
\[
 (I-\rho_i(l(g)))x_i=P_{g,i}(x_1,\ldots,x_{i-1})
\]
has a unique solution once the previous layers are fixed. Thus \(g\) fixes a point
of \(U/B\). Properness and torsion freeness forbid this. By integrality
\(D_{\mathrm{selected}}\le d-1\).

For the sharper assertion fix \(B'\) as in the statement and put
\(W=\mathfrak b'/\mathfrak b\subset V\). The quotient \(V/W\) is
trivial under \([L,L]\). By complete reducibility we can therefore
delete its constituents from the count in \S\ref{sec:1.5} without
changing a single reservation. With the very same selected projections
the rightmost bound in \eqref{eq:13.5} becomes \(\dim W\).
In case of equality, the preceding analysis now gives a product of
split tori in \([L,L]\) with no zero weight on \(W\).

The action on \(U/B'\) has solvable image. Indeed the translation
image is normal and nilpotent, and the quotient by it is an image
of \(L/[L,L]\). Hence a sufficiently deep derived subgroup of
\(\Delta\) fixes every point of \(U/B'\). Its Levi projection is
Zariski dense in \([L,L]\), since taking commutators of dense
subgroups gives a closure containing all commutators of the closure,
and the connected semisimple derived group is perfect. Thus we can
choose a nonidentity element of this subgroup with \(I-l(g)\)
invertible on \(W\), where \(l(g)\) acts by the tangent representation.
The nonidentity condition can be imposed even if \(W=0\), since
\([L,L]\) has a noncompact factor.

Such a \(g\) preserves the fiber \(B'/B\) over the identity coset,
so its translation part belongs to \(B'\). On this fiber the
triangular equations \eqref{eq:1.4} come from the lower central
series of \(B'\) itself. Its layers sum to \(W\) as an \(L\)-module,
so the successive fixed point equations again have a solution,
a contradiction. This argument
requires neither normality of \(B\) in \(B'\) nor finite generation
of the derived subgroup.
\end{proof}

\begin{remark}[Odd orthogonal groups]
In \(B_q\), \(q\ge2\), only the defining type can have a moved zero
weight below the threshold. In even rank the central line is fixed and
the longest element negates every nonzero weight. In odd rank outside
\(\mathcal T\) the plane argument saves strictly by \eqref{eq:13.4} or
the first row of \eqref{eq:13.2}. Unselected positive cost precludes
equality. Factors in \(\mathcal T\), including tensor contributions,
are covered by Proposition~\ref{prop:allocation}, independently of the
number of other factors.
\end{remark}

\subsection{The compact quotient}\label{sec:13.6}

\begin{proof}[Proof of the main theorem]
By the affine reduction of Chapter~\ref{ch:1}, every finite cover
of the reduced compact quotient has a nonzero top homology class
with coefficients in \(\mathbb F_2\).
If a noncompact factor remains, the dimension theorem supplies the
selected classifying models. Tensoring their cellular free resolutions
over \(\mathbb F_2\) gives, by the field K\"unneth formula, a free
resolution for the product of length at most \(d-1\). Its restriction
along the joint embedding of the finite-index subgroup of \(\Delta\)
is still free, by coset representatives, regardless of the index
in the product. The subgroup's degree-\(d\) homology therefore
vanishes, contradicting the mod-two top class of its closed
aspherical quotient.
Thus the discrete semisimple projection is finite by compactness. This also holds
directly for \(d=0\) by properness.

Now \(D\) of \S\ref{sec:1.3} has finite index. The central-line induction
there makes \(D_0\cap U\) polycyclic, with infinite cyclic kernel at every
nontrivial step. Its extension by a free abelian group of finite rank is
polycyclic by lifting a cyclic series and appending one in the kernel.
This gives virtual polycyclicity of \(D\). For a finite initial kernel
restrict to its centralizer and take the preimage there of the intersection
of its image with the finite-index polycyclic subgroup. Subgroups inherit
a cyclic series by intersection, and the remaining finite abelian kernel
also has one. Thus \(\Pi\) is virtually polycyclic and hence virtually solvable.
\end{proof}

\section{Background on algebraic groups, flags and dimension}\label{ch:14}

For ease of reference we collect the background facts used in the
dimension argument. Three distinctions are worth keeping in view
when consulting the proofs. An algebraic image need not give a
surjection on real points, a flag and its refinements involve
different parabolics, and the dimension of a classifying manifold
may exceed that of a classifying CW model. The sections below can
be read independently.

\subsection{Algebraic groups and real points}\label{sec:14.1}

The reductions in Chapter~\ref{ch:1} rely on the characteristic-zero
structure and image theorems for linear algebraic groups, Levi
decomposition over \(\mathbb R\), complete reducibility for reductive
groups and their finite central product decomposition~\cite{Borel,Mostow}.
Algebraic connectedness gives irreducibility. The real
identity component is Zariski dense by smooth local coordinates, and the real
points have finitely many components by semialgebraicity. A finite-index
subgroup of a Zariski dense group remains dense in a connected hull by
irreducibility. The analogous orbit argument applies to flag varieties.

An algebraic image has Lie algebra the image of the differential.
An onto differential gives an open image and hence surjectivity
on connected Lie groups. The map on all real points need not be onto. Finite
central maps on identity groups are proper coverings, and full preimages of
dense subgroups are algebraically dense by dimension. The kernel acts
trivially on pulled-back spaces. For simultaneous identity limits on covers
we use the common power and local exponential argument of \S\ref{sec:8.3}.

For a unipotent algebraic subgroup the polynomial curve through all integral
powers of any element stays in the subgroup. Conversely exponentials of its
Lie algebra belong to the real identity group. Thus exponential coordinates
identify homomorphisms with their differentials, including the effective
unipotent image on labels. Real Jordan decomposition in the hull separates
commuting elliptic, positive split and unipotent factors and is functorial.
For \(k\exp H\exp N\), apply the finite version of \eqref{eq:2.6} to any
regular equation on its powers. Each exponential-polynomial coefficient
vanishes on the compact power closure by successive leading terms. Varying
the two real parameters independently gives the split and nilpotent
exponential curves in the hull, as used in Lemma~\ref{lem:log}.

\subsection{Semisimple groups and flags}\label{sec:14.2}

The flag arguments use Cartan and real Bruhat decomposition,
restricted roots and conjugacy of maximal split parts and compact
tori~\cite{Knapp}, complex highest weights, root strings and finite
root systems~\cite{Humphreys}, and the subword, deletion and exchange
properties of Bruhat order~\cite{BB}. Averaging over
the simply connected compact form with algebra
\(\mathfrak k+i\mathfrak p\) gives Cartan inner products by real restriction.
For a commuting split vector group first separate its real weights.
A maximal torus of \(\mathfrak m\) completes \(\mathfrak a\) to a Cartan
algebra since the centralizer is \(\mathfrak m+\mathfrak a\). At group
level it is \(MA\) by Cartan decomposition. The algebraic centralizer of a
torus in a connected reductive group is connected, with roots vanishing on
the torus and Weyl stabilizer generated by their reflections. Its real points
may be disconnected.

The two positions in a split panel differ by one simple step, with the
shorter position at one flag by the rank-one Bruhat cell.

\begin{samepage}
Multiplication of the two opposite strict groups with the common Levi between them gives an
algebraic isomorphism onto the big cell. Uniqueness over the complexification
gives the factors on real points. Removing the strict factors keeps the
middle in the given connected real group. With convergent Cartan frames,
divergence of the simple gaps selects the top output line and opposite
input kernel flag in the strictly dominant model. The inverse interchanges
the tests. First lowerings give the converse (\S\ref{sec:2.1}). For a plane
use the gap at its dimension and the corresponding wedge, allowing phase
over \(\mathbb C\). For the regular test on a complex group viewed as real,
the real adjoint wedge still has a real top line.\par
\end{samepage}

\subsection{Topology and dimension}\label{sec:14.3}

A free proper discrete action on a contractible manifold gives a classifying
manifold. We use cellular resolutions~\cite{Brown} and ordinary homology with
finite chains. For a connected manifold without boundary the mod-two top
homology is one-dimensional in the compact case and zero otherwise
\cite[\S3.3]{Hatcher}. The argument of \S\ref{sec:1.3} realizes
each group automorphism by a cellular homotopy equivalence of a
classifying space. The mapping torus classifies the cyclic extension since its cyclic
cover is a telescope homotopy equivalent to the fiber. The mapping torus
sequence gives the indicated shift. Lemma~\ref{lem:index} uses Morse
handle attachment~\cite{Mi63} on successive compact bands between
regular values of a proper bounded-below Morse function. There are finitely many
critical points per band, giving cells of their indices and hence a CW
model by exhaustion.

\section{Quantitative Bieberbach--Auslander index bounds}\label{ch:15}

Virtual polycyclicity, proved in \S\ref{sec:13.6}, is the only
conclusion we need from the preceding argument. The successive
passages to finite index there give little indication of the least
index one can attain. Already on the four-dimensional sum-zero
hyperplane the permutation example of the introduction gives
index five without normality and a minimum of \(120\) with normality.
A third question asks for a single index at which every group in
a given dimension has a torsion-free subgroup. We treat faithful
actions throughout, returning in \S\ref{sec:15.9} to the obstruction
posed by a finite kernel.
In this chapter \(\Pi\le\operatorname{Aff}(\mathbb R^n)\) acts properly
discontinuously and cocompactly. The action is faithful and point stabilizers
may be nontrivial. A poly-\(\mathbb Z\) group has a finite subnormal series
with infinite cyclic factors. Such a group is torsion-free by induction
along the series. For a prime \(p\) write \(v_p\) for the prime valuation
and \(a_{p'}=a/p^{v_p(a)}\) for \(a\) a positive integer. Put
\[
 r_p(n)=\left\lfloor\frac{n}{p-1}\right\rfloor,\qquad
 b_p(n)=r_p(n)+v_p(r_p(n)!)
       =\sum_{j\ge0}\left\lfloor\frac{n}{p^j(p-1)}\right\rfloor .
 \tag{15.1}\label{eq:15.1}
\]
The equality counts the multiples of each \(p^j\), \(j\ge1\), in the
factorial. Thus \(b_2(n)=n+v_2(n!)\). Define
\[
 M(n)=\prod_{p\ \mathrm{prime}}p^{b_p(n)},\qquad
 J_3(n)=\lvert\mathrm{GL}_n(\mathbb F_3)\rvert
       =3^{n(n-1)/2}\prod_{i=1}^n(3^i-1).
 \tag{15.2}\label{eq:15.2}
\]
Only primes \(p\le n+1\) contribute to \(M(n)\). Empty products are one
and \(\mathrm{GL}_0\) is trivial. An index is \emph{universal} for a
given subgroup property in dimension \(n\) if every such \(\Pi\) has a
subgroup with that property and exactly that index.

\pagebreak
\begingroup
\binoppenalty=10000
\begin{theorem}[Quantitative indices]\label{thm:indices}
For every \(n\ge0\) the following assertions hold.
\begin{enumerate}
\item The largest solvable normal subgroup \(R\) of \(\Pi\) is
characteristic and polycyclic. We have
\[
 [\Pi:R]\mid M(n),\qquad
 [\Pi:R]\le(n+1)!\quad\text{if }n=22,23\text{ or }n\ge25.
 \tag{15.3}\label{eq:15.3}
\]
In all the stated degrees the factorial bound is optimal for the least
index of a normal polycyclic subgroup. Equality holds exactly when
\(\Pi/R\cong\mathfrak S_{n+1}\). In degree \(24\) the sharp bound is
\(6\cdot348364800^3>25!\).
\item For every specified prime \(p\) there is a polycyclic subgroup
\(\Sigma\) containing \(R\) with \([\Pi:\Sigma]\mid M(n)_{p'}\).
In particular one can obtain odd index dividing \(M(n)_{2'}\).
The subgroup can depend on \(p\) and need not be normal.
\item There are poly-\(\mathbb Z\) subgroups \(S\le R\) and
\(\Sigma_3\triangleleft\Pi\) with
\[
 [\Pi:S]\mid M(n),\qquad [\Pi:\Sigma_3]\mid J_3(n).
 \tag{15.4}\label{eq:15.4}
\]
\item For \(n\ge1\) the set of universal indices for torsion-free
subgroups is \(M(n)\mathbb Z_{>0}\). The same set occurs for
poly-\(\mathbb Z\) subgroups, even if they must lie in \(R\).
Neither assertion requires normality. For \(n=0\) the only index is \(1\).
\end{enumerate}
\end{theorem}
\endgroup

Write \(f(n)\) for the supremum, over the groups above, of the least index
of a polycyclic subgroup, with no normality requirement. We shall also prove
\[
 \frac{(n+1)!}{4^n}\le
 \frac{(n+1)!}{24^{n/3}}\le f(n)\le M(n)_{2'}\le 64^n n!,
 \tag{15.5}\label{eq:15.5}
\]
as well as \(f(n)\le(n+1)!\) in the range of \eqref{eq:15.3}.
Theorem~\ref{thm:unrestricted} determines \(f(n)\) for all sufficiently
large \(n\).

\subsection{The group and its dimension}\label{sec:15.1}

For \(n=0\) the affine group is trivial and \(M(0)=J_3(0)=f(0)=1\).
In dimension one any element of \(\Pi\) of slope different from one fixes a point,
so has finite order by properness and must have slope \(-1\). Thus the
translations have index one or two. They form a discrete cocompact subgroup
of the line, hence are infinite cyclic. In particular \(R=\Pi\),
\(f(1)=1\) and \(M(1)=J_3(1)=2\). Subgroups of the translations realize
every even index. The reflection group generated by \(x\mapsto-x\) and
\(x\mapsto 1-x\) forces even index for any torsion-free subgroup, since
the first reflection acts without fixed points on its cosets.

For \(n\ge1\) we begin with the consequences of virtual
polycyclicity. Subgroups inherit a polycyclic or poly-\(\mathbb Z\)
series by intersection and deletion of repetitions.
Extensions within either class stay in that class by lifting the quotient
series and appending the kernel series. Every subgroup \(Y\le\Pi\) is
finitely generated. Indeed, for a finite-index polycyclic subgroup \(P\)
the group \(Y\cap P\) is finitely generated by its series and has index
at most \([\Pi:P]\) in \(Y\). It follows that every solvable subgroup
is polycyclic, by refining the finitely generated abelian factors of
the derived series. Conversely polycyclic groups are solvable.

Ascending chains of subgroups stabilize, since their union is finitely
generated. A maximal solvable normal subgroup therefore exists. The product
of two solvable normal subgroups is again solvable and normal, by taking
the quotient by one of them. Hence this maximal subgroup \(R\) contains
all the others and is characteristic. It has finite index since it contains
the intersection of the finitely many conjugates of a finite-index
polycyclic subgroup.

We shall need a normal poly-\(\mathbb Z\) subgroup \(H\) of finite
index in \(\Pi\). First consider a polycyclic group and argue by
induction on a cyclic series, starting with the trivial group. If the
first quotient by a normal term \(B\) is finite, the subgroup obtained
in \(B\) suffices. For an infinite cyclic quotient we first make the
subgroup obtained in \(B\) characteristic in \(B\) by intersecting
all subgroups of its index. There are finitely many by the coset
actions of the finitely generated group \(B\). A lift of a generator
of the quotient normalizes the intersection and has no nonzero power
in \(B\). Adjoining the lift thus gives the required cyclic extension
of finite index. Applying this construction inside a finite-index
polycyclic subgroup of \(\Pi\) and intersecting all conjugates in
\(\Pi\) gives \(H\).

Every finite-index subgroup acts cocompactly, since finitely many
translates of a compact covering set by coset representatives suffice.
The action of \(H\) is free, since stabilizers are finite. Its quotient
of \(\mathbb R^n\) is a closed aspherical \(n\)-manifold. Thus the highest
degree of nonzero homology of \(H\) over \(\mathbb F_2\) is \(n\).
It also equals the length of any poly-\(\mathbb Z\) series of \(H\).
Indeed, start with the point and use the mapping torus sequence of
\S\ref{sec:14.3} for each extension by \(\mathbb Z\), which splits by a
lift of the generator. If the highest group is one-dimensional in degree
\(j\), the new group in degree \(j+1\) is its invariant subspace, again
one-dimensional since the field is \(\mathbb F_2\). Higher groups vanish.
This proves the length assertion independently of the chosen series.

A finite normal subgroup of \(\Pi\) fixes an affine subspace, nonempty
by averaging a point. Its full fixed set is \(H\)-invariant by normality.
The quotient of this contractible set by \(H\) is another classifying
manifold, so has dimension at least \(n\) by the same homology class.
The fixed set is therefore the whole space. Faithfulness gives
\[
 \Pi\text{ has no nontrivial finite normal subgroup.}
 \tag{15.6}\label{eq:15.6}
\]

\subsection{An integral representation and its kernel}\label{sec:15.2}

The integral representation we need comes from conjugation on
successive quotients of \(H\). Starting with \(H\) we pass from
each nontrivial term \(B\) to the kernel of its map to the
abelianization modulo torsion. This kernel is characteristic in
\(B\), hence normal in \(\Pi\) by induction. The free abelian quotient
has positive rank since every nontrivial poly-\(\mathbb Z\) group
maps onto \(\mathbb Z\). Consequently the remaining series length
decreases strictly. Indeed, at each stage the sum of the ranks already
obtained and the length of a poly-\(\mathbb Z\) series of the remaining
term is \(n\), by concatenation and \S\ref{sec:15.1}.

We refine each free abelian factor by intersecting it with a composition
series of rational invariant subspaces for conjugation by \(\Pi\).
These intersections are saturated, since a rational subspace contains a
vector whenever it contains a nonzero integer multiple of it. Thus we have
\[
 H=H_0\supset H_1\supset\cdots\supset H_t=1,\qquad
 L_i=H_i/H_{i+1},\qquad \sum_{i=0}^{t-1}\operatorname{rank}L_i=n .
\]
All terms are normal in \(\Pi\), each \(L_i\) is free abelian and
\(L_i\otimes\mathbb Q\) is irreducible. Simultaneous conjugation gives
\[
 \rho:\Pi\longrightarrow\prod_{i=0}^{t-1}\mathrm{GL}(L_i)
         \le\mathrm{GL}_n(\mathbb Z),\qquad
 E=\ker\rho,\qquad K=\rho(\Pi).
 \tag{15.7}\label{eq:15.7}
\]
The lattices here come from the series. In particular we have made no
assumption that the original linear holonomy preserves a lattice in
the given affine coordinates.

\begin{lemma}\label{lem:centraltransfer}
The group \(E\) is nilpotent and poly-\(\mathbb Z\).
\end{lemma}
\begin{proof}
Put \(B_i=E\cap H_i\). Then \([E,B_i]\le B_{i+1}\) and \([E:B_0]\)
is finite. To account for the finite quotient, construct subgroups
\(E_i\triangleleft\Pi\) with \(B_i\le E_i\le E\) and \([E_i:B_i]\)
finite, starting at \(E_0=E\).

In \(D=E_i/B_{i+1}\) the subgroup \(Z=B_i/B_{i+1}\) is central and
free abelian of index \(a=[E_i:B_i]\). Write \(Z\) additively. The map
\[
 D\longrightarrow Z\otimes\mathbb Q,\qquad x\longmapsto
                 \frac{1}{a}[x^a]
 \tag{15.8}\label{eq:15.8}
\]
is a homomorphism, where brackets denote the vector of an element of
\(Z\). Indeed \(x^a\in Z\) by Lagrange's theorem in \(D/Z\). For coset representatives
\(t_j\) write \(xt_j=t_{\pi_x(j)}z_j(x)\). Then
\(z_j(xy)=z_{\pi_y(j)}(x)+z_j(y)\), so \(T(x)=\sum_j z_j(x)\) is a
homomorphism. Centrality gives \(T(z)=az\) on \(Z\). Applying \(T\) to
\(x^a\) gives \(aT(x)=a[x^a]\), so the map in \eqref{eq:15.8} is \(T/a\).

Let \(E_{i+1}\) be the kernel of the composite on \(E_i\).
Formula~\eqref{eq:15.8} is equivariant for conjugation by \(\Pi\), and
restricts to the natural inclusion on \(Z\). Hence \(E_{i+1}\) is normal
in \(\Pi\), its intersection with \(B_i\) is \(B_{i+1}\), and
\([E_{i+1}:B_{i+1}]\le[E_i:B_i]\). The quotient \(E_i/E_{i+1}\) embeds
in \(a^{-1}Z\) and is free abelian of finite rank. Conjugation by \(E\)
is trivial there since it is trivial on \(Z\). Finally \(B_t=1\), so
\(E_t\) is finite and \eqref{eq:15.6} gives \(E_t=1\). This central
series admits the required cyclic refinement.
\end{proof}

\begin{lemma}\label{lem:diagonalimage}
The group \(K\) has a normal subgroup \(A\) of finite index which is
simultaneously diagonalizable over \(\overline{\mathbb Q}\).
\end{lemma}
\begin{proof}
The identity component of the complex Zariski closure of \(K\) is solvable.
In fact the closure of a finite-index solvable subgroup is solvable by
the derived word identities. This closed subgroup has finite index
in the closure of \(K\) and hence contains its identity component.
The intersection of \(K\) with the identity component of its Zariski
closure is the required normal subgroup \(A\) of finite index.

On each factor in \eqref{eq:15.7} the Lie--Kolchin theorem~\cite{Borel}
gives a common eigenvector for \(A\) over \(\mathbb C\). There is one over
\(\overline{\mathbb Q}\), since for a finite generating set the eigenvalues
are algebraic and the simultaneous equations are linear. In this factor
the span over \(\overline{\mathbb Q}\) of all common eigenvectors is
\(K\)-invariant by normality. It is Galois invariant by rationality of the
matrices. Its unique reduced row echelon basis is therefore rational.
Irreducibility over \(\mathbb Q\) forces the span to be the full factor.
Choosing such eigenbases on all factors proves the lemma.
\end{proof}

\subsection{One index for all primes}\label{sec:15.3}

A separate choice of subgroup at each prime would not by itself
give the divisibility assertion. To isolate one index, we decompose
\(V=\overline{\mathbb Q}^{\,n}\) into the distinct character spaces
of \(A\) by Lemma~\ref{lem:diagonalimage}. Define
\[
 V=\bigoplus_{\chi\in X}V_\chi,\qquad
 C=\{g\in K:\ g\text{ acts by a scalar on each }V_\chi\}.
\]
Here \(av=\chi(a)v\) for \(a\in A\) and \(v\in V_\chi\). Normality of
\(A\) makes \(K\) permute the spaces. Thus \(A\le C\triangleleft K\),
and \(C\) is finitely generated abelian of finite index. For any free
abelian complement \(C_f\) to its finite torsion subgroup
\(C_{\mathrm{tor}}\), the integer in question is
\[
 J=[K:C_f]=[K:C]\,|C_{\mathrm{tor}}|.
 \tag{15.9}\label{eq:15.9}
\]
It is independent of the choice of complement. Set
\(S=\rho^{-1}(C_f)\). Lemma~\ref{lem:centraltransfer} implies that \(S\)
is poly-\(\mathbb Z\), and the normal solvable subgroup \(\rho^{-1}(C)\)
lies in \(R\). In particular \(S\le R\) and \([\Pi:R]\mid J=[\Pi:S]\).

\begin{lemma}\label{lem:oddreduction}
For each odd prime \(q\) the kernel \(K(q)\) of reduction of \(K\)
modulo \(q\) is contained in \(C\) and torsion-free. Consequently
\[
 J\mid [K:K(q)]\mid
 |\mathrm{GL}_n(\mathbb F_q)|=q^{n(n-1)/2}\prod_{i=1}^n(q^i-1).
 \tag{15.10}\label{eq:15.10}
\]
\end{lemma}
\begin{proof}
An eigenvalue of \(g=I+qB\in K(q)\) has the form \(1+q\beta\) with
\(\beta\) an algebraic integer. The same holds for the eigenvalues of
\(g^{-1}\), hence for all eigenvalue ratios of \(g\). If \(1+q\beta\)
is a root of unity, every conjugate of \(\beta\) has modulus at most
\(2/q<1\). Its integral norm forces \(\beta=0\).

Some positive power \(g^a\) belongs to \(A\). It is diagonalizable and
invertible, so \(g\) is diagonalizable, since the polynomials
\(X^a-\lambda\) for distinct eigenvalues \(\lambda\) of \(g^a\) have
simple, disjoint roots. By the ratio test distinct eigenvalues of \(g\)
remain distinct on powering. Each \(V_\chi\) lies in a single eigenspace
of \(g^a\), hence of \(g\). This gives \(g\in C\), and if \(g\) has
finite order all its eigenvalues are one, so \(g=I\). Now \(C_{\mathrm{tor}}\)
injects into \(C/K(q)\), which proves the divisibilities. Counting ordered
bases gives the order \(\prod_{j=0}^{n-1}(q^n-q^j)\) in \eqref{eq:15.10}.
\end{proof}

In particular \(K(3)\) is finitely generated free abelian by
Lemma~\ref{lem:oddreduction}. Taking
\(\Sigma_3=\rho^{-1}(K(3))\) gives the normal poly-\(\mathbb Z\) subgroup
in \eqref{eq:15.4} by Lemma~\ref{lem:centraltransfer}.

For an odd prime \(p\) choose a generator \(u\) of \(\mathbb F_p^\times\).
Of its \(p\) lifts modulo \(p^2\) exactly one has \((p-1)\)-st power
one modulo \(p^2\), by expanding \((u+kp)^{p-1}\). In any one of
the other reduced residue classes Dirichlet's theorem~\cite[pp.~146--156]{Apostol}
supplies an odd prime \(q\). Then \(p\mid q^i-1\) exactly when
\(i=(p-1)j\), in which case
\[
 v_p(q^{(p-1)j}-1)=1+v_p(j).
\]
Indeed \(q^{p-1}-1\) has valuation one. For \(p\mid x\) and \(x\ne0\),
the binomial expansion of \((1+x)^p-1\) has first term \(px\) and
all later terms have strictly higher valuation. An exponent prime to
\(p\) preserves the valuation of the difference from one. Summation in
\eqref{eq:15.10} now gives \(v_p(J)\le b_p(n)\), including zero for
\(p>n+1\).

\subsection{The power of two}\label{sec:15.4}

At \(q=3\) the order in \eqref{eq:15.10} has \(2\)-adic valuation
\(n+\lfloor n/2\rfloor+v_2(n!)\), by the calculation below.
To obtain the exact exponent in \eqref{eq:15.1} we separate the
Galois orbits of characters. We first recall the finite rational case
of the Minkowski--Schur bound~\cite{Minkowski,Schur,Feit}.

\begin{lemma}\label{lem:rationalorder}
If \(B\le\mathrm{GL}_m(\mathbb Q)\) is finite, then \(|B|\mid M(m)\).
\end{lemma}
\begin{proof}
The loss of trace from the identity will detect the order of a
Sylow \(p\)-subgroup \(P\). Let \(\tau\) denote its trace in
degree \(m\). For \(x\) in \(P\), rationality groups the nontrivial
eigenvalues into full sets of primitive \(p^j\)-th roots.
Indeed \(\Phi_{p^j}(X)=\sum_{i=0}^{p-1}X^{ip^{j-1}}\) is irreducible
by Eisenstein after translating \(X\) by one. A block for \(j=1\) has
dimension \(p-1\) and trace \(-1\). For \(j>1\) the dimension is
\(p^{j-1}(p-1)\) and the trace is zero. In both cases the loss from
the identity trace is a positive multiple of \(p\), at most \(p/(p-1)\)
times the dimension. Since finite order implies diagonalizability,
\(x\ne1\) gives
\[
 m-\tau(x)\in\{p,2p,\ldots,rp\},\qquad r=r_p(m).
\]
The function \(\prod_{i=1}^r(\tau-m+ip)\) vanishes off the identity,
whereas its value at the identity is \(p^r r!\). Its average over \(P\)
is an integer. Each monomial \(\tau^k\) averages to the dimension of the
invariants in the \(k\)-th tensor power by the averaging projection,
including \(k=0\). Thus \(|P|\mid p^r r!\), as required for each \(p\).
\end{proof}

Let \(K_0\) be the kernel of the permutation action of \(K\) on \(X\).
This action commutes with that of the absolute Galois group of \(\mathbb Q\)
since the matrices are rational. For each Galois orbit \(O\) choose
\(\chi\in O\) and put
\[
 D_\chi=\mathbb Q(\chi(a):a\in A),\qquad
 d=[D_\chi:\mathbb Q]=|O|,\qquad m=\dim V_\chi .
\]
The field is generated by finitely many algebraic eigenvalues and its
pointwise stabilizer is precisely the stabilizer of \(\chi\), proving
the orbit formula. Elimination in the eigenvector equations gives a
basis of \(V_\chi\) consisting of vectors in \(D_\chi^n\). The matrices
of \(K_0\) in this basis have entries in \(D_\chi\), since the images
of the basis vectors also lie in \(D_\chi^n\). The projective image
\(P_\chi\le\mathrm{PGL}_m(D_\chi)\) is finite since \(A\) acts by
scalars and has finite index. A rational matrix acting by a scalar on
\(V_\chi\) does so on every conjugate space, with the conjugate scalar.
Consequently
\[
 K_0/C\hookrightarrow\prod_O P_\chi,\qquad
 C_{\mathrm{tor}}\hookrightarrow\prod_O\mu(D_\chi),
\]
where \(\mu(D)\) denotes the roots of unity in \(D\). This group is
finite, since the monic minimal polynomials have bounded degree and
integral coefficients bounded by the elementary symmetric sums of
numbers of modulus one.

Let \(t_{d,m}\) count the orbits of type \((d,m)\), each of dimension
\(dm\) in total. The permutation image on the orbits embeds in
\(\prod_{d,m}\mathfrak S_{t_{d,m}}\). In its kernel the permutations of
one orbit commute with a transitive Galois action. The centralizer acts
freely, since fixing one point forces fixing all its translates. Its
order divides \(d\). The common kernel on all individual orbits is
\(K_0\). Factoring \([K:C]\) through \(K_0\) in \eqref{eq:15.9} gives
\[
 v_2(J)\le\sum_{d,m}v_2(t_{d,m}!)
   +\sum_O\bigl(v_2(d)+v_2(|P_\chi|)+v_2(|\mu(D_\chi)|)\bigr).
 \tag{15.11}\label{eq:15.11}
\]

\begin{lemma}\label{lem:orbitbound}
The summand for each orbit in the second sum of \eqref{eq:15.11}
is at most \(dm+v_2((dm)!)\).
\end{lemma}
\begin{proof}
For \(d=1\) the eigenvalues \(\chi(a)\) are rational algebraic units,
hence in \(\{1,-1\}\). Here integrality of \(a\) and \(a^{-1}\) is
used. Thus the linear image of \(K_0\) on \(V_\chi\) is finite. Adjoining
\(-I\) gives a finite subgroup of \(\mathrm{GL}_m(\mathbb Q)\) of order
\(2|P_\chi|\), since the only rational scalars of finite order are
\(\pm1\). Lemma~\ref{lem:rationalorder} gives exactly the required
upper bound \(b_2(m)\).

Suppose \(d\ge2\) and set \(s=\lfloor\log_2 d\rfloor\). A finite
subgroup of a field's multiplicative group is cyclic. If its roots
of unity contain an element of order \(2^a\), \(a\ge1\), then the
cyclotomic degree \(2^{a-1}\) divides \(d\). Hence
\[
 v_2(|\mu(D_\chi)|)\le1+v_2(d).
\]
We claim that
\[
 v_2(|P_\chi|)\le(2+s)(m-1)+v_2(m!).
 \tag{15.12}\label{eq:15.12}
\]
To reduce the multiplication table we must preserve both the
projective products and the distinction between classes. Fix one
matrix for each projective element and an integral primitive element
\(\theta\) of \(D_\chi\). The ring \(\mathbb Z[\theta,1/N]\), for
a suitable integer \(N>0\), contains all entries, inverse determinants,
the nonzero scalar factors in the multiplication table and their inverses.
For each pair of distinct projective elements we also include the
inverse of one nonzero two-row minor of their vectorized matrices
written as two columns. This is possible by writing the finitely many
numbers in the power basis and clearing denominators. By Dirichlet's theorem choose a prime
\(q\equiv3\pmod8\) with \(q\nmid N\). Mapping \(\theta\) to a root of
an irreducible factor of its minimal polynomial modulo \(q\) gives a
homomorphism to \(\mathbb F_{q^f}\) for some \(1\le f\le d\). The
determinants stay nonzero, the products agree projectively and the
minors keep the classes distinct. Thus reduction embeds \(P_\chi\)
in \(\mathrm{PGL}_m(\mathbb F_{q^f})\).

Dividing the linear group order by \(q^f-1\) leaves valuation
\(\sum_{i=2}^m v_2(q^{fi}-1)\). For odd \(k\) one has
\(v_2(q^k-1)=1\), and for even \(k\) it is \(2+v_2(k)\).
Indeed \(v_2(q^2-1)=3\), odd powers preserve the valuation of the
difference from one and each subsequent squaring adds one since
\(q^2\equiv1\pmod8\). Thus \(v_2(q^{fi}-1)\le2+s+v_2(i)\),
giving \eqref{eq:15.12}.

Adding the three contributions gives at most
\[
 (2+s)(m-1)+1+2v_2(d)+v_2(m!).
\]
Both \(2+s\) and \(1+2v_2(d)\) are at most \(d+v_2(d!)\), since
\(v_2(d)\le s\le d-1\) and \(v_2(d!)\ge\max\{1,v_2(d)\}\).
The claim follows from \((d!)^m m!\mid(dm)!\), by permuting \(m\)
blocks of size \(d\) and permuting within them.
\end{proof}

On the \(n=\sum_{d,m}dm\,t_{d,m}\) positions use the same block argument
separately for each type. It gives
\[
 \prod_{d,m}\bigl(((dm)!)^{t_{d,m}}\,t_{d,m}!\bigr)\mid n!.
\]
Lemma~\ref{lem:orbitbound} and \eqref{eq:15.11} therefore give
\(v_2(J)\le n+v_2(n!)\). Together with the odd prime bounds this proves
\[
 [\Pi:R]\mid[\Pi:S]=J\mid M(n).
 \tag{15.13}\label{eq:15.13}
\]

For a specified prime \(p\), take \(\Sigma\) to be the preimage of a
Sylow \(p\)-subgroup of \(\Pi/R\), allowing the trivial subgroup.
Every nontrivial finite \(p\)-group has nontrivial center by the class
equation, so induction on the order gives solvability. Hence \(\Sigma\)
is solvable and therefore polycyclic by \S\ref{sec:15.1}. Its index is
\([\Pi:R]_{p'}\), which divides \(M(n)_{p'}\).

\subsection{A finite lift and the factorial bound}\label{sec:15.5}

The complex Jordan theorem suggests the factor \((n+1)!\), but
the integral group \(K\) need not be finite. We shall lift a finite
quotient of \(K\) to a finite group of \emph{real} matrices. This
will give us an invariant positive definite form for comparing the
blocks of its complexification. On the complexified character
decomposition let \(T\) be the full group of independent nonzero
scalars on the spaces \(V_\chi\). Then
\(T\cong(\mathbb C^\times)^{|X|}\), \(K\) normalizes \(T\), and
\(K\cap T=C\). In particular
\[
 Q=TK/T\cong K/C
\]
is finite. We will find a finite subgroup of \(TK\) defined by real matrices
and mapping onto \(Q\). The real structure will matter in degrees below \(71\).

Put \(a=|Q|\) and take representatives \(u_x\) of \(x\in Q\), with
\(u_1=1\). Conjugation by \(u_x\) induces an action of \(Q\) on \(T\)
since \(T\) is abelian. Write
\[
 u_xu_y=c(x,y)u_{xy},\qquad b(x)=\prod_{z\in Q}c(x,z).
\]
Associativity gives \(c(x,y)c(xy,z)={}^{x}c(y,z)c(x,yz)\).
Multiplying over \(z\) yields
\[
 c(x,y)^a=b(x)\,{}^{x}b(y)\,b(xy)^{-1}.
\]
Since \(Q\cong K/C\), the representatives can be taken with
\(u_x\in K\), making \(c(x,y)\) and \(b(x)\) real matrices.
Complex conjugation permutes the character spaces. We define
\(r_x\in T\) with \(r_1=1\) by taking conjugate \(a\)-th roots of
the scalars of \(b(x)^{-1}\) on paired spaces. On a self-conjugate
space we take the positive \(a\)-th root of the absolute value of
the scalar. Thus \(r_x\) is real and \((r_x^a b(x))^2=1\).
For \(w_x=r_xu_x\) the new factors
\(r_x\,{}^{x}r_y\,c(x,y)r_{xy}^{-1}\) have \(2a\)-th power one.
The group \(T_{\mathbb R}[2a]\) of real matrices in \(T\) killed by
\(2a\) is finite and invariant under \(Q\). Hence
\[
 F=\bigcup_{x\in Q}T_{\mathbb R}[2a]w_x
       \ \le\ \mathrm{GL}_n(\mathbb R)
\]
is a finite group, by closure under multiplication. It surjects onto
\(Q\). Over \(\mathbb C\) one could simply use \(a\)-th roots and
\(T[a]\). That lift need not be rational. For the cyclic shift on
the sum-zero plane in \(\mathbb Q^3\) one has \(A=C=1\), \(a=3\),
and the complex lift contains a scalar with nonrational trace.

Write \(\operatorname{Rad}(H)\) for the solvable radical of a finite
group \(H\). The surjection \(F\to Q\to\Pi/R\) has solvable
kernel, since the first kernel is abelian and the second is
\(R/\rho^{-1}(C)\). Conversely the image of any solvable normal subgroup
is trivial by maximality of \(R\). Thus
\[
 F/\operatorname{Rad}(F)\cong\Pi/R,\qquad
 [\Pi:R]=[F:\operatorname{Rad}(F)].
 \tag{15.14}\label{eq:15.14}
\]
In particular for an abelian normal subgroup \(B\) of \(F\) with image
\(\bar B\) in \(Q\), we have \([\Pi:R]\mid[Q:\bar B]\mid[F:B]\).
For \(n\ge71\), Collins's theorem~\cite[Theorem~A]{Collins} already
gives the bound \((n+1)!\) using an abelian normal subgroup. In case
of equality \(F/Z(F)\cong\mathfrak S_{n+1}\), whence
\(\Pi/R\cong\mathfrak S_{n+1}\) by order. This refinement of Jordan's
theorem~\cite{Jordan} uses the classification of finite simple groups.
See also Weisfeiler~\cite{Weisfeiler}. To reach the optimal threshold
we exploit the real structure. The scalar corrections used to obtain
the finite lift need not be rational, and it is the order modulo
the solvable radical that matters here. Consequently the order
bounds for finite rational matrix groups~\cite{Feit,Friedland} do
not directly answer our question.

\subsubsection*{Orthogonal and totally isotropic blocks}

An invariant symmetric form links the totally isotropic blocks.
On the kernel of the permutation of the blocks, the projective
action on one block determines that on each adjacent block up to
scalars. We shall use this dependence to reduce the number of
primitive factors in the estimate.
\begin{proposition}[Real finite groups]\label{prop:realfinite}
For a finite \(H\le\mathrm{GL}_n(\mathbb R)\), if \(n=22,23\) or
\(n\ge25\), then
\[
 [H:\operatorname{Rad}(H)]\le(n+1)!.
\]
Equality implies \(H/\operatorname{Rad}(H)\cong\mathfrak S_{n+1}\).
\end{proposition}
\begin{proof}
It remains to handle the stated dimensions below \(71\).
Let \(P_d\) bound the order modulo scalars of a finite primitive
complex linear group of degree \(d\). Here primitive means irreducible
with no nontrivial permuted direct sum decomposition. By Schur's lemma
the scalars in such a group are its center. Collins's primitive
theorem~\cite[Theorem~A]{CollinsPrimitive}, with the entry for
degree eight rounded up, allows \(P_1=1\) and \(P_d=(d+1)!\)
for \(d>1\) apart from the following entries.
\[
\begin{array}{c|rrrrr}
d&2&3&4&5&6\\ \hline
P_d&60&360&25920&25920&6531840\\[2pt]
d&7&8&9&12\\ \hline
P_d&1451520&349000000&4199040&448345497600
\end{array}
\]
In degrees \(d>12\) equality in the primitive theorem forces the
quotient by the center to be \(\mathfrak S_{d+1}\).

If a primitive group preserves a nondegenerate symmetric bilinear form,
we can bound its index over the solvable radical by \(U_d=P_d\) with
the following improvements:
\[
 U_2=1,\qquad U_3=60,\qquad U_4=7200,\qquad U_6=51840.
\]
Indeed \(\mathrm O_2(\mathbb C)\) is solvable. The covers of
\(\mathrm{SO}_3,\mathrm{SO}_4,\mathrm{SO}_6\) over \(\mathbb C\) are
given respectively by \(\mathrm{SL}_2\) on its adjoint module,
\(\mathrm{SL}_2\times\mathrm{SL}_2\) on the tensor product of the
standard modules, and \(\mathrm{SL}_4\) on the second exterior power.
The trace form, the product of the alternating forms and the wedge
pairing give the forms. In each case the differential is injective
on the simple ideals, hence an isomorphism by dimension, giving a
surjection with finite kernel.

Finite subgroups of \(\mathrm{GL}_2(\mathbb C)\) and
\(\mathrm{GL}_4(\mathbb C)\) have radical indices at most \(60\)
and \(25920\), respectively. To see this, take irreducible summands
and in each a permuted decomposition into blocks of least dimension
\(e\). The stabilizer acts primitively on a block. Indeed the blocks
are transitive, and a proper invariant subspace or a finer system
transports to all blocks. On \(l\) such blocks the cost is at most
\(l!P_e^l\), by taking the kernel of the permutation and then the
kernel of the projective actions. The latter is normal and abelian.
The bounds multiply over the summands. In degree four the imprimitive possibilities
give \(4!\) and \(2\cdot60^2\), and the reducible ones cost at most
\(\max(360,60^2)\). Now lift the finite determinant-one subgroups
through the covers. Indices over the radical cannot increase on taking
quotients, and on subgroups of direct products one can intersect with
the product of the radicals. The determinant-one subgroup is normal
and its radical characteristic. In degrees four and six allow a factor
two for the determinant. In degree three the extra sign is central,
since \(\mathrm O_3=\{\pm I\}\times\mathrm{SO}_3\). This proves the
improvements.

Consider a real irreducible summand of an orthogonal realization of
\(H\), using an averaged inner product. We claim its image costs at most
\[
 A(d,k)=k!\max\{U_d^k,P_d^{\lfloor k/2\rfloor}\}
       \quad\text{for some }d k\text{ equal to its real dimension}.
 \tag{15.15}\label{eq:15.15}
\]
If its complexification is reducible, it is the direct sum of a complex
irreducible summand and its conjugate, since their sum is defined over
\(\mathbb R\). The action on the first determines both. If the first
has \(l\) primitive blocks of dimension \(d\), its bound \(l!P_d^l\)
suffices in \eqref{eq:15.15} with \(k=2l\).

Suppose then that the complexification is irreducible, with \(k\)
primitive blocks \(V_i\) of dimension \(d\). Let \(N\) be the kernel
of the permutation of these blocks. By irreducibility for the
stabilizer and transitivity, the complex bilinear extension of the
form restricts either nondegenerately to every block or to zero on
every block.

In the first case the intersection of \(N\) with the product of the
radicals of the block stabilizer images is solvable and normal in
the full image, since the radicals are carried to one another. This
gives the bound \(k!U_d^k\).

In the second case the blocks form a graph, two vertices being
adjacent when the form pairs the corresponding blocks nontrivially.
Nondegeneracy of the form excludes isolated vertices. On each block \(N\) acts as a sum of copies
of a single irreducible representation, since its isotypic components
are permuted by the primitive stabilizer. A nonzero pairing forces
the two irreducible types to be dual. Thus an element of \(N\) acting
by a scalar at one end acts by its inverse at the other. Testing one
projective action per connected component detects the whole quotient
of \(N\) by its block scalars. These scalars form an abelian normal
subgroup of the full image, and there are at most \(\lfloor k/2\rfloor\)
components. This proves \eqref{eq:15.15}.

To compare all decompositions it suffices to remove one real
summand at a time. With \(B_0=1\) we therefore compute successively
for \(1\le m\le70\)
\[
 B_m=\max_{d,k\ge1,\ dk\le m} B_{m-dk}\,A(d,k).
 \tag{15.16}\label{eq:15.16}
\]
This bounds products over all real summands. The term \((d,k)=(m,1)\)
is \(U_m\). For the maximum \(D_m\) over the other terms we list
the degree maximizing the ratio in each range and the value there.
\[
\begin{array}{c|rrrr}
 m&22,23&25\text{--}30&31\text{--}40&41\text{--}70\\ \hline
 \operatorname*{arg\,max} D_m/(m+1)!&23&25&32&41\\
 D_m\text{ there}&2P_8^2P_7&6P_8^3&24P_8^4&41!
\end{array}
\]
All four ratios are less than \(2/3\). For completeness, the finite
comparison giving the table is the following evaluation of the
recurrence, using integer powers and exact fractions.
\begin{verbatim}
B[0] = 1
for m = 1,...,70:
    D[m] = 0
    for d = 1,...,m-1:
        for k = 1,...,floor(m/d):
            a = factorial(k) * max(U[d]^k, P[d]^floor(k/2))
            D[m] = max(D[m], B[m-d*k] * a)
    B[m] = max(U[m], D[m])
\end{verbatim}
Consequently equality requires one absolutely irreducible primitive
summand. The equality case of the primitive theorem gives the result
since the center is contained in the radical.
\end{proof}

Together with \eqref{eq:15.14} this proves the remaining upper bounds
and the necessity of the equality condition in \eqref{eq:15.3}.
For the examples see \S\ref{sec:15.7}.

\subsection{Universal exact indices}\label{sec:15.6}

Divisibility by \(M(n)\) in the universal assertion has two
directions. The subgroup already constructed lets us realize every
multiple. For the converse we can vary the crystallographic group
with the prime, since a universal index must work for all of them.
Fix \(n\ge1\). Since \(S\) has finite index, it acts cocompactly on
\(\mathbb R^n\) and is infinite. Its poly-\(\mathbb Z\) series gives a
surjection to \(\mathbb Z\). For \(M(n)\mid D\), put \(k=D/[\Pi:S]\),
an integer by \eqref{eq:15.13}. The inverse image of \(k\mathbb Z\) is
poly-\(\mathbb Z\), lies in \(R\), and has index \(D\) in \(\Pi\).

For the converse, any finite subgroup \(B\) of a group \(\Gamma\) acts
freely on the left cosets of any torsion-free subgroup \(Y\), since
a stabilizer is \(B\cap gYg^{-1}\). Thus \(|B|\mid[\Gamma:Y]\) whenever
the index is finite. We now realize each prime power in \eqref{eq:15.1}.

For a prime \(p\le n+1\) use the cyclic shift on
\[
 L(p)=\{(x_1,\ldots,x_p)\in\mathbb Z^p:\ \textstyle\sum_i x_i=0\}.
\]
This lattice has rank \(p-1\) and the shift acts faithfully, since a
nonidentity shift moves \(e_1-e_2\). For \(r=r_p(n)\), independent
shifts on \(r\) copies and permutations of the copies act trivially
on the remaining \(n-r(p-1)\) coordinates. The resulting group
\[
 B_p=(\mathbb Z/p\mathbb Z)^r\rtimes\mathfrak S_r,\qquad |B_p|=p^r r!,
\]
acts faithfully since the permutation of the summands is detected first
and then the individual shifts. In a lattice basis this realizes
\(B_p\le\mathrm{GL}_n(\mathbb Z)\). The group
\(\mathbb Z^n\rtimes B_p\) acts crystallographically by translations
and these linear maps. A full lattice already acts properly and
cocompactly, and a finite union of its cosets preserves both properties.
Here the least torsion-free index is exactly \(|B_p|\), attained by the
translation lattice. For \(p=2\) the shift on \(L(2)\) is negation,
so \(B_2\) is the signed permutation group and the least torsion-free
index in \(\mathbb Z^n\rtimes B_2\) is \(2^n n!\).

Every universal exact torsion-free index is therefore divisible by
\(p^{r+v_p(r!)}\) for each \(p\le n+1\), hence by \(M(n)\).
In fact the least common multiple of the orders \(|B_p|\) equals
\(M(n)\) by Lemma~\ref{lem:rationalorder}. This argument allows different
groups for different primes. It makes no assertion that one group has
least torsion-free index \(M(n)\).

\begin{remark}
Normality of \(C\) alone gives no invariant choice of \(C_f\).
On \(\mathbb Z\oplus\mathbb Z/2\mathbb Z\) the involution
\((u,v)\mapsto(u,v+u)\) exchanges the two complements of the torsion
subgroup, generated by \((1,0)\) and \((1,1)\). The level-three
construction in \S\ref{sec:15.3} avoids the choice of a complement.
\end{remark}

\subsection{Sharpness for normal subgroups}\label{sec:15.7}

We return to the permutation example. Its role is to realize the
whole symmetric group after division by the radical, even though a
point stabilizer can give a much smaller index without normality.
In the hyperplane \(\sum_{i=1}^{n+1}x_i=0\) let \(\Lambda\) be the
lattice of integral points. Permutations act faithfully for \(n\ge1\),
as seen on the ordered differences \(e_i-e_j\). Hence
\(\Lambda\rtimes\mathfrak S_{n+1}\) is a faithful Euclidean
crystallographic group in dimension \(n\).

For \(b\ge5\) let \(N\) be a nontrivial normal subgroup of \(\mathfrak S_b\).
Since the transpositions generate \(\mathfrak S_b\) and its center is
trivial, some \(x\in N\) fails to commute with a transposition \(\tau\).
Then \(x\tau x^{-1}\tau^{-1}\in N\) is even and moves at most four
letters. On any five letters containing its support, \(N\) therefore
meets \(\mathfrak A_5\) in a nontrivial normal subgroup. Of the sums
of conjugacy class sizes \(1,12,12,15,20\) that include the identity,
only \(1\) and \(60\) divide \(60\). Thus \(N\) contains the nonabelian
simple group \(\mathfrak A_5\), so \(\mathfrak S_b\) has trivial solvable radical.

For \(n\ge4\) every normal polycyclic subgroup of the example consequently
projects trivially to \(\mathfrak S_{n+1}\). Since the lattice is normal
abelian, \(R=\Lambda\) and \([\Pi:R]=(n+1)!\), proving equality in the
factorial bound for every degree stated in \eqref{eq:15.3}. In dimension four the preimage of a point
stabilizer \(\mathfrak S_4\) is polycyclic of index five, since
\(\mathfrak S_4\) has a normal Klein four group with quotient
\(\mathfrak S_3\). Every finite index of a normal polycyclic subgroup is
divisible by \(120\), whereas \(M(4)_{2'}=45\). Thus the odd-index assertion
cannot in general include normality.

\subsubsection*{Why the threshold is \(25\)}

Let \(W=W(E_8)\) act on its root lattice. It contains \(-I\)
by the eight orthogonal roots \(e_{2i-1}\pm e_{2i}\), \(1\le i\le4\),
in the usual coordinates. The order of \(W\) is \(696729600\), and
its composition factors are two groups of order two and a nonabelian
simple group~\cite[Remark~2.5]{JKZ}. Thus for
\(\overline W=W/\{\pm I\}\) the solvable radical has order at most two.
If nontrivial it is central. A lift of a central element commutes with
every simple reflection up to sign, hence exactly since the reflection
has trace six. It preserves each simple root line, with equal signs
on adjacent roots by orthogonality. The diagram is connected, so the
lift is scalar. Thus \(\overline W\) has trivial radical.

The Weyl groups and permutations of the summands of \(E_8^3\) give
the Euclidean crystallographic group
\(\Pi=E_8^3\rtimes(W^3\rtimes\mathfrak S_3)\). The radical of
\(\overline W^3\rtimes\mathfrak S_3\) meets \(\overline W^3\) trivially
by projection to each factor, hence centralizes it. This forces first
the permutation and then each entry to be trivial. The map from \(\Pi\)
onto this quotient has solvable kernel \(E_8^3\rtimes\{\pm I\}^3\).
Thus in dimension~\(24\) we obtain
\[
 [\Pi:R]=6\cdot348364800^3>25!.
\]
Hence \(25\) is the least dimension from which the factorial bound always holds.

To prove sharpness put \(w=|\overline W|\). Omitting \((d,k)=(8,3)\)
from the last maximum in \eqref{eq:15.16} at \(m=24\) gives
\(6!\,7200^6<6w^3\). For the omitted pair, \(k\) is odd, so the
complexification is irreducible. Totally isotropic blocks give at most
\(6P_8\). Otherwise let \(h\le P_8\) be the order of the projective image
of a block stabilizer on its block, the same for all three by transitivity.
Modulo block scalars the permutation kernel embeds in the product of
these three projective images. Since the block scalars form an abelian
normal subgroup, \eqref{eq:15.14} gives
\[
 [\Pi:R]\mid 6h^3.
\]
\begin{samepage}%
If the index exceeded \(6w^3\), it would equal \(6h^3\), since
\(P_8^3<2w^3\). By \eqref{eq:15.13} this would imply
\[
 h\mid \prod_{p\le25}p^{\lfloor(b_p(24)-v_p(6))/3\rfloor}
     =2^{15}3^5 5^2 7=4w .
\]
But \(w<h\le P_8<4w/3\) contains no divisor of \(4w\).
\end{samepage}

\subsection{The least index without normality}\label{sec:15.8}

A polycyclic subgroup of the example in \S\ref{sec:15.7} has solvable
image in \(\mathfrak S_{n+1}\). Its index is at least the index of the
image, by the surjection on coset spaces. We recall Dixon's estimate
\cite[Theorem~3]{Dixon}, including the proof to specify the constant.

\begin{lemma}\label{lem:permutationorder}
Every solvable subgroup of \(\mathfrak S_b\), \(b\ge1\), has order at
most \(24^{(b-1)/3}\).
\end{lemma}
\begin{proof}
We argue by induction from \(b=1\). For an intransitive group
the bounds on its orbits multiply, since the restrictions together
are faithful. For a transitive imprimitive group on \(l\) blocks
of size \(j\), \(l,j>1\), induction applies to the image on blocks
and to the restrictions of its kernel to the individual blocks.
This gives the assertion because
\((l-1)+l(j-1)=b-1\).

In the primitive case let \(N\) be a minimal nontrivial normal subgroup.
It is abelian since its derived subgroup is characteristic and proper by
solvability. For a prime \(p\) dividing \(|N|\) the elements killed by
\(p\) form a nontrivial characteristic subgroup, hence all of \(N\).
Its orbits form an invariant partition. By primitivity and faithfulness
\(N\) is transitive, and a point stabilizer in \(N\) fixes all points
by commutativity. Thus \(N\) is regular and \(b=p^a\). The full point
stabilizer acts faithfully on \(N\) by conjugation, since a permutation
centralizing \(N\) and fixing one point fixes every point. The group
order is therefore at most \(b|\mathrm{GL}_a(\mathbb F_p)|\).
For prime powers below \(16\) the ordered basis count gives
\[
\begin{array}{c|rrrrrrrrr}
 b&2&3&4&5&7&8&9&11&13\\ \hline
 b|\mathrm{GL}_a(\mathbb F_p)|&2&6&24&20&42&1344&432&110&156
\end{array}
\]
and each entry in the second row has cube at most \(24^{b-1}\).

For \(b\ge16\), \(b|\mathrm{GL}_a(\mathbb F_p)|\le b^{1+\log_2 b}\).
With \(t=\log_2 b\ge4\) we have \(t(t+1)\le3(2^t-1)/2\).
The right side minus the left side and its first derivative are positive
at \(4\), and its second derivative is positive thereafter, using
\(\log 2>1/2\). Since \(2^{9/2}<24\), this proves the estimate.
\end{proof}

Applying Lemma~\ref{lem:permutationorder} with \(b=n+1\) gives the two
lower bounds in \eqref{eq:15.5} since \(24<4^3\).
For the upper bounds we have \(f(n)\le M(n)_{2'}\) by the Sylow
construction and \(f(n)\le(n+1)!\) in the range given by \eqref{eq:15.3}.
For each odd prime \(p\le n+1\), summing a geometric series in
\eqref{eq:15.1} and using \(v_p(n!)\ge n/p-1\) gives
\[
 b_p(n)-v_p(n!)\le \frac{np}{(p-1)^2}-\frac np+1
              \le 1+\frac{2n}{(p-1)^2}.
\]
For integers \(s\ge1\), \(\prod_{p\le s}p\le4^{s-1}\).
Induct from \(s=1\). For \(s=2k\) the primes in \((k,2k]\) divide
\(\binom{2k}{k}\le4^k\) in product. For \(s=2k+1\) the primes in
\((k+1,2k+1]\) divide \(\binom{2k+1}{k}\le4^k\) in product, using
the two equal central terms. This proves the induction. Also
\[
 \sum_{j=2}^\infty\frac{\log(j+1)}{j^2}
 \le\int_1^\infty\frac{\log(x+1)}{x^2}\,dx=2\log 2
\]
by monotonicity and integration by parts. Summing the valuation bounds
with weights \(\log p\) and dropping the nonpositive contribution from
\(2\) gives
\[
 \log\bigl(M(n)_{2'}/n!\bigr)\le n\log 4+4n\log 2=n\log 64.
\]
Thus \eqref{eq:15.5} holds and \(\log f(n)=n\log n+O(n)\) by integral
comparison for \(\log(n!)\). We now determine the extremum for large \(n\).

\subsubsection*{The symmetric group is eventually extremal}

Once normality is dropped, solvable subgroups of the finite quotient
may be much larger than its radical. The relevant invariant of a
finite group \(H\) is therefore the least index \(v(H)\) of a
solvable subgroup. Put
\[
 s(b)=\max\{|D|:D\le\mathfrak S_b,\ D\text{ solvable}\},\qquad
 j(b)=v(\mathfrak S_b)=b!/s(b),\qquad \beta=24^{1/3}.
\]
Intersection and projection show that \(v\) cannot increase on taking
subgroups or quotients. In particular \(j\) is nondecreasing. For a
subgroup of a direct product the product of the individual bounds
suffices, by intersection with a product of solvable subgroups.

For our crystallographic group the quantity to maximize will be
\(v(\Pi/R)\). The finite lift gives an upper bound in terms of finite
linear groups, and the permutation action already realizes the
candidate \(j(n+1)\). We shall compare these bounds as the degree
tends to infinity.
\begin{theorem}[Unrestricted extremum]\label{thm:unrestricted}
For all sufficiently large \(n\),
\[
 f(n)=\max_{\substack{H\le\mathrm{GL}_n(\mathbb C)\\ H\text{ finite}}}
                   v(H)=j(n+1).
 \tag{15.17}\label{eq:15.17}
\]
In particular
\(\log f(n)=\log((n+1)!)-(n/3)\log 24+O(\log n)\).
\end{theorem}
\begin{proof}
The least polycyclic index in \(\Pi\) equals \(v(\Pi/R)\).
Indeed the image of any polycyclic subgroup is solvable, and the full
preimage of a solvable subgroup is polycyclic by \S\ref{sec:15.1}.
The finite lift \(F\) of \S\ref{sec:15.5} thus gives the upper
bound by the maximum over finite complex linear groups. The example
in \S\ref{sec:15.7} realizes \(j(n+1)\) for \(n\ge4\), so it
remains to bound \(v(H)\) for those groups.

We first need a uniform estimate, including the loss from rounding
the permutation degree. On \(4^i\) letters the iterated wreath product
of \(\mathfrak S_4\) has order \(\beta^{4^i-1}\), by induction starting
at \(i=0\). For each base-four digit \(r\) in place \(i\), take \(r\)
such blocks and let \(\mathfrak S_r\) permute them. The loss relative
to \(\beta^{r4^i}\) is \(\beta^r/r!\le8\) for \(0\le r\le3\).
There are at most \(1+\log_4 b\) digits, so the total loss is at
most \(8b^{3/2}\). Together with Lemma~\ref{lem:permutationorder}
this gives
\[
 \frac{\beta^b}{8 b^{3/2}}\le s(b)\le\beta^{b-1}\qquad(b\ge1).
 \tag{15.18}\label{eq:15.18}
\]
Thus for \(L(d)=(d+1)^{5/2}d!\) we have
\[
 (d+1)!\,\beta^{-d}\le j(d+1)\le 8 L(d)\,\beta^{-d}.
\]

\emph{Primitive groups.}
Let \(H\) be primitive of degree \(d\), with \(d\) large, and make
it unitary by averaging. If \([H:Z(H)]\le\exp(d/\log d)\), this
already bounds \(v(H)\) by less than \(j(d+1)\).
Otherwise Green's large primitive group theorem
\cite[Proposition~4.2]{Green} gives a normal alternating subgroup
\(\mathfrak A_t\) with \(t\gg d/(\log d)^4\).
We use the formulation and numbering of the author's preprint
cited with the published paper. Restriction is isotypic by primitivity.
Writing the multiplicity as \(b\), the nontrivial irreducible type has
degree at least \(t-1\) for large \(t\), and
\(\operatorname{Aut}(\mathfrak A_t)=\mathfrak S_t\)
\cite[Proposition~A.6]{Green}. Thus \(b(t-1)\le d\).
By Schur's lemma the centralizer \(D\) of \(\mathfrak A_t\) in \(H\)
embeds in \(\mathrm{GL}_b(\mathbb C)\), and \(H/D\le\mathfrak S_t\).

If \(b=1\), \(D\) consists of scalars, so lifting a solvable subgroup
gives \(v(H)\le j(t)\le j(d+1)\). If \(b\ge2\), use a solvable
subgroup inside \(D\) itself. Jordan's theorem in its sharp large-degree
form~\cite{Collins} gives \(v(D)\le C(b+1)!\) with an absolute \(C\),
absorbing the finitely many small degrees. Since \(b=O((\log d)^4)\)
and \(t\le d/2+1\),
\[
 v(H)\le t!\,C(b+1)!< (d+1)!\,\beta^{-d}
\]
for large \(d\), by taking logarithms. This proves the primitive
bound. Enlarging a constant for small degrees gives the uniform
estimate \(v(H)\le C_1 L(d)\beta^{-d}\) for all primitive groups.

\emph{Imprimitive irreducible groups.}
Let a system of \(k\ge2\) blocks have least block dimension \(d\),
so \(n=dk\). If \(d=1\) the diagonal kernel is abelian and
\(v(H)\le j(k)\). Otherwise the kernel of the permutation of the
blocks acts on each block through a subgroup of the corresponding
primitive block stabilizer image. Thus
\[
 \frac{v(H)}{(n+1)!\,\beta^{-n}}
 \le \frac{k! C_1^k (d+1)^{5k/2}(d!)^k}{(dk+1)!}
 \le \left(\frac{C_1(d+1)^{5/2}}{(k!)^{(d-1)/k}}\right)^k .
\]
Indeed \((dk)!/(d!)^k\ge(k!)^d\) by distributing \(d\) rows of
\(k\) distinct objects, one object per row in each labeled block.
The parenthesis tends to zero uniformly as \(dk\to\infty\) with
\(d,k\ge2\). For large \(d\) use \((k!)^{1/k}\ge\sqrt2\),
and for bounded \(d\) use \((k!)^{1/k}\to\infty\).
This proves the eventual bound for all irreducibles, and hence also
a uniform estimate \(C_2 L(n)\beta^{-n}\) for them in every degree.

\emph{Reducible groups.}
Suppose the irreducible degrees are \(d_1,\ldots,d_k\), \(k\ge2\),
of sum \(n\). Then \(v(H)\le C_2^k\beta^{-n}\prod_i L(d_i)\).
The ratios \(L(d+1)/L(d)=(d+1)(1+1/(d+1))^{5/2}\) increase for
\(d\ge1\), by differentiation. Moving one degree at a time from a
smaller part to a larger one gives
\(\prod_i L(d_i)\le L(1)^{k-1}L(n-k+1)\).
For \(k\ge3\), the ratio to \((n+1)!\beta^{-n}\) is therefore at most
\[
 C_2(C_2L(1))^{k-1}(n+1)^{3/2}(e/n)^{k-1}.
\]
Here \(n!/(n-k+1)!\ge(n/e)^{k-1}\), since the largest \(k-1\)
integers have geometric mean at least \((n!)^{1/n}\ge n/e\).
The bound tends uniformly to zero. For two parts both at least two,
use \(L(2)L(n-2)\) instead, giving a ratio \(O(n^{-1/2})\).
A single line alongside an irreducible of degree \(n-1\) costs no
index, so the bound in that case is \(j(n)\le j(n+1)\) for large \(n\).
This proves \eqref{eq:15.17}, and \eqref{eq:15.18} gives the logarithmic
estimate.
\end{proof}

For completeness the permutation quantity in \eqref{eq:15.17} can
be evaluated without enumerating subgroups (see also~\cite{SolvSeq}).
The initial values are \(s(b)=b!\) for \(1\le b\le4\). For \(b>4\)
the value of \(s(b)\) is the maximum of
\[
 s(i)s(b-i)\quad(1\le i<b),\qquad
 s(d)^k s(k)\quad(dk=b,\ d,k\ge2).
 \tag{15.19}\label{eq:15.19}
\]
These values are attained by direct and wreath products, and the
orbit and block arguments of Lemma~\ref{lem:permutationorder} suffice
unless the group is primitive. For \(b=5,7,8,9,11,13\), the two
constructions give at least \(24,144,1152,1296,6912,82944\),
respectively. Compare the table in that lemma. At \(b=8\) the bound
\(1344\) drops to \(448\). Indeed \(\mathrm{GL}_3(\mathbb F_2)\) is
perfect since the elementary transvections generate it by elimination
and each is a commutator using the third index. Its solvable subgroups
are proper and cannot have index two.

For \(b\ge16\) put \(q(b)=b^{1+\log_2 b}\). On sixteen letters
the wreath product has order \(24^5\). We have \(2q(17)<24^5\)
and \(q(19)<24^5\), since \(19^4<2^{17}\) and
\(\max(2^4 17^{21},19^{21})<24^{20}\).
On \(16\le b\le19\) let the remaining letters permute independently,
so the construction gives at least \(2q(b)\). Thereafter add four
letters at a time with an independent \(\mathfrak S_4\), since
\((\log q)'(x)=(1+2\log_2 x)/x\le9/16\) for \(x\ge16\)
and \(\exp(9/4)<24\). Thus a primitive solvable group never attains
\(s(b)\) for \(b>4\), proving \eqref{eq:15.19}.

The equality cases depend on whether \(j(n)\) and \(j(n+1)\)
coincide. The range here is still that of the asymptotic argument
for \eqref{eq:15.17}. The threshold \(25\) in the normal problem
does not give a starting dimension for this assertion.
\begin{corollary}[Equality without normality]\label{cor:extremal}
For all sufficiently large \(n\), the least polycyclic index of \(\Pi\)
equals \(f(n)\) if and only if
\[
 \Pi/R\cong\mathfrak A_m\quad\text{or}\quad
 \Pi/R\cong\mathfrak S_m,\qquad
 m\in\{n,n+1\},\qquad j(m)=j(n+1).
\]
All the indicated quotients occur. Excluding the two quotients
of degree \(n+1\), the sharp upper bound is \(j(n)\).
\end{corollary}
\begin{proof}
We first show that \(v(\mathfrak A_b)=j(b)\) for \(b\ge2\).
Intersection with \(\mathfrak A_b\) gives a solvable subgroup of
order at least \(s(b)/2\). For the reverse bound induct from \(2,3,4\).
For an intransitive group consider the product of its orbit images.
If any image contains an odd permutation, the sign cuts the order of
the product in half. Otherwise apply induction on an orbit of size
at least two, the trivial group being clear. For an imprimitive group
apply the same argument to the kernel of the block permutation on
its individual blocks. With \(k\) blocks of size \(d\) this gives
an order bound \(s(k)s(d)^k/2\) for the group. The primitive bounds
just proved are at most \(s(b)/2\) except possibly for \(b=5\).
Here every proper subgroup of \(\mathfrak A_5\) has index at least
five by simplicity and \(4!<60\), as required.

Also \(j(b)>j(b-2)\) for \(b>4\). Otherwise a solvable subgroup
of order \(s(b)=b(b-1)s(b-2)\) is transitive on ordered pairs of
distinct letters, by bounding their stabilizers. This forces primitivity,
which we just excluded.

For a finite complex linear group \(H\) of large degree \(n\) attaining
\(j(n+1)\), inspect the proof of Theorem~\ref{thm:unrestricted}.
In the primitive case only multiplicity one with \(j(t)=j(n+1)\)
survives. Thus \(t=n\) or \(n+1\), and the quotient by the scalar
centralizer contains \(\mathfrak A_t\) inside \(\mathfrak S_t\).
This quotient has trivial radical, so it is \(H/\operatorname{Rad}(H)\).
The other cases with possible equality are a system of lines or a line
plus an irreducible summand. Both require \(j(n)=j(n+1)\). This proves
the classification whenever \(j(n)<j(n+1)\).

If \(j(n)=j(n+1)\), in these last two cases pass to the permutation
image on the sum-zero hyperplane or to the image on the irreducible
summand, respectively. Both have degree \(n-1\) and the kernel is
abelian. Quotienting by a solvable normal subgroup preserves both
\(v\) and the quotient by the radical, by taking full preimages.
Now \(j(n-1)<j(n)\), so the case just proved in degree \(n-1\)
gives the conclusion, which passes to \(\Pi\) by \eqref{eq:15.14}.
The converse follows from \(v(\mathfrak A_m)=v(\mathfrak S_m)=j(m)\).
Either permutation group acting on the sum-zero lattice of rank
\(m-1\) realizes the corresponding quotient, with a trivial lattice
direction added if \(m=n\).

For the last assertion we return to the \emph{real} lift \(F\). In the primitive
case on its complexification, multiplicity one now forces \(t\le n\)
when the large alternating subgroup occurs. The bounds for small index over the center
and for higher multiplicity are \(o(j(n))\) by the same factorial
comparison. A system of lines costs at most \(j(n)\). For \(k,d\ge2\)
the imprimitive bound is also \(o(j(n))\). Indeed the parenthesis
in that estimate is at most \(\exp(-c d)\) for some \(c>0\) and
large \(dk\), by the same two cases, absorbing the extra factor
\(n+1\) when comparing with \(j(n)\).

If \(F\) has a real invariant line or plane, its action there is
solvable by orthogonality, so projection to the complement suffices.
Otherwise a real splitting has dimensions \(a,n-a\ge3\). By
Theorem~\ref{thm:unrestricted} and Jordan's theorem in bounded degrees,
the uniform estimate \(C_3 L(a)\beta^{-a}\) applies to all finite
linear groups. The product estimate is therefore at most
\(C_3^2 L(3)L(n-3)\beta^{-n}=o(j(n))\).
Finally, for a real irreducible with reducible complexification, one
complex summand of dimension \(n/2\) is faithful and gives the same
strict saving. The degree-\(n\) lattice example above attains \(j(n)\).
\end{proof}

\begin{corollary}\label{cor:hirsch}
Theorem~\ref{thm:indices} holds for all virtually polycyclic groups of
Hirsch length \(n\) with no nontrivial finite normal subgroup. The
extremal values in that theorem, Theorem~\ref{thm:unrestricted}
and Corollary~\ref{cor:extremal} are unchanged in this class.
\end{corollary}
\begin{proof}
The construction in \S\ref{sec:15.1} gives a normal finite-index
poly-\(\mathbb Z\) subgroup \(H\) without using the affine action.
Its series has length \(n\) by the definition of Hirsch length.
Indeed intersection with a subgroup of finite index preserves the
number of infinite cyclic factors, since each image has finite index
in the corresponding factor. For \(n=0\) the
group is finite and hence trivial under our hypothesis. For \(n>0\)
the arguments from \S\ref{sec:15.2} on use only this length,
\eqref{eq:15.6} and the group properties of \S\ref{sec:15.1}.
In particular \(S\) in \S\ref{sec:15.6} is infinite by finite index.
All the crystallographic witnesses belong to this class.
\end{proof}

\subsection{Actions with a finite kernel}\label{sec:15.9}

For an abstract crystallographic action the kernel is finite by properness.
By \eqref{eq:15.6} applied to the faithful image it contains every finite
normal subgroup. Its size cannot be bounded in terms of dimension.
For fixed \(n\ge0\) and \(k\ge1\), let
\[
 \widetilde\Pi_k=\mathbb Z^n\times\mathfrak A_5^k
\]
act by translations through the first factor. The quotient is compact,
and each of the finitely many translations returning a compact set has
just \(60^k\) lifts. Thus the action is proper.

Each projection of a polycyclic subgroup to a simple factor is solvable,
hence proper. A proper subgroup of \(\mathfrak A_5\) has index at least
five, since its coset action is faithful by simplicity and \(4!<60\).
The joint image has order at most \(12^k\), so the index is at least
\(5^k\). Equality holds for \(\mathbb Z^n\times\mathfrak A_4^k\),
since \(\mathfrak A_4\) has a normal Klein four group with cyclic quotient.
With normality required, all projections are trivial and the minimum
is \(60^k\), attained by the translations. The same minimum holds for
torsion-free and for poly-\(\mathbb Z\) subgroups by the free coset
action of \(\mathfrak A_5^k\). Thus even with a fixed translation image
the quantitative conclusions do not extend to arbitrary finite kernels.

\section*{Formalization}
\addcontentsline{toc}{section}{Formalization}
The archived Stage-1 Lean~4 companion treats part of the finite
algebraic argument in an earlier text. Its 121 theorems in 14 subject
modules cover finite permutations and descent at block boundaries, tensor
allocation, Clifford and Hessian identities, and selected finite weight
and orbit calculations. It does not formalize the quantitative index
results in Chapter~\ref{ch:15}. The main theorem, the dimension theorem,
the logarithm lemma and the weight condition remain outside this
formalization, as do the geometric and topological arguments in
Chapters~1--3, 6--11 and 13--14.

\section*{Verification}
\addcontentsline{toc}{section}{Verification}
The finite checks in \texttt{verify.py} are independent of the Lean proofs.
They include the algebraic identities, inequalities and finite models
for the earlier chapters. For Chapter~\ref{ch:15} they also test prime
valuations, character orbits, congruence kernels, transfer and finite
lifts. In dimensions through \(128\) they compare \(M(n)\) with the least
common multiple of the witness orders from \S\ref{sec:15.6}.
The finite comparison in Proposition~\ref{prop:realfinite} uses
\eqref{eq:15.16} through degree \(70\). The script checks all its
entries, the four reported maxima and the degree-\(24\) comparison
in \S\ref{sec:15.7}. It also tests \eqref{eq:15.19}.
The main and dimension theorems and the eventual equality
\eqref{eq:15.17} require no numerical verification.

\clearpage
\pdfbookmark[1]{Author Contributions and Disclosure}{contributions}
\section*{Author Contributions and Disclosure}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}